\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=158mm,textheight=241mm,centering,headheight=14pt]{geometry}
\usepackage{amssymb,mathtools,booktabs,array,tabularx}
\usepackage[mathscr]{euscript}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{23,52,92}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\tikzset{proof diagram/.style={font=\small,align=center},
 inputbox/.style={draw=ink!60,line width=.45pt,fill=ink!2,text width=40mm,
   minimum height=11.5mm,inner sep=2pt},
 resultbox/.style={inputbox,draw=ink,line width=.65pt,fill=ink!7},
 arr/.style={-{Stealth[length=1.9mm,width=1.4mm]},ink,line width=.48pt}}
\usepackage[unicode,colorlinks,allcolors=ink,hypertexnames=false,pdflang=en]{hyperref}
\hypersetup{bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
 pdfauthor={Ziwei Hong and Mo Li},
 pdftitle={Primes, Liouville sums and the distribution of prime factors on Gaussian lines},
 pdfkeywords={Gaussian integers, Liouville function, prime values of quadratic polynomials, Hecke characters, distribution of prime factors}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.7\linespacing\@plus.25\linespacing}{.28\linespacing}%
  {\normalfont\bfseries\raggedright}}
\makeatother

\newcommand{\N}{\mathrm N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\OOm}{\mu_{\OO}}
\newcommand{\LLm}{\Lambda_{\OO}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\1}{\mathbf 1}
\newcommand{\Sf}{\mathfrak S}
\newcommand{\ee}{\mathfrak e}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\bbI}{\mathfrak b}

\newcommand{\ppI}{\mathfrak p}
\newcommand{\ddI}{\mathfrak d}
\newcommand{\fff}{\mathfrak f}

\newcommand{\cH}{\mathcal H}

\newcommand{\cW}{\mathcal W}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\ad}{\mathrm{adm}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\isec}[1]{Section~\ref{#1}}
\newcommand{\Corref}[1]{Corollary~\ref{#1}}
\newcommand{\Tref}[1]{Theorem~\ref{#1}}
\newcommand{\Lref}[1]{Lemma~\ref{#1}}
\newcommand{\Pref}[1]{Proposition~\ref{#1}}
\newcommand{\Href}[1]{Hypothesis~\ref{#1}}

\title[Prime factors on Gaussian lines]
{Primes, Liouville sums and the distribution of\\
prime factors on Gaussian lines}
\author[Ziwei Hong]{Ziwei Hong\textsuperscript{1}}
\address{\llap{\textsuperscript{1}\enspace}School of Mathematics,
Renmin University of China, Beijing, China\newline
\hspace*{\parindent}School of Mathematics and Statistics,
University of New South Wales, Sydney, Australia}
\email{\href{mailto:ziwei.hong@unsw.edu.au}{ziwei.hong@unsw.edu.au}}
\author[Mo Li]{Mo Li\textsuperscript{2}}
\address{\llap{\textsuperscript{2}\enspace}The Chinese University
of Hong Kong, Shenzhen, China}
\email{\href{mailto:limof1995@gmail.com}{limof1995@gmail.com}}
\date{}

\begin{document}

\begin{abstract}
We count the prime values of $n^2+m^2$ and estimate the sums of the
Liouville and M\"obius functions over these norms. On each line
$1\le m\le H$ we maximize the absolute error over all subintervals
of $[N,2N]$. For $N^{\frac{1}{3}-\frac{1}{1000}}\le H\le N$ the sum
of the maximal errors is $O_A(NH(\log N)^{-A})$ for every $A>0$.
The saving below the exponent $\frac{1}{3}$ comes from summing over
small cofactors before forming a mean square for quadratic roots.

We also determine the positive moments over $m$ of the number
of $n$ for which $\Omega(n^2+m^2)=j$. With $v=\log\log(N^2)$, the
moment of order $q$ changes behaviour at
$j-1=\min\{5,2^{\frac{q+1}{2q}}\}v$. At the critical order
$q_0=\frac{\log 2}{\log(25/2)}$ the primes $2$ and $5$ give the same
exponential rate. If $\frac{j-1}{v}$ tends to a fixed number greater
than $5$ and we give each line weight proportional to its count
raised to the power $q_0$, then $\frac{2v_2(m)}{j-1-5v}$ is
asymptotically uniform on $[0,1]$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a fixed positive integer $m$, it is conjectured that $n^2+m^2$
is prime for infinitely many positive integers $n$. The case $m=1$
is one of Landau's problems. It is also unknown whether the number
of prime factors of $n^2+1$, counted with multiplicity, is as often
odd as even. In this paper we consider both questions on averaging
over $1\le m\le H$. Our aim is to take $H$ as small as possible
while allowing $n$ to run over a different subinterval of $[N,2N]$
on each line.

These two questions concern the same polynomial
\[
 P_m(I,w)=\sum_{n\in I\cap\Z}w^{\Omega(n^2+m^2)},
\]
where $\Omega(a)$ is the number of prime factors of $a$ counted
with multiplicity. Indeed, the coefficient of $w$ counts the primes,
whereas $P_m(I,-1)$ is the sum of the Liouville function
$\lambda(a)=(-1)^{\Omega(a)}$. We obtain an expansion for
$P_m(I,w)$ which is uniform on the unit circle. The coefficient
of $w^j$ counts the norms having exactly $j$ prime factors.

\subsection{Main results}
Throughout the paper we write
\[
 X=N^2,\qquad L=\log N,\qquad \ell=\log X.
\]
For a subinterval $I$ of $[N,2N]$, with either convention at the
endpoints, let
\[
 \pi_m(I)=\#\{n\in I\cap\Z:n^2+m^2\ \text{is prime}\}.
\]
Let $\rho_m(p)$ be the number of solutions of $a^2+m^2\equiv0\bmod p$
and put
\[
 \Sf(m)=\prod_p\frac{1-\frac{\rho_m(p)}{p}}{1-\frac{1}{p}},
 \qquad \mathcal L_m(I)=\Sf(m)\int_I\frac{\dd x}{\log(x^2+m^2)}.
\]
The product is taken in increasing order of the primes. For $p\nmid m$
we have $\rho_m(p)=1+\chi_{-4}(p)$, while $\rho_m(p)=1$ for $p\mid m$.
In particular $\Sf(m)$ depends only on the prime divisors of $m$.

The range in our first theorem extends below $N^{\frac{1}{3}}$
by a fixed power of $N$. The supremum in each sum is taken separately
for every $m$.

\begin{thm}\label{thm:lines}
Let $A>0$ be fixed. Uniformly for
\[
 N^{\frac{1}{3}-\frac{1}{1000}}\le H\le N
\]
we have
\begin{align}
 \sum_{m\le H}\sup_{I\subset[N,2N]}
   \big|\pi_m(I)-\mathcal L_m(I)\big|
       &\ll_A NH L^{-A},\label{eq:introprimes}\\
 \sum_{m\le H}\sup_{I\subset[N,2N]}
   \left|\sum_{n\in I\cap\Z} f(n^2+m^2)\right|
       &\ll_A NH L^{-A},\label{eq:introsigns}
\end{align}
where $f$ is the Liouville function $\lambda$ or the M\"obius function $\mu$. In
\eqref{eq:introsigns} one may also restrict the inner sum to
$(n,m)=1$.
\end{thm}

In particular, given $B,C>0$, both errors are $O(NL^{-C})$
simultaneously for every $I$ and all but $O_{B,C}(HL^{-B})$
values of $m$. This follows on taking $A>B+C$. The exceptional
set may contain any prescribed ordinate, in particular $m=1$,
for every $N$.

\subsection{A phase transition in the moments}
For $j\ge1$ put
\[
 C_{j,m}(I)=[w^j]P_m(I,w),\qquad
 P_{j,m}(I)=\frac{C_{j,m}(I)}{|I|},\qquad
 \mathcal M_q=\frac{1}{H}\sum_{m\le H}P_{j,m}(I)^q .
\]
Here we count all pairs, including those for which $(n,m)>1$.
The first moment is the density of norms with $j$ prime factors
in the rectangle. For large $j$ this density can be much larger
than the corresponding density on almost every line. The moments
of order $q$ allow us to identify which lines account for the
difference.

For $p>1$ define
\begin{equation}\label{eq:ratefn}
 \mathcal I_p(r)=
 \begin{cases}
   1-r+r\log r,&0\le r\le p,\\
   1-p+r\log p,&r\ge p,
 \end{cases}
 \qquad 0\log 0=0.
\end{equation}
The second branch is the tangent to the first at $p$. Write
\[
 v=\log\log X,\qquad k=j-1,\qquad r=\frac{k}{v},\qquad
 \kappa_q=\min\left\{5,2^{\frac{q+1}{2q}}\right\},\qquad
 q_0=\frac{\log 2}{\log(25/2)} .
\]
For any prime $p$ we use $v_p$ for the $p$-adic valuation.

\begin{thm}\label{thm:momintro}
Fix $B,R,q>0$. Let $N^{\frac{997}{3000}}\le H\le N$ and let
$I\subset[N,2N]$ be an interval of length at least $NL^{-B}$.
Uniformly for integers $0\le k\le Rv$ we have
\begin{equation}\label{eq:introMq}
 \log\mathcal M_q=-qv\,\mathcal I_{\kappa_q}(r)
                  +O_{B,R,q}(1+\log v).
\end{equation}
Suppose further that $r\to r_0>5$, and choose an ordinate $m\le H$
with probability proportional to $C_{j,m}(I)^q$. Then
\[
 \frac{2v_2(m)}{v}\ \Longrightarrow\
 \begin{cases}
  0, & 0<q<q_0,\\
  \operatorname{Unif}[0,r_0-5], & q=q_0,\\
  r_0-\kappa_q, &q>q_0 .
 \end{cases}
\]
At $q=q_0$ we have, more generally,
\begin{equation}\label{eq:introUnif}
 \frac{2v_2(m)}{k-5v}\ \Longrightarrow\ \operatorname{Unif}[0,1]
 \qquad\text{if}\qquad \frac{k-5v}{\sqrt{5v}}\longrightarrow+\infty .
\end{equation}
\end{thm}

To see why two primes enter the answer, observe that
$v_2(n^2+m^2)\le 2v_2(m)+1$. Thus a large contribution from $2$
requires an ordinate divisible by a large power of $2$. By contrast,
$5$ is the least split prime and its valuation in $n^2+m^2$ is
unbounded on every line. For instance, when $r\to3$, \Corref{cor:rate}
gives, for all but $o(H)$ ordinates,
\[
 \frac{P_{j,m}(I)}{\mathcal M_1}
       = L^{\,1-3\log(3/2)+o(1)}=o(1).
\]

The critical order is particularly instructive. The contribution
from $2v_2(m)\sim bv$ is governed by the minimum in \eqref{eq:qmin}.
At $q=q_0$ every $b$ between $0$ and $r-5$ gives the same exponent
when $r>5$. To deduce \eqref{eq:introUnif} we need the leading
constants for the individual values of $v_2(m)$. We show in
\isec{sec:critorder} that these constants agree throughout the
interior and that the two end ranges have negligible total mass.
\Tref{thm:sharpmoment} gives the full asymptotics for $\mathcal M_q$,
including the range $k-\kappa_qv=O(\sqrt v)$.

\subsection{Dependence of the results}
Both main theorems follow from the expansion
\eqref{eq:mainmax} for multiplicative weights on Gaussian ideals.
For the prime count we need its linear coefficient. The proof of
\Tref{thm:momintro} uses the same error estimate for coefficients
whose indices grow with $N$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[proof diagram]
\node[inputbox] (a) at (-5,0) {Angular sums\\\eqref{eq:pntproj}, \S\ref{sec:zerofree}};
\node[inputbox] (b) at (0,0) {Spectral estimate\\\eqref{eq:spectral}, \S\ref{sec:specend}};
\node[inputbox] (c) at (5,0) {Counting in a strip\\\Pref{prop:fine}, \S\ref{sec:fineproof}};
\node[inputbox] (d) at (-5,-1.7) {Projection\\\Pref{prop:zero}};
\node[inputbox] (e) at (0,-1.7) {Bilinear estimates\\\Pref{hyp:res}, \S\ref{sec:auxbil}};
\node[inputbox] (f) at (5,-1.7) {Joint mean square\\\Pref{prop:joint}};
\node[inputbox] (g) at (2.5,-3.35) {Remainder\\\Corref{cor:res}};
\node[inputbox] (h) at (-5,-3.35) {Selberg--Delange\\\Pref{prop:SD}};
\node[resultbox,text width=68mm] (i) at (0,-5.1) {Uniform expansion on horizontal lines\\
\Tref{thm:main} and \Corref{cor:complete}};
\node[resultbox,text width=60mm] (j) at (-3.65,-6.95) {Primes and cancellation\\\Tref{thm:lines}, \S\ref{sec:finishlines}};
\node[resultbox,text width=60mm] (k) at (3.65,-6.95) {Moments and the critical law\\\Tref{thm:momintro}, \S\S\ref{sec:typical}--\ref{sec:sharp}};
\draw[arr] (a)--(d);
\draw[arr] (d)--(h);
\draw[arr] (b.south)--([xshift=-8mm]f.north);
\draw[arr] (c)--(f);
\draw[arr] (e.south)--([xshift=-9mm]g.north);
\draw[arr] (f.south)--([xshift=9mm]g.north);
\draw[arr] (h.south)--([xshift=-26mm]i.north);
\draw[arr] (g.south)--([xshift=22mm]i.north);
\draw[arr] ([xshift=-21mm]i.south)--(j.north);
\draw[arr] ([xshift=21mm]i.south)--(k.north);
\end{tikzpicture}
\caption{The proof in the range $H\ge N^{\frac{997}{3000}}$.
Arrows point from an estimate to its application.}\label{fig:lines}
\end{figure}

Sections~\ref{sec:ang}--\ref{sec:sd} reduce the expansion to four
estimates. The first, \eqref{eq:pntproj}, is proved in
\isec{sec:zerofree}. The count of \Pref{prop:fine} occupies
Sections~\ref{sec:special}--\ref{sec:refine}. The spectral and
bilinear estimates are proved in Sections~\ref{sec:auxspec}
and~\ref{sec:auxbil}, respectively. We assemble these results in
\Corref{cor:complete} on page~\pageref{cor:complete}. Readers interested
in the distribution of prime factors may proceed from
\isec{sec:consequence} and that corollary to \isec{sec:sathe}.

\subsection{Earlier work}\label{sec:sources}
Fouvry and Iwaniec \cite[Theorem~1]{FI} obtained an asymptotic
formula for the sum of $\Lambda(n^2+m^2)$ over $n^2+m^2\le X$ with
an arbitrary bounded weight on $m$. The error term in their theorem
is $O_A(X(\log X)^{-A})$. When the weight is supported on $m\le H$
and $H\le N^{1-\eps}$ this error exceeds the area of the rectangle.
For results on sparse sets of ordinates, subject to conditions on
the support and concentration of the coefficients, we refer to
Merikoski \cite[Theorem~1.3]{M}.

For the family considered here, Pouly \cite[Theorem~1.1]{P}
gives estimates with an arbitrary power saving in $\log N$ for
$H\ge N^{\frac{427}{1115}+\eps}$, with a logarithmic weight on the
primes. In \cite[Theorem~1.2]{P} he also obtains cancellation for the Liouville
and M\"obius functions when $H\ge N^{\frac{1}{3}-o(1)}$. The distribution
of the number of prime factors and the valuations at small primes
in this latter range is studied for binary quadratic forms in
\cite{P2}.

More recently, Pouly \cite[Theorem~1.1]{P3} has given bounds in terms
of
\[
 \rho=\frac{\log\log X+\log^+(N/H^3)}{\log X},
 \qquad \log^+x=\max(0,\log x).
\]
His bounds for the mean maximal errors, normalized by $N$, are
$O(\rho^2)$ for the von Mangoldt function and $O(\rho^3)$ for
$\lambda$ and $\mu$. For $H=N^{\frac{1}{3}-\delta}$ with $\delta>0$
fixed, $\rho$ tends to $\frac{3\delta}{2}$. For
$0<\delta\le\frac{1}{1000}$, \Tref{thm:lines} gives an arbitrary
power saving in $\log N$ at this height. In our companion paper
\cite{HLsectors}, we consider a common interval on all the lines.
Summing over the ordinates before taking absolute values allows us
to treat rectangles of height $H\ge N^{\frac{7}{27}+\eps}$.

Pouly \cite[Theorem~1.1]{P2} approximates the joint law of the
number of prime factors and their small prime valuations for a
class of binary quadratic forms. The error there is measured on
the scale of the whole interval, with a fixed accuracy parameter.
When $j$ is a large multiple of $\log\log X$, the event $\Omega=j$
can itself have probability a negative power of $\log X$.
The uniform coefficient estimate \eqref{eq:cauchyc} permits a
relative asymptotic even in this range. In particular we can
compare the contributions of the different values of $v_2(m)$
to the conditional law in \eqref{eq:introUnif}.

\subsection{Outline of the proof}
To allow the intervals to vary with $m$, we first introduce arbitrary
coefficients of modulus at most one on the ordinates. Following
\cite{P,P2,Bridge}, we project these coefficients onto the additive
characters of small denominator. The projection gives rise to sums
over Gaussian ideals twisted by finite and angular characters.
At angular frequency zero the principal character yields an Euler
product depending on $m$. The resulting Selberg--Delange expansion
in \Tref{thm:main} contains the factors
$\frac{1}{\Gamma(w-\nu)}$, $\nu=0,1,\ldots$, all of which vanish
at $w=-1$. At $w=0$ the regular factor in \eqref{eq:DS} is
independent of $s$, so that only the term $\nu=0$ contributes to
the coefficient of $w$. This gives $\mathcal L_m(I)$.
Cauchy's formula allows us to take the supremum over $I$ inside
the integral on the unit circle, as in \eqref{eq:cauchyc}.

The restriction on $H$ in \Tref{thm:lines} comes from the part
orthogonal to the characters of small denominator. After applying the two bounds
of \Pref{hyp:res} the only remaining sums involve three smooth factors
of norm lengths $A\le B\le C$ and a cofactor $v$ of norm
$\N v\asymp R$, where
\[
 ABCR\asymp N^2,\qquad CR<\frac{N}{H}L^{C_*}.
\]
Since $N^2R^2\ll(CR)^3$, such a sum can occur only if
$H^3R^2\ll NL^{3C_*}$. This gives the exponent $\frac{1}{3}$ and
also shows that $R\le N^{\frac{3\delta}{2}+o(1)}$ when
$H\ge N^{\frac{1}{3}-\delta}$.

Poisson summation in the longest factor leaves products $vab$ of
the other three variables. On dividing by the greatest common
divisor $g$ of the coordinates, write
\[
 y=\frac{vab}{g}=u+\ii w',\qquad Z^2=\frac{RAB}{g^2}.
\]
The argument of the exponential sum is a multiple of
$\xi_y=\frac{u(w')^{-1}}{\N y}\bmod 1$, where the inverse is
taken modulo $\N y$. In particular $u(w')^{-1}$ is a root of
$-1$ modulo $\N y$. Since $|y|\asymp Z$ for every $v$ in the
sum, we can collect all the representations of a given $y$ before
applying Cauchy--Schwarz. The multiplicity is bounded by a divisor
function. If $S_v(j)$ denotes the resulting sum over $a,b$ with
phase $j\xi_{vab/g}$ and $d_v$ is the weight of $v$, we seek the
mean square estimate
\[
 \sum_{1\le |j|\le Z^{\frac{3}{2}}}
     \left|\sum_v d_v S_v(j)\right|^2
             \ll_\eps \frac{Z^{4+\eps}}{T},
\]
where $T$ measures the size of the changes of basis in
\Pref{prop:joint}.

We remove the primitivity condition from the nonnegative square
in \eqref{eq:positive} before expanding it. On a fixed annulus
there are at most $T^{3+o(1)}$ compatible pairs of changes of basis.
For a relative matrix $G$ with $G^tG\ne I$, the resulting problem
is to count solutions of
\[
        G(x_1x_2)=x_3x_4,\qquad x_i\in\Z[\ii],
\]
with one product restricted to a narrow strip. We apply the
two-dimensional delta method of \cite{LMV,LP,Bridge}. The main
term cancels with the corresponding term from a truncated local
density. In estimating the error we combine the periodic
coefficients before taking absolute values and retain a restriction
on the direction of the second dual product.

Write $T=Z^{\mathfrak t}$, let $U=Z^{u_*}$ be the
denominator cutoff in the local density and write the error in the
count as $O_\eps(Z^{2-\eta_*+\eps})$. By \eqref{eq:tau},
\[
 \max\left\{R,\frac{Z^2}{NH}\right\}\le Z^{\tau+o(1)},
 \qquad \tau=\frac{18\delta}{8+3\delta}.
\]
The pairs of matrices after normalization contribute a factor
$T^{1+o(1)}$ and the two cofactors a factor $O(R^2)$. Thus the
inequalities needed in \eqref{eq:joint} and \eqref{eq:transferloss}
are
\[
        \tau<\mathfrak t,\qquad 4\mathfrak t<\eta_*,
               \qquad 8\mathfrak t<u_*.
\]
For $\delta=\frac{1}{1000}$ we take
$\mathfrak t=\frac{57}{25}\delta$ and $u_*=30\delta$.
The saving in \Pref{prop:fine} is $\eta_*=\frac{23}{2500}$,
so that $\tau<\frac{9}{4}\delta<\mathfrak t$ and
$\eta_*-4\mathfrak t=\frac{2}{25}\delta$.
This gives the exponent $\frac{997}{3000}$ in \Tref{thm:lines}.
The estimates of \Pref{prop:compactcount} and \Corref{cor:middle}
give $\delta=\frac{1}{1500}$ and $\frac{1}{1200}$, respectively.

The last row of the table in \isec{sec:joint} gives the parameters
for \Tref{thm:lines}. Hypotheses~\ref{hyp:root} and~\ref{hyp:count}
enter only the alternative estimates in \Corref{cor:res}.

\subsection{Notation and sources}
The angular argument draws on \cite{Notes,Energy,Lines}. For the
local densities we start from \cite[Sections~2--11]{Bridge}.
The dependence of the multiplicity counts on the small primes
is also discussed in \cite{Guide}. In \isec{sec:localmeans} we
evaluate the limiting covariance of the prime density $\Sf(m)$
and the secondary term $B_m$ in the semiprime count directly
from the local factors.

All logarithms are natural. We write $e(t)=\exp(2\pi\ii t)$,
$\OO=\Z[\ii]$, $\N z=|z|^2$ and $\N\aaI$ for the norm of an ideal.
Sums over ordinates start at $m=1$. In the counting problem of
Sections~\ref{sec:special}--\ref{sec:refine}, $m$ denotes a modulus.

\part{Estimates on individual lines}

\section{Mean values of angular sums}\label{sec:ang}

\subsection{The angular large sieve}
Let $0<c_0<C_0$ and $C>0$ be fixed. For $1\le P\le M^{C_0}$,
we consider, as $M$ tends to infinity, the sums
\[
 A_P(k)=\frac{1}{P}\sum_{0\ne z\in\Z[\ii]}b_z\exp(\ii k\arg z),
 \qquad |k|\le CM,\quad k\in\Z,
\]
where $|b_z|\le1$ and the coefficients are supported on
$c_0\sqrt P\le |z|\le C_0\sqrt P$. The coefficients are independent
of $k$. In particular, we may restrict the sum to one generator of
each ideal. We take the arguments modulo $2\pi$. In
Sections~\ref{sec:ang}--\ref{sec:proj}, the notation $U\lesssim V$
means that $U\ll_\eps M^\eps V$ for every $\eps>0$.

For any fixed positive integer $j$, the large sieve gives
\begin{equation}\label{eq:lsangle}
 \sum_{|k|\le CM}|A_P(k)|^{2j}\lesssim 1+\frac{M}{P^j}.
\end{equation}
Indeed, on expanding $A_P(k)^j$ and collecting terms with the same
product, we obtain coefficients of size at most $P^{-j}M^{o(1)}$
by the divisor bound in $\Z[\ii]$. We further collect the terms
on each ray from the origin. There are $O(D^2)$ rays whose primitive
generator has absolute value in $[D,2D)$, each containing
$O(P^{\frac{j}{2}}/D)$ distinct products. Thus the sum of the squares of the
absolute values of the resulting coefficients is
\[
 \ll P^{-2j}M^{o(1)}
      \sum_{\substack{D\ll P^{\frac{j}{2}}\\D\ \mathrm{dyadic}}}
      D^2\left(\frac{P^{\frac{j}{2}}}{D}\right)^2
 \ll P^{-j}M^{o(1)}.
\]
The spacing of the distinct arguments is $\gg P^{-j}$, which proves
\eqref{eq:lsangle}.

For coefficients bounded by a divisor function of fixed order, we
may replace $M^{o(1)}$ in this argument by a power of $\log(2M)$.
To see this, write $P$ for the norm length after convolution and
suppose that $|b_z|\le\tau_h(\N z)$. Write $z=gv$ with $g\ge1$ an
integer and $v$ primitive. For a given $v$ and an admissible $g$,
the number of multiples of $v$ in the annulus is $O(g)$. Hence,
before division by $P$, Cauchy--Schwarz on each ray gives
\[
 \sum_{v\ \mathrm{primitive}}\left|\sum_g b_{gv}\right|^2
 \ll \sum_{g\ll\sqrt P}g\,\tau_h(g)^4
       \sum_{\N v\asymp P/g^2}\tau_h(\N v)^2
 \ll P(\log(2P))^{O_h(1)}.
\]
The last estimate follows from the usual divisor moment bounds,
since an integer $n$ has $O(\tau_2(n))$ representations as a Gaussian
norm.

\subsection{Large values}
Suppose that $P\le M$, and let $R$ denote the number of integers
$|k|\le CM$ for which $|A_P(k)|\ge V$. We shall use the bound
\begin{equation}\label{eq:quicknew}
 RV^4\lesssim V^2+\left(\frac{M}{P}\right)^{\frac{1}{3}}
                  V^{\frac{4}{3}}+MP^{-\frac{7}{5}}
\end{equation}
of \cite[(1.9)]{Energy}. We include a derivation in the proof of
\Lref{lem:trunc} below.

For a smooth radial weight and $k\ne0$, \eqref{eq:pairproj} below
with $j=2$ gives $|A_P(k)|\lesssim M^{\frac{1}{7}}P^{-\frac{2}{7}}$.
Thus on any nonempty level of the nonzero frequencies we have
\[
 \left(\frac{M}{P}\right)^{\frac{1}{3}}V^{\frac{4}{3}}
 \lesssim M^{\frac{1}{3}+\frac{4}{21}}P^{-\frac{1}{3}-\frac{8}{21}}
          =M^{\frac{11}{21}}P^{-\frac{5}{7}}.
\]
For $M^{\frac{11}{15}+\sigma}\le P\le M$ with $\sigma>0$ fixed,
each term in \eqref{eq:quicknew} therefore gives a power saving.
Summing over dyadic $V$ gives the same conclusion for the fourth
moment over $0<|k|\le CM$. For $P\ge M$ this follows at once from
the pointwise bound and \eqref{eq:lsangle} with $j=1$.
In particular,
$\frac{11}{15}<\frac{17}{23}<\frac{3}{4}$, and if
$M=X^{\frac{17}{50}+o(1)}$, then $X^{\frac{1}{4}}=M^{\frac{25}{34}+o(1)}$
with $\frac{25}{34}-\frac{11}{15}=\frac{1}{510}$.

For the products of angular sums in \isec{sec:ang}, the coefficients
need not be smooth. We shall obtain a fourth moment estimate for
shorter sums by restricting to frequencies at which we have a
pointwise saving.

\begin{lem}\label{lem:trunc}
Let $\sigma,\rho>0$ be fixed. If $P\ge M^{\frac{11}{16}+\sigma}$,
then for some $c>0$ depending only on $\sigma,\rho,c_0,C_0$ and $C$,
\begin{equation}\label{eq:trunc}
 \sum_{\substack{|k|\le CM\\ |A_P(k)|\le M^{-\rho}}}|A_P(k)|^4
 \ll M^{-c}.
\end{equation}
\end{lem}

When $b_z=1$ throughout the annulus, $A_P(0)\asymp1$, so that the
restriction on the size of $A_P(k)$ is necessary for general
coefficients. Theorem~1 of \cite{Energy} gives the larger range
$P\ge M^{\frac{2}{3}+\sigma}$. For the range in \Lref{lem:trunc} it
suffices to use a sixth moment over primitive directions.

\begin{proof}
Suppose that \eqref{eq:trunc} fails. Along a sequence of values of $M$
tending to infinity, the left hand side is then at least $M^{-o(1)}$.
The frequencies with $|A_P(k)|<M^{-1}$ contribute $O(M^{-3})$.
By dyadic subdivision we obtain a set $W$ of $R$ frequencies with
\[
 V\le |A_P(k)|\le 2V,\qquad |A_P(k)|\le M^{-\rho}\quad(k\in W),
 \qquad RV^4\ge M^{-o(1)}.
\]
By \eqref{eq:lsangle} with $j=2$ we have $RV^4\le M^{o(1)}$.
Passing to a subsequence, we may thus write
\[
 P=M^{p+o(1)},\qquad V=M^{-\beta+o(1)},\qquad R=M^{4\beta+o(1)}.
\]
We shall pass to further subsequences whenever necessary to ensure
that the exponents below have limits. Applying \eqref{eq:lsangle}
with $j=1$ to $RV^2$ gives
\[
 0<2\rho\le2\beta\le a<\frac{5}{16},\qquad a=1-p.
\]

We estimate the additive energy of $W$ in two ways. Put
\[
 r(h)=\#\{(u,v)\in W^2:u-v=h\},\qquad
 E=\sum_h r(h)^2=M^{e+o(1)},\qquad
 F(\alpha)=\sum_{u\in W}\exp(\ii u\alpha).
\]
Let $B(h)$ be the sum $A_P(h)$ with coefficients equal to one on the
whole annulus. Choose $|\eta_u|=1$ so that
$\eta_u A_P(u)=|A_P(u)|$. Applying Cauchy--Schwarz in $z$ to
$\sum_{u\in W}\eta_u A_P(u)$ and expanding the square gives
\begin{align}
 R^2V^2&\ll R+\sum_{h\ne0}r(h)|B(h)|
        \lesssim R+E^{\frac{1}{2}}M^{\frac{a}{2}+o(1)},\label{eq:gram}\\
 e&\ge 12\beta-a.\label{eq:lowerE}
\end{align}
For the second estimate in \eqref{eq:gram} we used
\eqref{eq:lsangle} for $B$. The lower bound \eqref{eq:lowerE}
follows since $R^2V^2=M^{6\beta+o(1)}$ and $6\beta>4\beta$.

For the upper bound, we follow \cite[Lemma~11.4]{GM}. There are $E$
triples $(u,v,w)\in W^3$ with $u+v-w\in W$. Extending the sum of
squares over these triples to all of $W^3$ and expanding, we obtain
\begin{equation}\label{eq:guth}
 EV^2\le\sum_{u,v,w\in W}|A_P(u+v-w)|^2
 \le\frac{1}{P^2}\sum_{z,z'} |F(\arg(z\overline{z'}))|^3.
\end{equation}
Indeed, the sum over the three frequencies gives
$F^2\overline F$ at the argument of $z\overline{z'}$. For $D$ dyadic,
let $\mathcal P_D$ consist of the primitive Gaussian integers $v$
with $D\le|v|<2D$. For each such $v$ there are $O(P/D)$ possible
products $z\overline{z'}$ on its ray, each with at most $M^{o(1)}$
representations. The contribution from $\mathcal P_D$ is bounded by
\begin{equation}\label{eq:dyad}
 \frac{M^{o(1)}}{PD}\sum_{v\in\mathcal P_D}|F(\arg v)|^3
 \lesssim \min\left\{\frac{DR^3}{P},
              \frac{D^2+M}{PD}\sqrt{RE}\right\}.
\end{equation}
The first estimate follows from $|F|\le R$. For the second, we
apply Cauchy--Schwarz and the large sieve to $F$ and $F^2$, whose
coefficients have squared $\ell^2$ norms $R$ and $E$, respectively.

These inequalities also give \eqref{eq:quicknew} for any
$W\subset[-CM,CM]\cap\Z$ on which $|A_P|\ge V$, with $P\le M$. In fact, since $D\ll P$,
taking the geometric mean of the first bound in \eqref{eq:dyad} and
the term involving $M$ in the second bound gives
\[
 EV^2\lesssim \sqrt{RE}
                 +\frac{M^{\frac{1}{2}}}{P}R^{\frac{7}{4}}E^{\frac{1}{4}}.
\]
Unless $RV^2\ll1$, the argument of \eqref{eq:gram} gives
$R^4V^4\lesssim EM/P$. Substituting the respective bounds
$E\lesssim RV^{-4}$ and
$E\lesssim M^{\frac{2}{3}}P^{-\frac{4}{3}}R^{\frac{7}{3}}V^{-\frac{8}{3}}$
arising from the two terms above proves \eqref{eq:quicknew}.

We now use primitivity to obtain a third estimate for the sum in
\eqref{eq:dyad}. For arbitrary complex coefficients $c_v$ we claim
that
\begin{equation}\label{eq:primsix}
 \sum_{|k|\le CM}\left|\sum_{v\in\mathcal P_D}
          c_v\exp(\ii k\arg v)\right|^6
 \lesssim (M+D^6)\left(\sum_{v\in\mathcal P_D}|c_v|^2\right)^3.
\end{equation}
After cubing the inner sum, the distinct arguments are spaced by
$\gg D^{-6}$. By the large sieve, it remains to bound the sum of
squares of the coefficients collected on each ray. Conjugating the
last three factors in the expansion of this sum, we may majorize it
by the sum of absolute weights over sextuples $(v_1,\ldots,v_6)$
whose product is a nonzero rational integer. The weights on the last
three factors are then $|c_{\overline{v_j}}|$.

No inert prime divides a primitive Gaussian integer. At a split prime,
the two conjugate prime ideals occur with the same total multiplicity
in the product. We pair their occurrences bijectively. Primitivity
ensures that the two members of a pair belong to distinct factors.
The prime ideal above $2$ occurs at most once in each factor and with
even multiplicity in the product, so its occurrences can also be
paired. For $i<j$, let $\mathfrak d_{ij}$ be the product of the prime
ideals at $i$ paired with those at $j$. We then have
\[
 (v_i)=\prod_{j<i}\overline{\mathfrak d_{ji}}
              \prod_{j>i}\mathfrak d_{ij}.
\]
For each $i$ we sum the absolute weights over the at most four generators
of the ideal on the right that lie in $\mathcal P_D$. This gives a
nonnegative function of the five ideals incident to $i$. The square of its
$\ell^2$ norm is $\ll M^{o(1)}\sum_v|c_v|^2$, since a given ideal has
at most $M^{o(1)}$ ordered factorizations into five ideals. Summing the
product of these six functions over all $\mathfrak d_{ij}$ counts
each admissible sextuple at least once. Each $\mathfrak d_{ij}$
occurs in just two functions, so successive applications of
Cauchy--Schwarz give the product of their six $\ell^2$ norms.
This proves \eqref{eq:primsix}.

By duality, or by applying H\"older's inequality on $W$ with exponent
six in \eqref{eq:primsix}, we get
\[
 \sum_{v\in\mathcal P_D}|F(\arg v)|^2
 \lesssim R^{\frac{5}{3}}(M+D^6)^{\frac{1}{3}}.
\]
Multiplying by $R$ bounds the corresponding third moment. We choose a
dyadic range making the largest contribution to \eqref{eq:guth} and
write $D=M^{d+o(1)}$. Since $d\le p$, we obtain from the second and
first estimates in \eqref{eq:dyad}, respectively, and then from the
sixth moment,
\begin{align}
 e&\le 8\beta+2(a-d)_+,\label{eq:eupper}\\
 e&\le 14\beta+d-p,\label{eq:etrivial}\\
 e&\le \left(14-\frac{4}{3}\right)\beta+d-p
                       +\left(\frac{1}{3}-2d\right)_+.\label{eq:e6}
\end{align}
Here $x_+=\max\{x,0\}$.

We first show that $\beta\le\frac{a}{4}$. Otherwise
\eqref{eq:lowerE} and \eqref{eq:eupper} imply
$d\le\frac{3a}{2}-2\beta<a$. Combining \eqref{eq:lowerE} with
\eqref{eq:etrivial} and \eqref{eq:e6}, we find that
\[
 1-2a\le\min\left\{d+2\beta,\ d+\frac{2}{3}\beta+
                            \left(\frac{1}{3}-2d\right)_+\right\}.
\]
For $d\ge\frac{1}{6}$, the second expression is at most
$\frac{3a}{2}-\frac{4\beta}{3}<\frac{7a}{6}<1-2a$. For
$d\le\frac{1}{6}$, the average of the two expressions is
$\frac{1}{6}+\frac{4\beta}{3}\le\frac{1}{6}+\frac{2a}{3}<1-2a$, where the
last inequality uses $a<\frac{5}{16}$. Both cases give a contradiction.

We can now show that $e\le8\beta$. For $d\ge a$ this is
\eqref{eq:eupper}. If $\frac{1}{6}\le d<a$, we apply \eqref{eq:e6}
with $d+\frac{14}{3}\beta\le\frac{13a}{6}<p$. If $d<\frac{1}{6}$,
we apply \eqref{eq:etrivial} with
$d+6\beta\le\frac{1}{6}+\frac{3a}{2}<p$.

Returning to \eqref{eq:gram}, we see that the terms with
$|B(h)|<M^{-2}$ contribute at most $R^2M^{-2}=o(R^2V^2)$.
Hence on some dyadic level $W'$ of $B$ in $0<|h|\le2CM$ we have
\[
 \sum_{h\in W'}r(h)|B(h)|\ge M^{6\beta-o(1)}.
\]
Write $|W'|=M^{r'+o(1)}$ and $|B(h)|=M^{-\beta'+o(1)}$ on $W'$.
Bounding the sum first by $\max_{W'}|B|\sum_h r(h)$ and then by
$\max_{W'}|B|\sqrt{|W'|E}$, and using \eqref{eq:lsangle} for the
fourth moment of $B$, yields
\[
 6\beta\le8\beta-\beta',\qquad
 6\beta\le4\beta+\frac{r'}{2}-\beta',\qquad r'\le4\beta'.
\]
These inequalities force $\beta'=2\beta$ and $r'=4\beta'$.
Thus $W'$ is a level of the same type as $W$, with $\beta$ replaced
by $2\beta$. Iterating gives a contradiction to $\beta\le\frac{a}{4}$
after a bounded number of steps, since initially $\beta\ge\rho$.
The frequency interval at most doubles at each step, so the constants
in the moment bounds remain uniform for this finite iteration.
\end{proof}

\subsection{Large values on a short interval}\label{sec:group}
We apply \Lref{lem:trunc} to bound the sum over $k$ of a product
of absolute values of angular sums. The case of three factors requires a further
restriction on the size of a common set of large values. We obtain
this restriction by applying the second moment estimate on a shorter
interval of frequencies.

Let $\mathcal V$ be a set of integers in an interval of length $J$
contained in $[-CM,CM]$, where $1\le J\le M$. If $P$ lies between
two fixed positive powers of $M$, then
\begin{equation}\label{eq:sparsegram}
 \sum_{k\in\mathcal V}|A_P(k)|^2
 \lesssim 1+|\mathcal V|\frac{J^{\frac{1}{3}}}{P^{\frac{1}{2}}}.
\end{equation}
Indeed, let $\Phi$ be a fixed nonnegative smooth function of compact
support in $(0,\infty)$, with $\Phi\ge1$ on $[c_0^2,C_0^2]$. For
$\sum_{k\in\mathcal V}|a_k|^2=1$, Cauchy--Schwarz gives
\[
 \left|\sum_{k\in\mathcal V}a_k A_P(k)\right|^2
 \ll \frac{1}{P}\sum_{z\ne0}\Phi\left(\frac{\N z}{P}\right)
        \left|\sum_{k\in\mathcal V}a_k\exp(\ii k\arg z)\right|^2.
\]
The diagonal terms contribute $O(1)$. For $k\ne k'$ we have
$0<|k-k'|\le J$. Applying \eqref{eq:pairproj} below with
$q=1$, $t=0$ and $j=1$ to the smooth sum over $z$, we bound its
normalized value by $O(J^{\frac{1}{3}}P^{-\frac{1}{2}})$. Now
$(\sum_{k\in\mathcal V}|a_k|)^2\le|\mathcal V|$, and
\eqref{eq:sparsegram} follows by duality. In particular no smoothness
of the coefficients $b_z$ is required.

Suppose that $W\subset[-CM,CM]\cap\Z$ satisfies
\[
 |W|=M^{r+o(1)},\qquad |A_P(k)|=M^{-\beta+o(1)}\quad(k\in W),
 \qquad P=M^{p+o(1)}.
\]
If $2\beta<r$, fix $0<\eps<r-2\beta$ and put
$s=1-r+2\beta+\eps$. Partitioning $[-CM,CM]$ into intervals of
length $J=M^s$, we find one containing at least
$M^{2\beta+\eps+o(1)}$ elements of $W$. We apply
\eqref{eq:sparsegram} to these elements and divide by their number.
The diagonal term is then $\ll M^{-2\beta-\eps+o(1)}$. Comparing exponents
and letting $\eps$ tend to zero, we obtain
\begin{equation}\label{eq:beta}
 -2\beta\le\frac{1-r+2\beta}{3}-\frac{p}{2},\qquad
 16\beta\ge 3p-2+2r.
\end{equation}
For several sums on a common level set $W$, this argument may use a
different interval for each sum, since $r$ depends only on $W$.

\subsection{Three factors}
\begin{prop}\label{prop:three}
Let $C,\sigma,\rho>0$ be fixed, and let
$\mathcal K\subset[-CM,CM]\cap\Z$. Suppose that
$P_i\le M$ for $1\le i\le3$ and that
\[
 P_1P_2P_3\ge M^{\frac{36}{13}+\sigma},\qquad
 |A_{P_i}(k)|\le M^{-\rho}\quad(1\le i\le3,\ k\in\mathcal K).
\]
Then for some $c>0$ we have
\[
 \sum_{k\in\mathcal K}|A_{P_1}(k)A_{P_2}(k)A_{P_3}(k)|\ll M^{-c}.
\]
\end{prop}

\begin{proof}
If the assertion fails, then along a sequence of values of $M$ the
sum is at least $M^{-o(1)}$. The terms for which one of the three
factors is less than $M^{-2}$ in absolute value contribute $O(M^{-1})$.
By dyadic subdivision of the three factors and passage to a subsequence
we obtain a common level set $W\subset\mathcal K$ with
\[
 |W|=M^{r+o(1)},\qquad P_i=M^{p_i+o(1)},\qquad
 |A_{P_i}(k)|=M^{-\beta_i+o(1)}\quad(k\in W),
\]
where, on writing $S=p_1+p_2+p_3$ and
$b=\beta_1+\beta_2+\beta_3$, we have
\[
 S\ge\frac{36}{13}+\sigma,\qquad 3\rho\le b\le r.
\]
Since $p_i\ge S-2>\frac{10}{13}>\frac{11}{16}$,
\Lref{lem:trunc} gives $r<4\beta_i$ for every $i$.
If $2\beta_i\ge r$ for some $i$, the other two $\beta_j$ have sum
greater than $\frac{r}{2}$, contrary to $b\le r$. Thus
$2\beta_i<r$ for all three indices.

By \eqref{eq:lsangle} with $j=1$ we have $r-2\beta_i\le1-p_i$.
Summing this inequality and \eqref{eq:beta} over $i$ gives
\[
 3r-2b\le3-S,\qquad 16b\ge3S-6+6r.
\]
Since $b\le r$, it follows that
\begin{equation}\label{eq:nowindow}
 \frac{3(S-2)}{10}\le r\le3-S.
\end{equation}
This implies $13S\le36$, a contradiction.
\end{proof}

\subsection{Products with a bounded number of factors}
\begin{thm}\label{thm:pack}
Fix a positive integer $\ell$ and $C,\sigma,\rho>0$. Let
$\mathcal K\subset[-CM,CM]\cap\Z$. Suppose that $P_i\le M$ for
$1\le i\le\ell$ and that
\[
 \prod_{i=1}^\ell P_i\ge M^{\frac{36}{13}+\sigma},\qquad
 |A_{P_i}(k)|\le M^{-\rho}\quad(1\le i\le\ell,\ k\in\mathcal K).
\]
Then for some $c>0$ depending only on the fixed parameters we have
\[
 \sum_{k\in\mathcal K}\prod_{i=1}^\ell|A_{P_i}(k)|\ll M^{-c}.
\]
The same estimate holds if the coefficients are bounded uniformly
by $M^{o(1)}$.
\end{thm}

\begin{proof}
The product of two normalized angular sums is an angular sum whose
length is the product of the two lengths. Its coefficients are given
by convolution in $\Z[\ii]$. Since $\ell$ is fixed, the divisor bound
shows that all coefficients obtained by grouping factors in this
way are $O(M^{o(1)})$. Dividing each sum by the maximum of one and
the largest absolute value of its coefficients preserves the pointwise bound
and introduces at most a factor $M^{o(1)}$ in the final estimate.

We combine the two shortest sums as long as the product of their
lengths does not exceed $M$. The hypothesis on $\prod_i P_i$
ensures that at least three sums remain. Each has a pointwise bound
of $M^{-\rho}$ on $\mathcal K$, and the product of any two lengths
exceeds $M$.

If there are at least five sums, pair the two shortest and then
the next two. For each pair the second moment of the product is
$\lesssim1$ by \eqref{eq:lsangle}. Cauchy--Schwarz applied to the
two products, together with the pointwise bound for the remaining
sums, gives the result.

For four sums, write the lengths as $M^a,M^b,M^d,M^e$ in increasing
order. Then
\[
 a+b>1,\qquad d>\frac{1}{2},\qquad
 e\ge\frac{9}{13}+\frac{\sigma}{4},\qquad
 \frac{9}{13}-\frac{11}{16}=\frac{1}{208}.
\]
We apply H\"older's inequality with exponents $2,4,4$ to the product
of the first two sums and to the last two sums individually.
The first two moment bounds are $\lesssim1$ by \eqref{eq:lsangle},
while the fourth moment of the longest sum over $\mathcal K$ is
$\ll M^{-c}$ for some $c>0$ by \Lref{lem:trunc}.

If three sums remain, the assertion follows from \Pref{prop:three}.
\end{proof}

The restriction $|k|\le CM$ in \Tref{thm:pack} is retained in all
its variants below. For example, let $M$ be a square, take
$P_1=P_2=P_3=M$ and suppose the annulus contains $\sqrt M$. If
$b_{\sqrt M}=1$ is the only nonzero coefficient in each sum, then
$A_{P_i}(k)=M^{-1}$ for every $k$. The length and pointwise bounds
hold with $\sigma=\frac{1}{10}$ and $\rho=\frac{1}{2}$, whereas the sum
of the absolute products over $1\le k\le M^3$ is one.

For the application to horizontal lines in \isec{sec:lines}, we
may replace $\frac{36}{13}$ in \Tref{thm:pack} by $\frac{20}{7}$.
In this range the argument can be given without \eqref{eq:primsix}.
Indeed, suppose that $p>\frac{5}{7}$ in the proof of \Lref{lem:trunc}.
Since $RV^4\ge M^{-o(1)}$ and $\beta\ge\rho>0$, the first and last
terms of \eqref{eq:quicknew} are negligible. The middle term gives
$4\beta\le a$. If $d<a$, then
$d+6\beta<\frac{5a}{2}<p$, so \eqref{eq:etrivial} gives $e\le8\beta$.
The same bound follows from \eqref{eq:eupper} if $d\ge a$.
The iteration on the differences now applies unchanged, using
\eqref{eq:quicknew} also for $B$. Writing $S$ for the sum of the length exponents, we see that for four factors the largest
exponent is at least $\frac{S}{4}>\frac{5}{7}$, and for three
factors each exponent is at least $S-2>\frac{5}{7}$. This proves the
assertion in the stated range. The smaller threshold $\frac{36}{13}$
will give more flexibility in grouping the factors.

\section{Products of twisted sums over Gaussian ideals}\label{sec:proj}

The projection in \isec{sec:lines} leads to products of sums over
ideals of $\OO=\Z[\ii]$ twisted by a common angular character. To retain
the full prime and M\"obius weights in these products, we shall combine
\Tref{thm:pack} with a short convolution identity. The distinction
between the zero and nonzero angular frequencies enters through the
prime ideal theorem.

Put $X=N^2$, $L=\log N$ and $\ell=\log X$. All lengths of sums over
ideals refer to the norm. We write $\OOm$ and $\LLm$ for the M\"obius
and von Mangoldt functions on ideals of $\OO$, respectively. Let $\chi$
be a character modulo $(q)$, where $q\le L^C$, extended by zero on the
nonunits modulo $(q)$. We say that $k\in\Z$ is admissible if
$\chi(\ii)\ii^k=1$. For such $k$ the formula
\[
 \psi_k((z))=\chi(z)\exp(\ii k\arg z)
\]
is independent of the choice of generator. In sums over $k$ we indicate
this restriction by a superscript $\ad$.

\subsection{Estimates for a single twist}
For $W\in C_c^\infty(0,\infty)$, put
\[
 A(P,k,t;G)=\frac{1}{P}\sum_{\aaI}G(\aaI)\psi_k(\aaI)
  \left(\frac{\N\aaI}{P}\right)^{-\ii t}
             W\left(\frac{\N\aaI}{P}\right).
\]
We suppose that the support of $W$ lies in a fixed compact subinterval
of $(0,\infty)$ and that $\|W^{(j)}\|_\infty\ll_j L^{O_j(1)}$ for each
fixed $j\ge0$. The estimates of \cite[Section~13]{Bridge} used below
are uniform for $X^\gamma\le P\le X^C$ and $|k|+|t|\le X^C$, where
$\gamma>0$ may be arbitrarily small.

Write $T_1=2+|k|+|t|$. For $k\ne0$ and every fixed integer $j\ge0$,
we have
\begin{equation}\label{eq:pairproj}
 |A(P,k,t;1)|\ll L^{C_j}
 \left(\frac{T_1^2}{P^{j+2}}\right)^{\frac{1}{2^{j+2}-2}}.
\end{equation}
In particular, apart from the power of $L$, the bounds for $j=0,1,2$
are respectively
\[
 \frac{T_1}{P},\qquad \frac{T_1^{\frac{1}{3}}}{\sqrt P},
 \qquad T_1^{\frac{1}{7}}P^{-\frac{2}{7}}.
\]
Taking $G=\log\N$ amounts to replacing $W(u)$ by $W(u)\log(Pu)$
and hence changes only $C_j$.

For $G=\OOm$ or $\LLm$, we prove the following form of \cite[(13.4)]{Bridge}.
\begin{equation}\label{eq:pntproj}
 A(P,k,t;G)=\1_{\{G=\LLm,\ k=0,\ \chi\ {\rm principal}\}}
       \int_0^\infty W(u)u^{-\ii t}\dd u+O_D(L^{-D})
\end{equation}
for every fixed $D>0$. For $G=\OOm$ we may further restrict the norm
to an interval. In the application to \Lref{lem:blockpnt} we shall
also use \eqref{eq:pntproj} for $P\ge\exp((\log X)^{\frac{19}{20}})$.
We give the details of the uniformity in $k,t$ and $q$.

\subsection{The zero-free region and Mellin inversion}\label{sec:zerofree}
Let $\mathfrak f$ be the finite conductor of the primitive Hecke
character inducing $\psi_k$. Since $\mathfrak f\mid(q)$, we have
$\N\mathfrak f\le q^2\le L^{2C}$. Following \cite[Lemma~6.1]{P},
we show that for every fixed $C'>0$ there is a $c=c(C,C')>0$ such
that, after removal of the principal pole, $L(s,\psi_k)$ has no zeros
in
\[
 \Rea s\ge1-cL^{-\frac{3}{4}},\qquad |k|+|\Ima s|\le X^{C'}.
\]

Let $e_0$ be the order of the subgroup of units congruent to $1$
modulo $\mathfrak f$. Then $e_0\in\{1,2,4\}$ and $e_0\mid k$.
The map $u\mapsto u^{-e_0}$ on the image of the units extends to a
character of $(\OO/\mathfrak f)^\times$. Multiplying this character
by $(z/|z|)^{e_0}$ gives a Hecke character on the ideals prime to
$\mathfrak f$, since every ideal of $\OO$ is principal. The inducing
character differs from the $(k/e_0)$-th power of this character by
a character of finite order. Thus the archimedean index in the
zero-free region is $k/e_0$.

Put $\tau=\Ima s$ and $V=\max\{|k|/e_0,|\tau|\}$. For $V$ sufficiently
large we apply Coleman's zero-free region \cite{Coleman} in the form
of \cite[Theorem~2.5]{K}, passing to the conjugate character if
necessary. The denominator in that estimate satisfies
\[
 \max\{\log(2\N\mathfrak f),(\log V)^{\frac{2}{3}}(\log\log V)^{\frac{1}{3}}\}
 \ll_{C,C'}L^{\frac{2}{3}}(\log L)^{\frac{1}{3}}=o(L^{\frac{3}{4}}).
\]

When $V$ is bounded the finite conductor may still vary with $N$.
We omit the Euler factor at $(1+\ii)$ if it is present. Each odd ideal
has a unique generator congruent to $1$ modulo $(1+\ii)^3$, since the
four units represent the four invertible classes modulo this ideal.
These generators are multiplicative. On them $\psi_k$ is the product
of $(z/|z|)^k$ and a residue class character. On inflating the latter
to modulus $(8q)$, the incomplete $L$-function occurs as a factor of
the product in \cite[Section~2.7, Lemma~2.12]{M}. The width of the
zero-free region for this product is
\[
 \frac{c_1}{\log(8q(2+|\tau|)(2+|k|))}
  \gg\frac{1}{\log(2q)}\gg_C\frac{1}{\log(2L)},
\]
with at most one exceptional zero, which is real and simple and
can occur only for $k=0$. At $s=1$ the nonprincipal factors for
$k=0$ are nonzero by the nonvanishing theorem for finite-order Hecke
characters. For $k\ne0$, the character $\psi_k^2$ is nonprincipal.
The inequality $3+4\cos\theta+\cos(2\theta)\ge0$ gives, by the
Euler products, for real $\sigma>1$,
\[
 \zeta_{\Q(\ii)}(\sigma)^3 |L(\sigma,\psi_k)|^4
               |L(\sigma,\psi_k^2)|\ge1.
\]
Letting $\sigma$ tend to one from the right excludes a zero at one.
Away from $s=1$ all the factors are holomorphic in the
region, so the assertion for the product applies to each factor.

Any exceptional real zero $\beta$ in either range belongs to a
real character of finite order. By the Siegel bound for the primitive
character over the fixed field $\Q(\ii)$ \cite[Lemma~3.1]{K}, we have
for every fixed $\nu>0$
\[
 1-\beta\gg_\nu(\N\mathfrak f)^{-\nu}
            \ge q^{-2\nu}\ge L^{-2C\nu}.
\]
Taking $2C\nu<\frac{3}{4}$ excludes $\beta$ from the stated region for
large $N$, even if we replace the bound $q^2$ for the conductor by
$(8q)^2$. The implied constant may be ineffective. The omitted Euler
polynomials have no zeros for $\Rea s>0$.

To obtain bounds on the new line of integration, let $Z_k(s)$ denote
$L(s,\psi_k)$ multiplied by $(s-1)/(s+1)$ in the principal case
and by $1$ otherwise. Set $\omega=L^{-\frac{7}{8}}$ and
$s_0=1+2\omega+\ii v$. We take $C'$ larger than all the height
exponents used below, so that the branch of $\log Z_k$ obtained by
continuation from the right is holomorphic in the disc about $s_0$ of
radius $cL^{-\frac{3}{4}}/2$. On the concentric disc of radius $\omega$
the Euler product and the factor removing the pole give
$|\log Z_k|\ll\log L$. On the larger disc polynomial growth in the
conductor and height on fixed vertical strips \cite[Chapter~5]{IK}
gives $\Rea\log Z_k\ll L$. By the Borel--Carath\'eodory theorem,
$|\log Z_k|\ll L$ on the disc of half this radius. In Hadamard's
three-circles theorem at radius $4\omega$, the exponent of the latter
bound is
\[
 \frac{\log 4}{\log(cL^{-\frac{3}{4}}/(4\omega))}
        \ll\frac{1}{\log L}.
\]
It follows that $|\log Z_k|\ll\log L$ for $|s-s_0|\le4\omega$.
Cauchy's estimate therefore bounds $Z_k$, $1/Z_k$ and $Z_k'/Z_k$
by fixed powers of $L$ in $1-\omega\le\Rea s\le1+2\omega$ at the
required heights.

Write $\widehat W(s)=\int_0^\infty W(y)y^{s-1}\dd y$. By Mellin
inversion, $A(P,k,t;G)$ is the integral on $\Rea s=1+2\omega$,
with measure $\dd s/(2\pi\ii)$, of
\[
 P^{s-1+\ii t}\widehat W(s)
 \begin{cases}
  \dfrac{1}{L(s+\ii t,\psi_k)}, &G=\OOm,\\[5pt]
  -\dfrac{L'(s+\ii t,\psi_k)}{L(s+\ii t,\psi_k)},&G=\LLm.
 \end{cases}
\]
We truncate at heights $\pm X^{C+2}$ and move the contour to
$\Rea s=1-\omega$. Repeated integration by parts in $\widehat W$
makes the tails on the initial line and both horizontal integrals
negligible. For $G=\LLm$ and $\psi_k$ principal the pole at
$s=1-\ii t$ contributes $\widehat W(1-\ii t)$. In all cases the new
vertical integral is $\ll P^{-\omega}L^{O(1)}$. This proves
\eqref{eq:pntproj} in the asserted range, since
$\omega\log P\gg L^{\frac{3}{40}}$ even at the lower limit of $P$
in \Lref{lem:blockpnt}.

For the additional interval restriction on a M\"obius sum, we smooth
each endpoint over relative width $L^{-B}$. By counting lattice
squares in the resulting annuli, the change in the normalized sum is
\[
 \ll\|W\|_\infty\big(L^{-B}+P^{-\frac{1}{2}}\big).
\]
We first fix $B$ sufficiently large in terms of $D$ and the bounds
on $W$, and then apply the smooth estimate.

\subsection{Smooth angular sums}
For \eqref{eq:pairproj}, we separate residue classes modulo $(q)$
and rescale each to a translated lattice of radius $Z=\sqrt P/q$.
After division by $T_1$ the phase is locally the real part of
$c\log z$, with $|c|\asymp1$. In Poisson summation the zero frequency
vanishes upon integration over the full annulus, since $k\ne0$.
If $T_1$ is less than a sufficiently small multiple of $Z$, repeated
integration by parts bounds the remaining terms by an arbitrarily
large negative power of $Z$. For $T_1\gg Z$, the number of relevant
dual points is $O((1+T_1/Z)^2)$. For a holomorphic function $f$ the
determinant of the real Hessian of $\Rea f$ is $-|f''|^2$.
Two-dimensional stationary phase thus gives a factor $T_1^{-1}$
in each integral, yielding \eqref{eq:pairproj} for $j=0$.

To iterate this bound we work on small discs. A difference with
shift $h$ has height $T_1|h|/Z$ and normalized phase given by the
real part of a small holomorphic perturbation of a negative power
of $z$ with nonzero coefficient. Indeed, the difference quotient is
the integral of the derivative along the segment joining the two
points. On nested discs chosen in advance for any fixed number of
differences, this representation makes the derivative bounds and
nondegeneracy uniform in the length and direction of the shift.
Suppose the normalized bound for the differenced sum at height $H_1$
is $(H_1/Z)^{2u} Z^{2v-2}$, apart from powers of $L$. Averaging over
integral shifts in a square of side $U$ and applying Cauchy--Schwarz
bounds the square of the original normalized sum, up to the same type
of factor, by
\[
 U^{-2}+\left(\frac{T_1U}{Z^2}\right)^{2u} Z^{2v-2}.
\]
In fact, for $T_1|h|/Z$ less than a sufficiently small multiple of $Z$,
nonstationary phase gives $(1+T_1|h|/Z)^{-4}$, which is summable over
$h$ uniformly for $T_1\gg Z$. These shifts contribute to the first
term. At heights comparable to $Z$ we use the initial stationary
phase estimate. Balancing the two terms gives the transformation
\[
 (u,v)\longmapsto
 \left(\frac{u}{2+2u},\frac{1+u+v}{2+2u}\right).
\]
Starting with $(\frac{1}{2},\frac{1}{2})$ and iterating $j$ times proves
\eqref{eq:pairproj}. Only finitely many derivatives of the weight
are required for each fixed $j$.

For lengths exceeding the angular frequency range, a second moment
is more useful. Let $M=X^\kappa$, with $\frac{1}{3}\le\kappa<\frac{13}{36}$,
and suppose that $|t|\le X^{\frac{1}{200}}$. For $P\ge M$ we have
\begin{equation}\label{eq:duallong}
 \sum_{0<|k|\le M}^{\ad}|A(P,k,t;1)|^2
       \ll L^{C'}\frac{M}{P}+O_D(X^{-D}).
\end{equation}
This is the analogue of (17.3) and Section~24 of~\cite{Lines} with a
finite character. We apply Poisson summation in each residue class.
For $|k|\asymp J\gg\sqrt P/q$, the nonzero dual vectors $v$ contributing
to the sum have $\N v\asymp R_2=q^2J^2/P$, up to a rapidly decreasing
error. Rotating $v$ to the first coordinate axis and rescaling by
$r=|v|\sqrt P/(qJ)$, we extract $\exp(\ii k\arg v)r^{2\ii t}$. The
remaining integral is
\[
 \frac{1}{r^2}\int_{\R^2} W\left(\frac{|x|^2}{r^2}\right)
 |x|^{-2\ii t}\exp(\ii k\arg x-2\pi\ii Jx_1)\dd x .
\]
Since $|t|/J=o(1)$, stationary phase bounds this integral and each
fixed derivative in $r$ by $O(L^{C'}/J)$, where $C'$ may depend on
the order of the derivative. Fourier inversion in $\log r$ separates
the dependence on $v$ from that on $k$. By the large sieve for the
dual angular sum, the contribution of this interval to
\eqref{eq:duallong} is
\[
 \ll L^{C'}\frac{(J+R_2)R_2}{J^2}\ll L^{C''}\frac{J}{P}.
\]
The factors arising from the residue classes are absorbed by the
powers of $L$. For $J$ below a sufficiently small multiple of
$\sqrt P/q$ we use nonstationary phase on the full annulus as above.
Summing over dyadic $J$ proves \eqref{eq:duallong}.

\subsection{Products at nonzero angular frequencies}
\begin{prop}\label{prop:project}
Let $\frac{1}{3}\le\kappa<\frac{13}{36}$ and $M=X^\kappa$. For a fixed
number of smooth sums as in \eqref{eq:pntproj}, with $G_i=\OOm$ or $\LLm$,
suppose that $P_i\ge X^\gamma$, $|t_i|\le X^{\frac{1}{200}}$ and
\[
 M^{\frac{36}{13}+\eta}\le U=\prod_i P_i\ll X,
\]
where $\gamma,\eta>0$ are fixed. Then for every fixed $D>0$ we have
\begin{equation}\label{eq:prodproj}
 \sum_{0<|k|\le M}^{\ad}\prod_i |A(P_i,k,t_i;G_i)|\ll_D L^{-D}.
\end{equation}
\end{prop}
\begin{proof}
We use Heath-Brown's identity \cite{HB} for convolution on ideals.
Put $m_0=\OOm\1_{\N\le(6X)^{1/h}}$, where $h$ is a fixed positive
integer. Since $(\1_{\aaI=(1)}-m_0*\mathbf1)^{*h}$ vanishes on ideals
of norm at most $6X$, we have on this range
\[
 \OOm=\sum_{j=1}^h(-1)^{j-1}\binom hj m_0^{*j}*\mathbf1^{*(j-1)},
 \qquad \LLm=\OOm*\log\N.
\]
We may replace $6X$ by a suitable constant multiple of $X$ depending
on the supports. We insert these identities, partition the variables
dyadically with smooth weights and separate the original cutoffs by
Mellin inversion. The absolute integrals of the Mellin transforms are
bounded by fixed powers of $L$, and we may truncate the additional
imaginary parameters at a fixed multiple of $X^{\frac{1}{200}}$.
The product of the lengths is $\asymp U$. We choose $h$ sufficiently
large that each $m_0$ has length at most $M^{\frac{1}{20}}$, and
denote by $n_0$ a fixed upper bound for the resulting number of factors.

Fix $\eps>0$ with $n_0\eps<\eta/4$. Suppose first that an
$m_0$ factor has length at least $M^\eps$. By \eqref{eq:pntproj},
including the interval restriction on its norm, this factor is
$\ll_B L^{-B}$ for any fixed $B>0$, uniformly in $k$. The product
$V$ of the other lengths satisfies
\[
 V\ge M^{\frac{36}{13}-\frac{1}{20}-o(1)}
    >M^{\frac{8}{3}+\eta_0}
\]
for some fixed $\eta_0>0$. It suffices to bound the sum over $k$ of
the absolute product of these remaining factors by a fixed power of $L$.

If we can divide the remaining factors into two groups of lengths
at least $M$, the assertion follows by Cauchy--Schwarz and the
logarithmic form of \eqref{eq:lsangle} with $j=1$ for each group.
Suppose no such division is possible. A factor of length $P\ge M$
must then satisfy $P>V/M$ and is necessarily smooth. By
\eqref{eq:pairproj} with $j=0$ for this factor and Cauchy--Schwarz
for the complementary product, the sum is
\[
 \ll L^{O(1)}\frac{M}{P}\sqrt M
               \left(\frac{MP}{V}\right)^{\frac{1}{2}}
 \ll L^{O(1)}\frac{M^{\frac{5}{2}}}{V}.
\]
If all lengths are less than $M$, we multiply them in succession
until the product first reaches $M$. Write $P$ for the last length
included. The products of the lengths preceding and following it are
both less than $M$, whence $P>V/M^2$. Thus this factor is again smooth.
Applying \eqref{eq:pairproj} with $j=1$ to it and the second moment
bound to the two other products gives
\[
 \ll L^{O(1)}\frac{M^{\frac{1}{3}}}{\sqrt P}
             \left(\frac{M^2P}{V}\right)^{\frac{1}{2}}
  =L^{O(1)}\frac{M^{\frac{4}{3}}}{\sqrt V}.
\]
Both bounds save a fixed power of $M$. This proves the assertion in
the presence of an $m_0$ factor of length at least $M^\eps$.

Otherwise we estimate all factors of length less than $M^\eps$
trivially. They contribute at most a fixed power of $L$. The remaining
factors are smooth and the product $U_{\rm ret}$ of their lengths is
at least $M^{\frac{36}{13}+\frac{\eta}{2}}$. Fix
$0<\delta_1<\eta/(8n_0)$. If one of these lengths satisfies
$P\ge M^{1+\delta_1}$, Cauchy--Schwarz, \eqref{eq:duallong} and
the large sieve for the complementary product give the bound
\[
 L^{O(1)}\left(\frac{M}{P}+\frac{M^2}{U_{\rm ret}}\right)^{\frac{1}{2}}
       +O(X^{-2}),
\]
which saves a fixed power of $M$.

In the remaining case all the lengths are bounded by
$M'=M^{1+\delta_1}$. On decreasing $\delta_1$ if necessary, we have
$U_{\rm ret}>(M')^{\frac{36}{13}+\frac{\eta}{8}}$. Taking $j$ with
$(j+2)\eps>2$ in \eqref{eq:pairproj} gives a pointwise power saving
for every retained factor on the original set of nonzero frequencies.
We may therefore apply \Tref{thm:pack} with parameter $M'$ and with
$\mathcal K$ equal to this same set. In particular the pointwise
bounds are required only for $0<|k|\le M$. This proves
\eqref{eq:prodproj}.
\end{proof}

\section{Multiplicative functions and weights on the ordinates}\label{sec:block}

We group prime ideals over the same rational prime before decomposing a
weighted sum into convolutions. This allows us to impose a condition on
both coordinates of a Gaussian integer and to count prime factors of its
norm with or without multiplicity.

\subsection{Local weights}
For each rational prime $p$, let $\aaI_p$ be the part of $\aaI$ supported
on the prime ideals above $p$, and write $\N\aaI_p=p^v$. Fix an integer
$J\ge1$ and constants $1\le B_0<\sqrt2$ and $C_0$. We consider weights
of the form
\begin{equation}\label{eq:Fclass}
 \begin{gathered}
 F(\aaI)=\prod_p F_p(\aaI_p),\qquad F_p(1)=1,\qquad
 |F_p(\aaI_p)|\le\tau_J(p^v)B_0^v,\\
 F_p(\ppI)=w\qquad (\N\ppI=p>L^{C_0}),
 \end{gathered}
\end{equation}
where $\tau_J$ denotes the ordered $J$-fold divisor function and
$w\in\C$ is independent of $p$. Subject to the bound in \eqref{eq:Fclass},
the terms with $v=1$ at primes $p\le L^{C_0}$ are arbitrary, and those
with $v\ge2$ may distinguish the two primes above a split prime. We allow
$F$ to vary with $N$, uniformly in the fixed parameters, but use the same
$F$ on all horizontal lines.

For $t=\N\aaI$ the three weights
\[
 w^{\Omega(t)},\qquad w^{\omega(t)},\qquad \mu^2(t)w^{\omega(t)}
\]
have local factors $w^v$, $w$ and $w\1_{v=1}$, respectively, for $v\ge1$.
The first family satisfies \eqref{eq:Fclass} on every closed disc
$|w|\le R<\sqrt2$, and the other two on every fixed disc $|w|\le R<\infty$.
At $w=-1$ the first and third give $\lambda(t)$ and $\mu(t)$, while
the linear coefficient of the first detects primes. For any of the
three weights we may impose coprimality of the coordinates by multiplying
each $F_p(\aaI_p)$ by $\1_{(p)\nmid\aaI_p}$.

\subsection{Moments of the majorant}
The function
\[
 D(\aaI)=\tau_J(\N\aaI)B_0^{\Omega(\N\aaI)}
\]
is submultiplicative and increasing under divisibility. When $B_0>1$,
its growth on prime powers precludes a divisor bound of fixed order.
We use the following estimates to truncate the coefficients.

\begin{lem}\label{lem:envelope}
There exists $\eta>0$ such that, for $N^{\frac{1}{4}}\le H\le N$ and every
fixed $C$,
\begin{align}
 \sum_{\substack{|n|\le CN\\ 1\le m\le H}} D((n+\ii m))^{2+\eta}
       &\ll NH L^{C'},&
 \sum_{\N\aaI\le C X} D(\aaI)^{2+\eta}&\ll X L^{C'} .
\end{align}
\end{lem}

\begin{proof}
Choose $s=2+\eta$ and $u>1$ with $B_0^{su}<2$, and put
$u'=\frac{u}{u-1}$. We split each ideal according as the underlying
rational primes are at most $p_0$ or greater than $p_0$, where $p_0$
is a sufficiently large constant. By H\"older's inequality it suffices
to bound the corresponding strip averages of orders $su$ and $su'$,
respectively, by powers of $L$.

Among the primes $p\le p_0$, write $(h)$ for the product of the inert
part and the largest even power of the prime ideal above $2$ dividing
$(n+\ii m)$. The remaining exponent above $2$ is at most one and
contributes a bounded factor. Fix the part over the split primes in
this range and denote its norm by $d$. Since $h\mid m$, we have $h\le H$.
Dividing both coordinates by $h$ and counting points in the resulting
ideal lattice gives the bound
\[
 \ll \frac{NH}{h^2d}+\frac{N}{h\sqrt d}
 \ll \frac{NH}{h^2\sqrt d},
\]
where $d\ll N^2/h^2$ whenever the lattice count is nonzero.
After multiplication by the weights of order $su$, the sums over
the valuations converge by geometric decay.
Indeed, the ratios for $h$ are bounded by $B_0^{2su}/p^2$ and
those for $d$ by $B_0^{su}/\sqrt p$, with $p\ge5$ in the latter case.
The separate treatment of $2$ avoids a factor $2^{-\frac{1}{2}}$ per unit
of valuation, which would be insufficient for the full range of $B_0$.

For $p>p_0$ the prime ideals of norm greater than $N^{\frac{1}{8}}$ contribute
a bounded factor, since their number, counted with multiplicity, is
bounded. Multiply the remaining prime ideals successively, closing a
group as soon as its norm exceeds $N^{\frac{1}{8}}$. Including the last,
possibly incomplete, group, there are at most $b$ groups for some
absolute constant $b$, each of norm at most $N^{\frac{1}{4}}$. By submultiplicativity,
the weight of their product is bounded by the $b$th power of the
largest weight. Summing over all possible divisors $\ddI$ representing
such a group, we bound the strip average of order $su'$ by
\[
 \ll\sum_{\substack{\N\ddI\le N^{\frac{1}{4}}\\
                  p\mid\N\ddI\Rightarrow p>p_0}}
       \frac{D(\ddI)^{bsu'}}{\N\ddI}.
\]
Indeed, $\sqrt{\N\ddI}\le H$ absorbs the boundary term in the lattice
count. Taking $p_0>2B_0^{bsu'}$ and increasing it, if necessary, to
account for the polynomial factors in the valuations, we obtain
$1+O(1/p)$ for each Euler factor. Their product is $\ll L^{C'}$.
For the planar estimate we sum $D(\aaI)^s/\N\aaI$ over all ideals of
norm at most $CX$. The same Euler product bound applies since $B_0^s<2$.
\end{proof}

Suppose $\sum_{m\le H}|b_m|^2\le H$. By H\"older's inequality, any
subset containing a proportion $d$ of the points in the strip contributes
\[
 \ll NH L^{C'}d^{\frac{1}{2}-\frac{1}{s}},\qquad s=2+\eta,
\]
to the sum of $|b_m F((n+\ii m))|$. If a divisor $\bbI$ of $\aaI$
satisfies $D(\bbI)>L^E$, we also have
\[
 D(\aaI)^2\1_{D(\aaI)>L^E}\le L^{-\eta E}D(\aaI)^{2+\eta}.
\]
An initial increase of $J$ accommodates additional divisor weights of
fixed order on the product. In particular, we may prescribe the
accuracy of the truncations for the remainder before choosing the
parameters of the projection.

\subsection{Decomposition into blocks}
Put $Y=X^{\frac{1}{1000}}$. We first omit ideals having a factor $\aaI_p$
with either $p>Y$ and $v\ge2$, or $p\le Y$ and $p^v>Y^2$.
There are at most $v+1$ ideals of norm $p^v$. Over the indicated pairs
with $p^v\ll X$ we have
\[
 \sum_{p,v}(v+1)p^{-v}\ll L^C Y^{-1},\qquad
 \sum_{p,v}(v+1)p^{-\frac{v}{2}}\ll L^C.
\]
The first estimate follows from the second by
$p^{-v}\le Y^{-1}p^{-\frac{v}{2}}$. Each ideal of norm $d$ has
$O(NH/d+N/\sqrt d)$ multiples in the strip. Thus the number of
omitted points admits a power saving, which persists after weighting
by \Lref{lem:envelope}. The same argument applies in the plane.

The $k$ prime ideals above rational primes $p>Y$ now have distinct
prime norms. We sum over ordered $k$-tuples of such ideals with
coefficient $w^k/k!$. For $p\le Y$ we arrange the nontrivial parts
$\aaI_p$ in decreasing order of $p$, keeping each part intact.
We multiply them in this order until the norm first reaches $Y$,
then start a new block. The final block has norm less than $Y$ and
may be the unit ideal. Writing $p_{\min}(\bbI)$ and $p_{\max}(\bbI)$
for the extreme prime factors of $\N\bbI$, we have for each complete
block $\bbI$, with $p_{\min}=p_{\min}(\bbI)$,
\begin{equation}\label{eq:block}
 \begin{gathered}
 Y\le\N\bbI\le Y^3,\qquad
 \frac{\N\bbI}{\N\bbI_{p_{\min}}}<Y,\\
 p\mid\N\bbI\quad\Longrightarrow\quad p\le Y,\quad\N\bbI_p\le Y^2.
 \end{gathered}
\end{equation}
Conversely, these conditions and the inequalities
$p_{\min}(\bbI)>p_{\max}(\bbI')$ for consecutive nonempty blocks
recover the unique decomposition. Both $k$ and the number of blocks
are bounded by absolute constants. Each block carries the coefficient
$F(\bbI)$, which we truncate to $D(\bbI)\le L^E$ as above.

Before separating the blocks we smooth the lower bound on the large
prime norms to the right of $Y$ over a relative width $L^{-E_1}$.
The harmonic sum over ideals in the transition interval is
$\ll L^{-E_1}+Y^{-\frac{1}{2}}$, and the boundary term in the lattice count,
divided by $NH$, is $O(\sqrt Y/H)$. By \Lref{lem:envelope} we may
therefore attain any prescribed logarithmic accuracy. We replace the
prime indicator on each large factor by $\LLm/\log\N$ and remove
the distinctness condition. Repeated large primes, inert prime ideals
and higher prime ideal powers are covered by the preceding estimates
for prime powers, with one modification. If the underlying prime of
an added factor is $p\le Y$, this factor may overlap a small block.
Its norm then satisfies $Y<p^v\ll X$ with $v\ge2$, also for an inert
prime ideal. Using $p^{-v}\le Y^{-\frac{1}{2}}p^{-\frac{v}{2}}$ gives bounds
$\ll L^C Y^{-\frac{1}{2}}$ and $\ll L^C$ for the two sums above, respectively.
The product of the small block weights depends only on their product
ideal, a divisor of the original ideal, and so remains bounded by $D$
of the latter. Both the multiplicity of the factorizations and the
constant coefficients are bounded by divisor functions of fixed order.
The resulting error thus retains a power saving. In the projection we
may restrict the large factors to ideals coprime to $(q)$.

To separate consecutive blocks we apply Fourier inversion to a smooth
function of $\log p-\log p'$ which vanishes on the negative half-line
and at zero, equals one from $(2X)^{-1}$ to $2\log X$, and is cut off
smoothly beyond $2\log X$. Distinct primes in the blocks have logarithms
spaced by at least $(2X)^{-1}$. The $L^1$ bounds for the function and
its first two derivatives give the Fourier bound
$\ll\min(\log X,|t|^{-1},X|t|^{-2})$, of integral $O(\log X)$.
Repeated integration by parts permits truncation at $|t|\le X^4$
with an error smaller than any prescribed negative power of $X$.
The resulting imaginary powers involve only the largest and smallest
rational primes of the blocks and leave the long smooth factors
unchanged.

\subsection{Cancellation in a complete block}
\begin{lem}\label{lem:blockpnt}
Let $\bbI$ range over the complete blocks in \eqref{eq:block} with
$\N\bbI\asymp P$, allowing the restrictions $D(\bbI)\le L^E$ and
$(\bbI,(q))=1$. Let $\psi_k$ and the smooth cutoff be as in
\isec{sec:proj}, with $q\le L^C$ and $|k|\le X^C$.
If $k\ne0$ or $\chi$ is nonprincipal, the sum of $F(\bbI)\psi_k(\bbI)$
with this cutoff is $O_A(P L^{-A})$ for every fixed $A>0$.
The estimate holds uniformly upon twisting by imaginary powers of
$\N\bbI$, $p_{\max}(\bbI)$ and $p_{\min}(\bbI)$ of heights at most $X^C$.
\end{lem}

\begin{proof}
For the unrestricted coefficients we may first impose $D(\bbI)\le L^E$
with $E$ sufficiently large. Indeed, by the planar estimate of
\Lref{lem:envelope} at scale $P$ and $B_0^2<2$,
\[
 \sum_{\substack{\N\bbI\asymp P\\D(\bbI)>L^E}}D(\bbI)
 \le L^{-E}\sum_{\N\bbI\asymp P}D(\bbI)^2
 \ll P L^{C_6-E}.
\]
Put $Z_1=\exp((\log X)^{\frac{19}{20}})$. By Rankin's method, the
number of ideals in the sum with $p_{\max}(\bbI)\le Z_1$, divided by
$P$, is
\[
 \ll P^{-1/\log Z_1}\prod_{p\le Z_1}(1-p^{-1+1/\log Z_1})^{-2}
 \ll L^C\exp(-c(\log X)^{\frac{1}{20}}).
\]
For $p=p_{\max}(\bbI)>Z_1$ with $p^2\mid\N\bbI$, summing the
reciprocals of the prime powers gives the bound $O(L^C/Z_1)$ for
the same proportion. Both estimates absorb the bound $L^E$ on the
coefficients.

For the remaining ideals write $\bbI=\bbI'\ppI$ with $\N\ppI=p$
the largest prime factor of $\N\bbI$, and fix $\bbI'$. The coefficient
of $\ppI$ is $w$. The conditions in \eqref{eq:block}, together with
$p>p_{\max}(\bbI')$ when $\bbI'\ne(1)$, restrict $p$ to an interval, while
$D(\bbI)=JB_0D(\bbI')$ makes the truncation independent of $p$.
If $\bbI'$ is the unit ideal, the smallest prime is also $p$, and
we combine the two twists. In all cases the inner sum reduces to a
twisted prime ideal sum over an interval with $p>Z_1$.

We use \eqref{eq:pntproj} with the weight divided by the logarithm
of the norm. In a dyadic interval of length comparable to $T$, the
contribution from higher prime powers and inert prime ideals is
$O(\sqrt T\log^2 T)$ before normalization.
On $\Rea s=1-L^{-\frac{7}{8}}$ the saving is at least
$\exp(-cL^{\frac{3}{40}})$ even at the lower scale $Z_1$.
We smooth the endpoints on each dyadic interval over a relative width
$L^{-A'}$, with $A'$ sufficiently large, and count lattice points in
the transition intervals. Incorporating the imaginary powers in the
height of the $L$-function keeps all heights bounded by fixed powers of
$X$, and no pole occurs under the stated character condition.
Finally, the sum over $\bbI'$ introduces only fixed powers of $L$
from the truncated coefficients and from
$\sum_{\N\bbI'\le CX}\frac{1}{\N\bbI'}\ll L$.
\end{proof}

\subsection{The projection onto additive characters}\label{sec:lines}
To estimate the sum of the absolute errors on the individual lines,
we introduce arbitrary coefficients $|a_m|\le1$ for $1\le m\le H$.
For $N^{\frac{997}{3000}}\le H\le N$ and $F$ as in \eqref{eq:Fclass},
consider
\begin{equation}\label{eq:goalweighted}
 \sum_{z=n+\ii m}a_m W(n,m)F((z)),\qquad
 W(n,m)=V\left(\frac{n^2+m^2}{X}\right)U_+\left(\frac{n}{N}\right).
\end{equation}
We take $V\in C_c^\infty(\R)$ supported in $[1,5]$, with
$\|V^{(j)}\|_\infty\ll_j L^{C_j}$ for every fixed $j\ge0$.
The fixed smooth function $U_+$ is supported in $(\frac{1}{2},3)$ and equals
one on $[1,2]$. Restricting to the positive real half-plane in this
way allows weights $F$ which are not invariant under conjugation.

\subsection{Orthogonality at small denominators}\label{sec:orthog}
Write $e(t)=\exp(2\pi\ii t)$ and put $T_0=L^D$. Partition the
ordinates into $\lceil T_0^6\rceil$ consecutive intervals of equal
length up to rounding. On each interval we project $a$ orthogonally
onto the span of the functions $e(-hm/q)$, where $h/q$ runs over
the reduced fractions modulo one with $q\le T_0$. Denote the projection
by $p$ and write $a=p+b$. Orthogonality gives
\[
 \sum_{m\le H}|p_m|^2+\sum_{m\le H}|b_m|^2\le H.
\]
Distinct fractions are spaced by at least $T_0^{-2}$. Hence the Gram
matrix, normalized by the interval length, has diagonal entries one
and off-diagonal entries $O(T_0^8/H)$. As each row has $O(T_0^2)$
entries, the inverse has bounded absolute row sums. In particular,
the projection coefficients are $O(1)$ and
$\|p\|_\infty+\|b\|_\infty\ll T_0^2$.

On each interval we may subtract from $e(vm/H)$ its value at the
left endpoint when summing against $b_m e(hm/q)$. The difference
is $O(|v|T_0^{-6})$, so that $\sum_m|b_m|\le H$ gives
\begin{equation}\label{eq:ortho}
 \left|\sum_m b_m e\left(\frac{hm}{q}+\frac{vm}{H}\right)\right|
 \ll H|v|T_0^{-6}\qquad(q\le T_0).
\end{equation}
We use this estimate in two ranges of the factor lengths. The remaining
range will determine the lower bound on $H$.

The following bounds correspond to the two applications of
\cite[Lemma~12]{Bridge}.
\begin{prop}\label{hyp:res}
Let $z$ be a product of a fixed number of Gaussian factors whose norm
lengths have product $\asymp N^2$. In the sum over the factors, use
the weight $b_{\Ima z}W(\Rea z,\Ima z)$ of \eqref{eq:goalweighted}.
Put
\[
 Y_0=\frac{N}{H} L^{C_*}.
\]
The sum is $O_A(NH L^{-A})$ if one smooth factor has length at least
$Y_0$ or if the factors admit a partition into two groups each of
length at least $Y_0$. The coefficients of each group depend only on
the Gaussian product in that group. A smooth factor $w$ of length $P$
has weight $V_1(\N w/P)$, where $V_1$ is supported in a fixed compact
subinterval of $(0,\infty)$ and
$\|V_1^{(j)}\|_\infty\ll_j L^{C_j}$ for every fixed $j\ge0$.
The other coefficients are bounded by a divisor function of fixed
order times a fixed power of $L$. After prescribing the logarithmic
losses from the number of boxes and the integrals separating the
variables, one may choose $D$ and then $C_*$ sufficiently large.
\end{prop}

We prove this proposition in \isec{sec:auxbil}. After truncating the
large coefficients, we may discard common coordinate divisors
$g>L^{E'}$. Indeed, $g\mid n,m$ gives a total of $O(NH L^{-E'})$
points, to which we apply H\"older's inequality with exponents $2,4,4$
for the line weight, the divisor bound and the indicator of this set,
respectively. For the remaining $g$, detecting $g\mid m$ by additive
characters in \eqref{eq:ortho} gives the required estimate at small
denominators for the rescaled weights $b_{gj}/g$. We fix $E'$ before
choosing $D$. In the bilinear sum we separate $U_+$ in the angle and
the norm, whereas for a single smooth factor we include $U_+$ in the
test function for Poisson summation. With $Q=T_0^{\frac{3}{4}}$, the
bounds corresponding to (12.3) and (12.4) of~\cite{Bridge}, divided
by $NH$, are respectively
\[
 \big(g^2L^{-C_*}+L^{C_1}Q^{-\frac{1}{32}}\big)^{\frac{1}{2}},
 \qquad Q^{-2}+Q^3 L^{2-C_*/2},
\]
up to fixed powers of $L$.

\subsection{The principal character at zero angular frequency}\label{sec:zeroangle}
The projection gives a sum over ideal norms with local factors
depending on the ordinate. For $(\alpha)=\aaI$ and $q\ge1$ put
\[
 Z_q(\aaI)=\frac{1}{|(\OO/(q))^\times|}
 \sum_{u\in(\OO/(q))^\times}e\left(\frac{\Ima(\alpha u)}{q}\right),
 \qquad Z_1=1.
\]
This average is unchanged if $\alpha$ is multiplied by a unit or by
a rational integer coprime to $q$. For real $y$ and $t>0$ define
\[
 f_y(t)=
 \begin{cases}
 \displaystyle\frac{W(\sqrt{t-y^2},y)}{2\sqrt{t-y^2}},& t>y^2,\\[4pt]
 0,&t\le y^2.
 \end{cases}
\]
On the support we have $t\asymp X$ and $\sqrt{t-y^2}\asymp N$.
Consequently $Nf_y(Xu)$ is smooth in $u$ with fixed compact support
and derivative bounds uniform in $y$ up to powers of $L$.

\begin{prop}\label{prop:zero}
For every fixed $A>0$ and $D$ sufficiently large in terms of $A$
and the test function, the contribution of $p$ to
\eqref{eq:goalweighted} is
\begin{equation}\label{eq:mainproject}
 \frac{4}{\pi}\sum_{m\le H}a_m
 \sum_{\aaI}g_m(\aaI)F(\aaI)f_m(\N\aaI)+O_A(NH L^{-A}),
\end{equation}
where
\begin{align}
 P_{p,m}(\bbI)&=\Prb\big((U_p+\ii m)_p=\bbI\big),\qquad
 h_p=\prod_{\ppI\mid(p)}\left(1-\frac{1}{\N\ppI}\right),
 \label{eq:localprob}\\
 g_m(\aaI)&=\prod_p\frac{P_{p,m}(\aaI_p)\N\aaI_p}{h_p}.
 \label{eq:gm}
\end{align}
Here $U_p$ has Haar probability distribution on $\Z_p$. The estimate
is independent of the estimates for quadratic roots.
\end{prop}

\begin{proof}
We first evaluate the contribution of $e(-hm/q)$ on one interval
$\mathcal J$ of the partition. There are $O(T_0^8)$ such terms in the
projection. We smooth the endpoints of $\mathcal J$ inwards over
intervals of length $HL^{-C_2}$. By \Lref{lem:envelope} their total
contribution to the error is $\ll_A NH L^{-A}$ for $C_2$ sufficiently
large in terms of $A$ and $D$.

Extract from $(z)$ its entire part $\ddI$ above the primes dividing
$q$. Since $q\le L^D$, there are at most
$(CL)^{O(\log L)}=X^{o(1)}$ possible $\ddI$ of norm $\ll X$.
For those of norm greater than $Y$ the lattice bound
$O(NH/\N\ddI+N/\sqrt{\N\ddI})$ gives a power saving after summation.
We may thus restrict to $\N\ddI\le Y$ and, by \Lref{lem:envelope},
to $D(\ddI)\le L^E$, where $D(\ddI)$ denotes the majorant in
\isec{sec:block}. We also apply the decomposition of that section
to the part of $(z)$ coprime to $(q)$, making all truncations and
smooth approximations in the lattice sum before separating variables.
For the projection, $E$, $C_2$ and the precision of these approximations
may all be chosen after the exponent $D$.

Fix a generator $\alpha$ of $\ddI$. The complementary factor $u$
is a unit modulo $(q)$, so we expand $e(-h\Ima(\alpha u)/q)$ in
multiplicative characters on the unit group. At most $q^2$ characters
occur, with coefficients independent of the angular frequency and
bounded in modulus by one. We expand the smooth planar weight in
the angle and in $\log(\N z/X)$. For angular frequency $k$ and
Mellin parameter $t$, its Fourier coefficient is
\[
 \ll_j \frac{L^{C_j}}{K_0}
 \left(1+\frac{|k|}{K_0}+|t|\right)^{-j},\qquad K_0=\frac{N}{H}.
\]
Indeed, the support is covered by a bounded number of angular intervals
of length $O(1/K_0)$. After dilation of the angular variable, all
derivatives of fixed order are bounded by powers of $L$, giving the
estimate by integration by parts. Summation over the four generators
leaves only the compatible pairs $(\chi,k)$. Taking $M=X^{\frac{167}{500}}$,
we have
\[
 K_0\le X^{\frac{2003}{6000}},\qquad
 \frac{M}{K_0}\ge X^{\frac{1}{6000}}.
\]
We may therefore restrict to $|k|\le M$ and $|t|\le X^{\frac{1}{200}}$
with an error smaller than any fixed negative power of $X$.

Suppose first that $k\ne0$ and that the decomposition contains a
complete block. We apply \Lref{lem:blockpnt} to this block, obtaining
an arbitrary logarithmic saving uniformly in $k$. Expand the large
prime factors by the short convolutions of \isec{sec:proj}. All
nonsmooth factors have length $\ll X^{\frac{13}{500}}$. Since
$\N\ddI\le Y$ and the chosen block has norm at most $Y^3$, the product
of the remaining lengths is at least
\[
 X^{1-\frac{4}{1000}-o(1)}>M^{\frac{8}{3}+\eta_0}
\]
for some fixed $\eta_0>0$. The estimates in the proof of
\Pref{prop:project}, applied either to two groups or to the factor
at which the partial product first reaches $M$, bound the sum of the
remaining absolute products over $k$ by a fixed power of $L$.

If there is no complete block, the product of $\N\ddI$ and the norm
of the final block is at most $Y^2$. There is then at least one large
prime factor, and \Pref{prop:project} applies to the product of all
such factors, since
\[
 \frac{499}{500}>
 \frac{20}{7}\frac{167}{500}>
 \frac{36}{13}\frac{167}{500}.
\]
In particular, the shorter argument at the end of \isec{sec:ang}
applies. In the smooth case of \Pref{prop:project} the loss in the
length exponent from discarding short factors and enlarging the
frequency window can be taken smaller than the fixed excess over
$\frac{20}{7}$. When a long M\"obius factor is estimated separately,
the threshold for the remaining product is $\frac{8}{3}$. The sums over
$\ddI$ and the final block are bounded by the corresponding harmonic
sums.

If $k=0$ and $\chi$ is nonprincipal, we apply \Lref{lem:blockpnt}
to one complete block or \eqref{eq:pntproj} to one large prime factor.
The extra twists by powers of the largest and smallest primes occur
only on the blocks. Since $X/K_0=NH$, all these contributions together
are $\ll_A NH L^{-A}$ on choosing the precision in the individual
estimates after the fixed logarithmic losses.

It remains to evaluate the term with $k=0$ and $\chi$ principal.
We retain the discrete sum over ideal norms. To restore the original
weights we estimate the approximation errors separately in the lattice
sum and in its principal term. For the former we have used lattice
counts in the strip. For the latter the angular measure of the support
is $O(H/N)$, so the planar ideal bounds of \isec{sec:block} apply
with this factor. In particular, the planar moment estimate controls
the error at the endpoints of $\mathcal J$. This procedure introduces
no factor $M$ into the truncation errors.

The coefficient of the principal character is $Z_q(\aaI)$, since
the part of $\aaI$ complementary to $\ddI$ is a unit modulo $(q)$
and $(h,q)=1$. At fixed norm $t$ the four generators contribute the
angular measure $4\,\dd\theta/(2\pi)$. On the half-plane of positive
real part the substitution $y=\sqrt t\sin\theta$ gives
$\dd\theta=\dd y/\sqrt{t-y^2}$. Hence the main term for the chosen
interval and fraction is
\[
 \frac{4}{\pi}\sum_{\aaI}F(\aaI)Z_q(\aaI)
        \int_{\mathcal J}f_y(\N\aaI)\dd y.
\]

To sum over the projection, let $d_{h,q}$ be the coefficient of
$e(-hm/q)$ on $\mathcal J$ and let $J_1$ be the number of ordinates
in $\mathcal J$. Orthogonality and the spacing of the fractions give
\[
 J_1d_{h,q}=\sum_{m\in\mathcal J}a_m e(hm/q)+O(T_0^4),
\]
since the other $O(T_0^2)$ exponentials each contribute $O(T_0^2)$.
The ideal sum with weight $f_y$ and its derivative in $y$ are
$O(NL^{C_3})$ and $O(NL^{C_3}/H)$, respectively, with $C_3$
independent of $D$. We evaluate this sum at a fixed point of
$\mathcal J$, apply the identity for $J_1d_{h,q}$ and then restore
the ordinate $y=m$ in each summand. The total error is
\[
 \ll L^{C_3}(NH T_0^{-4}+N T_0^{12}).
\]
We have thus obtained \eqref{eq:mainproject} with $g_m(\aaI)$
replaced by the finite sum
\[
 \sum_{q\le T_0}c_q(m)Z_q(\aaI),\qquad
 c_q(m)=\sum_{h\bmod q}^{*} e\left(\frac{hm}{q}\right).
\]

We next identify the full series. For $\ppI^e\Vert(p^b)$ write
$l=v_{\ppI}(\aaI)$. Additive orthogonality on the unit group gives
the local factor of $Z_{p^b}(\aaI)$ as
\[
 \begin{cases}
 1,&l\ge e,\\
 -1/(\N\ppI-1),&l=e-1,\\
 0,&l<e-1.
 \end{cases}
\]
Under Haar probability measure on the plane over $\Z_p$, the event
that the $p$-part is exactly $\aaI_p$ has probability $h_p/\N\aaI_p$.
Conditioned on this event, the point is a generator of $\aaI_p$
times a uniform local unit. Conditioning instead on the ordinate $m$
gives the probability in \eqref{eq:localprob}. Fourier inversion in
the ordinate modulo $p^b$, with $b$ large enough to distinguish all
the prescribed valuations, thus gives
\[
 \frac{P_{p,m}(\aaI_p)\N\aaI_p}{h_p}
 =\sum_{j=0}^b c_{p^j}(m)Z_{p^j}(\aaI).
\]
The higher terms vanish by the local formula. Multiplying over $p$
gives
\begin{equation}\label{eq:Ram}
 g_m(\aaI)=\sum_{q\ge1}c_q(m)Z_q(\aaI).
\end{equation}
Both the product and the series converge absolutely for fixed
$\aaI,m$.

Finally, for each $\ppI^e\Vert(q)$ the local sum in absolute value
starts at $l=e-1$, with the factor $1/(\N\ppI-1)$ at that endpoint.
Summing the geometric tail and using submultiplicativity of $D$
together with $\sum_{\ppI\mid(p)}e_{\ppI}\log_p\N\ppI=2v_p(q)$
for $e_{\ppI}=v_{\ppI}((q))$, we obtain
\begin{equation}\label{eq:qtail}
 \sum_{\N\aaI\ll X}\frac{D(\aaI)|Z_q(\aaI)|}{\N\aaI}
 \ll L^{C_4}\frac{\tau(q)^{C_4}B_0^{2\Omega(q)}}{q^2}.
\end{equation}
Choose $0<\delta_0<1$ with $B_0^2<2^{2-\delta_0}$. Then
\[
 \sum_{q\ge1}\frac{\tau(q)^{C_4+1}B_0^{2\Omega(q)}}{q^{2-\delta_0}}
 <\infty.
\]
Using $\sum_{m\le H}|c_q(m)|\le H\tau(q)$ in \eqref{eq:qtail}
bounds the contribution of $q>T_0$ by
$O(NH L^{C_4}T_0^{-\delta_0})$. Taking $D$ sufficiently large now
gives \eqref{eq:mainproject}.
\end{proof}

\section{The contribution of three smooth factors}\label{sec:res}

Suppose that $N^{\frac{1}{3}-\delta}\le H\le N$, where
$0<\delta\le\frac{1}{1000}$ is fixed. We consider the contribution of
$b_m$ to \eqref{eq:goalweighted}. The two estimates in \Pref{hyp:res}
reduce the problem to a sum of three smooth factors of nearly equal
length and a short cofactor. We apply Poisson summation to the longest
factor, retaining the sum over the cofactor in the resulting mean square.

\subsection{The lengths of the factors}
We use the decomposition of \isec{sec:block} and fix the accuracy of
the truncations before choosing the parameters of the projection.
Expanding each large prime factor by the convolution identity with
$h=40$, we find that every nonsmooth factor has norm length
$\ll N^{\frac{51}{1000}}$. The number of dyadic boxes, the smoothing
of their endpoints and the integrals separating the variables introduce
at most fixed powers of $L$. Indeed, the bilinear estimate is uniform
in the arguments of the coefficients. For a smooth factor, each of
the finitely many derivatives of a Mellin twist introduces at most
a polynomial in the Mellin parameter, which we integrate against the
rapidly decreasing transform. The twists of large height arising from
the ordering of adjacent blocks affect only the small blocks.

Recall that $Y_0=\frac{N}{H}L^{C_*}$. In any box left by
\Pref{hyp:res} every length is less than $Y_0$. A smooth factor
of length at least $Y_0$ would give the first estimate. A nonsmooth
factor of this length would leave a complementary product of length
$\gg N^{2-\frac{51}{1000}}>Y_0$, giving the second estimate.
Set aside the second longest factor and multiply the longest by the
remaining factors in succession until the product first reaches $Y_0$.
This is possible since $N^2/Y_0^2$ tends to infinity. Both the product immediately
before this step and the complementary product immediately afterwards
are less than $Y_0$. The factor added at this step therefore has length
$\gg N^2/Y_0^2$ and is no longer than the third longest factor.

Write $A\le B\le C$ for the three largest lengths and $R$ for the product
of the other lengths. Since $AB\gg N^4/Y_0^4\gg Y_0$, a further
application of the second criterion gives
\begin{equation}\label{eq:box}
 ABCR\asymp N^2,\qquad H^2 L^{-2C_*}\ll A\le B\le C,\qquad
 CR<Y_0 .
\end{equation}
In particular, all three factors are smooth. If
$H\ge N^{\frac{1}{3}}L^{C_*+1}$, the lower bound for $A$ already
exceeds $Y_0$ and no such box occurs.

Combining the remaining factors, we obtain a cofactor $v$ of norm
$\N v\asymp R$ with coefficient $d_v$ bounded by a divisor function of
fixed order times a power of $L$. We may choose one generator for each
cofactor ideal. Put
\[
 c=\log_N C-\frac{2}{3},\qquad r=\log_N R,\qquad
 D_*=RAB\asymp\frac{N^2}{C}.
\]
The inequalities $C^3R\gg N^2$ and $CR<Y_0$ yield
$3c+r\ge0$ and $c+r\le\delta$, up to $o(1)$. Thus
\begin{equation}\label{eq:expo}
 0\le r\le\frac{3\delta}{2},\qquad
 -\frac{r}{3}\le c\le\delta-r,\qquad
 \log_N D_*=\frac{4}{3}-c.
\end{equation}
We suppress terms of size $o(1)$ in these relations between exponents.
All strict inequalities used to obtain a power saving will have a
margin independent of $N$.

\subsection{Reduction to roots of a quadratic congruence}
Denote the three smooth variables by $a,b,c'$ and their radial weights
by $W_1,W_2,W_3$, respectively. We sum over all generators of the
three ideals, absorbing the fixed multiplicity in $d_v$. Indeed,
for a fixed generator $v$ and product $n+\ii m$, the choices of the
units multiplying $a$ and $b$ determine the unit multiplying $c'$.
We write
\[
 vab=gy,\qquad g=\cont(vab),\qquad y=u+\ii w',\qquad (u,w')=1.
\]
For fixed $v,a,b$, the equation $vabc'=n+\ii m$ has a solution
$c'\in\OO$ precisely when $g\mid n$, $g\mid m$ and
\[
 \frac{n}{g}\equiv t_y\frac{m}{g}\pmod{\N y},\qquad
 t_y\equiv u(w')^{-1}\pmod{\N y}.
\]
Indeed, $w'$ is invertible modulo $\N y$ by primitivity, and the
displayed congruence makes both coordinates of
$(n+\ii m)\overline y/g$ divisible by $\N y$. In particular,
$t_y^2\equiv-1\pmod{\N y}$. Put $\xi_y=t_y/(\N y)\bmod 1$,
with $\xi_y=0$ if $\N y=1$.

The estimate for common divisors in \isec{sec:orthog} allows us to
restrict to $g\le L^{E'}$. For each such $g$ put
\[
 D_0=\frac{D_*}{g^2},\qquad Z=\sqrt{D_0},\qquad J_0=\frac{D_0H}{N}.
\]
These scales are independent of the choice of $v$ in the box.
For $m'=m/g$, Poisson summation over $n/g$ in the above progression
transforms the sum over $c'$ into
\begin{equation}\label{eq:pois}
 \frac{Ng}{D_*}\sum_{l\in\Z} e(lm'\xi_y)\,
 \cW\!\left(\frac{\N y}{D_0},\frac{gm'}{H},\frac{lNg}{D_*}\right).
\end{equation}
Here $\cW(x,t,s)$ is the Fourier transform at $s/x$ of
\[
 u\longmapsto \frac{1}{x}
 W_3\!\left(\frac{N^2}{CD_*}\frac{u^2+(Ht/N)^2}{x}\right)
 V\big(u^2+(Ht/N)^2\big)U_+(u).
\]
For $x\asymp1$ and $0\le t\le1$, this transform and its derivatives
of any fixed order decay rapidly in $s$, with constants bounded by
powers of $L$. In the term $l=0$ we use Fourier inversion in $t$
and detect $g\mid m$ by additive characters. Since $g\le T_0$,
\eqref{eq:ortho} gives a factor $T_0^{-6}$, which absorbs the fixed
powers of $L$ on taking $D$ sufficiently large.

For any fixed $\eps>0$ we may restrict the remaining sum to
$0<|l|\le N^\eps D_* /(Ng)$ by integrating by parts sufficiently
often in $u$. We separate the variables in \eqref{eq:pois} by Fourier
inversion in $\log x,t,s$, inserting smooth cutoffs independent of $v$.
The transform is integrable against any fixed polynomial weight, with
a bound of the form $L^{O(1)}$. Since
\[
 x=\frac{\N y}{D_0}=\frac{\N v}{R}\frac{\N a}{A}\frac{\N b}{B},
\]
we can incorporate the imaginary powers of the three quotients into
$d_v,W_1,W_2$, respectively. For fixed Fourier parameters the sum over
$l,m'$ now has coefficients $c_j$, with $j=lm'$, independent of
$v,a,b$. They satisfy
\begin{equation}\label{eq:coefJ}
 1\le |j|\le N^\eps J_0,\qquad
 \sum_j|c_j|^2\ll N^{\eps+o(1)}J_0 .
\end{equation}
In fact, there are at most $\tau_2(|j|)$ choices of $(l,m')$ for each
$j$. Cauchy--Schwarz and $\sum_{m'}|b_{gm'}|^2\le H$ give the second
inequality since $D_*H/(Ng)=gJ_0$ and $g\le L^{E'}$.

Put
\[
 S_v(j)=\sum_{\substack{a,b\ne0\\\cont(vab)=g}}
 W_1\!\left(\frac{\N a}{A}\right)W_2\!\left(\frac{\N b}{B}\right)
 e(j\xi_{vab/g}).
\]
Suppose that we have the bound
\[
 \sum_{1\le|j|\le N^\eps J_0}
     \left|\sum_v d_v S_v(j)\right|^2\ll D_0^2\mathcal Q^2.
\]
Applying Cauchy--Schwarz in $j$ and using \eqref{eq:coefJ}, we see
that the contribution of the nonzero frequencies in \eqref{eq:pois},
divided by $NH$, is bounded by
\begin{equation}\label{eq:transferloss}
 \frac{Ng}{D_*NH}\big(N^{\eps+o(1)}J_0\big)^{\frac{1}{2}}D_0\mathcal Q
 = N^{\frac{\eps}{2}+o(1)}\,\frac{1}{g}
                 \sqrt{\frac{D_0}{NH}}\,\mathcal Q .
\end{equation}

Uniformity over bounded families of smooth tests is
sufficient to integrate this estimate over the Fourier parameters.
By homogeneity the implied constant may be bounded by a constant
times a product of finitely many $C^j$ norms. Otherwise, for every $j$
we could choose tests of $C^j$ norm at most one for which the required
constant exceeds $j$. Together these tests form a bounded smooth
family, a contradiction. The resulting polynomial dependence on the
Fourier parameters is absorbed by the weighted integral above.

\subsection{An estimate for a fixed cofactor}
We first record the range obtained by bounding the mean square for
each $v$ separately. For this comparison we formulate the estimate of
\cite[Theorem~2 and Appendix~A]{Bridge} as a hypothesis.

\begin{hyp}\label{hyp:root}
Let $D_v=\N v\,AB/g^2$ and $\xi=4\cdot10^{-8}$. Suppose that
$\N v,g\le D_v^\xi$ and
$D_v^{\frac{1}{2}-\xi}\le A,B\le D_v^{\frac{1}{2}+\xi}$.
For $W_i$ in bounded smooth families supported on
$[\frac{1}{2},2]$, we have
\[
 \sum_{1\le |j|\le D_v^{\frac{1}{2}+\xi}} |S_v(j)|^2\ll D_v^{2-\xi}.
\]
\end{hyp}

Since $D_v\asymp D_0$, the bounds $N^2/(RC^2)\ll A\le B\le C$
and \eqref{eq:expo} give
\[
 -\frac{3\delta}{2}\le -r-\frac{3c}{2}
 \le\log_N\frac{A}{\sqrt{D_v}}
 \le\log_N\frac{B}{\sqrt{D_v}}
 \le\frac{3c}{2}\le\frac{3\delta}{2}
\]
up to $o(1)$. The existence of a box in \eqref{eq:box} also implies
$H\le N^{\frac{1}{3}+o(1)}$, so that
\[
 \frac{J_0}{Z}\ll\frac{H}{g\sqrt C}
             \le N^{\frac{\delta}{4}+o(1)}.
\]
For the range of $\delta$ in \eqref{eq:gapweak} below we have
$\frac{3\delta}{2}<\xi(\frac{4}{3}-\delta)$. Hence all the conditions of
\Href{hyp:root} hold for sufficiently small $\eps$.

The triangle inequality in $\ell^2$ now gives
$\mathcal Q\ll N^{o(1)} R D_0^{-\frac{\xi}{2}}$.
Apart from $\frac{\eps}{2}+o(1)$, the exponent of $N$ on the
right of \eqref{eq:transferloss} is at most
\[
 r+\frac{\delta-c}{2}-\frac{\xi}{2}\left(\frac{4}{3}-c\right)
 \le\frac{9}{4}\delta-\frac{\xi}{2}\left(\frac{4}{3}+\frac{\delta}{2}\right),
\]
where the maximum in \eqref{eq:expo} occurs at
$r=\frac{3\delta}{2}$ and $c=-\frac{\delta}{2}$.
Consequently \Href{hyp:root} gives a power saving whenever
\begin{equation}\label{eq:gapweak}
 0<\delta<\frac{8\xi}{27-3\xi}.
\end{equation}
The factor $R$ in this argument comes from the triangle inequality.
In \isec{sec:joint} we estimate the sum over $v$ directly in $\ell^2$.

\section{A mean square for quadratic roots}\label{sec:joint}

We retain the notation of \isec{sec:res}. For fixed $g$, the products
$vab=gy$ all lie in the same range $|y|\asymp Z$, independently of
$v$. Thus we can combine their weights before averaging over changes
of basis. The divisor bound controls the multiplicity of any given
product. We shall require a corresponding estimate for the local
densities, which we prove in \eqref{eq:sumv}.

\subsection{The counting and spectral estimates}
We use $Z=\sqrt{D_0}$ in place of the parameter $X$ in
\cite[Sections~2--11]{Bridge} and put $R_*=\sqrt Z$. Throughout
this section $\lesssim$ allows a factor $Z^\eps$ for every fixed
$\eps>0$. Write
\[
 T=Z^{\mathfrak t},\qquad U=Z^{u_*},\qquad
 B_*=T^2=Z^{b_0},\qquad b_0=2\mathfrak t.
\]
We average over matrices of norm $\asymp T$ and truncate the
denominators in the local densities at $U$. For a relative matrix
$G$ with $G^tG\ne I$, let $O_\eps(Z^{2-\eta_*+\eps})$ denote the
error in the corresponding counting estimate. The choices of parameters
for the four estimates are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.48}
\begin{tabular}{@{}lcccc@{}}\toprule
Counting estimate & $\delta$ & $\mathfrak t$ & $u_*$ & $\eta_*$ \\ \midrule
\cite[Appendix~A]{Bridge} & $10^{-7}$ & $\frac{9\delta}{4}$ & $10^{-4}$ & $10^{-4}$\\
\Pref{prop:compactcount} & $\frac{1}{1500}$ & $\frac{57\delta}{25}$ & $30\delta$ & $\frac{31}{5000}$\\
Proof of \Corref{cor:middle} & $\frac{1}{1200}$ & $\frac{57\delta}{25}$ & $30\delta$ & $\frac{77}{10000}$\\
\Pref{prop:fine} & $\frac{1}{1000}$ & $\frac{57\delta}{25}$ & $30\delta$ & $\frac{23}{2500}$\\ \bottomrule
\end{tabular}
\end{center}
In the third row we use only the counting estimate established in the
proof of \Corref{cor:middle} prior to the application of the present
mean square. The first row alone requires the following input from
\cite[Theorem~3 and (A.1), (A.2)]{Bridge}.

\begin{hyp}\label{hyp:count}
Let $G\in\SL_2(\Z)$ satisfy $G^tG\ne I$ and suppose that its entries
are bounded in absolute value by $B_*$. Write
$\mathcal L_G(x)=G(x_1 x_2)-x_3 x_4$. Let $A_0$ be a weight of integer
period $M_0\le B_*$ with $|A_0|\le1$. Suppose that $\Phi$ is supported
on $B_*^{-1}\le |x_i|\le B_*$ for each $i$ and satisfies
$\|\partial^j\Phi\|_\infty\le C_j B_*^{10(j+1)}$. Then
\begin{equation}\label{eq:count}
 \sum_{\substack{x\in\OO^4\\\mathcal L_G(x)=0}}
 A_0(x)\Phi(x/R_*)=Z^2 I_\Phi(0)\,\mathfrak S_{A_0,G}
                      +O_\eps(Z^{2-10^{-4}+\eps}).
\end{equation}
Here $I_\Phi$ is the density of the pushforward of $\Phi(x)\dd x$
under $\mathcal L_G$, and
\[
 \mathfrak S_{A_0,G}=\sum_{\lambda\in\Q^2/\Z^2}
       \E_x A_0(x)e(\lambda\cdot\mathcal L_G(x)),
\]
where $\E_x$ denotes the average over a common integer period of the
summand.
\end{hyp}

We may interchange the two pairs of variables and change the sign of
$\mathcal L_G$ in \eqref{eq:count}. In all four cases the period of
the arithmetic weight in the mixed correlations below is at most $B_*$.

The next estimate is the case $\kappa=\frac{1}{4}$ of
\cite[(3.2)]{Bridge}. We prove it in \isec{sec:auxspec}. Let
\[
 f(s)=\sum_{1\le |j|\le Z^{\frac{3}{2}}}a_j e(js),
       \qquad \sum_j |a_j|^2=1.
\]
For every primitive ideal $\ee$ with $\N\ee\le U^2$ and every $W$ in
a bounded smooth family supported on a fixed compact subinterval of
$(0,\infty)$, we have
\begin{equation}\label{eq:spectral}
 \left|\sum_{\substack{y\ {\rm prim}\\\ee\mid(y)}}
       W\!\left(\frac{\N y}{Z^2}\right) f(\xi_y)\right|
       \lesssim Z^{2-\frac{1}{8}}.
\end{equation}
We derive \eqref{eq:spectral} in \isec{sec:auxspec} using a weak
large sieve for the real spectrum and Selberg's $\frac{3}{16}$ bound
for the exceptional spectrum.

\subsection{The size of the cofactor}
In order to use \eqref{eq:transferloss} we compare both $R$ and
$D_0/(NH)$ with $T$. By \eqref{eq:expo}, $CR<Y_0$ and
$H\ge N^{\frac{1}{3}-\delta}$, we have
\begin{align}
 \log_N Z &=\frac{2}{3}-\frac{c}{2}+o(1),\\
 \max\left\{\log_Z R,\log_Z\frac{D_0}{NH}\right\}
 &\le \frac{\delta-c}{\frac{2}{3}-\frac{c}{2}}+o(1)
 \le \frac{18\delta}{8+3\delta}+o(1).
 \label{eq:tau}
\end{align}
Indeed, the first quotient decreases with $c$ and
$c\ge-\frac{\delta}{2}+o(1)$. Writing $\tau=\frac{18\delta}{8+3\delta}$
we obtain
\begin{equation}\label{eq:tinygap}
 \mathfrak t-\tau
 =\left(\mathfrak t-\frac{9\delta}{4}\right)
        +\frac{27\delta^2}{32+12\delta}>0 .
\end{equation}
The quadratic term is essential for the first row of the table.
In the other three rows the first term equals $\frac{3\delta}{100}$.
In particular, $\N v<T$ and $g\,\N v\,\N v'\le B_*$ for $N$
sufficiently large, even on allowing any fixed powers of $L$.

\begin{prop}\label{prop:joint}
Choose a row of the table above, assuming \Href{hyp:count} only
if the first row is chosen. For a box
satisfying \eqref{eq:box} and coefficients $d_v$ independent of $j$,
supported on $\N v\asymp R$ and bounded by $Z^{o(1)}$, we have
\begin{equation}\label{eq:joint}
 \sum_{1\le |j|\le Z^{\frac{3}{2}}}
       \left|\sum_v d_v S_v(j)\right|^2\lesssim \frac{Z^4}{T}.
\end{equation}
The estimate is uniform for the smooth weights in \isec{sec:res}.
\end{prop}

\subsection{The local densities}
We begin the proof of \Pref{prop:joint} by duality. Absorb $v$ into
the first variable, so that the original product $vab$ is now written
as $ab$ with $v\mid a$. Define
\begin{align*}
 \Phi_v(x_1,x_2)&=W_1\!\left(\frac{Z\N x_1}{\N v\,A}\right)
                 W_2\!\left(\frac{Z\N x_2}{B}\right),\\
 w_v(y)&=\sum_{\substack{ab=gy\\v\mid a}}
                  \Phi_v\!\left(\frac{a}{R_*},\frac{b}{R_*}\right).
\end{align*}
By the definition of $S_v(j)$, it suffices to prove that
\[
 \left|\sum_{y\ {\rm prim}} w_*(y) f(\xi_y)\right|
       \lesssim\frac{Z^2}{\sqrt T},\qquad
 w_*(y)=\sum_v d_v w_v(y),
\]
uniformly in the coefficients of $f$. In this formulation
$|w_*(y)|\lesssim1$ follows from the divisor bound for the number of
factorizations of $gy$ into three Gaussian integers.

The pushforward of $\Phi_v(x_1,x_2)\dd x_1\dd x_2$ under multiplication
has density
\[
 I_v(s)=\int_{\C}\Phi_v(x,s/x)\frac{\dd x}{\N x}.
\]
For $\lambda\in\Q^2/\Z^2$ we define the annihilator ideal
\[
 \fff(\lambda)=\{a\in\OO:\lambda\cdot(ab)\in\Z
                              \text{ for all } b\in\OO\}.
\]
Averaging first over $b$, we obtain the local Fourier coefficient
\[
 \beta_v(\lambda)=\E_{a,b}\1_{v\mid a} e(\lambda\cdot(ab))
              =\frac{1}{\N[(v),\fff(\lambda)]},
\]
where the brackets denote the least common multiple of ideals. Write
$\den\lambda$ for the least positive integer denominator of $\lambda$.
We approximate $w_v$ by
\[
 P_v(y)=I_v(gy/Z)\sum_{\den\lambda\le U}\beta_v(\lambda)e(-\lambda\cdot gy),
 \qquad P_*(y)=\sum_v d_v P_v(y).
\]
On substituting $x=\sqrt{\N v\,A/Z}\,x'$ we find
\[
 I_v(gy/Z)=\int_{\C} W_1(\N x')
 W_2\!\left(\frac{R}{\N v}\frac{\N y}{Z^2\N x'}\right)
                         \frac{\dd x'}{\N x'} .
\]
Since $R/\N v\asymp1$, each fixed derivative with respect to
$\N y/Z^2$ is bounded by a constant times finitely many smooth
norms of the two weights. In particular these derivatives grow
at most as fixed powers of $L$ for the original cutoffs. The
supports of $w_*$ and $P_*$ lie in a fixed
annulus $|y|\asymp Z$.

To bound $P_*$ without losing a factor $R$, we sum the local
coefficients over $v$ for each annihilator ideal $\fff$. We have
\begin{equation}\label{eq:sumv}
 \sum_{\N v\asymp R}\frac{|d_v|}{\N[(v),\fff]}
 \lesssim\frac{1}{\N\fff}\sum_{\mathfrak c\mid\fff}
        \N\mathfrak c\sum_{\substack{\N v\asymp R\\\mathfrak c\mid(v)}}
        \frac{1}{\N v}
 \lesssim\frac{1}{\N\fff}.
\end{equation}
Indeed, $\N\mathfrak c\ll R$ whenever the inner sum is nonempty,
in which case this sum is $O(1/\N\mathfrak c)$. The integer
$\den\lambda$ is the positive generator of $\fff(\lambda)\cap\Z$, so
it depends only on $\fff(\lambda)$, and
$\N\fff(\lambda)\le(\den\lambda)^2$. By M\"obius inversion the
Ramanujan sum over the characters with annihilator $\fff$ is
\[
 \sum_{\fff(\lambda)=\fff} e(-\lambda\cdot gy)
 =\sum_{\substack{\ddI\mid\fff\\ \ddI\mid(gy)}}
                \OOm(\fff/\ddI)\N\ddI.
\]
Combining this identity with \eqref{eq:sumv} and writing
$\fff=\ddI\aaI$, we obtain
\[
 |P_*(y)|\lesssim
 \sum_{\ddI\mid(gy)}\sum_{\N\aaI\le U^2/\N\ddI}
                    \frac{1}{\N\aaI}\lesssim1.
\]
In particular, the bound holds for complex $d_v$.

For primitive $y$ we may apply \eqref{eq:spectral} separately for each
$v,\fff,\ddI$, since the condition $\ddI\mid(gy)$ is equivalent to
$\ddI/(\ddI,(g))\mid(y)$. If this last ideal is imprimitive, the
sum is empty. By \eqref{eq:sumv} it follows that
\[
 \left|\sum_{y\ {\rm prim}} P_*(y) f(\xi_y)\right|
 \lesssim Z^{2-\frac{1}{8}}
  \sum_{\N\fff\le U^2}\sum_{\ddI\mid\fff}\frac{\N\ddI}{\N\fff}
 \lesssim U^2 Z^{2-\frac{1}{8}}.
\]

\subsection{Averaging over changes of basis}
For the difference $w_*-P_*$, we average over
\[
 \cH=\{h\in\SL_2(\Z): c_1 T\le\|h\|_{\rm F}\le C_1 T\}.
\]
In contrast with the disc in \cite{Bridge}, we use a cutoff on an
annulus of positive inner radius. This restricts the number of pairs
of matrices that occur upon squaring. We choose $c_1,C_1$ and a
smooth annular cutoff $0\le\psi_0\le1$ so that, with $\psi=\psi_0^2$,
\begin{equation}\label{eq:rhogeo}
 \rho(x)=\frac{1}{T}\sum_{h\in\cH}\psi(h^{-1}x),\qquad
 1\ll\rho(x)\ll\log(2T)
\end{equation}
on a fixed neighbourhood of the annulus supporting $w_*(Zx)$ and
$P_*(Zx)$.

For the lower bound, fix $e_0=x/|x|$ and contract $\Z^2$ by a factor
$1/T$ in the direction perpendicular to $e_0$. The resulting lattice
has a reduced basis $b_1,b_2$ of lengths $s_1,s_2$ satisfying
$s_1s_2\asymp1/T$ and $s_i\ll1$. Indeed, we may take a shortest
vector and reduce a complementary vector along it, since the images
of the standard basis vectors both have length at most one.
Choose the signs so that $b_j\cdot e_0\ge0$. The sine of the angle
between the basis vectors is bounded away from zero, and hence
$b_i\cdot e_0\gg s_i$ for at least one $i$.

For a sufficiently large constant $C$, a positive proportion of the
pairs $1\le n_j\le C/s_j$ are coprime, by the bound
$\sum_{k\ge2}k^{-2}<1$. The same holds on imposing
$n_i\ge c_2/s_i$ with $c_2>0$ sufficiently small. Applying the inverse
contraction to $n_1 b_1+n_2 b_2$ gives $\gg T$ primitive rows $r$ with
\[
 |r|\ll T,\qquad 1\ll r\cdot e_0\ll1.
\]
At most $O(c_1T+1)$ of these rows have length less than $c_1T$.
For $c_1$ sufficiently small we can therefore restrict to $|r|\asymp T$.
Complete $r$ to a determinant-one matrix $h^{-1}$, reducing its second
row along $r$ so that the parallel and perpendicular components have
lengths at most $|r|/2$ and exactly $1/|r|$, respectively. Thus
$\|h\|_{\rm F}\asymp T$ and $|h^{-1}x|\asymp1$. Taking $C_1$
sufficiently large and $\psi_0=1$ on the resulting fixed annulus
gives the lower bound in \eqref{eq:rhogeo}.

Conversely, among first rows of $h^{-1}$ of length $\asymp D'$,
the strip $|r\cdot e_0|\ll1$ contains $O(D')$ possibilities.
Each admits $O(1+T/D')$ completions. Summing over dyadic $D'\ll T$
gives the upper bound in \eqref{eq:rhogeo}. Replacing $O(D')$ by
$O((D')^2)$ on removing the strip condition gives $\#\cH\ll T^2$.

On the common annulus define
\[
 v_0(y)=\frac{w_*(y)-P_*(y)}{\rho(y/Z)},
\]
and extend $v_0$ by zero. We compare the frequencies associated with
$y$ and $h^{-1}y$, regarding Gaussian integers as column vectors.
For primitive $y$ choose $\gamma_y\in\SL_2(\Z)$ with bottom row $y^t$.
Then $\gamma_y\ii=\xi_y+\ii/\N y\bmod\Z$, and the bottom row of
$\gamma_y(h^{-1})^t$ is $(h^{-1}y)^t$. The identity
\[
 \left|\gamma_y(h^{-1})^t\ii-\gamma_y\ii\right|^2
 =\frac{\|h\|_{\rm F}^2-2}{\N y\,\N(h^{-1}y)}
\]
bounds the displacement on $\R/\Z$ by $O(T^2/Z^2)$ on our support.

For $|y|\asymp D$, each interval of length $D^{-2}$ contains only
$O(1)$ abscissae $\xi_y$ counted with multiplicity. Indeed, the
corresponding points in the modular orbit of $\ii$ have bounded
hyperbolic diameter, and this orbit is discrete with finite stabilizer.
Applying the large sieve on each dyadic annulus and summing, we obtain
\[
 \sum_{\substack{|y|\ll Z\\y\ {\rm prim}}}|f(\xi_y)|^2\ll Z^2.
\]
The same argument gives a bound $\ll Z^5$ with
$f(\xi_y)$ replaced by $f'(\xi_y+s)$, uniformly in $s$.
By \eqref{eq:rhogeo}, for fixed $y$ the total normalized weight of the
matrices is $O(\log(2T))$. Integrating $|f'(\xi_y+s)|$ over
$|s|\ll T^2/Z^2$ and applying Cauchy--Schwarz in $y$ thus bounds
the total change by $\lesssim (T^2/Z^2)Z\,Z^{\frac{5}{2}}=T^2Z^{\frac{3}{2}}$.
Changing variables to $z=h^{-1}y$, we are left with
\[
 \frac{1}{T}\sum_{z\ {\rm prim}}f(\xi_z)\psi(z/Z)
                          \sum_{h\in\cH}v_0(hz).
\]

By Cauchy--Schwarz, the first factor involving $f$ is $\ll Z$.
We remove the primitivity condition from the second factor while
the summands are still nonnegative. Its square is bounded as follows.
\begin{align}
 &\frac{1}{T^2}\sum_{z\ {\rm prim}}\psi(z/Z)
              \left|\sum_{h\in\cH}v_0(hz)\right|^2
 \le\frac{1}{T^2}\sum_{z\in\OO}\psi(z/Z)
              \left|\sum_{h\in\cH}v_0(hz)\right|^2\notag\\
 &\qquad=\frac{1}{T^2}\sum_{h,h'\in\cH}\sum_{y\in\OO}
              \psi(h^{-1}y/Z)v_0(y)\overline{v_0(h'h^{-1}y)}.
 \label{eq:positive}
\end{align}
Thus the frequencies $\xi_z$ occur only at primitive vectors, and
the correlations on the right are unrestricted. In particular, we
avoid the M\"obius inversion and the truncation at $D_1$ following
(3.9) of \cite{Bridge}.

If $G=h'h^{-1}$ is a rotation, there are at most four choices of $h'$
for each $h$. The pointwise bound $|v_0(y)|\lesssim1$ and summation
over $h$ in \eqref{eq:rhogeo} show that these pairs contribute
$\lesssim Z^2/T$ to \eqref{eq:positive}.

\subsection{The support of the correlations}\label{sec:match}
Call a pair $h,h'$ admissible if there is a real vector $z_0$ with
\[
 |z_0|\asymp1,\qquad |h z_0|\asymp1,\qquad |h'z_0|\asymp1,
\]
where the implied constants depend only on the fixed supports.
Only admissible pairs contribute to \eqref{eq:positive}.
Let $e_h$ be a unit right singular vector of $h$ corresponding to its
smaller singular value. Since the larger singular value is $\asymp T$,
the direction of $z_0$ is within $O(1/T)$ of $\pm e_h$. It follows
that $|h'e_h|\ll1$. The strip count used for \eqref{eq:rhogeo}
therefore gives $O(T\log(2T))$ choices of $h'$ for each $h$, and
\begin{equation}\label{eq:matched}
 \#\{(h,h')\text{ admissible}\}\lesssim T^3,\qquad
 \|G\|\ll T,\qquad G=h'h^{-1}.
\end{equation}
To see the norm bound, write $z$ in the basis $e_h,e_h^\perp$.
If $|hz|\ll1$, its coordinates are $O(T)$ and $O(1/T)$, so
$|h'z|\ll T$. If also $|z|\ll1$, the first coordinate is $O(1)$
and hence $|h'z|\ll1$.

Take a smooth cutoff $\chi_0$ equal to one on the original annulus
and supported in the neighbourhood in \eqref{eq:rhogeo}. Set
\[
 L_h(x)=\frac{\chi_0(x)\psi_0(h^{-1}x)}{\rho(x)},\qquad
 \Psi(x)=L_h(x)L_{h'}(Gx),
\]
extending the quotient by zero outside that neighbourhood.
Since $(h')^{-1}G=h^{-1}$, the product $\Psi(y/Z)$ accounts for
$\psi(h^{-1}y/Z)$ and both denominators in \eqref{eq:positive}.
Moreover $|Gx|\ll1$ on the support of $L_h$ by the preceding bound
with $z=h^{-1}x$.

We claim that $\Psi$ is supported in a single strip and has uniformly
bounded derivatives up to factors $Z^\eps$ in the coordinates of
that strip. Let $e$ be a unit right singular vector of $h^{-1}$
for the smaller singular value. Write
\[
 d_1=e,\qquad d_2=\frac{e^\perp}{T},\qquad x=ad_1+bd_2.
\]
On the support of $L_h$ we have $|a|\asymp1$ and $|b|\ll1$.
Every $h''$ contributing to $\rho(x)$ satisfies $|(h'')^{-1}x|\ll1$
and $\|(h'')^{-1}\|\ll T$. Consequently $|(h'')^{-1}d_j|\ll1$
for $j=1,2$. In these coordinates each differentiated summand is
bounded and there are $O(T\log(2T))$ summands. By \eqref{eq:rhogeo}
all derivatives of $L_h$ of fixed order are $\lesssim1$.

For the second factor, both $d_j$ and $h^{-1}d_j$ are bounded, so
$|Gd_j|\ll1$ by \eqref{eq:matched} and its proof. On the support of
$\Psi$ we also have $|Gx|\asymp1$. Since $\det G=1$,
\[
 |\det(Gx,Gd_j)|=|\det(x,d_j)|\ll\frac{1}{T}.
\]
Thus $Gd_j$ is a bounded multiple of $Gx$ up to an error $O(1/T)$.
It follows that $|(h'')^{-1}Gd_j|\ll1$ for every $h''$ contributing
to $\rho(Gx)$. The same differentiation argument applies to
$L_{h'}(Gx)$, proving the claim. In particular $|Ge|\ll1$, and the
$L^1$ norm of the Fourier transform of $\Psi$ is $\lesssim1$ by
invariance under the linear change of coordinates.

\subsection{The four main terms}
Fix an admissible pair $h,h'$ for which $G^tG\ne I$, and fix $v,v'$.
Consider the correlation of $w_v(y)-P_v(y)$ with
$w_{v'}(Gy)-P_{v'}(Gy)$, weighted by $\Psi(y/Z)$.
In the term involving $w_v(y)\overline{w_{v'}(Gy)}$, assign the first
pair of variables to $Gy$ and the second pair to $y$. The equation
is then $x_1x_2=G(x_3x_4)$, with weights
\begin{align}
 A_0(x)&=\1_{v'\mid x_1}\1_{v\mid x_3}\1_{g\mid x_3 x_4},\notag\\
 \Phi(x)&=\overline{\Phi_{v'}(x_1,x_2)}\,\Phi_v(x_3,x_4)
                    \Psi(x_3x_4/g).\label{eq:crossweight}
\end{align}
On the equation we have $x_1x_2/g=G(x_3x_4/g)$. The extension
\eqref{eq:crossweight} off the equation leaves the density at zero
unchanged and confines the strip weight to the second product. This
reduces the frequency range for the first product by a factor $T$.

The period $g\,\N v\,\N v'$ is at most $B_*$ by \eqref{eq:tinygap}.
By $A\le B\le C$, $ABCR\asymp N^2$ and \eqref{eq:expo},
\[
 -\frac{r}{2}+o(1)\le\log_N\frac{B}{Z}\le\frac{3\delta}{2}+o(1),
 \qquad \frac{\N v\,A}{Z}\frac{B}{Z}\asymp g^2.
\]
For the first row of the table the four variables therefore satisfy
$B_*^{-1}\le |x_i|\le B_*$. Each differentiation of the strip weight
introduces a factor $O(T)$, and composition with $G$ and with the
product map introduces at most a further factor $O(B_*)$ each.
Thus $\|\partial^j\Phi\|_\infty\ll_j B_*^{10(j+1)}$, as required
in \Href{hyp:count}.

For the other three estimates we take
$l_2=l_4=\sqrt{B/Z}$ and $l_1=l_3=1/l_2$. We have
\[
 \left|\log_Z\frac{B}{Z}\right|
 \le\frac{\frac{3\delta}{2}}{\frac{2}{3}-\frac{\delta}{2}}+o(1)
 =\frac{9\delta}{4-3\delta}+o(1)<\frac{57\delta}{25},
\]
since $57\delta<1$. Thus $T^{-\frac{1}{2}}\le l_j\le T^{\frac{1}{2}}$.
After rescaling $x_j=l_j u_j$, the annular radii and their reciprocals
are $\lesssim1$, as are the derivatives of each radial weight.
The strip factor $\Psi(s/g)$ satisfies \eqref{eq:slim}, since $g$ is
bounded by a power of $L$. Its long axis has direction $e$ with
$|Ge|\ll1$, and the absolute value of the coordinate along this axis
is $\asymp g$ on its support. Also $|G(x_3x_4)|\ll g$, whence
$|\mathcal L(x)|\lesssim1$. This verifies in particular the additional
hypotheses of \Pref{prop:fine}.

The archimedean factor for this count is
\[
 \mathcal I=Z^2\int_{\C}\Psi(s/g)\,I_v(s)\overline{I_{v'}(Gs)}
                   \dd s\ll Z^2g^2.
\]
Expanding the condition $g\mid x_3x_4$ by additive characters and
averaging over each pair of variables gives the main term
$\mathcal I$ times
\begin{equation}\label{eq:crossmain}
 \frac{1}{g^2}\sum_{\nu\in(g^{-1}\Z/\Z)^2}
   \sum_{\lambda\in\Q^2/\Z^2}
      \beta_v(\nu+G^t\lambda)\overline{\beta_{v'}(\lambda)}.
\end{equation}
We show that the other three main terms have this same form, with one
or both denominators restricted to be at most $U$.

Write $\mu=\nu+G^t\lambda\bmod\Z^2$. If we replace $w_{v'}$ by
$P_{v'}$, its expansion gives a frequency $\lambda$ with
$\den\lambda\le U$. The remaining variables satisfy $x_3x_4=gy$,
so detecting $g\mid x_3x_4$ gives precisely the frequency $\mu$.
Conversely, on replacing $w_v$ by $P_v$ we start with $\den\mu\le U$
and use $Gy$ as the variable. Since $G^{-1}$ is integral, this gives
$\lambda=(G^{-1})^t(\mu-\nu)$ with $\nu$ running over
$(g^{-1}\Z/\Z)^2$ as before. Finally, in the product of the two local
models both restrictions hold, and orthogonality in $y$ requires
\[
 g(\mu-G^t\lambda)\in\Z^2.
\]
Each such pair determines exactly one $\nu$. In the mixed terms the
factor $g^{-2}$ comes from detecting divisibility by $g$, and in the
product of the two models it comes from the substitution $s=gy/Z$.
In each case the remaining integral equals $\mathcal I$, by the
definition of $I_v$ and the equality $\det G=1$.

To justify the replacement of these three sums by their main terms,
apply Poisson summation in each residue class. There are $O(U^6)$
frequency pairs, the period is at most $B_* U^2$, and the mesh in
the rescaled variables is at most $B_*U^2/\sqrt Z$. Using twelve
derivatives and the preceding support bounds, the sum of the
nonzero dual terms is
\[
 \lesssim U^6 Z^2 B_*^{138}
             \left(\frac{B_*U^2}{\sqrt Z}\right)^{12}\ll Z^{-1}.
\]
Indeed, the exponent of $Z$ in the middle expression is
$-4+300\mathfrak t+30u_*<-1$, as $\mathfrak t<\frac{1}{400}$ and
$u_*\le\frac{3}{100}$.

\begin{proof}[Completion of the proof of \Pref{prop:joint}]
Subtracting the two mixed terms from the original correlation and
adding the product of the two models restricts \eqref{eq:crossmain}
to $\den\mu>U$ and $\den\lambda>U$ simultaneously. For an upper bound
on the absolute sum we may discard the former restriction. Write
$\lambda=r_1/m$ with $r_1$ primitive modulo $m$, and put
$r_2=G^tr_1$ and $Q_j=\N r_j$. The inclusion
$g\fff(\nu+G^t\lambda)\subseteq\fff(G^t\lambda)$ and the elementary
divisors of the matrix of Gaussian multiplication give
\[
 |\beta_v(\nu+G^t\lambda)\beta_{v'}(\lambda)|
 \le \frac{g^2}{m^4}(m,Q_1)(m,Q_2).
\]
Let $\tau(m)$ denote the divisor function. Summing over projective
directions at each prime power and applying the Chinese remainder
theorem as in the estimate following \eqref{eq:linelift} with $k=1$,
we obtain
\[
 \sum_{r_1\in\mathbb P^1(m)}(m,Q_1)(m,Q_2)
     \le b_G m\tau(m)^3.
\]
The resultant $b_G$ is nonzero since $G^tG\ne I$, and $b_G\ll T^4$
by \eqref{eq:matched}. Allowing at most $m$ unit multiples for each
direction gives
\[
 \sum_{\den\lambda>U}
 |\beta_v(\nu+G^t\lambda)\beta_{v'}(\lambda)|
 \ll g^2 T^4\sum_{m>U}\frac{\tau(m)^3}{m^2}
 \lesssim \frac{g^2 T^4}{U}.
\]
Together with the bound for $\mathcal I$ and the error in the counting
estimate, this bounds the correlation for fixed $h,h',v,v'$ by
\[
 \lesssim Z^2\left(Z^{-\eta_*}+\frac{g^4 T^4}{U}\right)+O(Z^{-1}).
\]

There are $O(R^2)$ pairs of cofactors, and by \eqref{eq:matched} the
number of matrix pairs divided by $T^2$ is $\lesssim T$. Since
$R\le T$ and $g\lesssim1$, the two contributions to
\eqref{eq:positive}, divided by $Z^2/T$, are
$\lesssim Z^{4\mathfrak t-\eta_*}$ and
$\lesssim Z^{8\mathfrak t-u_*}$, respectively. The required
inequalities are therefore
\begin{equation}\label{eq:lastledger}
 4\mathfrak t<\eta_*,\qquad 8\mathfrak t<u_* .
\end{equation}
In the first row of the table
$8\mathfrak t=18\delta<10^{-4}=\eta_*=u_*$.
For the other three rows $\eta_*\ge\frac{46}{5}\delta$ and
$u_*=30\delta$, so
\[
 \eta_*-4\mathfrak t\ge\frac{2\delta}{25},\qquad
 u_*-8\mathfrak t=\frac{294\delta}{25}.
\]
Including the rotations, we conclude that \eqref{eq:positive}
is $\lesssim Z^2/T$. Combining this with the estimates for the local
model and the displacement of the frequencies gives
\[
 \left|\sum_{y\ {\rm prim}}w_*(y) f(\xi_y)\right|
 \lesssim U^2 Z^{2-\frac{1}{8}}+T^2 Z^{\frac{3}{2}}+\frac{Z^2}{\sqrt T}
 \lesssim\frac{Z^2}{\sqrt T},
\]
where we have used $2u_*+\frac{\mathfrak t}{2}<\frac{1}{8}$ and
$5\mathfrak t<1$. By duality this proves \eqref{eq:joint}.
\end{proof}

\subsection{The estimate for the remainder}
\begin{cor}\label{cor:res}
For $H\ge N^{\frac{997}{3000}}$ the contribution of the remainder
$b$ to \eqref{eq:goalweighted} is $O_A(NH L^{-A})$.
Replacing \Pref{prop:fine} by \Pref{prop:compactcount} or by
\Href{hyp:count} gives the same estimate for
$H\ge N^{\frac{499}{1500}}$ or $H\ge N^{\frac{1}{3}-10^{-7}}$,
respectively. Using \Href{hyp:root} in place of the joint mean square, the
estimate holds for $H\ge N^{\frac{1}{3}-\delta}$ with $\delta$ as in
\eqref{eq:gapweak}.
\end{cor}

\begin{proof}
For the last assertion we apply \isec{sec:res}. In the remaining
cases we may take $\eps$ sufficiently small that
$N^\eps J_0\le Z^{\frac{3}{2}}$, since $J_0/Z\le N^{\frac{\delta}{4}+o(1)}$.
By \Pref{prop:joint} we can take $\mathcal Q\lesssim T^{-\frac{1}{2}}$
in \eqref{eq:transferloss}. In view of \eqref{eq:tau}, the contribution
of each box relative to $NH$ is then
\[
 \ll Z^{-\frac{\mathfrak t-\tau}{2}+O(\eps)+o(1)} .
\]
By \eqref{eq:tinygap} we have
$\frac{\mathfrak t-\tau}{2}=\frac{27\delta^2}{64+24\delta}$ in
the first row of the table and
$\frac{\mathfrak t-\tau}{2}>\frac{3\delta}{200}$ in the other
three rows. Having fixed $\delta,\mathfrak t,u_*,\eta_*$, we choose
the auxiliary exponents so that their total contribution is less than
half the smallest of the positive margins above. This fixes the
orders of differentiation in the truncations. The remaining power
saving absorbs the powers of $L$ from the number of boxes, the
separation integrals and the sum over $g$.
\end{proof}

\section{The Selberg--Delange expansion and its applications}\label{sec:sd}

The inner sum in \eqref{eq:mainproject} depends on $m$ through
the local factors of $g_m$ and the test function $f_m$.
We first evaluate the sum over ideals for each $m$ separately. To
pass to intervals that vary with $m$, we shall need the error in the
expansion to be proportional to $\|f_m\|_1$, apart from a term
admitting an arbitrary power saving in $\log N$.

\subsection{The Euler product}
Let $K=\Q(\ii)$, so that $\zeta_K(s)=\zeta(s)L(s,\chi_{-4})$.
In the notation of \eqref{eq:localprob}, put
\[
 \mathfrak R_{p,m}=(U_p+\ii m)_p,\qquad
 V_{p,m}=\log_p\N\mathfrak R_{p,m},\qquad
 h_p(s)=\prod_{\ppI\mid(p)}\big(1-(\N\ppI)^{-s}\big).
\]
In particular $h_p(1)=h_p$ and
$P_{0,p}:=\Prb(V_{p,m}=0)=1-\frac{\rho_m(p)}{p}$.
Since $h_p(1)=(1-\frac{1}{p})(1-\frac{\chi_{-4}(p)}{p})$ and
$L(1,\chi_{-4})=\frac{\pi}{4}$, we obtain from \eqref{eq:gm}
\begin{equation}\label{eq:S}
 \Sf(m)=\prod_p\frac{P_{0,p}}{1-\frac{1}{p}}
       =\frac{4}{\pi} g_m(1),
\end{equation}
where the primes are taken in increasing order. For $p\nmid 2m$
we have $\frac{P_{0,p}}{h_p(1)}=1+O(p^{-2})$. At the remaining
primes the quotient is $1+O(p^{-1})$ and is bounded away from
zero. As $\sum_{p\mid 2m}\frac{1}{p}\ll 1+\log\log L$ for $m\le N$,
it follows that $\Sf(m)^{\pm1}\ll(\log L)^{O(1)}$ uniformly in $m$.

For $\Rea s>1$ the Dirichlet series associated with the inner sum
in \eqref{eq:mainproject} factors as
\begin{align}
 \mathcal D_{m,F}(s)
 &=\frac{4}{\pi}\sum_{\aaI}
   \frac{g_m(\aaI)F(\aaI)}{(\N\aaI)^s}
   =(s-1)^{-w}\mathcal H_{m,F}(s),\label{eq:DS}\\
 \mathcal H_{m,F}(s)
 &=\Sf(m)\big((s-1)\zeta_K(s)\big)^w
   \prod_p\left\{h_p(s)^w\,
   \frac{\E\big[F_p(\mathfrak R_{p,m})p^{(1-s)V_{p,m}}\big]}{P_{0,p}}\right\}.\label{eq:H}
\end{align}
Indeed, after division by $g_m(1)$ the local factor of the sum in
\eqref{eq:DS} is the quotient of the expectation in \eqref{eq:H}
by $P_{0,p}$. We define the powers in these identities by continuation
from positive real bases for $s>1$. This requires no choice of a
logarithm of the local expectation, which can vanish. Evaluating the
regular factor at $s=1$ gives
\begin{equation}\label{eq:G}
 \mathcal H_{m,F}(1)=G_{m,F}(w)
 :=\prod_p\left\{\E F_p(\mathfrak R_{p,m})
                 \left(1-\frac{1}{p}\right)^{w-1}\right\}.
\end{equation}
This is the local density in \cite{Bridge}, now with no prescribed
prime divisor of the cofactor.

\begin{lem}\label{lem:uniformSD}
Fix $B_0,J,C_0$ as in \eqref{eq:Fclass} and let $w$ range over a
bounded set. For every fixed $C_5>0$ there is a $c_5>0$ such that
$\mathcal H_{m,F}(s)$ is holomorphic in a neighbourhood of the
rectangle
\[
  1-\frac{c_5}{\log L}\le\Rea s\le 1+\frac{1}{\ell},\qquad
  |\Ima s|\le L^{C_5}.
\]
For each fixed integer $k\ge0$ we have, uniformly for $1\le m\le N$,
\[
 \max_{|s-1|\le c_5/\log L}
      |\mathcal H_{m,F}^{(k)}(s)|\ll_k(\log L)^{O_k(1)} .
\]
\end{lem}

\begin{proof}
Write $\sigma=\Rea s$ and $\alpha=\frac{c_5}{\log L}$. Suppose
first that $p>L^{C_0}$ and $p\nmid 2m$. If $p\equiv1\bmod4$, each
of the two simple roots of $x^2+m^2$ modulo $p$ contributes
$(1-\frac{1}{p})p^{-v}$ to $\Prb(V_{p,m}=v)$ for $v\ge1$.
By \eqref{eq:Fclass} the quotient in \eqref{eq:H} is therefore
\[
  1+2wp^{-s}\frac{1-\frac{1}{p}}{1-\frac{2}{p}}+O(p^{-2\sigma}).
\]
Multiplication by $(1-p^{-s})^{2w}$ cancels the term $2wp^{-s}$
up to $O(p^{-1-\sigma})$. If $p\equiv3\bmod4$, then
$V_{p,m}=0$ and $h_p(s)=1-p^{-2s}$. In either case the factor in
braces in \eqref{eq:H} is $1+O(p^{-2+2\alpha})$ for
$\sigma\ge1-\alpha$.

For every $p$ and $v\ge1$ we have
\[
 \Prb(V_{p,m}\ge v)\le 2p^{-\lceil v/2\rceil}.
\]
In fact, if $v\le2v_p(m)$ then the event is equivalent to
$p^{\lceil v/2\rceil}\mid U_p$. Otherwise, writing $d=v_p(m)$, we
must have $v_p(U_p)=d$. After dividing both coordinates by $p^d$
we have at most two simple roots modulo $p^{v-2d}$ for odd $p$.
For $p=2$ the sum of two odd squares has valuation one.

Since $B_0<\sqrt2$, we may assume $B_0^2\,2^{2\alpha}<2$ with a
fixed margin. Summing the bound in \eqref{eq:Fclass} against the
preceding probabilities separately for even and odd $v$ gives
$1+O_{B_0,J}(p^{-1+2\alpha})$ as an upper bound for the modulus of
each exceptional factor, with the range of $w$ fixed. For
$p\le L^{C_0+2}$ we have $p^{2\alpha}\ll1$, so Mertens' estimate
bounds the product over these primes by $(\log L)^{O(1)}$.
The remaining exceptional primes divide $2m$. There are $O(L)$
of them, and their product of local factors is bounded.

The classical zero-free region for $\zeta_K$ allows us to choose
$c_5$ so that $(s-1)\zeta_K(s)$ is holomorphic and nonzero on a
neighbourhood of the rectangle. In a fixed disc about $1$ this
function and its reciprocal are bounded. The assertion about
derivatives follows by Cauchy's formula, on reducing $c_5$ by a
factor of two. For $|\Ima s|\ge1$ we also have, in a slightly
narrower strip,
\[
 |\log\zeta_K(s)|\ll\log\log(|\Ima s|+4).
\]
Indeed, put $T=|\Ima s|+4$ and centre a disc at
$1+\frac{c}{\log T}+\ii\Ima s$ with $c>0$ sufficiently small.
The Euler product bounds the logarithm at the centre. The convexity
bound on a larger zero-free disc of radius $\asymp1/\log T$
bounds its real part by $O(\log\log T)$, and the estimate follows
by Borel--Carath\'eodory. In particular the growth in $|\Ima s|$
of the regularized zeta factor in \eqref{eq:H} is at most polynomial,
with degree depending only on the bound for $|w|$.
\end{proof}

\subsection{The density on a line}
We apply Mellin inversion directly to the smooth weight $f_m$.
This gives the coefficients of a density, for which the Mellin
integral has no factor $\frac{1}{s}$.

\begin{prop}\label{prop:SD}
Let $f_m$ be as in \isec{sec:zeroangle} and put
$\|f_m\|_1=\int_0^\infty |f_m(t)|\dd t$.
For any fixed $A>0$ and positive integer $J_0'$ we have
\begin{align}
 \frac{4}{\pi}\sum_{\aaI}g_m(\aaI)F(\aaI)f_m(\N\aaI)
 &=\int_1^\infty f_m(t)\mathcal D^{[J_0']}_{m,F}(t)\dd t\notag\\
 &\quad+O\big(\|f_m\|_1(\log L)^{C_{J_0'}}L^{\Rea w-1-J_0'}\big)
       +O_A(NL^{-A}),\label{eq:SD}\\
 \mathcal D^{[J_0']}_{m,F}(t)
 &=\sum_{\nu=0}^{J_0'-1}
     \frac{\mathcal H_{m,F}^{(\nu)}(1)}{\nu!\,\Gamma(w-\nu)}
     (\log t)^{w-1-\nu}.\label{eq:density}
\end{align}
The derivatives are taken with respect to $s$, and $\frac{1}{\Gamma}$
is the entire reciprocal gamma function. Only the last error term
depends on the derivative bounds for the test function. If
$\|V\|_\infty\ll1$, then $\|f_m\|_1\ll N$.
\end{prop}

\begin{proof}
Let $U_m(u)=Nf_m(Xu)$ and
$\widehat U_m(s)=\int_0^\infty U_m(u)u^{s-1}\dd u$. By
\eqref{eq:DS} the left-hand side of \eqref{eq:SD} equals
\[
 \frac{1}{2\pi\ii N}\int_{\Rea s=1+\frac{1}{\ell}}
     X^s\widehat U_m(s)(s-1)^{-w}\mathcal H_{m,F}(s)\dd s .
\]
On the line of integration the series of absolute values is
$\ll L^{O(1)}$, as follows by replacing $F$ by the majorant $D$
of \isec{sec:block} and estimating the Euler factors.

Truncate the integral at height $L^{C_5}$ and move the line to
$\Rea s=1-h$, where $h=\frac{c_5}{3\log L}$. We take the branch
of $(s-1)^{-w}$ determined by $|\arg(s-1)|<\pi$ and use a Hankel
contour about $[1-h,1]$ with inner radius $\frac{1}{\ell}$.
Integration by parts gives
$\widehat U_m(s)\ll_j L^{C_j}(1+|\Ima s|)^{-j}$ throughout the
rectangle. Choosing $j$ larger than the polynomial growth exponent
in the proof of \Lref{lem:uniformSD} by at least two, and then
$C_5$ sufficiently large, we bound the tails and the horizontal
segments by $O_A(NL^{-A})$. On the new vertical line the factor
$\exp(-h\ell)$ gives the same bound.

On the Hankel contour we substitute
\[
 \frac{X^s}{N}\widehat U_m(s)=\int_0^\infty f_m(t)t^{s-1}\dd t
\]
and expand $\mathcal H_{m,F}(s)$ at $s=1$. With $u=s-1$, the
term of order $\nu$ involves the integral
\[
 \frac{1}{2\pi\ii}\int_{\rm Hankel} t^u u^{\nu-w}\dd u
 =\frac{(\log t)^{w-\nu-1}}{\Gamma(w-\nu)}+O_A(L^{-A}).
\]
Indeed $t\asymp X$ on the support of $f_m$, so extending the two
sides of the cut to $-\infty$ introduces an exponentially small
error. The Taylor remainder is
$\ll(\log L)^{O_{J_0'}(1)}|u|^{J_0'}$ by \Lref{lem:uniformSD}.
Apart from this power of $\log L$, the integral of the remainder
for fixed $t$ is bounded by
\[
 \ell^{\Rea w-1-J_0'}+
 \int_{\frac{1}{\ell}}^{h}t^{-r}r^{J_0'-\Rea w}\dd r
 \ll L^{\Rea w-1-J_0'} .
\]
Integration against $|f_m(t)|$ proves \eqref{eq:SD}.
\end{proof}

\subsection{Intervals varying with the ordinate}

\begin{thm}\label{thm:main}
Let $F$ satisfy \eqref{eq:Fclass}, with the same weight on all
lines. Fix $A>0$ and an integer $J_0'>A+|w|+1$. Uniformly for
$N^{\frac{997}{3000}}\le H\le N$, we have
\begin{equation}\label{eq:mainmax}
 \sum_{m\le H}\sup_{I\subset[N,2N]}
 \left|\sum_{n\in I\cap\Z} F((n+\ii m))-
          \int_I\mathcal D^{[J_0']}_{m,F}(x^2+m^2)\dd x\right|
           \ll_A NH L^{-A}.
\end{equation}
The supremum is over subintervals $I$ chosen independently for each
$m$. The estimate is uniform in $H$ and in the indicated family of
weights, which may depend on $N$.
\end{thm}

\begin{proof}
For a smooth weight $W$ as in \eqref{eq:goalweighted}, we combine
\Pref{prop:zero}, the first assertion of \Corref{cor:res} and
\Pref{prop:SD}. The estimate for the remainder uses the last row
of the table in \isec{sec:joint}. The change of
variables $t=x^2+m^2$ gives
\[
 \int_1^\infty f_m(t)\mathcal D^{[J_0']}_{m,F}(t)\dd t
 =\int_0^\infty W(x,m)\mathcal D^{[J_0']}_{m,F}(x^2+m^2)\dd x,
\]
since the factor $2x$ cancels the denominator in $f_m$.

Fix an interval $I_m\subset[N,2N]$ and a complex number $a_m$ of
modulus one for each $m$. Partition $[1,5]$ into intervals of
length $\asymp L^{-M_1}$. For the ordinate $m$, retain those
intervals contained in the image of $I_m$ under
$x\mapsto (x^2+m^2)/X$. On each interval of the partition take
a smooth minorant of its indicator, between zero and one and equal
to one outside boundary strips of width $L^{-3M_1}$ within the
interval. We may take the $j$th derivative to be $O_j(L^{3jM_1})$.
As $x\asymp N$, the two ends of $I_m$ and all the boundary
strips together affect at most
$O(NL^{-M_1}+L^{M_1})$ integers on each line. By
\Lref{lem:envelope} and H\"older's inequality their total
contribution is $\ll_A NH L^{-A}$ on choosing $M_1$ sufficiently
large. The corresponding integral over the omitted intervals
satisfies the same bound by \eqref{eq:density} and
\Lref{lem:uniformSD}.

For each interval of the partition, apply the smooth estimate with
coefficient $a_m$ if the interval was retained on the $m$th line
and zero otherwise. Use the exponent $A+M_1+3$ in the errors from
the projection, the remainder and the Mellin truncation. For the
first error in \eqref{eq:SD} we sum the $L^1$ norms of $f_m$
over the partition before estimating. Their sum for each $m$ is
at most $N$ by the change of variables above, so the resulting
bound is
\[
 \ll NH(\log L)^{C_{J_0'}}L^{\Rea w-1-J_0'}\ll_A NH L^{-A}.
\]
Finally, choose each $a_m$ to make the discrepancy on $I_m$
real and nonnegative. The uniformity in the choice of the $I_m$
gives \eqref{eq:mainmax}.
\end{proof}

The same proof gives \eqref{eq:mainmax} with weaker estimates for
the remainder. For $H\ge N^{\frac{1}{3}}L^{C(A)}$ with $C(A)$
sufficiently large, \eqref{eq:box} leaves no exceptional lengths
and \Pref{hyp:res} suffices. The first two counting arguments give
$H\ge N^{\frac{499}{1500}}$ and $H\ge N^{\frac{133}{400}}$ by
\Pref{prop:compactcount} and \Corref{cor:middle}, respectively.
The alternatives in \Corref{cor:res} give
$H\ge N^{\frac{1}{3}-\delta}$ with $\delta$ as in \eqref{eq:gapweak}
under \Href{hyp:root}, or $\delta=10^{-7}$ under \Href{hyp:count}.

\subsection{The prime count and the Liouville and M\"obius sums}\label{sec:consequence}
We apply \Tref{thm:main} to the three families of weights in
\isec{sec:block}. In what follows $I$ ranges over subintervals
of $[N,2N]$ and $N^{\frac{997}{3000}}\le H\le N$.

\begin{proof}[Deduction of \Tref{thm:lines} from the expansion]
For $t=\N\aaI$ the weights $w^{\Omega(t)}$ and
$\mu^2(t)w^{\omega(t)}$ specialize at $w=-1$ to $\lambda(t)$ and
$\mu(t)$, respectively. We may multiply either weight by
$\prod_p\1_{(p)\nmid\aaI}$ to restrict the sum to primitive points.
Since $\frac{1}{\Gamma(-1-\nu)}=0$ for every integer $\nu\ge0$, the
density \eqref{eq:density} vanishes identically for all four
choices of $F$. Hence \eqref{eq:mainmax} gives
\begin{equation}\label{eq:lambda}
 \sum_{m\le H}\sup_I
 \left|\sum_{n\in I\cap\Z}F((n+\ii m))\right|
 \ll_A NH L^{-A}\qquad(A>0).
\end{equation}
The product estimates for the nonzero angular frequencies allow
us to omit the auxiliary sieve weight of \cite[Section~14]{Bridge}.
In particular there is no term of order $|I|\frac{\log L}{L}$
from the principal character.

For the prime count we take $F_w(\aaI)=w^{\Omega(\N\aaI)}$.
Write $\mathscr R_m(I,w)$ for the difference inside the absolute
value in \eqref{eq:mainmax}. The estimates for the Euler factors in
\Lref{lem:uniformSD} apply uniformly on $|w|\le R$ for any fixed
$1<R<\sqrt2$. Thus $\mathscr R_m(I,w)$ is holomorphic in a
neighbourhood of the closed unit disc. By Cauchy's formula,
$|[w^j]\mathscr R_m(I,w)|$ is bounded by the mean of
$|\mathscr R_m(I,w)|$ on the unit circle, independently of $j$.
Taking the supremum on each line and then summing, we obtain
\begin{equation}\label{eq:cauchyc}
 \sum_{m\le H}\sup_{\substack{I\subset[N,2N]\\j\ge0}}|[w^j]\mathscr R_m(I,w)|
 \le\frac{1}{2\pi}\int_{-\pi}^{\pi}\sum_{m\le H}
       \sup_I|\mathscr R_m(I,e^{\ii\theta})|\dd\theta
 \ll_A NH L^{-A}.
\end{equation}
The same argument applies to the two families with exponent
$\omega(\N\aaI)$. For each of the three weights we may also
restrict to primitive points.

Put $H_m(s,w)=\mathcal H_{m,F_w}(s)$. At $w=0$ only the unit
ideal contributes to \eqref{eq:DS}, so $H_m(s,0)=\Sf(m)$ by
\eqref{eq:S}. For each $\nu\ge0$ we have
\[
 \frac{1}{\Gamma(w-\nu)}=(-1)^\nu\nu!\,w+O_\nu(w^2).
\]
Consequently the coefficient of $w$ in \eqref{eq:density} is
\[
 \sum_{\nu=0}^{J_0'-1}
       \frac{(-1)^\nu\partial_s^\nu H_m(1,0)}{(\log t)^{1+\nu}}
       =\frac{\Sf(m)}{\log t},
\]
since $H_m(s,0)$ is constant in $s$. On the arithmetic side
$\Omega(n^2+m^2)=1$ selects
precisely the rational prime norms. In particular neither an
inert prime ideal nor a higher prime power contributes.
Taking $j=1$ in \eqref{eq:cauchyc} now gives
\begin{equation}\label{eq:prime}
 \sum_{m\le H}\sup_I
 \left|\pi_m(I)-\Sf(m)\int_I\frac{\dd x}{\log(x^2+m^2)}\right|
 \ll_A NH L^{-A}.
\end{equation}
Thus \Tref{thm:main} implies both assertions of
\Tref{thm:lines}. We complete the proof in \isec{sec:finishlines}.
\end{proof}

\subsection{Division by a small ideal}
Let $\ee$ be an integral ideal with $q=\N\ee\le L^C$, where
$C>0$ is fixed. To count prime values of the quotient
$\frac{n^2+m^2}{q}$ subject to $\ee\mid(n+\ii m)$, we replace
$F_w$ by
\[
 F_{\ee,w}(\aaI)=
 \begin{cases}
  F_w(\aaI/\ee),&\ee\mid\aaI,\\
  0,&\text{otherwise}.
 \end{cases}
\]
At each $p\mid q$ the local weight $f_p$ of $F_{\ee,w}$ vanishes
at the unit ideal. Writing $\delta_1$ for the indicator of that
ideal, we express $f_p=(f_p+\delta_1)-\delta_1$. Both terms are
normalized at the unit ideal. Since $p\le L^C$, expansion gives
at most $2^{\omega(q)}\ll L^{O(1)}$ weights satisfying
\eqref{eq:Fclass}, on increasing $C_0$ if necessary.

By linearity, the regular factor in \eqref{eq:DS} at $w=0$ is
now $\frac{4}{\pi} g_m(\ee)q^{-s}$, since the only contributing
ideal is $\ee$. The coefficient of $w$ in the density is thus
\[
 \frac{4g_m(\ee)}{\pi q\log t}
   \sum_{\nu=0}^{J_0'-1}\left(\frac{\log q}{\log t}\right)^\nu.
\]
By \eqref{eq:gm},
\[
 \frac{g_m(\ee)}{q}\le g_m(1)\prod_{p\mid q}P_{0,p}^{-1}
                    \ll L^{O(1)}.
\]
As $\frac{\log q}{\log t}\ll_C\frac{\log L}{L}$, taking $J_0'$
sufficiently large allows us to replace the finite sum by the
infinite geometric series with error $O_A(L^{-A})$ in the
density. The resulting density is
\begin{equation}\label{eq:quot}
 \frac{4g_m(\ee)}{\pi q\log(t/q)} .
\end{equation}

For a primitive ideal $\ee$ the natural map
$\Z/q\Z\longrightarrow\OO/\ee$ is an isomorphism. Writing $u$
for the image of $-\ii$ under its inverse, we have
$u^2\equiv-1\bmod q$ and
$\ee\mid(n+\ii m)$ if and only if $n\equiv um\bmod q$.
On writing $n=qj+b$ with $b\equiv um\bmod q$, the quotient is
\[
 \frac{n^2+m^2}{q}=qj^2+2bj+\frac{b^2+m^2}{q}.
\]
The factor $g_m(\ee)$ can vanish when the congruence imposes a
further prime divisor on the quotient. For either sign weight
the same decomposition at $p\mid q$ gives \eqref{eq:lambda}
with the sign evaluated at the quotient and the restriction
$\ee\mid(n+\ii m)$. In both estimates we may take the maximum
over $\ee$ separately on each line, since we can increase the
exponent $A$ in \eqref{eq:mainmax} before summing over the
$O(L^C)$ ideals of norm at most $L^C$.

\subsection{Semiprimes}\label{sec:semi}
Let $C_{2,m}(I)$ denote the number of $n\in I\cap\Z$ for which
$\Omega(n^2+m^2)=2$. The coefficient of $w^2$ in the density
involves the first derivative of $H_m(s,w)$ with respect to
$w$ at zero. The corresponding local coefficients are
\[
 b_p(m)=\frac{\Prb(V_{p,m}=1)}{P_{0,p}}
 =\begin{cases}
   1,&p=2,\ m\ \text{odd},\\[2pt]
   \dfrac{2(p-1)}{p(p-2)},&p\equiv1\bmod4,\ p\nmid m,\\[4pt]
   0,&\text{otherwise}.
  \end{cases}
\]
Indeed, if $p\mid m$ then every positive valuation is at least
two. At a split prime $p\nmid m$ the two simple roots give
probability $\frac{2(p-1)}{p^2}$ for valuation one. At $2$ with
$m$ odd the valuations zero and one have equal probability.

Let $\gamma$ denote Euler's constant. Define
\begin{align}
 B_m&=\gamma+\sum_p\left(b_p(m)+\log\left(1-\frac{1}{p}\right)\right)
       \notag\\
    &=\lim_{y\to\infty}
       \left(\sum_{p\le y}b_p(m)-\log\log y\right),\label{eq:Bm}\\
 C_{\nu,m}&=\lim_{y\to\infty}
   \left(\sum_{p\le y}b_p(m)(\log p)^\nu-\frac{(\log y)^\nu}{\nu}\right)
                         \qquad(\nu\ge1).\label{eq:Cm}
\end{align}
The prime number theorem in progressions modulo four, together with
$\frac{2(p-1)}{p(p-2)}=\frac{2}{p}+O(p^{-2})$, gives convergence in
increasing order of the primes. The second equality in
\eqref{eq:Bm} follows from Mertens' formula. In particular,
\[
 B_m=B_1-\1_{2\mid m}
     -\sum_{\substack{p\mid m\\p\equiv1\bmod4}}\frac{2(p-1)}{p(p-2)}.
\]
An inert prime divisor of $m$ therefore affects $\Sf(m)$ but
leaves $B_m$ unchanged. We study the joint mean of these two
constants in \isec{sec:localmeans}.

\begin{cor}\label{cor:semi}
Write $t=x^2+m^2$, $u=\log t$ and $v=\log u$. For each fixed
$A>0$, let $J_1$ be a sufficiently large integer in terms of $A$.
Then
\begin{equation}\label{eq:semiprime}
 \sum_{m\le H}\sup_I\left|C_{2,m}(I)-
  \Sf(m)\int_I\frac{1}{u}\left(v+B_m+
         \sum_{\nu=1}^{J_1-1}\frac{C_{\nu,m}}{u^\nu}\right)\dd x\right|
  \ll_A NH L^{-A}.
\end{equation}
The same estimate holds for products of two distinct primes.
For the count with $\omega(n^2+m^2)=2$ we replace $b_p(m)$
in \eqref{eq:Bm} by $\frac{\Prb(V_{p,m}\ge1)}{P_{0,p}}$ and
$b_p(m)(\log p)^\nu$ in \eqref{eq:Cm} by
\[
 \frac{1}{P_{0,p}}\sum_{a\ge1}\Prb(V_{p,m}=a)(a\log p)^\nu.
\]
\end{cor}

\begin{proof}
Take $J_0'=J_1$ in \eqref{eq:density}. From \eqref{eq:G} we have
$H_m(1,0)=\Sf(m)$ and
$\partial_wH_m(1,0)=\Sf(m)(B_m-\gamma)$.
Since $\frac{1}{\Gamma(w)}=w+\gamma w^2+O(w^3)$, the term with
$\nu=0$ contributes
\[
 [w^2]\frac{H_m(1,w)e^{vw}}{u\Gamma(w)}
 =\frac{\Sf(m)}{u}(v+B_m).
\]
For $\nu\ge1$, the equality $\partial_s^\nu H_m(1,0)=0$ reduces
the contribution to
$(-1)^\nu u^{-1-\nu}\partial_s^\nu\partial_w H_m(1,0)$.
For real $h>0$, differentiating \eqref{eq:DS} at $w=0$ gives
\[
 \frac{\partial_w H_m(1+h,0)}{\Sf(m)}
   =\log h+\sum_p b_p(m)p^{-h}.
\]
By partial summation and \eqref{eq:Cm}, as $h\to0^+$,
\begin{align*}
 \sum_p b_p(m)(\log p)^\nu p^{-h}
 &=h\int_0^\infty e^{-hy}
      \left(\sum_{\log p\le y} b_p(m)(\log p)^\nu\right)\dd y\\
 &=(\nu-1)!\,h^{-\nu}+C_{\nu,m}+o(1).
\end{align*}
After $\nu$ differentiations the first term cancels the derivative
of $\log h$, giving
$(-1)^\nu\partial_s^\nu\partial_w H_m(1,0)=\Sf(m)C_{\nu,m}$.
We have taken the limit with $m$ fixed to identify the coefficients.
The uniform error in \eqref{eq:semiprime} follows from
\eqref{eq:cauchyc}.

For the squarefree weight $\mu^2(t)w^{\omega(t)}$ the local
coefficients of $w$ are unchanged. For $w^{\omega(t)}$ we replace
$b_p(m)p^{-h}$ by
\[
 \frac{1}{P_{0,p}}\sum_{a\ge1}\Prb(V_{p,m}=a)p^{-ah}.
\]
For $p\nmid 2m$ the contribution of $a\ge2$ to the derivative of
order $\nu$ at $h=0$ is $O_\nu(p^{-2}(\log p)^\nu)$.
Thus these additional terms and all their derivatives of fixed
order converge absolutely at $h=0$. This gives the stated
replacements in \eqref{eq:Bm} and \eqref{eq:Cm}, and
\eqref{eq:cauchyc} applies as before.
\end{proof}

\part{The counting, spectral and bilinear estimates}

\section{The count for a nonorthogonal matrix}\label{sec:special}

For a pair $h,h'$ in \eqref{eq:matched}, the correlation in
\eqref{eq:positive} involves two factorizations, one of $gy$ and the
other of $gGy$, where $G=h'h^{-1}$. Eliminating $y$ gives two quadratic
equations in eight integer variables. We apply the two-dimensional
$\delta$-method of \cite[Sections~4--11]{Bridge} to these equations.
The dependence on $G$ and on the divisibility conditions in
\eqref{eq:crossweight} will be important when we sum over the two
cofactors.

\subsection{The weights and the main term}

We retain the radius $Z$ of \isec{sec:joint} and write
$\mathcal R=\sqrt Z$ for the quantity denoted there by $R_*$.
For \Pref{prop:compactcount} we take $T=Z^{\frac{19}{12500}}$.
In the counting argument $m$ denotes a modulus, and $A\lesssim B$
means that $|A|\ll_\eps Z^\eps B$ for every $\eps>0$. The implied
constants may depend on the fixed family of test functions. In using
this convention a bounded number of times, we choose the individual
exponents sufficiently small in terms of the desired final exponent.
All ranges of coordinates, frequencies and denominators used below
are bounded by fixed powers of $Z$, apart from tails estimated separately.
For each truncation involving $Z^\eps$ we fix $\eps$ before choosing
the order of differentiation.

Identify $\C$ with $\R^2$ and let $G\in\SL_2(\Z)$ satisfy
$\|G\|\ll T$ and $G^tG\ne I$. As in \eqref{eq:crossweight}, we write
the factors of $gGy$ first. For $v_1,v_2\in\OO$ and $g\in\Z_{>0}$, set
\begin{equation}\label{eq:specdata}
 \begin{aligned}
 \mathcal L(x)&=x_1x_2-G(x_3x_4),& &x\in\C^4,\\
 A(x)&=\1_{v_1\mid x_1}\1_{v_2\mid x_3}\1_{g\mid x_3x_4},
 & &x\in\OO^4,
 \end{aligned}
 \qquad 0<\N v_i\le T,\quad 1\le g\lesssim1 .
\end{equation}
The factors in each pair may have different lengths. Accordingly, let
$l_j>0$ satisfy
\[
 l_1l_2=l_3l_4=1,\qquad T^{-\frac{1}{2}}\le l_j\le T^{\frac{1}{2}},
\]
and suppose that, up to complex conjugation of the factors,
\begin{equation}\label{eq:slim}
 \widetilde\Phi(u):=\Phi(l_1u_1,\ldots,l_4u_4)
       =\biggl(\prod_{j=1}^4 V_j(u_j)\biggr)P_2(u_3u_4).
\end{equation}
Each $V_j$ is smooth, supported on $Z^{-o(1)}\le |u_j|\le Z^{o(1)}$,
and has derivatives of every fixed order $\lesssim1$. For some
orthonormal basis $e,e^\perp$ of $\R^2$, the function
\[
 (a,b)\longmapsto P_2\biggl(ae+\frac{b}{T} e^\perp\biggr)
\]
has support of radius $\lesssim1$ and derivatives of every fixed order
$\lesssim1$. Thus the strip restriction in \eqref{eq:slim} is imposed
entirely on $u_3u_4$. We require in addition that
$|\mathcal L(x)|\lesssim1$ on the support of $\Phi$. In
\eqref{eq:crossweight} this follows from the common support condition
on $h,h'$ used to prove \eqref{eq:matched}.

Let $I(s)$ be the density of the image of $\Phi(x)\dd x$ under
$\mathcal L$. The normalization is given by
\[
 \int_{\C} f(s)I(s)\dd s=\int_{\C^4} f(\mathcal L(x))\Phi(x)\dd x
 \qquad(f\in C_c^\infty(\C)).
\]
For $\zeta\in\Q^2/\Z^2$ and $n\in\Z^2$, put
\[
 b(\zeta)=\E_x A(x)e(\zeta\cdot\mathcal L(x)),\qquad
 \mathfrak S(n)=\sum_{\zeta\in\Q^2/\Z^2} b(\zeta)e(-\zeta\cdot n),
\]
where $\E_x$ denotes the mean over a common period in the eight
integer coordinates. In these sections $\mathfrak S$ denotes the
singular series for the pair of quadratic equations. The factor $Z^2$
in the following asymptotic formula comes from the Jacobian
$\mathcal R^8=Z^4$ and the dilation by $Z$ in each of the two equations.

\begin{prop}\label{prop:compactcount}
Under the above hypotheses, the series defining $\mathfrak S(n)$ is
absolutely convergent for every $n\in\Z^2$, and
\begin{equation}\label{eq:compactcount}
 \sum_{\substack{x\in\OO^4\\\mathcal L(x)=0}} A(x)\Phi(x/\mathcal R)
     = Z^2 I(0)\mathfrak S(0)
       +O_\eps\!\left(Z^{2-\frac{31}{5000}+\eps}\right).
\end{equation}
\end{prop}

We give the proof in this section and
Sections~\ref{sec:arth}--\ref{sec:sumall}. Two properties of the
weights allow us to separate the variables without introducing large
powers of $T$. First, $A$ has period $M=g\N v_1\N v_2\lesssim T^2$,
and its Fourier expansion satisfies
\[
 A(x)=\sum_{\eta\bmod M}\widehat A(\eta)e\biggl(\frac{\eta\cdot x}{M}\biggr),
 \qquad \sum_{\eta\bmod M}|\widehat A(\eta)|\lesssim1.
\]
Indeed, the first two divisibility conditions in \eqref{eq:specdata}
are subgroup indicators, each with Fourier coefficients of absolute
sum one. The last condition involves four coordinates modulo $g$ and
contributes at most $g^4$. Secondly, the $L^1$-norm of $\widehat P_2$
is invariant under the change of scale in the short direction and is
therefore $\lesssim1$. The first pair of variables carries only the
smooth factors $V_1,V_2$. In estimating the resulting complete sums
we shall average the content of a binary cubic form together with
the common ideal factors of the dual variables. This will allow us
to use a ninth moment over the associated cubic fields in
\isec{sec:fields}.

\subsection{The singular series}

For $r\in\Z^2$ write
\[
 r_1=r,\qquad r_2=G^tr,\qquad Q_i(r)=\N r_i,\qquad F=Q_1Q_2 .
\]
Both $Q_i$ are positive definite of determinant one. Proportionality
would imply $GG^t=I$, so their resultant satisfies
\[
 1\le b_G:=|\operatorname{Res}(Q_1,Q_2)|=|Q_2(\ii,1)|^2\ll T^4 .
\]
Here $Q_2(\ii,1)$ denotes evaluation of the binary form over $\C$.
For $r$ primitive modulo $m$ define
\[
 \mathfrak t_i=((r_i),(m)),\qquad t_i=\N\mathfrak t_i=(m,Q_i(r)).
\]
The last equality follows from the elementary divisors of Gaussian
multiplication by $r_i$, since at every prime dividing $m$ at least
one coordinate of $r_i$ is a unit. Applying the resultant identity on
the corresponding affine chart gives $(t_1,t_2)\mid b_G$. In particular,
\[
 t_1t_2=(t_1,t_2)[t_1,t_2]\le b_G\gcd(m,F(r)).
\]

We shall also need the average of these bounds over directions with
a prescribed reduction. Write $\mathbb P^1(m)$ for primitive vectors
modulo $m$ up to multiplication by a scalar unit. For $m=hk$ let
$r\sim r_0\bmod k$ mean that the two directions agree modulo $k$,
with no restriction when $k=1$. Then
\begin{equation}\label{eq:linelift}
 \sum_{\substack{r\in\mathbb P^1(m)\\r\sim r_0\bmod k}} t_i
 \lesssim h\gcd(k,Q_i(r_0)).
\end{equation}
Indeed, $Q_1$ has at most two projective roots modulo each prime
power, by the corresponding bound for $x^2+1$. The same holds for
$Q_2$ since $G$ is unimodular. For $d\mid m$ each root modulo $d$
has $\lesssim m/[d,k]$ lifts satisfying the restriction modulo $k$,
and such a lift requires $(d,k)\mid Q_i(r_0)$. Summing with weight
$d$ gives \eqref{eq:linelift}.

For the product the corresponding bound is
\[
 \sum_{\substack{r\in\mathbb P^1(m)\\r\sim r_0\bmod k}} t_1t_2
 \le b_G h\,\tau(m)^3\gcd(k,F(r_0)).
\]
To see this, fix $p^a\Vert m$ and put $j=v_p(k)$ and
$u_i=(p^a,Q_i(r))$. We have
$u_1u_2\le p^{v_p(b_G)}(u_1+u_2)$. For $0\le\ell\le a$, the
condition $p^\ell\mid Q_i(r)$ leaves at most
$2p^{a-\max(j,\ell)}$ directions above $r_0\bmod p^j$ and implies
$p^{\min(j,\ell)}\mid Q_i(r_0)$. Summing over $\ell$ with weights
$p^\ell$ bounds the local sum of $u_i$ by
$2(a+1)p^{a-j}\gcd(p^j,Q_i(r_0))$. The assertion now follows from
$4(a+1)\le(a+1)^3$ and the Chinese remainder theorem.

Let $\zeta=r/m$ be in lowest terms. After we expand $A$ in Fourier
series, the mean defining $b(\zeta)$ vanishes unless the additional
linear frequency has denominator dividing $m$. For each remaining
frequency the average over $x_{2i}$ imposes a linear congruence on
$x_{2i-1}$ with at most $t_i$ solutions modulo $(m)$. Hence
\begin{equation}\label{eq:localcount}
 \left|b\biggl(\frac{r}{m}\biggr)\right|\lesssim
 \frac{t_1t_2}{m^4}\ll Z^{o(1)}\frac{T^4}{m^4}\gcd(m,F(r)),
 \qquad \sum_{\den\zeta>U}|b(\zeta)|\lesssim\frac{T^4}{U}.
\end{equation}
For the second estimate we use the product bound with $k=1$ and
allow at most $m$ scalar multiples of each direction. The sum over
all $m>U$ is then $\ll_\eps Z^\eps T^4
\sum_{m>U}\tau(m)^3/m^2$. This proves absolute convergence and the
asserted bound for $1\le U\le Z^{O(1)}$.

\subsection{The two-dimensional delta symbol}

We now use $U$ for the scale of the dual variables in the first
congruence sum. The cutoff for the local model in \isec{sec:joint}
will not occur in this argument. Put
\begin{gather}
 \lambda_0=\frac{41}{5000},\quad D=Z^{\frac{1}{3}-\lambda_0},\quad
 P=\frac{Z}{D},\quad Y=\sqrt{DZ},\quad J=\frac{Y}{D},\quad
 U=\frac{P}{\mathcal R},\quad V=\frac{Y}{\mathcal R},\label{eq:parameters}\\
 J^2=P,\qquad V^2=D,\qquad U=Z^{\frac{1}{6}+\lambda_0},\qquad
 Y^3=Z^{2-\frac{3\lambda_0}{2}} .\notag
\end{gather}
Choose real functions $\omega_1,\omega_2\in C_c^\infty(0,\infty)$
with
\[
 \int_{\R^2}\omega_1(|z|)\dd z=\int_0^\infty\omega_2(x)\dd x=1
\]
and extend $\omega_2$ evenly, taking both functions to vanish at zero. For a primitive vector $c\in\Z^2$
write $c^\perp=(-c_2,c_1)$. With $d\mid z$ denoting divisibility of
both coordinates, the form of \cite[(4.2)]{Bridge} that we use is
\begin{align}
 \Delta_1(z)&=\frac{1}{D^2}\sum_{\substack{n\ge1\\n\mid z}}
      \omega_1\biggl(\frac{|z|}{nD}\biggr),\notag\\
 \Delta_2(z)&=\frac{1}{D^2Y}\sum_{\substack{d\ge1\\d\mid z}}
    \sum_{c\ {\rm prim}}d\,\omega_1\biggl(\frac{|c|d}{D}\biggr)
    \sum_{\substack{q\ge1\\dq\mid c^\perp\cdot z}}
       \biggl\{\omega_2\biggl(\frac{dq}{Y}\biggr)
          -\omega_2\biggl(\frac{c^\perp\cdot z}{qY}\biggr)\biggr\},
       \notag\\
 \1_{z=0}&=-2\Delta_1(z)+\Delta_2(z)+O_A(Z^{-A}).\label{eq:deltaiden}
\end{align}
Indeed, for $u=c^\perp\cdot z/d$ and $Q=Y/d\gg J$ the normalized
inner sum is
\[
 \frac{1}{Q}\sum_{q\mid u}
   \biggl\{\omega_2\biggl(\frac{q}{Q}\biggr)
            -\omega_2\biggl(\frac{u}{qQ}\biggr)\biggr\}.
\]
For $u\ne0$ it vanishes on pairing the positive divisors $q$ and
$|u|/q$. For $u=0$ Poisson summation gives $1+O_A(Q^{-A})$.
If $z\ne0$ the equation $c^\perp\cdot z=0$ leaves precisely the
two primitive vectors $\pm z/\cont(z)$. Replacing $d$ by
$\cont(z)/d$ in the resulting sum gives $2\Delta_1(z)$ up to the
stated error. At $z=0$, $\Delta_1(0)=0$, and Poisson summation over
the nonzero integer vectors $dc$ gives $\Delta_2(0)=1+O_A(Z^{-A})$.

\subsection{Poisson summation}

In applying \eqref{eq:deltaiden} to $z=\mathcal L(x)$, take
$d=n$, $q=1$ in $\Delta_1$ and $n=dq$ in $\Delta_2$. After scaling
$x$ by $\mathcal R$ the respective weights are
\[
 \Omega_1(s)=\omega_1\biggl(\frac{P}{n}|s|\biggr),\qquad
 \Omega_2(s)=\omega_2\biggl(\frac{n}{Y}\biggr)
      -\omega_2\biggl(\frac{Y}{n}\frac{d}{D} c^\perp\cdot s\biggr).
\]
The support condition $|\mathcal L|\lesssim1$ gives $n\lesssim P$
and $n\lesssim Y$, respectively. The congruences may be detected by
\[
 \1_{d\mid z}\1_{n\mid c^\perp\cdot z}
   =\frac{q}{n^2}\sum_{\substack{r'\bmod n\\q\mid r'\cdot c}}
        e\biggl(\frac{r'\cdot z}{n}\biggr).
\]
Indeed, modulo $n$ the admissible $z$ are the $q$ multiples of $dc$.
Reducing $r'/n$ to $r/m$, put
\[
 \rho=\frac{n}{m},\qquad h=(m,d),\qquad k=\frac{m}{h} .
\]
Since $r'=\rho r$ and $n=dq$, the restriction on $r'$ becomes
$k\mid r\cdot c$, which is vacuous for $\Delta_1$.

Fix a term $e(\eta\cdot x/M)$ in the Fourier expansion of $A$.
For $\alpha\in\OO^4$ define
\begin{align}
 \mathcal G_m(r;u)&=\E_{x\bmod m}
      e\biggl(\frac{r\cdot\mathcal L(x)+u\cdot x}{m}\biggr),\notag\\
 I_j(\alpha)&=\int_{\C^4}\Phi(x)\Omega_j(\mathcal L(x))
       e\biggl(-\frac{\mathcal R\,\alpha\cdot x}{mM}\biggr)\dd x,\notag\\
 E_{m,k}(\alpha)&=m^4\!\!\sum_{\substack{r\bmod m\ {\rm prim}\\ k\mid r\cdot c}}
         \mathcal G_m(r;u),\qquad u=\frac{\alpha+m\eta}{M} .\label{eq:Enew}
\end{align}
The last expression is understood to be zero unless
$\alpha\equiv-m\eta\bmod M$. In fact, on applying Poisson summation
in each residue class modulo $(m)$, the frequency in the integral
is $u/m-\eta/M=\alpha/(mM)$ with $u\in\OO^4$. The Jacobian is
$\mathcal R^8=Z^4$. Thus the contributions of $\alpha\ne0$ to the
two averages, before multiplication by $-2$ and $1$ in
\eqref{eq:deltaiden}, are respectively
\begin{align}
 \mathcal D_1&=\frac{Z^4}{D^2}
    \sum_n\frac{1}{n^2}\sum_{m\mid n}\frac{1}{m^4}
         \sum_{\alpha\ne0}E_{m,1}(\alpha)I_1(\alpha),\label{eq:de1}\\
 \mathcal D_2&=\frac{Z^4}{D^2Y}
    \sum_{d\ge1}\sum_{c\ {\rm prim}}\omega_1\biggl(\frac{|c|d}{D}\biggr)
      \sum_{d\mid n}\frac{1}{n}\sum_{m\mid n}\frac{1}{m^4}
         \sum_{\alpha\ne0}E_{m,k}(\alpha)I_2(\alpha).\label{eq:de2}
\end{align}
In \eqref{eq:de2} we used $dq/n^2=1/n$. We keep the term
$\alpha=0$ separate, since its identification with the main term
in \eqref{eq:compactcount} requires summation over $\eta$ with the
coefficients $\widehat A(\eta)$.

\section{Complete sums and the content of a binary cubic form}\label{sec:arth}

\subsection{Reduction to projective directions}

We evaluate the complete sums in \eqref{eq:Enew} by first summing
over the second variable of each pair. The two phases that remain
have denominators related to $Q_1$ and $Q_2$. On combining them we
obtain a binary cubic form whose projective roots determine the local
factors at almost all primes.

For $\widehat A(\eta)\ne0$ we have
\[
 \frac{g\overline v_i\eta_{2i-1}}{M},\quad
 \frac{g\eta_{2i}}{M}\in\OO \qquad(i=1,2).
\]
Indeed, the lattice $v_i\OO$ has dual $\overline v_i^{-1}\OO$ for
the Euclidean pairing on $\C$, and the condition $g\mid x_3x_4$
contributes frequencies in $g^{-1}\OO$ in each of the last two
variables. For $\alpha\equiv-m\eta\bmod M$ we may therefore clear
the denominators separately in each coordinate and put
\begin{equation}\label{eq:abdual}
 a_i=\frac{g\overline v_i\alpha_{2i-1}}{M},\qquad
 b_i=\frac{g\alpha_{2i}}{M},\qquad
 z_i=v_i\N v_{3-i}\,a_i b_i,\qquad i=1,2 .
\end{equation}
These are Gaussian integers. In particular,
\[
 g\overline v_i u_{2i-1}\equiv a_i,\qquad
 g u_{2i}\equiv b_i\pmod{(m)}
\]
even when $(m,M)>1$. For $z=(z_1,z_2)$ let
\[
 C_z(r)=(r_1\cdot z_1)Q_2(r)-(r_2\cdot z_2)Q_1(r).
\]
The map from the four coordinates of $z$ to the coefficients of
$C_z$ has determinant of absolute value $b_G$. Indeed, up to signs
and ordering, its matrix is the Sylvester matrix of $Q_1,Q_2$
composed with the change of variables $z_2\mapsto Gz_2$, which has
determinant one. In particular, $C_z$ determines $z$ uniquely.

If one of the products in \eqref{eq:abdual} vanishes, we can clear
the denominator of the remaining phase without introducing the
quadratic form from the other pair. We therefore define
\[
 C_z^*(r)=
 \begin{cases}
 C_z(r),& z_1z_2\ne0,\\
 r_i\cdot z_i,& z_i\ne0,\ z_{3-i}=0,\\
 0,&z_1=z_2=0.
 \end{cases}
\]

\begin{lem}\label{lem:projectivesum}
For the frequencies above we have
\begin{equation}\label{eq:projectivesum}
 |E_{m,k}(\alpha)|\le
 \sum_{\substack{r\in\mathbb P^1(m)\\r\sim c^\perp\bmod k}}
 t_1t_2\gcd(m,C_z^*(r))
             \prod_{i=1}^2\1_{\mathfrak t_i\mid a_i,b_i}.
\end{equation}
Denote the right-hand side for $k=1$ by $E_m^+$, defined for all
integral $a_i,b_i$ in \eqref{eq:abdual} independently of the
congruence modulo $M$. If $\alpha\equiv-m\eta\bmod M$, $p\Vert m$
and $p\nmid 2M b_G\N z_1\N z_2$, then the local factor of $E_{m,1}/m$
at $p$ is
\begin{equation}\label{eq:frob}
 \#\{r\in\mathbb P^1(p):C_z(r)=0\}-1+
    \frac{\#\{r\in\mathbb P^1(p):F(r)=0\}-1}{p}.
\end{equation}
\end{lem}

\begin{proof}
For the first pair, orthogonality in $x_2$ gives
$\bar r_1x_1\equiv-\bar u_2\bmod(m)$. This congruence is soluble
precisely when $\mathfrak t_1\mid u_2$. In that case its solutions
form a coset of the kernel of multiplication by $\bar r_1$ on
$\OO/(m)$, of cardinality $t_1$. The character
$x_1\mapsto e(u_1\cdot x_1/m)$ is trivial on this kernel precisely
when $\mathfrak t_1\mid u_1$, since the transpose map is
multiplication by $r_1$. Thus the normalized mean over the first
pair vanishes unless $\mathfrak t_1\mid u_1,u_2$, which implies
$\mathfrak t_1\mid a_1,b_1$. When $\mathfrak t_1\mid u_1,u_2$
the mean equals
$t_1m^{-2}e(s_1/m)$, where $s_1=u_1\cdot x_1\bmod m$ is independent
of the choice of solution. The corresponding congruences for the
two phases are
\[
 Q_1s_1\equiv-r_1\cdot(u_1u_2),\qquad
 Q_2s_2\equiv r_2\cdot(u_3u_4)\pmod m,
\]
the opposite signs coming from $\mathcal L$.

As $c$ is primitive, $k\mid r\cdot c$ selects the direction
$c^\perp\bmod k$. Multiplying $r$ by a scalar unit multiplies
$s_1+s_2$ by its inverse. For each admissible direction the sum over
its representatives is consequently a Ramanujan sum of absolute
value at most $(m,s_1+s_2)$. Put $B=g^2\N v_1\N v_2$. By
\eqref{eq:abdual} we have $Bu_{2i-1}u_{2i}\equiv z_i\bmod(m)$, so
\[
 BQ_1Q_2(s_1+s_2)\equiv-C_z(r)\pmod m .
\]
This gives \eqref{eq:projectivesum} if both products are nonzero.

Suppose now that $z_1=0$. When $a_1=0$ we have
$g\N v_1u_1\equiv0\bmod(m)$. When $b_1=0$ we have
$gu_2\equiv0\bmod(m)$, so $gx_1$ belongs to the kernel on which
the character is trivial. In either case
$g\N v_1s_1\equiv0\bmod m$, whence
$BQ_2(s_1+s_2)\equiv r_2\cdot z_2\bmod m$. The case $z_2=0$
follows by interchanging the two pairs, and when $z_1=z_2=0$
we use the bound $m$ for the Ramanujan sum.

For $k=1$ the Chinese remainder theorem factors the sum over primitive
vectors and the complete means into local sums. The scalar units
introduced in the additive characters can be absorbed into $r$ and
$u$. Scaling $u$ by a unit multiplies both phases by the square of
that unit, leaving each Ramanujan sum unchanged.

At a prime $p$ as in the statement, the divisibility conditions
exclude every direction with $F(r)=0$, since each $a_i b_i$ is a
unit modulo $(p)$. No such direction is a root of $C_z$. Indeed,
the two quadratic forms have no common projective root modulo $p$,
and the orthogonal complement of a nonzero isotropic vector is its
own span. Thus $Q_i(r)=r_i\cdot z_i=0$ would imply
$p\mid\N z_i$. On each remaining direction the Ramanujan sum equals
$p-1$ if $C_z(r)=0$ and $-1$ otherwise. Summing over the $p+1$
directions with the excluded ones omitted, and dividing by $p$,
gives \eqref{eq:frob}.
\end{proof}

\subsection{A majorant for the complete sums}

For fixed $a_i,b_i$ the function $c_m=E_m^+/m$ is nonnegative and
multiplicative by the Chinese remainder theorem. For $z\ne(0,0)$
and $M_1\le Z^{O(1)}$ we claim that
\begin{equation}\label{eq:cm}
 c_m\lesssim T^4m,\qquad
 \sum_{m\le M_1}c_m\lesssim T^4M_1 .
\end{equation}
The first estimate follows on bounding the gcd in
\eqref{eq:projectivesum} by $m$ and applying the product estimate
following \eqref{eq:linelift} with $k=1$.

For the mean value, let the exceptional primes be those dividing
$2b_G$, any nonzero $\N z_i$, or the content of $C_z^*$. If only
$z_i$ is nonzero, include the prime divisors of the resultant of
$r_i\cdot z_i$ and $Q_{3-i}$. This resultant is nonzero by positive
definiteness. The product of the exceptional primes is $Z^{O(1)}$.
Using the first estimate of \eqref{eq:cm} on the entire part of the
modulus supported on these primes gives a factor $\lesssim T^4$
in the Dirichlet series of $c_m$ at $1+\eps$. Indeed, the product
bound gives $c_m\le b_Gm\tau(m)^3$, and for any nonzero integer
$|a|\le Z^{O(1)}$ we have
\[
 \prod_{p\mid a}\bigl(1+O_\eps(p^{-\eps})\bigr)=Z^{o(1)}.
\]

Suppose that $z_1z_2\ne0$ and that $p$ is not exceptional. The
divisibility restrictions in \eqref{eq:projectivesum} force
$\mathfrak t_i=(1)$ for both pairs modulo $p^a$. To estimate the
remaining gcd we use the bound $O(p^{\lfloor 2j/3\rfloor})$ for
the number of projective roots of a primitive binary cubic modulo
$p^j$. On either affine chart the polynomial has Gauss norm one
over $\Q_p$. Factoring it over $\overline{\Q}_p$ and using
multiplicativity of the Gauss norm, we see that a point of $\Z_p$
where its absolute value is at most $p^{-j}$ lies within
$p^{-j/3}$ of a root in the unit ball. All points associated with
a given root belong to one residue class modulo $p^{\lceil j/3\rceil}$.
This proves the bound. Lifting the roots from $p^j$ to $p^a$ gives
\[
 c_{p^a}\ll 1+\frac{1}{p^a}\sum_{j=1}^a
           p^j p^{a-j}p^{\lfloor 2j/3\rfloor}
       \ll (a+1)p^{\lfloor2a/3\rfloor}.
\]
Since $a-\lfloor2a/3\rfloor=\lceil a/3\rceil$, the product of the
remaining Euler factors converges at $1+\eps$.

If $z_i$ alone is nonzero, then $t_i=1$ on the contributing
directions, while $t_{3-i}$ and $(p^a,r_i\cdot z_i)$ are coprime by
the resultant condition. Their product is bounded by their sum.
Both forms have a bounded number of projective roots at every level,
giving $c_{p^a}\ll a+1$. This proves the second estimate in
\eqref{eq:cm} in both cases, by summing the Dirichlet series with
an arbitrarily small $\eps$.

\subsection{The exceptional part of the modulus}

For the average over cubic fields in \isec{sec:fields}, we separate
the primes at which \eqref{eq:frob} applies from the rest of the
modulus. Suppose $z_1z_2\ne0$ and $C_z$ is separable. Let
$\mathcal C$ denote the gcd of the four coefficients of $C_z$, and set
\[
 \mathcal T_i=\N((a_i),(b_i)),\qquad
 \mathcal T=\mathcal T_1\mathcal T_2.
\]
Let $\mathcal S_z$ contain all primes dividing
$2M b_G\N z_1\N z_2\operatorname{disc}(C_z)$ or the leading
coefficient of $C_z(x,1)$. We may include further primes depending
on $z$ provided $\prod_{p\in\mathcal S_z}p\le Z^{O(1)}$.
Write $\mathcal B_z$ for the set of positive integers $b$ for which
$p\Vert b$ implies $p\in\mathcal S_z$. We factor $m=bl$ by taking
\[
 b=b_z(m)=\prod_{\substack{p^a\Vert m\\p\in\mathcal S_z\ {\rm or}\ a\ge2}}p^a.
\]
Then $b\in\mathcal B_z$, $(b,l)=1$, and $l$ is squarefree with
all its prime factors outside $\mathcal S_z$. We shall use
\begin{equation}\label{eq:bad1}
 \sum_{\substack{b\in\mathcal B_z\\b\le M_1}}
       \frac{c_b}{b^{\frac{2}{3}}}
       \lesssim \mathcal T\mathcal C^{\frac{1}{3}}.
\end{equation}
Indeed, $\mathfrak t_i\mid a_i,b_i$ implies $t_i\mid\mathcal T_i$.
We can therefore take the factor $\mathcal T$ outside the whole sum
and estimate the remaining gcd over all directions. For
$p\in\mathcal S_z$ the number of roots of $C_z$ modulo $p^j$ is
\[
 \ll p^{\frac{2j}{3}}(p^j,\mathcal C)^{\frac{1}{3}},
\]
as follows by dividing out the content and lifting the resulting
roots. Hence the normalized sum of the gcd modulo $p^a$ is
$\ll (a+1)p^{\frac{2a}{3}}(p^a,\mathcal C)^{\frac{1}{3}}$. The product
of the last factors over $p^a\Vert b$ is at most
$\mathcal C^{\frac{1}{3}}$. For $p\notin\mathcal S_z$ each of the at
most three projective roots is simple and lifts uniquely, giving
a normalized sum $\ll a+1$. The exponent of each such prime in $b$
is at least two whenever it is positive. Thus at
$\frac{2}{3}+\eps$ the product over $p\notin\mathcal S_z$ converges,
and the product over $\mathcal S_z$ is $Z^{o(1)}$ after extraction
of the content factor. Since $M_1\le Z^{O(1)}$, this gives
\eqref{eq:bad1}.

\subsection{A joint average over the dual variables}

To retain the exponent $\frac{2}{3}$ in \eqref{eq:bad1} we sum
$\mathcal T\mathcal C^{\frac{1}{3}}$ directly over the frequencies.
For $\alpha\ne0$ let $W$ be the dyadic parameter given by
\begin{equation}\label{eq:Wdef}
 W\le\max_j\left|\frac{l_j\alpha_j}{M}\right|<2W .
\end{equation}
When $z_1z_2\ne0$, define $W_i$ similarly with $j$ restricted to
$2i-1,2i$. Put
\[
 W=\max(W_1,W_2),\qquad W_-=\min(W_1,W_2),\qquad
 \mathcal V=W_1^4W_2^4=W^4W_-^4.
\]
As $l_{2i-1}l_{2i}=1$, we have
$|a_i b_i|\lesssim\sqrt{\N v_i}\,W_i^2$.

\begin{lem}\label{lem:jointcontent}
For fixed $W_1,W_2$ we have
\begin{equation}\label{eq:tcnew}
 \sum_{\alpha}\mathcal T\mathcal C^{\frac{1}{3}}
 \lesssim T^4\mathcal V ,
\end{equation}
where the sum is over the frequencies in these ranges for which
\eqref{eq:abdual} gives integral values and $z_1z_2\ne0$. The same
bound holds with both $W_i$ replaced by a common upper bound $W$.
\end{lem}

\begin{proof}
Let $h_0$ be the gcd of the four integer coordinates of
$a_1b_1,a_2b_2$. Applying the adjugate of the coefficient matrix
of $z\mapsto C_z$ shows that $\mathcal C$ divides $b_G$ times the
gcd of the coordinates of $z_1,z_2$. Since
$\bar v_i z_i=\N v_1\N v_2\,a_i b_i$, we obtain
\[
 \mathcal C\le b_G\N v_1\N v_2\,h_0\ll T^6h_0 .
\]

For each pair choose $Y_i\lesssim\sqrt{\N v_i}\,W_i^2$ with
$|a_i b_i|\le Y_i$. Fix $k\ge1$ and sum over the frequencies of
pair $i$ for which $k\mid a_i b_i$. A common ideal divisor $\ddI$
of $a_i,b_i$ forces the product to be divisible by
$[\ddI^2,(k)]$. The number of nonzero multiples of this ideal in
the disc of radius $Y_i$ is $\ll Y_i^2/\N[\ddI^2,(k)]$, and each
such product has $\lesssim1$ factorizations. Bounding $\mathcal T_i$
by the sum of the norms of all common ideal divisors gives
\[
 \sum_{k\mid a_i b_i}\mathcal T_i
 \lesssim \frac{Y_i^2}{k^2}
   \sum_{\N\ddI\le Y_i}\frac{\N(\ddI^2,(k))}{\N\ddI}
 \lesssim \frac{Y_i^2}{k}.
\]
For the last inequality, group the ideals by $\ee=(\ddI,(k))$.
Then $(\ddI^2,(k))=(\ee^2,(k))$ and
\[
 \frac{\N(\ee^2,(k))}{\N\ee}
 \le\min\biggl(\N\ee,\frac{k^2}{\N\ee}\biggr)\le k.
\]
There are $\lesssim1$ choices for $\ee$ and the sum of the reciprocal
norms of $\ddI/\ee$ is $\lesssim1$.

Finally, $k\mid h_0$ is equivalent to $k\mid a_i b_i$ for both pairs.
Using $h_0^{\frac{1}{3}}\le\sum_{k\mid h_0}k^{\frac{1}{3}}$ we conclude that
\[
 \sum_{\alpha}\mathcal T\mathcal C^{\frac{1}{3}}
 \lesssim T^2Y_1^2Y_2^2\sum_{k\ge1}k^{-\frac{5}{3}}
 \lesssim T^4\mathcal V .
\]
\end{proof}

Combining \eqref{eq:bad1} and \eqref{eq:tcnew}, we obtain
\[
 \sum_{\substack{\alpha\\C_z\ {\rm separable}}}
   \sum_{\substack{b\in\mathcal B_z\\b\asymp K}}
     \frac{c_b}{b}
 \lesssim T^4\mathcal V K^{-\frac{1}{3}}
 \qquad(1\le K\le Z^{O(1)}),
\]
where $\alpha$ is restricted as in \Lref{lem:jointcontent}. The
exponent $\frac{1}{3}$ is used in \isec{sec:fields} to sum over the
exceptional part of the modulus.

\section{Cubic fields and a ninth moment estimate}\label{sec:fields}

The dependence of \eqref{eq:frob} on $z$ is through the number of
projective roots of $C_z$ modulo $p$. For an irreducible cubic with
Galois group $S_3$, this number minus one is the trace of Frobenius
in the two-dimensional irreducible representation of $S_3$. We use
this interpretation to estimate the average of $\frac{E_{m,1}(\alpha)}{m}$
over $m$. In the resulting correlation sum, two distinct forms may
give rise to the same cubic field. We first bound the number of such
pairs.

\subsection{The multiplicity of a cubic field}

For a binary cubic form $f(x,y)=ax^3+bx^2y+cxy^2+dy^3$ over $\Z$,
let $H(f)=\max(|a|,|b|,|c|,|d|)$. If $f$ is irreducible, we say
that $f$ defines $K$ if $K$ is isomorphic to the field generated
over $\Q$ by a root of $f(x,1)$.

\begin{lem}\label{lem:field}
Let $H_0\ge 2$. Among the forms $f$ with $H(f)\le H_0$, the
following estimates hold.
\begin{enumerate}
\item The number of reducible forms and irreducible forms of square
discriminant is $O_\eps(H_0^{3+\eps})$.
\item For a cubic field $K$ of discriminant $d_K$, the number of
irreducible forms defining $K$ is
\[
 \ll_\eps \frac{H_0^{2+\eps}}{\sqrt{|d_K|}},
\]
uniformly in $K$. If there is such a form, then $|d_K|\ll H_0^4$.
\end{enumerate}
\end{lem}

\begin{proof}
By Gauss's lemma, a nonzero reducible $f$ is the product of an
integral linear form and an integral quadratic form. The product
of their heights is $\ll H_0$, since multiplication on the product of
the two unit spheres in the coefficient spaces has image bounded away
from zero. Summing over dyadic intervals $[D_1,2D_1)$ for the height
of the linear form, we find that the number of reducible forms,
including the zero form, is
\[
 \ll 1+\sum_{D_1\ll H_0} D_1^2\left(\frac{H_0}{D_1}\right)^3
 \ll H_0^3.
\]
For the discriminant $\Delta$ of $f$ we have
\[
 (2b^3-9abc+27a^2d)^2+27a^2\Delta=4(b^2-3ac)^3.
\]
There are $O(H_0^3)$ choices with $a=0$ or $b^2=3ac$.
For the remaining triples $a,b,c$, a square value of $\Delta$
gives a representation of the nonzero integer on the right as
$u^2+3v^2$. Counting ideal divisors in $\Q(\sqrt{-3})$ and using
the finiteness of the unit group gives $O_\eps(H_0^\eps)$ such
representations. Each value of $u=2b^3-9abc+27a^2d$ determines $d$.

For the second assertion, choose a root $\theta\in K$ of $f(x,1)$
and put $u=a\theta$, $v=a\theta^2+b\theta$. Since
\[
 u^2=av-bu,\qquad uv=-cu-ad,\qquad v^2=-cv-du-bd,
\]
the lattice $\mathcal A=\Z+\Z u+\Z v$ is an order in $K$. Changing
from the basis $1,\theta,\theta^2$ to $1,u,v$ gives
\[
 \Delta=\operatorname{disc}\mathcal A=n^2d_K,\qquad
 n=[\OO_K:\mathcal A],
\]
so that $|d_K|\ll H_0^4$ and $n\ll H_0^2$. Moreover $|u|,|v|\ll H_0$
under every embedding of $K$. This follows for $u$ from
$u^3+bu^2+acu+a^2d=0$, and for $v$ by applying the same argument
to the reciprocal polynomial and using $v+c=-\frac{d}{\theta}$.

In the Minkowski embedding of $K$, let $\Lambda$ be the orthogonal
projection of $\OO_K$ onto the plane perpendicular to the image of $1$.
Then $\Lambda\simeq\OO_K/\Z$ has covolume $\asymp\sqrt{|d_K|}$.
The images of $u,v$ form an ordered basis of the sublattice
$\Gamma\simeq\mathcal A/\Z$ of covolume $D_1\asymp n\sqrt{|d_K|}$.
Conversely, this ordered basis determines $f$. Indeed, if $[w]_{u,v}$
denotes the column of coordinates of $w$ modulo $\Z$ in this basis,
then the multiplication laws give
\[
 f(x,y)=\det\left(\binom{x}{y},\,[(xu+yv)^2]_{u,v}\right).
\]
Changing either lift adds a multiple of the first column to the
second.

We record the number of possible bases for a fixed planar lattice of
covolume $D_1$. If there is a basis with both lengths at most $CH_0$,
then $D_1\ll H_0^2$ and the shortest nonzero length $\lambda$ satisfies
$\lambda\gg \frac{D_1}{H_0}$. The latter bound follows by pairing a shortest
vector with a basis vector independent of it. There are two primitive
vectors on the line through a shortest vector, each admitting
$O(1+\frac{H_0}{\lambda})$ completions. Off this line the number of vectors of
length $\asymp s$ is $O(\frac{s^2}{D_1})$, since the parallel lattice lines
are spaced $\frac{D_1}{\lambda}$ apart and the points on each line are spaced
$\lambda$ apart. A primitive first vector of length $\asymp s$ admits
$O(1+\frac{H_0}{s})$ completions. Summing over dyadic $s\ll H_0$ yields
$O(\frac{H_0^2}{D_1})$ ordered bases.

It remains to sum $\frac{1}{n}$ over the orders that can occur. Choose a
basis of $\Lambda$ with lifts $u,v$ to $\OO_K$, and let $f_0$ be
the index form of $1,u,v$, given by the same determinant as above.
Writing $u_i,v_i$ for the conjugates and $D$ for the embedding
determinant of $1,u,v$, we have, up to sign,
\[
 f_0(x,y)=\frac{1}{D}\prod_{i<j}
       \big((u_i-u_j)x+(v_i-v_j)y\big).
\]
This follows by evaluating the embedding determinant of
$1,xu+yv,(xu+yv)^2$. The determinant of the coefficients of any
two of the three linear forms is $\pm D$. Hence
$\operatorname{disc}(f_0)=D^2=d_K$.

The index form $f_0$ is primitive, including at $2$. Indeed, if all
its coefficients vanished modulo a prime $p$, then in
$\OO_K/p\OO_K$ we could write
\[
 u^2=A+Bu,\qquad v^2=C+D'v,\qquad uv=E+Fu+G_0v,
 \qquad B=2G_0,\quad D'=2F.
\]
The products of $u-G_0$ and $v-F$, including their squares, would
all be scalars. Associativity and linear independence force all
three scalars to be zero. The span of $u-G_0$ and $v-F$ would thus
be a two-dimensional space of square-zero elements. On the other hand, factoring $p\OO_K$
shows that the space of square-zero elements has dimension
\[
 \sum_{\mathfrak p\mid p}f_{\mathfrak p}
       \left\lfloor\frac{e_{\mathfrak p}}{2}\right\rfloor\le 1,
\]
where $e_{\mathfrak p}$ and $f_{\mathfrak p}$ are the ramification
index and residue degree.

By the elementary divisor theorem we may write
$\Gamma=A\Gamma'$ uniquely, with $A\ge1$ and $\Lambda/\Gamma'$
cyclic of order $b'$. Thus $n=A^2b'$. The lattice $\Gamma'$ is
the inverse image in $\Lambda$ of a line generated by a primitive
vector $w$ modulo $b'$. Since $\mathcal A$ is closed under squaring,
the coordinates of the square of a lift of $Aw$, divided by $A$,
must lie on this line modulo $b'$. Taking the determinant with $w$
gives the necessary condition
\[
 b'\mid Af_0(w).
\]
For $p^j\Vert b'$ put $a_0=v_p(A)$. There are $O(p^j)$ possible
directions modulo $p^j$ if $j\le a_0$. If $j>a_0$, each projective
root of $f_0$ modulo $p^{j-a_0}$ has $p^{a_0}$ lifts. There are at
most three such roots for $p\nmid d_K$, and
$O(p^{\frac{2(j-a_0)}{3}})$ otherwise by the primitive cubic
estimate in \isec{sec:arth}.

For fixed $A$, we sum these bounds with weight $\frac{1}{b'}$.
The local sums are $1+O(\frac{1}{p})$ for $p\nmid Ad_K$,
$1+O(p^{-\frac{1}{3}})$ for $p\mid d_K$, $p\nmid A$, and
$O(1+a_0)$ for $p\mid A$. The first product is over
$p\ll H_0^2$. The other two products are $O_\eps(H_0^\eps)$ by
the divisor bound, since $A,|d_K|\le H_0^{O(1)}$. Summing with
weight $A^{-2}$, we obtain
\[
 \sum_{\mathcal A}\frac{1}{[\OO_K:\mathcal A]}
       \ll_\eps H_0^\eps.
\]
Combining this with the bound for the number of bases of $\Gamma$
proves the lemma.
\end{proof}

\begin{lem}\label{lem:fieldpairs}
Let $n_K$ be the number of irreducible forms in \Lref{lem:field}
defining $K$. Then
\begin{equation}\label{eq:fieldpairs}
 \sum_{\substack{K/\Q\\{}[K:\Q]=3}}n_K^2\ll_\eps H_0^{4+\eps},
\end{equation}
where the sum is over isomorphism classes.
\end{lem}

\begin{proof}
In view of \Lref{lem:field}, it suffices to show that the number of
cubic fields with $|d_K|\le D_0$ is $O(D_0\log(2D_0))$. To this end,
choose a reduced basis of $\Lambda$ of lengths $\lambda\le\mu$.
The sine of the angle between the two basis vectors is bounded below
by an absolute positive constant and
$\lambda\mu\asymp\sqrt{|d_K|}$. Also $\lambda\gg1$, since the product
of the squared differences of the three conjugates of any nonrational
algebraic integer in $K$ is a nonzero integer. Translating the lifts
$u,v$ by rational integers to bound their components in the direction
of $1$, we obtain $|u|\ll\lambda$ and $|v|\ll\mu$ in every embedding.

The coordinates of the projection of an algebraic integer $w$ in
this basis are $\ll\frac{\|w\|}{\lambda}$ and $\ll\frac{\|w\|}{\mu}$, respectively,
where $\|w\|$ denotes the Minkowski norm. Applying these bounds to
$u^2,uv,v^2$ in the determinant defining $f_0$, we see that the four
coefficients of $f_0$ are bounded in absolute value by a constant times
\[
 \frac{\lambda^2}{\mu},\qquad\lambda,\qquad\mu,\qquad
 \frac{\mu^2}{\lambda},
\]
respectively. The leading coefficient is nonzero since $u$ has
degree three. Thus each of these four bounds is $\gg1$.

The index form determines the isomorphism class of $K$. Indeed, the
roots of $f_0(x,1)$ are $-\frac{v_i-v_j}{u_i-u_j}$ for $i<j$. An
automorphism of the normal closure fixing the remaining embedding can
at most interchange $i$ and $j$, and hence fixes the ratio. The ratio
therefore belongs to the corresponding conjugate of $K$. If it were
rational, a nonrational element of $\Q u+\Q v$ would have two equal
conjugates, which is impossible. Thus each root generates a field
isomorphic to $K$.

For fixed dyadic ranges of $\lambda,\mu$ there are consequently
$O(\lambda^2\mu^2)$ possible coefficient vectors. Summing first over
$\lambda\le\mu\ll\frac{\sqrt{D_0}}{\lambda}$ and then over $\lambda\gg1$
gives the asserted bound for the number of fields. Partial summation
and \Lref{lem:field} now yield
\[
 \sum_K n_K^2
 \ll_\eps H_0^{4+\frac{\eps}{2}}
       \sum_{|d_K|\ll H_0^4}\frac{1}{|d_K|}
 \ll_\eps H_0^{4+\eps}.
 \qedhere
\]
\end{proof}

\subsection{Correlations for nonisomorphic cubic fields}

We return to the frequencies in \eqref{eq:abdual} with $z_1z_2\ne0$
and fix the dyadic ranges $W_1,W_2$ in \eqref{eq:Wdef}. We have
\[
 |z_i|\lesssim T^2 W^2,\qquad
 H(C_z)\le H_0\lesssim T^4 W^2,\qquad
 \#\{\alpha\}\lesssim T^2\mathcal V.
\]
Indeed, $|a_ib_i|\lesssim\sqrt{\N v_i}\,W_i^2$ and
$\norm{G}\ll T$. For the last bound we count $a_i,b_i$ separately.
When the range is nonempty, both radii are bounded below by a
positive constant, and their product is
$\lesssim\sqrt{\N v_i}\,W_i^2$. For each $z$, the number of
representations by $\alpha$ is $\lesssim1$ by the divisor bound in
$\OO$.

Let $\mathcal Z$ consist of the distinct $z$ for which $C_z$ is
irreducible with Galois group $S_3$, and write $K_z$ for the cubic
field defined by $C_z$. Since $z\mapsto C_z$ is injective,
\Lref{lem:field} gives $\lesssim T^{12}W^6$ frequencies $\alpha$ with
$z\notin\mathcal Z$. By \eqref{eq:fieldpairs},
\[
 \#\{(z,z')\in\mathcal Z^2:K_z\simeq K_{z'}\}
 \lesssim T^{16}W^8.
\]

For $z\in\mathcal Z$, define the multiplicative function $a_z$ by
\eqref{eq:frob} at primes $p\notin\mathcal S_z$, extending it by
zero to integers divisible by a prime in $\mathcal S_z$ or by a
prime square. Let $\phi\in C_c^\infty(0,\infty)$ be fixed. We claim
that for $K_z\not\simeq K_{z'}$ and $1\le b,Q\le Z^{O(1)}$,
with $b$ an integer, we have
\begin{equation}\label{eq:artin}
 \sum_{(l,b)=1}a_z(l)\overline{a_{z'}(l)}
             \phi\left(\frac{l}{Q}\right)
 \lesssim Q^{\frac{1}{2}}H_0^4.
\end{equation}

\begin{proof}
Write $D_z=|d_{K_z}|$ and let $E$ be the quadratic subfield of
the normal closure of $K_z$. The permutation representation on
the three roots of $C_z$ is the direct sum of the trivial
representation and $\pi_z=\operatorname{Ind}_E^\Q\chi$, where
$\chi$ is a character of order three of the Galois group of the
normal closure over $E$. We identify $\chi$ with a primitive Hecke
character of $E$ by class field theory. The conductor formula for
induction, or equivalently comparison of the completed functions in
$\zeta_{K_z}(s)=\zeta(s)L_E(s,\chi)$, gives
\[
 |d_E|\N_{E/\Q}\mathfrak f_\chi=D_z,\qquad
 D_z\mid |\operatorname{disc}(C_z)|,\qquad D_z\ll H_0^4,
\]
where the last two assertions follow from the order constructed in
\Lref{lem:field}. We use $E',\chi'$ for the corresponding objects
attached to $z'$.

For $p\notin\mathcal S_z$ the reduction of $C_z(x,1)$ has degree
three and is separable. Since $F$ has at most four projective roots
modulo $p$, \eqref{eq:frob} gives
\[
 a_z(p)=\tr\pi_z(\operatorname{Frob}_p)+O\left(\frac{1}{p}\right).
\]
We therefore consider the $L$-function $\mathscr L(s)$ of
$\pi_z\otimes\overline{\pi_{z'}}$. We show that it is entire and
has absolute conductor $\mathfrak q\le(D_zD_{z'})^2$.

Suppose first that $E\ne E'$ and put $F_0=EE'$. The two distinct
index-two subgroups have a single double coset. Thus the tensor
product is induced from $F_0$ by the character $\vartheta$ obtained
by multiplying the restrictions of $\chi$ and $\overline{\chi'}$.
Both restrictions have order three since the base changes have
degree two. Conjugation by an element acting nontrivially on $E$
and trivially on $E'$ inverts the first restriction and fixes the
second. Hence $\vartheta$ is nonprincipal.

The order generated by $\OO_E$ and $\OO_{E'}$ in $F_0$ has
discriminant $d_E^2d_{E'}^2$, as follows by taking the tensor product
of the trace pairings. Moreover, the conductor of the pullback
of $\chi$ by the norm divides $\mathfrak f_\chi\OO_{F_0}$. Indeed,
locally the norm of a unit congruent to $1$ modulo
$\mathfrak a\OO_{F_0}$ is congruent to $1$ modulo $\mathfrak a$,
by taking the determinant of multiplication. This applies also at
ramified primes. Applying the analogous assertion to $\chi'$ gives
\begin{align*}
 \mathfrak q
   &=|d_{F_0}|\N_{F_0/\Q}\mathfrak f_\vartheta\\
   &\le |d_Ed_{E'}|^2
       (\N_{E/\Q}\mathfrak f_\chi)^2
       (\N_{E'/\Q}\mathfrak f_{\chi'})^2
     =(D_zD_{z'})^2.
\end{align*}

If $E=E'$, the tensor product is the direct sum of the inductions
of $\chi\overline{\chi'}$ and $\chi\chi'$. If either character were
principal, we would have $\chi'=\chi^{\pm1}$. The normal closures
would coincide, and their cubic subfields would be conjugate,
contrary to $K_z\not\simeq K_{z'}$. Both finite conductors divide
$\mathfrak f_\chi\mathfrak f_{\chi'}$, whence
\[
 \mathfrak q\le |d_E|^2
    (\N\mathfrak f_\chi\,\N\mathfrak f_{\chi'})^2
    \le (D_zD_{z'})^2.
\]

For completeness, the same conductor inequality follows directly
from the ramification groups, including the wild inertia groups.
In a common local splitting field, let $G_j$ be the $j$th ramification
group in the lower numbering, $j\ge0$. If $x$ and $y$ denote the
dimensions of the $G_j$-fixed subspaces of $\pi_z$ and $\pi_{z'}$,
respectively, then
\[
 \operatorname{codim}(\pi_z\otimes\overline{\pi_{z'}})^{G_j}
 \le 4-xy\le 2(2-x)+2(2-y).
\]
In fact the fixed subspace of the tensor product contains the
tensor product of the fixed subspaces, with the second conjugated.
Multiplying by $\frac{|G_j|}{|G_0|}$ and summing over $j$ gives the local
inequality by the Artin conductor formula and the
conductor--discriminant identity for the two permutation
representations.

In either case $\mathscr L(s)$ is an entire Hecke $L$-function
or a product of two such functions, of total degree four and
conductor $\mathfrak q\ll H_0^{16}$. Write $s=\sigma+\ii\tau$ and
fix $0<\eps<\frac{1}{4}$. The Euler product gives
$|\mathscr L(1+\eps+\ii\tau)|\le\zeta(1+\eps)^4$. Since the
archimedean parameters belong to a fixed finite set, the functional
equation and Stirling's formula give
\[
 |\mathscr L(-\eps+\ii\tau)|
   \ll_\eps\big(\mathfrak q(2+|\tau|)^4\big)^{\frac{1}{2}+\eps}.
\]
By convexity, the exponent at $\sigma=\frac{1}{2}+\eps$ is
$\frac{1+2\eps}{4+8\eps}=\frac{1}{4}$. We obtain
\[
 \left|\mathscr L\left(\frac{1}{2}+\eps+\ii\tau\right)\right|
 \ll_\eps\big(\mathfrak q(2+|\tau|)^4\big)^{\frac{1}{4}}
 \ll_\eps H_0^4(2+|\tau|).
\]

For $\sigma>1$ we may write
\[
 \sum_{(l,b)=1}\frac{a_z(l)\overline{a_{z'}(l)}}{l^s}
       =\mathscr L(s)\mathscr E(s).
\]
For $p\notin\mathcal S_z\cup\mathcal S_{z'}$ with $p\nmid b$,
multiplying $1+a_z(p)\overline{a_{z'}(p)}p^{-s}$ by the reciprocal
Euler factor of $\mathscr L(s)$ gives
$1+O(p^{-1-\sigma}+p^{-2\sigma})$ for $\sigma\ge\frac{1}{2}+\eps$.
At each omitted prime the reciprocal Euler factor alone is bounded
in absolute value by $(1+p^{-\sigma})^4$. The product of the omitted
primes is $Z^{O(1)}$. There are therefore $O(\log Z)$ such primes
and the sum of their inverse square roots is $O(\sqrt{\log Z})$.
Consequently $\mathscr E$ is holomorphic in $\sigma>\frac{1}{2}$ and
$\mathscr E(s)\lesssim1$ for $\sigma\ge\frac{1}{2}+\eps$, uniformly
in the fields and $b$. Mellin inversion and a shift to
$\sigma=\frac{1}{2}+\eps$ now give \eqref{eq:artin}, since the Mellin
transform of $\phi$ decays rapidly on vertical lines and
$Q\le Z^{O(1)}$.
\end{proof}

\subsection{A ninth moment over cubic forms}

Let $1\le M_1\le Z^{O(1)}$ and let $(\beta_l)$ be a sequence
independent of $z$ with $|\beta_l|\le1$. Put
\[
 V_z(M_1)=\max_{I\subset[M_1,2M_1]}
       \left|\frac{1}{M_1}\sum_{l\in I}\beta_l a_z(l)\right|,
\]
where the maximum is over subintervals. Taking the ninth power
increases the length of the correlation sum in \eqref{eq:artin}
to order $M_1^9$ before we remove the repeated prime factors.

\begin{lem}\label{lem:nine}
For fixed dyadic ranges $W_1,W_2$ we have, uniformly in $(\beta_l)$,
\begin{equation}\label{eq:nine}
 \sum_{z\in\mathcal Z}V_z(M_1)^9
   \lesssim\mathcal V\left(T^8W_-^{-4}
                    +T^{10}W^4M_1^{-\frac{9}{4}}\right).
\end{equation}
\end{lem}

\begin{proof}
We first remove the maximum over $I$. On the cyclic group of order
$J=\lceil4M_1\rceil$, the Fourier coefficients of the indicator of
any such interval are $\ll(1+|h|)^{-1}$ for $-\frac{J}{2}<h\le\frac{J}{2}$.
The triangle inequality in $\ell^9(\mathcal Z)$ thus reduces the
estimate, up to a logarithmic factor, to sums over $[M_1,2M_1]$
with $\beta_l$ replaced by $\beta_l e(\frac{hl}{J})$. For each $h$ these
coefficients are still common to all $z$.

We expand the ninth power of the full sum inside the absolute value.
For a tuple of squarefree integers $l_1,\ldots,l_9$, write
$l_1\cdots l_9=bl$, where $l$ is squarefree, $(l,b)=1$ and every
prime divisor of $b$ occurs to exponent at least two. By
multiplicativity,
\[
 \prod_{i=1}^9a_z(l_i)=a_z(l)\prod_{p^a\Vert b}a_z(p)^a.
\]
The product over $p\mid b$ is $\lesssim1$ by \eqref{eq:frob}.
For fixed $b,l$, the sum $\gamma_b(l)$ of the products of the
$\beta_{l_i}$ over the corresponding tuples is independent of $z$
and satisfies $|\gamma_b(l)|\le\tau_9(bl)\lesssim1$.

Fix $b$ and write $Q=\frac{M_1^9}{b}$, so $Q\le l\le 2^9Q$.
Let $\phi\in C_c^\infty(0,\infty)$ be a nonnegative majorant
of $\1_{[1,2^9]}$. Choosing a phase of modulus one for each $z$
and applying Cauchy--Schwarz in $l$, we obtain
\begin{align*}
 &\left(\sum_{z\in\mathcal Z}
       \left|\sum_{(l,b)=1}\gamma_b(l)a_z(l)\right|\right)^2\\
 &\qquad\lesssim Q\sum_{z,z'\in\mathcal Z}
       \left|\sum_{(l,b)=1}a_z(l)\overline{a_{z'}(l)}
                 \phi\left(\frac{l}{Q}\right)\right|\\
 &\qquad\lesssim T^{16}W^8 Q^2+
               T^{20}\mathcal V^2W^8 Q^{\frac{3}{2}}.
\end{align*}
Indeed, for the $\lesssim H_0^4$ pairs with $K_z\simeq K_{z'}$
we bound the inner sum by $\lesssim Q$. For the other pairs
\eqref{eq:artin} applies even if the two quadratic subfields
coincide. Their contribution is
$\lesssim(T^2\mathcal V)^2H_0^4Q^{\frac{3}{2}}$, and
$H_0^4\lesssim T^{16}W^8$. For $2^{-9}\le Q<1$ the same bound
follows by increasing the implied constant.

Taking square roots and dividing by $M_1^9$, we obtain for this $b$
the bound
\[
 \lesssim \frac{T^8W^4}{b}
       +\frac{T^{10}\mathcal V W^4}{M_1^{\frac{9}{4}}b^{\frac{3}{4}}}.
\]
Since every such $b$ can be written as $a^2d^3$ with $d$ squarefree,
the sum of $b^{-\frac{3}{4}}$ converges. Summing over $b$ and using
$W^4=\mathcal V W_-^{-4}$ proves \eqref{eq:nine}.
\end{proof}

\subsection{The average over the modulus}

We apply \Lref{lem:nine} to the squarefree part of the modulus in
\eqref{eq:de1}. We retain a maximum over subintervals to allow
partial summation against the archimedean integral.

\begin{prop}\label{prop:mnet}
Fix $\eta,M$ and the dyadic ranges $W_1,W_2$ in \eqref{eq:Wdef}.
For $1\le M_1\le Z^{O(1)}$ we have
\begin{align}
 &\sum_\alpha\max_{I\subset[M_1,2M_1]}
    \left|\sum_{m\in I}\frac{E_{m,1}(\alpha)}{m}\right|\notag\\
 &\qquad\lesssim M_1\left[T^{16}W^6+T^7\mathcal V
       \left(W_-^{-\frac{4}{9}}
            +M_1^{-\frac{9}{43}}W^{\frac{16}{43}}\right)\right],
 \label{eq:mnet}
\end{align}
where the sum is restricted to frequencies with $z_1z_2\ne0$ and
the maximum is over subintervals.
\end{prop}

\begin{proof}
The $\lesssim T^{12}W^6$ frequencies with $z\notin\mathcal Z$
contribute $\lesssim M_1T^{16}W^6$ by \eqref{eq:cm}.
For $z\in\mathcal Z$, let $b_z(m)$ be the product of the prime
powers $p^a\Vert m$ with $p\in\mathcal S_z$ or $a\ge2$. Write
$m=bl$ with $b=b_z(m)$, and group the terms according to
$b\asymp K_1$. We give two estimates for each such range.

First, the sum of the absolute values of the factors at $l$ is
$\lesssim\frac{M_1}{b}$ by \eqref{eq:frob}. On dividing by $M_1\mathcal V$,
the contribution from this range is bounded by
\begin{equation}\label{eq:badlayer}
 \lesssim\frac{K_1^{-\frac{1}{3}}}{\mathcal V}
   \sum_\alpha\sum_{\substack{b\le 2M_1\\ b\in\mathcal B_z}}
        \frac{c_b}{b^{\frac{2}{3}}}
 \lesssim T^4 K_1^{-\frac{1}{3}},
\end{equation}
by \eqref{eq:bad1} and \eqref{eq:tcnew}.

For the second estimate, fix $b$ and a residue class $l\equiv r\bmod M$.
Both the integrality of $\frac{\alpha+bl\eta}{M}$ and its reduction modulo
$b$ when integral are independent of the choice of $l$ in this class.
By the Chinese remainder theorem and \eqref{eq:frob} we may therefore
write
\[
 \1_{b=b_z(bl)}\frac{E_{bl,1}(\alpha)}{bl}
      =B_{b,r}(\alpha)\1_{(l,b)=1}a_z(l),\qquad
 |B_{b,r}(\alpha)|\le c_b,
\]
where $B_{b,r}(\alpha)=0$ for $b\notin\mathcal B_z$. The exclusion
of primes in $\mathcal S_z$ is built into $a_z(l)$. Consequently,
for fixed $b,r$ the coefficients
$\beta_l=\1_{(l,b)=1}\1_{l\equiv r\bmod M}$ are independent of $z$.

After division by $M_1$, H\"older's inequality with exponents
$\frac{9}{8}$ and $9$ bounds the contribution for each $r$ by
\[
 \left(\sum_\alpha\sum_{\substack{b\asymp K_1\\ b\in\mathcal B_z}}
           \frac{c_b^{\frac{9}{8}}}{b}\right)^{\frac{8}{9}}
 \left(\sum_\alpha\sum_{b\asymp K_1}
           \frac{V_z(M_1/b)^9}{b}\right)^{\frac{1}{9}},
\]
where $b\le 2M_1$ in both sums. Since $c_b\lesssim T^4b$, we have
\[
 \sum_\alpha\sum_{\substack{b\asymp K_1\\ b\in\mathcal B_z}}
       \frac{c_b^{\frac{9}{8}}}{b}
 \lesssim T^{\frac{1}{2}}K_1^{-\frac{5}{24}}
    \sum_\alpha\sum_{\substack{b\le2M_1\\ b\in\mathcal B_z}}
       \frac{c_b}{b^{\frac{2}{3}}}
 \lesssim T^{\frac{9}{2}}K_1^{-\frac{5}{24}}\mathcal V .
\]
For the second factor, we apply \Lref{lem:nine} for each $b$ before
summing over $b$. When $\frac{1}{2}\le \frac{M_1}{b}<1$, the bound follows
directly from the bounded number of terms. Since each $z$ has
$\lesssim1$ representations and $\sum_{b\asymp K_1}\frac{1}{b}\ll1$, we get
\[
 \sum_\alpha\sum_{b\asymp K_1}\frac{V_z(M_1/b)^9}{b}
 \lesssim \mathcal V\left(T^8W_-^{-4}
 +T^{10}W^4\left(\frac{K_1}{M_1}\right)^{\frac{9}{4}}\right).
\]
Summing over the $M\lesssim T^2$ residue classes and normalizing
by $M_1\mathcal V$ as in \eqref{eq:badlayer}, we obtain
\[
 \lesssim T^{6+\frac{8}{9}}K_1^{-\frac{5}{27}}W_-^{-\frac{4}{9}}
       +T^{6+\frac{10}{9}}K_1^{\frac{7}{108}}
                         M_1^{-\frac{1}{4}}W^{\frac{4}{9}}.
\]
The first term is summable over dyadic $K_1$. For the second,
we take the smaller of this term and \eqref{eq:badlayer}, and bound
it by their weighted geometric mean with respective weights
$\frac{36}{43}$ and $\frac{7}{43}$. The powers of $K_1$ cancel, giving
\[
 T^{\frac{284}{43}} M_1^{-\frac{9}{43}}W^{\frac{16}{43}}.
\]
Since $\frac{284}{43}<7$, summing over the dyadic ranges proves
\eqref{eq:mnet}.
\end{proof}

\section{Oscillatory integrals and the zero frequency}\label{sec:waves}

In order to apply partial summation to the sum over $m$ in \eqref{eq:de1},
we require an estimate for $I_1(\alpha)$ and its derivative with respect
to the modulus. For $I_2(\alpha)$ we shall keep the two pairs of
frequencies separate whenever all four coordinates of $\alpha$ are
nonzero.

In \eqref{eq:Enew} we make the change of variables $x_i=l_i u_i$.
Since $l_1l_2=l_3l_4=1$, the Jacobian is one and
$\mathcal L(x)=\mathcal L(u)$. For $j=1,2$ put
\[
 P_1'=P,\qquad P_2'=Y,\qquad U_j'=\frac{P_j'}{\mathcal R},
 \qquad H_j=\frac{P_j'}{n},\qquad
 w=\frac{\rho W}{U_j'},\qquad K=H_jw=\frac{\mathcal R W}{m}.
\]
Thus $H_j^{-1}\lesssim1$ on the support of the integral. In this
section $H_j$ and $w$ refer to the scales of the integral, independently
of the height of the rectangle and the parameter of the multiplicative
weight. We write the linear phase as $-K a\cdot u$, where
\[
 a_i=\frac{l_i\alpha_i}{MW},\qquad 1\le\max_i|a_i|<2.
\]
These $a_i$ are real two-dimensional vectors, distinct from the
Gaussian integers in \eqref{eq:abdual}.

\begin{lem}\label{lem:archnew}
Let $\alpha\ne0$. We may restrict the integrals $I_j$ to
$w\lesssim T$ and, if $z_1z_2\ne0$, to $W_1\lesssim U_j'/\rho$.
If some $\alpha_i=0$, we may further restrict to $K\lesssim T^2$.
For the first integral we have
\begin{align}
 |I_1|+|m\partial_m I_1|
   &\lesssim T^{\frac{9}{2}} H_1^{-4}w^{-2}
       \min(1,K^{-\frac{9}{43}}),\label{eq:arch1}\\
 \intertext{and, if at least one coordinate of $\alpha$ vanishes,}
 |I_2|&\lesssim T^6 H_2^{-4}w^{-3}.\label{eq:arch2}
\end{align}
In differentiating we keep $\rho$, $\alpha$ and $W$ fixed and vary
$n=\rho m$ continuously. The errors in these and subsequent frequency
truncations of the same type are $O_A(Z^{-A})$ for any fixed $A>0$.
\end{lem}

\begin{proof}
By \eqref{eq:slim}, the weight in $u_1,u_2$ has derivatives of each
fixed order $\lesssim1$. In $u_3,u_4$ its derivatives of order $b$
are $\lesssim T^b$, and its support has volume $\lesssim T^{-1}$.
Indeed, for fixed $u_3$ the product $u_3u_4$ lies in a strip of width
$\lesssim T^{-1}$, and $|u_3|^{-2}\lesssim1$. It follows that
\begin{equation}\label{eq:Ffourier}
 \int_{\R^8}\big|\widehat{\widetilde\Phi}(\lambda)\big|\dd\lambda
     \lesssim T^{\frac{3}{2}}.
\end{equation}
For the first pair the Fourier transform has $L^1$ norm $\lesssim1$.
For the second pair Plancherel's identity gives an $L^2$ bound of
$\lesssim T^{-\frac{1}{2}}$. We apply Cauchy--Schwarz on the ball of
radius $T$ in $\R^4$, obtaining a factor $O(T^2)$, and use the
derivative bounds on successive dyadic annuli outside this ball.

The same estimates hold after applying the Euler operator
$u\cdot\nabla_u$ once to $\widetilde\Phi$. On the product $u_3u_4$
it induces twice the radial Euler operator, which commutes with the
linear rescaling of the strip in \eqref{eq:slim}. To estimate
$m\partial_m I_1$, we first put $u=mu'$ so that the linear phase is
independent of $m$. By the homogeneity of $\mathcal L$,
differentiating and returning to $u$ gives a linear combination of the
original integral and integrals with one Euler derivative on
$\widetilde\Phi$ or one radial derivative on the fixed cutoff. We can
therefore treat $I_1$ and $m\partial_m I_1$ together.

For fixed $u_1,u_3,u_4$, the change of variables
$u_2\mapsto\mathcal L(u)$ has Jacobian $|u_1|^2$. The support of
$\Omega_1$ restricts both real components of $\mathcal L(u)$ to an
interval of length $O(H_1^{-1})$, whereas the nonconstant term in
$\Omega_2$ restricts one component to length $O(H_2^{-1})$.
Its constant term occurs only for $H_2\asymp1$. We obtain
\[
 |I_1|+|m\partial_m I_1|\lesssim H_1^{-2},\qquad
 |I_2|\lesssim H_2^{-1}.
\]
Each differentiation of the amplitude in the first pair introduces
a factor $\lesssim H_j$ and in the second a factor $\lesssim T H_j$.
Integration by parts in each coordinate against the linear phase
gives $K\lesssim T H_j$ and $\mathcal R W_1/m\lesssim H_j$ whenever
$W_1$ is defined. These are the first two restrictions in the lemma.
For $K\lesssim T^2$ the preceding absolute bounds imply
\eqref{eq:arch1} and \eqref{eq:arch2}, since
\[
 K^2\max(1,K^{\frac{9}{43}})\lesssim T^{\frac{9}{2}},
 \qquad K^3\lesssim T^6.
\]

Suppose now that $K>T^2 Z^{\eps_1}$, where $\eps_1>0$ can be
taken arbitrarily small. We apply Fourier inversion to the cutoff in
$\mathcal L(u)$ and scale the Fourier variable by $w$. The resulting
phase is
\[
 K\big(t\cdot\mathcal L(u)-a\cdot u\big).
\]
For $I_1$ the variable $t$ ranges over $\R^2$, with a factor $w^2$.
For the nonconstant term of $I_2$ it ranges over the line parametrized
by $t=\theta\frac{d}{D}c^\perp$, with a factor $w$ in the
$\theta$-integral, since $|c|d/D\asymp1$. For the constant term of
$I_2$, repeated integration by parts against the linear phase suffices.

Write $t_1=t$ and $t_2=G^t t$ for the two bilinear frequencies in
this proof. The gradient of the bilinear part in either variable of
the $i$th pair has length $|t_i|$ times the modulus of the other
variable. Fix $0<\eps_2\ll\eps_1$. With smooth cutoffs we
may restrict to
\[
 Z^{-\eps_2}\le\max_i |t_i|\le Z^{\eps_2}.
\]
Below this range we integrate in a coordinate for which $|a_i|\ge1$,
and above it we choose a coordinate in the pair with largest $|t_i|$.
Each integration by parts gives a factor $\lesssim T/K$, with the
additional factor $1/\max_i|t_i|$ in the latter range. The gradient
is independent of the variable of integration, since the phase is
linear in that variable.

As $\|G^{-1}\|=\|G\|\ll T$, in the remaining range
$\min_i|t_i|\gg T^{-1}Z^{-\eps_2}$. If
$|a_i|<T^{-1}Z^{-2\eps_2}$ for some $i$, the corresponding
bilinear gradient dominates the linear term. Integration by parts in
that variable gives a factor $\lesssim T^2 Z^{2\eps_2}/K$ at
each step. In both arguments we may partition the gradient directions
into finitely many arcs. Choosing the number of integrations sufficiently
large makes the discarded integrals $O_A(Z^{-A})$. In particular, if
a coordinate vanishes this completes the proof.

It remains to estimate $I_1$ when all four coordinates are nonzero.
We use Fourier inversion on $\widetilde\Phi$ and put
$a'=a-\lambda/K$. The Fourier transform of the quadratic phase in
the $u$ variables gives
\[
 \frac{1}{K^4 |t|^2 |G^t t|^2}
 e\!\left(-K\frac{C_{z'}(t)}{F(t)}\right),
 \qquad z'=(a'_1a'_2,a'_3a'_4).
\]
Indeed, Fourier inversion in the second variable of each pair
fixes the first, with absolute determinant $K^2|t_i|^2$. Equivalently
we may insert a Gaussian factor and pass to the limit. The derivative
bounds used in \eqref{eq:Ffourier} allow us to restrict the Fourier
integral to $|\lambda|\le T Z^{\eps_2}$ with error $O_A(Z^{-A})$.
Thus $|a'_i|\ge T^{-1}Z^{-3\eps_2}$ for each $i$. To bound the
coefficient norm of the real binary cubic $C_{z'}$ from below, we
evaluate it at $(\ii,1)$. Since $Q_1(\ii,1)=0$ and
$|Q_2(\ii,1)|^2=b_G\ge1$, we have
\[
 \|C_{z'}\|\gg |C_{z'}(\ii,1)|
   =|z'_1|\,|Q_2(\ii,1)|\ge T^{-2} Z^{-6\eps_2}.
\]

Write $t=r e_0$, $|e_0|=1$, and $H_e=|G^t e_0|$.
On $r\asymp S$ the phase is $-K C_{z'}(e_0)/(rH_e^2)$.
Apart from $w^2 K^{-4}$ and the Fourier weight in
\eqref{eq:Ffourier}, the radial integral is
\[
 \lesssim S^{-2}H_e^{-2}
     \min\left(1,\frac{S H_e^2}{K|C_{z'}(e_0)|}\right).
\]
The second bound follows by one integration by parts, since applying
$r\partial_r$ to the dyadic partition, the smooth cutoffs in $t$ or
the Fourier weight of the original cutoff preserves their bounds.

For a nonzero real binary cubic $C$, the set of unit vectors $e_0$
such that $|C(e_0)|\le v$ has arc length
$\ll(v/\|C\|)^{\frac{1}{3}}$. Indeed, on either of two bounded affine
charts we can choose four points of this set separated by a constant
multiple of its measure in the chart, and interpolate the cubic at
those points. Hence
\[
 \int_{|e_0|=1}|C(e_0)|^{-\vartheta}\dd e_0
    \ll_\vartheta\|C\|^{-\vartheta}
     \qquad\left(0<\vartheta<\frac{1}{3}\right).
\]
Taking $\vartheta=\frac{9}{43}$, we majorize the minimum in the
radial bound by its second argument to the power $\vartheta$.
We have $S\ll Z^{\eps_2}$,
$(S H_e)^{-2}\ll T^2 Z^{2\eps_2}$ and $H_e\ll T$.
After summing the dyadic ranges we obtain, up to
$Z^{O(\eps_1+\eps_2)}$ and arbitrarily small powers of $Z$,
\[
 T^{\frac{3}{2}+2+4\vartheta}w^2 K^{-4-\vartheta}
   \le T^{\frac{9}{2}} H_1^{-4}w^{-2}K^{-\vartheta}.
\]
This proves \eqref{eq:arch1} on taking $\eps_1,\eps_2$
sufficiently small. The estimates are uniform in the real variable
$m$ for fixed $\rho$ and involve no cutoff depending on the
factorization of $m$.
\end{proof}

\subsection{The two frequency scales in the second integral}

For $\alpha_1\alpha_2\alpha_3\alpha_4\ne0$ we estimate the two
pairs in $I_2$ separately. We first invert the nonconstant term of
$\Omega_2$ in one real variable, with $|\theta|\lesssim1$, taking
$\theta=0$ for the constant term. We then apply Fourier inversion
to $P_2$ in the product $u_3u_4$. The $L^1$ norm of its Fourier
transform is $\lesssim1$ by invariance under linear rescaling, and
we may restrict its frequency to $|\lambda_2|\lesssim T$. The two
bilinear frequencies are
\[
 s_1=H_2\theta\frac{d}{D}c^\perp,\qquad
 s_2=\lambda_2-H_2\theta\frac{d}{D}G^t c^\perp .
\]
For dyadic $Q_i'\asymp1+|s_i|$ we have
$1\le Q_1'\lesssim H_2$ and $1\le Q_2'\lesssim T H_2$.
The integral in the $i$th pair, with weights $V_{2i-1}$ and $V_{2i}$,
is $\lesssim(Q_i')^{-2}$. Indeed, for $|s_i|\ge1$ we take the Fourier
transform in the second variable of the pair and change variables
in the first, with Jacobian $|s_i|^2$. For $|s_i|<1$ we use the
absolute bound. Integrating by parts in either variable when its
linear frequency dominates the bilinear gradient allows us to impose
\begin{equation}\label{eq:twoscales}
 \left|\frac{l_j\alpha_j}{M}\right|\lesssim
 W_i':=\frac{m}{\mathcal R}Q_i'
 \qquad (j=2i-1,2i).
\end{equation}
The absolute integral of the two Fourier weights is $\lesssim1$.
On a dyadic interval for $m$ we may therefore use the endpoints to
bound $W_i'$ and the ranges of the $Q_i'$ uniformly. For each pair
of dyadic scales this gives a common set of frequencies on which
to sum the arithmetic factors over $m$.

\subsection{The contribution of the zero frequency}\label{sec:zerocheck}
The frequency $\alpha=0$ and the nonzero frequencies for which
$z_1=z_2=0$ require separate treatments. We identify the first
contribution by applying the same two-dimensional identity to the
product of the real and local densities. For the second we sum over
the free coordinates of $\alpha$ by Poisson summation before estimating
the integrals.

Put $M_0(z)=Z^2 I(z/Z)\mathfrak S(z)$ for $z\in\Z^2$.
Multiplying \eqref{eq:deltaiden} by $M_0(z)$ and summing over $z$
gives
\[
 \sum_{z\in\Z^2}M_0(z)\big(-2\Delta_1(z)+\Delta_2(z)\big)
  =Z^2 I(0)\mathfrak S(0)+O_A(Z^{-A})
\]
for every $A>0$. Indeed, $I$ has bounded support up to a factor
$Z^{o(1)}$, and \eqref{eq:localcount} bounds $\mathfrak S(z)$
uniformly by a fixed power of $Z$. We expand $\mathfrak S(z)$,
detect the congruences as in \isec{sec:special} and apply Poisson
summation in $z$. For each $j$, before inserting the outer weights
of $\Delta_j$, we obtain
\[
 Z^4\frac{q}{n^2}
 \sum_{\zeta\in\Q^2/\Z^2} b(\zeta)
 \sum_{\lambda\in\Lambda^*}
   \widehat{I\Omega_j}\big(Z(\zeta-\lambda)\big),
 \qquad
 \Lambda^*=\left\{\frac{\mu}{n}:\mu\in\Z^2,\ q\mid c\cdot\mu\right\}.
\]
The choice of lift of $\zeta$ does not affect the inner sum. The
terms with $\lambda=\zeta$ coincide with the terms $\alpha=0$
in the original Poisson summation. In fact, summing over the
periodic Fourier coefficients recovers the complete mean $b(\zeta)$,
and the definition of $I$ gives
$\widehat{I\Omega_j}(0)=I_j(0)$.

It remains to estimate the terms with $u=\zeta-\lambda\ne0$.
Solving for $u_2$ in \eqref{eq:slim} shows that each derivative of
$I$ of order $a$ is $\lesssim T^a$. For $j=1$ we rescale both
coordinates by $n/P$. For $j=2$ we use the orthonormal directions
of $c$ and $c^\perp$ with scales $1$ and $n/Y$, respectively.
The latter rescaling also applies to the constant term of $\Omega_2$,
since then $n\asymp Y$. We obtain
$|\widehat{I\Omega_1}(Zu)|\lesssim(n/P)^2$ and
$|\widehat{I\Omega_2}(Zu)|\lesssim n/Y$. Repeated
integration by parts in the rescaled coordinates gives the restrictions
\begin{align}
 |nu|&\lesssim\frac{T}{D}
       &&(j=1),\label{eq:dualzero1}\\
 |nu|&\lesssim\frac{T}{J},\qquad
 |c\cdot(nu)|\lesssim\frac{Tq}{P}
       &&(j=2).\label{eq:dualzero2}
\end{align}
Here we used $|c|\asymp D/d$, $n=dq$ and $J=Z/Y$. To justify
these truncations we may first restrict $\den\zeta$ to a sufficiently
large fixed power of $Z$ by \eqref{eq:localcount}, since smoothness
gives a polynomial bound for the absolute sum over $\lambda$.
The remaining Fourier tails then contribute $O_A(Z^{-A})$.

Write $\zeta=a/r$ with $a$ primitive modulo $r$, and let
$b=(r,n)$, $r'=r/b$ and $n'=n/b$. For $\lambda=\mu/n$, the vector
\[
 v=n'a-r'\mu\in\Z^2\setminus\{0\}
 \qquad\text{satisfies}\qquad nu=\frac{v}{r'} .
\]
Since $(n',r')=1$, fixing $b,r'$ and $v$ determines $a\bmod r'$.
Replacing $a$ by $a+r'w$ replaces $\mu$ by $\mu+n'w$, where $w$
runs modulo $b$. Put
\[
 k_0=\frac{q}{(q,n')}=\frac{b}{(b,d)}.
\]
As $c$ is primitive and $k_0\mid b$, the condition $q\mid c\cdot\mu$
leaves at most $b^2/k_0$ lifts and implies
$\frac{q}{k_0}\mid c\cdot v$. For $j=1$ we have $q=k_0=1$ and
there are at most $b^2$ lifts.

The congruence $v\equiv n'a\pmod{r'}$ and the homogeneity of $F$
give $(r,F(a))\le b(r',F(v))$. Thus \eqref{eq:localcount} bounds
the sum of $|b(\zeta)|$ over these lifts by
\[
 \lesssim T^4\frac{(r',F(v))}{b k_0(r')^4}.
\]
For $r'\asymp A_1$ and fixed $v$ we have
$\sum_{r'\asymp A_1}(r',F(v))\lesssim A_1$ by summing over
divisors of the positive integer $F(v)$. Consequently the last
bound, summed over this interval, is $\lesssim T^4/(bk_0 A_1^3)$.

For $j=1$, \eqref{eq:dualzero1} gives $|v|\lesssim T A_1/D$,
whence $A_1\gtrsim D/T$. Summing over $v$, dyadic $A_1$ and
$b\mid n$ gives $\lesssim T^7 D^{-3}$. For $j=2$ and $c\cdot v=0$,
the vector $v$ is a nonzero multiple of $c^\perp$ of length
$\lesssim T A_1/J$, giving in the same way
$\lesssim T^7/(|c|J)^3$.

Suppose now that $j=2$ and $c\cdot v\ne0$. By \eqref{eq:dualzero2}
we have $|c\cdot v|\lesssim T A_1 q/P$. Since $c\cdot v$ is a
multiple of $q/k_0$ and the lattice spacing on each line is $|c|$,
the number of possible vectors is
\[
 \lesssim \frac{T A_1 k_0}{P}
      \left(1+\frac{T A_1}{|c|J}\right).
\]
A nonempty range requires $b\ge k_0\gtrsim P/(T A_1)$ and
$A_1\gtrsim J/T$. Multiplying the last two estimates and using these
lower bounds, we obtain
\[
 \lesssim \frac{T^5}{b P A_1^2}
     \left(1+\frac{T A_1}{|c|J}\right)
 \lesssim \frac{T^7}{P^2J}=\frac{T^7}{J^5},
\]
where $P=J^2$. Summing over $b\mid n$ and the dyadic ranges preserves
this bound up to an arbitrarily small power of $Z$.

We now insert the factor $Z^4q/n^2$, the bounds for the transforms
and the outer weights. For $\Delta_1$ the resulting error is
$\lesssim T^7 Z^2 P D^{-3}$. For $\Delta_2$ we sum over
$n\lesssim Y$ with $d\mid n$ and over $|c|\asymp D/d$, obtaining
an error of size
\begin{equation}\label{eq:zeroreal}
 \lesssim \frac{T^7 Z^4}{Y}\sum_{d\ll D}\frac{1}{d^3}
   \left(\frac{1}{J^5}+\frac{d^3}{D^3J^3}\right)
 \ll \frac{T^7 Z^4}{Y}
   \left(\frac{1}{J^5}+\frac{1}{D^2J^3}\right).
\end{equation}
With the parameters in \eqref{eq:parameters} both errors are smaller
by a fixed power of $Z$ than the error in \eqref{eq:compactcount}.

\subsection{Poisson summation over the free coordinates}\label{sec:free}

Suppose that $\alpha\ne0$ and $z_1=z_2=0$. By \eqref{eq:Wdef},
$W\gtrsim T^{-\frac{5}{2}}$, and \Lref{lem:archnew} gives
$\mathcal R W/m\lesssim T^2$. Thus we may restrict to
$m\gtrsim\mathcal R/T^5$. Within this range we expand the product
of the two indicators using
\[
 \1_{\alpha_{2i-1}\alpha_{2i}=0}
  =\1_{\alpha_{2i-1}=0}+\1_{\alpha_{2i}=0}
   -\1_{\alpha_{2i-1}=\alpha_{2i}=0}
    \qquad(i=1,2).
\]
Each pair now has at most one free coordinate. We include the origin
temporarily and restore the full sums in the free coordinates by the
rapid decay in \Lref{lem:archnew}.

Fix the primitive vector $r\bmod m$ and the periodic frequency
$\eta$ in \eqref{eq:Enew}. Consider first the condition $\alpha_1=0$,
so that $u_1=m\eta_1/M$ must be integral. Averaging over $x_2$ in
$\mathcal G_m$ imposes
\[
 \bar r_1x_1\equiv-\bar u_2\pmod{(m)} .
\]
By the proof of \Lref{lem:projectivesum}, the mean vanishes unless
$\mathfrak t_1\mid u_1,u_2$. Write $\mathfrak t_1=(b_0)$.
For $u_2=b_0 w$ the class of $x_1$ modulo the kernel of
multiplication by $\bar r_1$ is additive in $w$. The character
$e(u_1\cdot x_1/m)$ is trivial on this kernel. Moreover,
$M u_1=m\eta_1$ implies that replacing $w$ by $w+Mk$ leaves the
character unchanged. We may therefore sum over $k\in\OO$ for each
fixed residue $r_0=w\bmod M$ before taking absolute values.

In this class $u_2=b_0(r_0+Mk)$ and $\alpha_2=Mu_2-m\eta_2$.
In the original variables of integration the linear frequency is
\[
 \frac{\mathcal R\alpha_2}{mM}=\xi_0+B k,
 \qquad
 \xi_0=\frac{\mathcal R}{m}\left(b_0r_0-\frac{m\eta_2}{M}\right),
 \qquad B=\frac{\mathcal R M}{m}b_0,
\]
where $B$ acts by complex multiplication. For fixed values of the
other variables, denote the test function of this coordinate by $f$.
Poisson summation on $\R^2$ yields
\[
 \sum_{k\in\OO}\widehat f(\xi_0+B k)
  =s^2\!\!\sum_{y\in B^{-t}\Z^2} f(y)e(-\xi_0\cdot y),
 \qquad
 s=|\det B|^{-\frac{1}{2}}=\frac{m}{\mathcal R M\sqrt{t_1}}.
\]
In particular, the shift $\xi_0$ enters only through the phase.
The lattice on the right contains the origin and has spacing $s$.
Interchanging the two variables or treating the second pair gives
the same formula with $t_i$ in place of $t_1$. When both frequencies
of a pair are fixed at zero there is no summation in that pair.
The zero tuple occurs in the expansion with coefficient
$(1+1-1)^2=1$. We subtract its contribution once, subject to the
original congruence on $\eta$.

The support in each coordinate avoids the origin and has radius
$\lesssim T^{\frac{1}{2}}$. A nonzero contribution thus requires
$s\lesssim T^{\frac{1}{2}}$, so that the total mass of the sampled
points in each coordinate is
\[
 \lesssim s^2\left(1+\frac{T^{\frac{1}{2}}}{s}\right)^2\lesssim T.
\]
At least one variable in each pair is still integrated continuously.
Solving for such a variable in the first pair in terms of the product
gives the same factors $(n/P)^2$ and $n/Y$ as in the estimate for
the zero frequency. Consequently, for fixed $r$ and $\eta$,
\[
 \left|\sum_{\substack{\alpha\ne0,\ z_1=z_2=0\\
             \alpha\equiv-m\eta\bmod M}}
 m^4\mathcal G_m(r;u)I_j(\alpha)\right|
 \lesssim T^{20}t_1t_2
 \begin{cases}
   (n/P)^2,& j=1,\\
   n/Y,& j=2 .
 \end{cases}
\]
Indeed, the two sampled coordinates contribute $\lesssim T^2$
in total, and there are at most $M^4\lesssim T^8$ residue classes.
The volumes and Jacobian of the remaining changes of variables are
$\lesssim T^6$ after extracting the displayed factors.
These bounds also apply to the zero tuple subtracted above.

For \eqref{eq:de1} we sum over the unit multiples of each projective
direction and apply the product estimate following \eqref{eq:linelift}
with $k=1$. The contribution is
\[
 \lesssim \frac{T^{24} Z^4}{D^2 P^2}
  \sum_{n\lesssim P}\sum_{\substack{m\mid n\\m\gtrsim\mathcal R/T^5}}
     \frac{1}{m^2}
 \lesssim \frac{T^{34} Z^4}{D^2 P\mathcal R^2}.
\]
For \eqref{eq:de2} we apply the same estimate with $r_0=c^\perp$.
Since $[d,m]=md/h$, the number of admissible $n$ for fixed $d,m$
is $\lesssim Yh/(md)$. Writing $m=hk$, the remaining sum over the
moduli is bounded by
\[
 Y\sum_{h\mid d}\frac{h^2}{d}
    \sum_{k\gtrsim\mathcal R/(hT^5)}
       \frac{(k,F(c^\perp))}{(hk)^4}
       \lesssim \frac{YT^{15}}{\mathcal R^3}.
\]
Indeed, summing over divisors of $F(c^\perp)>0$ bounds the inner
sum by $\lesssim h^{-4}(hT^5/\mathcal R)^3$, and
$\sum_{h\mid d}h/d\lesssim1$. Summing over $d$ and $c$ gives a
contribution $\lesssim T^{39}Z^4/(Y\mathcal R^3)$. The two bounds
are uniform in $\eta$, so summation against the periodic Fourier
coefficients preserves them up to an arbitrarily small power of $Z$.

\section{Summation over the moduli}\label{sec:sumall}

To complete the proof of \Pref{prop:compactcount}, it remains to estimate
the terms of \eqref{eq:de1} and \eqref{eq:de2} for which
$z=(z_1,z_2)\ne(0,0)$ in \eqref{eq:abdual}. In $\mathcal D_2$ the
congruence $k\mid r\cdot c$ prescribes the projective class of $r$
modulo $k$. Thus, for fixed $c$ and $\alpha$, we can sum over the
moduli by taking divisors of
\[
                     A_c=C_z^*(c^\perp),
\]
provided $A_c\ne0$. When $A_c=0$ we count the possible $\alpha$
instead. In $\mathcal D_1$ the direction is unrestricted, and we use
the average over cubic fields in \Pref{prop:mnet}. Throughout we
fix a frequency $\eta$ in the Fourier expansion of $A$.

\subsection{Ordinary directions in the second sum}

Suppose that $z_1z_2\ne0$ and $A_c\ne0$. Recall that $h=(m,d)$,
$k=m/h$ and $\rho=n/m$. Each lift of $c^\perp$ to a projective
class $r$ modulo $m$ satisfies
\[
                  (m,C_z^*(r))\le h\gcd(k,A_c).
\]
There are $\lesssim h$ such lifts. Moreover, the divisibility
conditions in \eqref{eq:projectivesum} imply $t_i\le\mathcal T_i$,
where $\mathcal T_i=\N((a_i),(b_i))$. Hence
\[
             |E_{m,k}(\alpha)|
          \lesssim h^2\gcd(k,A_c)\mathcal T_1\mathcal T_2.
\]
For each fixed $d,c,\alpha$ we have
\[
 \sum_{m\lesssim Y}\frac{h^2\gcd(k,A_c)}{m}
 \le \sum_{h\mid d}h\sum_{k\lesssim Y}\frac{\gcd(k,A_c)}{k}
 \lesssim d .
\]
Indeed, expanding the greatest common divisor over divisors of $|A_c|$
bounds the inner sum by $O(\tau(|A_c|)\log(2Y))$.

Fix $d,c,\rho$ and restrict $m$ to $M_1\le m<2M_1$. For the two
bilinear frequencies in \eqref{eq:twoscales} take dyadic intervals of
sizes $Q_1',Q_2'$, where
\[
 Q_1'\lesssim\frac{Y}{\rho M_1},\qquad
 Q_2'\lesssim\frac{TY}{\rho M_1}.
\]
On these intervals the integral is $\lesssim (Q_1'Q_2')^{-2}$,
and we may impose
\[
 \left|\frac{l_j\alpha_j}{M}\right|
       \lesssim \frac{M_1Q_i'}{\mathcal R}
       \qquad (j=2i-1,2i).
\]
This region is independent of $m$. We may therefore fix $\alpha$
in the region and apply the preceding divisor bound before summing
over the frequencies. Clearing the denominators separately as in
\eqref{eq:abdual} and using $l_{2i-1}l_{2i}=1$, we obtain
\[
 |a_ib_i|\lesssim\sqrt{\N v_i}
             \left(\frac{M_1Q_i'}{\mathcal R}\right)^2,\qquad
 \sum_{\alpha_{2i-1},\alpha_{2i}}\mathcal T_i
       \lesssim \N v_i\left(\frac{M_1Q_i'}{\mathcal R}\right)^4,
\]
where the second estimate follows by taking $k=1$ in the proof of
\Lref{lem:jointcontent}.

Let $\Sigma_2$ denote the contribution of these ranges to the inner
sum in \eqref{eq:de2}, with $d,c,\rho$ fixed and the factor
$Z^4\omega_1(|c|d/D)/(D^2Y)$ omitted. Since
$n^{-1}m^{-4}=\rho^{-1}m^{-5}$ and the divisor bound includes a
factor $m^{-1}$, we deduce that
\begin{equation}\label{eq:gen2}
 |\Sigma_2|\lesssim \frac{dT^2}{\rho M_1^4}
       \left(\frac{M_1}{\mathcal R}\right)^8 (Q_1'Q_2')^2
 \lesssim \frac{dT^4Y^4}{\rho^5\mathcal R^8}.
\end{equation}
The support of $\omega_1$ gives
$\sum_{d,c}d\ll D^2\log(2D)$. Restoring the outer factor and summing
over the dyadic intervals and $\rho$, we obtain, since
$\mathcal R^8=Z^4$,
\begin{equation}\label{eq:eff2}
                  |\mathcal D_2|_{\rm ordinary}\lesssim T^4Y^3 .
\end{equation}

\subsection{Degenerate terms in the second sum}

For the remaining terms we use a single dyadic parameter $W$ as in
\eqref{eq:Wdef}. We first extend \eqref{eq:arch2} to the case where
all four coordinates of $\alpha$ are nonzero, obtaining
\begin{equation}\label{eq:crude2}
                |I_2|\lesssim T^6H_2^{-4}w^{-3}.
\end{equation}
For $K=H_2w\lesssim T^2$ this follows from the absolute bound
$|I_2|\lesssim H_2^{-1}$, since $K^3\lesssim T^6$. For larger $K$
we apply the quadratic integration in the proof of \Lref{lem:archnew}.
The frequency $t$ now varies on the line spanned by $c^\perp$.
Writing $t=re_0$ on either ray and $H_e=|G^te_0|$, we obtain from
\eqref{eq:Ffourier}
\[
 |I_2|\lesssim T^{\frac{3}{2}}wK^{-4}
    \int_{r\gtrsim1/\max(1,H_e)}r^{-4}H_e^{-2}\dd r
       \lesssim T^{\frac{7}{2}}wK^{-4}.
\]
Indeed, the integral is $\lesssim H_e^{-2}\max(1,H_e)^3\ll T^2$,
as $T^{-1}\ll H_e\ll T$. This proves \eqref{eq:crude2}.

Let $\mathcal D_2(W)$ denote the contribution of the terms under
consideration at scale $W$. Substituting $H_2=Y/(\rho m)$ and
$w=\rho W/V$ into \eqref{eq:crude2} gives
\begin{equation}\label{eq:rough2}
 |\mathcal D_2(W)|\lesssim\frac{T^6Z^4V^3}{D^2Y^5W^3}
 \sum_{d,c}\sum_{\rho\lesssim TV/W}\sum_\alpha
       \sum_{\substack{m\lesssim Y/\rho\\d\mid m\rho}}
                   \frac{|E_{m,k}(\alpha)|}{m}.
\end{equation}
We shall use $Z^4V^8/Y^5=Y^3$ to compare these bounds with
\eqref{eq:eff2}.

Suppose first that $z_i\ne0$, $z_j=0$ and $A_c\ne0$.
We bound $t_i$ by $\mathcal T_i$ in \eqref{eq:projectivesum} and
sum $t_j$ over the lifts using \eqref{eq:linelift}. This gives
\[
 |E_{m,k}(\alpha)|\lesssim h^2\mathcal T_i
            \gcd(k,Q_j(c^\perp))\gcd(k,A_c),
\]
even if both coordinates of the $j$th pair vanish. For nonzero
integers $u,v$, the inequality
$\gcd(k,u)\gcd(k,v)\le\gcd(u,v)\gcd(k,uv)$ allows us to sum over
$m$ as above. The innermost sum in \eqref{eq:rough2} is consequently
$\lesssim d\mathcal T_i\gcd(Q_j(c^\perp),A_c)$.

We average the last common divisor over primitive $c$ with
$|c|\asymp C_1$. Since $C_z^*$ is now a nonzero integral linear form
and $Q_j$ is positive definite, their resultant is nonzero.
Primitivity implies that $\gcd(Q_j(c^\perp),A_c)$ divides this
resultant. For each positive divisor $a$ of its absolute value,
there are $\lesssim 1+C_1^2/a$ such vectors $c$ satisfying
$a\mid Q_j(c^\perp)$. Indeed, there are $\lesssim1$ projective
roots modulo $a$, each giving a lattice of covolume $a$. The line
spanned by a shortest vector contains at most two primitive vectors.
Counting along the remaining parallel lines gives $O(C_1^2/a)$
vectors. Since $a\ll T^2C_1^2$ whenever there is a solution, summing
over the divisors with weight $a$ gives
\[
 \sum_{|c|\asymp C_1}^{\rm prim}\gcd(Q_j(c^\perp),A_c)
                   \lesssim T^2C_1^2 .
\]

For the nonzero pair we have $\sum\mathcal T_i\lesssim TW^4$.
In the other pair at least one coordinate vanishes and each integral
coordinate has modulus $\lesssim TW$. The nonzero pair forces
$TW\gtrsim1$, so there are $\lesssim T^2W^2$ choices, including the
zero pair. Since $C_1\asymp D/d$, summation over $d$ gives
$\sum_{d\ll D}d(D/d)^2\lesssim D^2$. Thus the contribution of these
terms to $\mathcal D_2$, divided by $Y^3$, is
\[
 \lesssim \frac{T^{11}}{V^5}
       \sum_{\rho\ge1}\sum_{W\lesssim TV/\rho}W^3
 \lesssim \frac{T^{14}}{V^2}.
\]

It remains to consider $A_c=0$. Fix $c$ with $|c|\asymp C_1$ and
put $r=c^\perp$. If $z_1z_2\ne0$, then
\[
             \frac{r_1\cdot z_1}{Q_1(r)}
             =\frac{r_2\cdot z_2}{Q_2(r)}.
\]
The denominator of the common value divides
$\gcd(Q_1(r),Q_2(r))$, hence divides $b_G$. By \eqref{eq:abdual},
$|z_i|\lesssim T^2W^2$, while $|r_i|\gg C_1/T$. The absolute value
of either quotient is therefore $\lesssim T^3W^2/C_1$. If this value
is nonzero, then $b_G\ll T^4$ gives $C_1\lesssim T^7W^2$. If it is
zero, each $z_i$ is a nonzero integral multiple of $r_i^\perp$,
since $r_i$ is primitive, and the same bound follows.

There are thus $\lesssim T^7W^2/C_1$ possible values of the quotient.
For a fixed value, consecutive integral points on the line for $z_i$
are spaced $|r_i|$ apart, giving $\lesssim T^7W^2/C_1$ choices for
each $z_i$. If only one product is nonzero, its line passes through
the origin, while the other pair has $\lesssim T^2W^2$ choices.
Each nonzero product has $\lesssim1$ factorizations. It follows that
\[
 \#\{\alpha\text{ admissible for }c\}
   \lesssim T^{21}\left(\frac{W^6}{C_1^3}+\frac{W^4}{C_1}\right),
 \qquad C_1\lesssim T^7W^2.
\]

We now majorize $|E_{m,k}(\alpha)|$ by $E_m^+$, dropping the
restriction on the direction modulo $k$. For fixed $c,\rho,m$ the
condition $d\mid m\rho$ leaves $\lesssim1$ choices for $d$.
Consequently \eqref{eq:cm} gives
\[
 \sum_{m\lesssim Y/\rho}\sum_{d\mid m\rho}
       \frac{E_m^+}{m}\lesssim \frac{T^4Y}{\rho}
\]
for each fixed $c,\rho,\alpha$. The divisor condition thus avoids
a factor $D/C_1$ in the summation over $d$. Summing over $c$ in
\eqref{eq:rough2}, the contribution for fixed $C_1,W,\rho$ divided
by $Y^3$ is
\[
 \lesssim \frac{T^{31}Y}{\rho D^2V^5}
          \left(\frac{W^3}{C_1}+WC_1\right)
 \lesssim \frac{T^{41}Y}{\rho D^2V^2},
\]
where we used $W\lesssim TV/\rho$ and $1\ll C_1\lesssim T^7W^2$.
Summation over $\rho$ and the dyadic ranges introduces at most
powers of $\log Z$. Since $Y/(D^2V^2)=Z^{-\frac{1}{3}+\frac{5}{2}\lambda_0}$,
these terms are smaller than \eqref{eq:eff2} by a power of $Z$.

\subsection{The first sum and the contribution of cubic fields}

For fixed $\rho$ and $\alpha$, take $m\asymp M_1$ and let $W$ be
as in \eqref{eq:Wdef}. Substituting $n=\rho m$ and $w=\rho W/U$
into \eqref{eq:arch1}, we obtain, with $\vartheta=\frac{9}{43}$,
\begin{equation}\label{eq:cost1}
 n^{-2}m^{-4}|I_1|\lesssim
       T^{\frac{9}{2}}\frac{U^2}{P^4W^2m^2}
       \min\left\{1,\left(\frac{M_1}{\mathcal R W}\right)^\vartheta\right\}.
\end{equation}
The same bound holds with $I_1$ replaced by $m\partial_m I_1$.
All congruences on $m$ are included in $E_{m,1}(\alpha)$. Hence
partial summation against $n^{-2}m^{-3}I_1$ allows us to apply
\eqref{eq:mnet} to the sums of $E_{m,1}(\alpha)/m$ over intervals.

We normalize by
\[
       \mathcal B=\frac{Z^4U^8}{D^2P^4}=Z^{2+6\lambda_0}.
\]
If precisely one product is nonzero, the preceding bounds for the
two pairs give $\lesssim T^3W^6$ choices for $\alpha$, and we use
\eqref{eq:cm}. For a reducible cubic or a cubic of square discriminant
we use the first term in \eqref{eq:mnet}. Replacing $T^{\frac{9}{2}}$
by $T^6$ in \eqref{eq:cost1}, the respective bounds after division
by $\mathcal B$ are
\[
 \frac{T^6}{U^6}\sum_{\rho\ge1}\sum_{W\lesssim TU/\rho}
 W^4\cdot
 \begin{cases}
   T^3T^4, & \text{one nonzero product},\\
   T^{16},& \text{reducible cubic or square discriminant}.
 \end{cases}
\]
These are $\lesssim T^{17}U^{-2}$ and $\lesssim T^{26}U^{-2}$,
respectively, since for $s>1$ the sum of $W^s$ over these ranges
is $\lesssim (TU)^s$.

For the remaining terms in \eqref{eq:mnet} we retain the two
frequency scales. By \Lref{lem:archnew},
$W_-\lesssim U/\rho$ and $W\lesssim TU/\rho$. The sharper bound for
$W_-$ follows from the choice of extension in \eqref{eq:slim}, as
the strip weight depends only on the second product. Since
$\mathcal V/W^2=W^2W_-^4$ and
\[
 M_1^{-\vartheta}
 \min\left\{1,\left(\frac{M_1}{\mathcal R W}\right)^\vartheta\right\}
                    \le (\mathcal R W)^{-\vartheta},
\]
we can sum over all dyadic intervals for the modulus without a
further subdivision. The two terms arising from isomorphic and
nonisomorphic fields, respectively, give
\begin{align}
 \frac{|\mathcal D_1|_{\rm remaining}}{\mathcal B}
 &\lesssim T^{\frac{23}{2}}U^{-6}
    \sum_{\rho\ge1}\sum_{\substack{W\lesssim TU/\rho\\ W_-\lesssim U/\rho}}
         W^2W_-^4\left(W_-^{-\frac{4}{9}}
                   +\mathcal R^{-\frac{9}{43}}W^{\frac{7}{43}}\right)\notag\\
 &\lesssim T^{\frac{27}{2}}U^{-\frac{4}{9}}
          +T^{\frac{27}{2}+\frac{7}{43}}Z^{-\frac{9}{86}}U^{\frac{7}{43}}.
 \label{eq:eff1}
\end{align}
In the last step we summed the two geometric series in $W$ and
$W_-$ separately and used $\mathcal R=\sqrt Z$.

\subsection{The exponent in the counting estimate}\label{sec:criterion}

We give the comparison of exponents in a form that applies also to
the estimates of \isec{sec:refine}. Write
\[
 T=Z^{\mathfrak t},\quad d_0=\frac{1}{3}-\lambda_0,\quad
 D=Z^{d_0},\quad P=Z^{1-d_0},\quad Y=Z^{\frac{1+d_0}{2}}.
\]
We continue to use $U=P/\mathcal R$ as in \eqref{eq:parameters}.
Our aim is an error $O_\eps(Z^{2-\eta_*+\eps})$. Throughout the
comparison we assume
\[
 0<\mathfrak t<\frac{1}{400},\qquad
 0<\lambda_0<\frac{1}{100},\qquad
 0<\eta_*<\frac{1}{100}.
\]

After division by $Z^2$, the errors from matching the zero frequencies
and from $z_1=z_2=0$ in Sections~\ref{sec:zerocheck} and~\ref{sec:free} are
\[
 \lesssim T^7\left(PD^{-3}+\frac{Z^2}{Y}
                (J^{-5}+D^{-2}J^{-3})\right)
         +T^{34}\frac{Z}{D^2P}+T^{39}\frac{\sqrt Z}{Y}.
\]
The degenerate terms of $\mathcal D_2$ and the two exceptional
classes in $\mathcal D_1$ just estimated contribute
\[
 \lesssim\frac{Y^3}{Z^2}
       \left(\frac{T^{14}}{V^2}+\frac{T^{41}Y}{D^2V^2}\right)
          +Z^{6\lambda_0}\frac{T^{17}+T^{26}}{U^2}.
\]
For the nonzero frequencies these estimates hold uniformly in $\eta$,
so that we may sum them with weights $|\widehat A(\eta)|$ by
$\sum_\eta|\widehat A(\eta)|\lesssim1$.

Using $J^2=P$, $V^2=D$ and $U^2=Z/D^2$, we find that the exponents
of $Z$ apart from the powers of $T$ in these two displays are,
in order,
\begin{align*}
 &1-4d_0,\quad 2d_0-1,\quad -d_0,\quad -d_0,\quad -\frac{d_0}{2},\\
 &\frac{d_0-1}{2},\quad -d_0,\quad 1-4d_0,\quad 1-4d_0.
\end{align*}
Each is at most $-\frac{1}{6}+4\lambda_0$. The sum of all these errors,
relative to $Z^2$, is therefore $\lesssim T^{41}Z^{-\frac{1}{6}+4\lambda_0}$,
where
\begin{equation}\label{eq:auxcost}
 T^{41}Z^{-\frac{1}{6}+4\lambda_0}
    \le Z^{-\frac{1}{6}+\frac{41}{400}+\frac{4}{100}}<Z^{-\frac{1}{50}} .
\end{equation}

It remains to compare \eqref{eq:eff2} and \eqref{eq:eff1} with the
required error. Write $T^\sigma Y^3$ for the bound in \eqref{eq:eff2}
and $T^\kappa$ for the common factor $T^{\frac{27}{2}}$ in the last
line of \eqref{eq:eff1}, retaining the extra factor $T^{\frac{7}{43}}$
in the second term. On dividing by $Z^2$, we have the three bounds
\[
 Z^{-\frac{3}{2}\lambda_0}T^\sigma,\qquad
 Z^{6\lambda_0}T^\kappa U^{-\frac{4}{9}},\qquad
 Z^{6\lambda_0-\frac{9}{86}}T^{\kappa+\frac{7}{43}}U^{\frac{7}{43}} .
\]
Since $U=Z^{\frac{1}{6}+\lambda_0}$, the corresponding exponents of $Z$ are
\[
 \sigma\mathfrak t-\frac{3}{2}\lambda_0,\qquad
 \kappa\mathfrak t+\frac{50}{9}\lambda_0-\frac{2}{27},\qquad
 \left(\kappa+\frac{7}{43}\right)\mathfrak t
         +\frac{265}{43}\lambda_0-\frac{10}{129}.
\]
All three are strictly less than $-\eta_*$ if and only if
\begin{equation}\label{eq:powercriterion}
 \frac{2(\eta_*+\sigma\mathfrak t)}{3}<\lambda_0<
 \min\left\{
   \frac{2-27(\eta_*+\kappa\mathfrak t)}{150},
   \frac{10-129\eta_*-(129\kappa+21)\mathfrak t}{795}
 \right\}.
\end{equation}
The lower bound comes from $\mathcal D_2$, while the upper bounds
come from the pairs of isomorphic and nonisomorphic fields in
$\mathcal D_1$, respectively. In particular, an improvement in
$\mathcal D_2$ alone affects only the lower bound.

To see which of the two upper bounds is restrictive, write the
three exponents as $-\eta_*-s_2$, $-\eta_*-s_{\cong}$ and
$-\eta_*-s_{\ncong}$, respectively. Eliminating $\lambda_0$ gives
\begin{align*}
 135s_{\cong}
  &=129s_{\ncong}+30s_2+24\eta_*+(30\sigma+21-6\kappa)\mathfrak t,\\
 530s_2+129s_{\ncong}
  &=10-659\eta_*-(530\sigma+129\kappa+21)\mathfrak t=:E_* .
\end{align*}
In each of our three applications $\eta_*>4\mathfrak t$,
$\sigma\ge1$ and $\kappa\le\frac{27}{2}$. Hence
\[
  24\eta_*+(30\sigma+21-6\kappa)\mathfrak t
   >(117+30\sigma-6\kappa)\mathfrak t>0 .
\]
If $s_2,s_{\ncong}>0$, then $s_{\cong}>\min\{s_2,s_{\ncong}\}$
since $129+30>135$. We may thus replace \eqref{eq:powercriterion} by
\begin{equation}\label{eq:reducedcriterion}
 0<530s_2<E_*,\qquad
 s_2=\frac{3}{2}\lambda_0-\sigma\mathfrak t-\eta_* .
\end{equation}
The minimum of the three savings is at most $\frac{E_*}{659}$,
with equality precisely when $s_2=s_{\ncong}$, provided that the
corresponding $\lambda_0$ is admissible.

For \Pref{prop:compactcount} we have
$(\sigma,\kappa)=(4,\frac{27}{2})$ by \eqref{eq:eff2} and
\eqref{eq:eff1}. Substituting $\mathfrak t=\frac{19}{12500}$,
$\lambda_0=\frac{41}{5000}$ and $\eta_*=\frac{31}{5000}$ gives
\[
           s_2=\frac{1}{50000},\qquad
           E_*-530s_2=\frac{11}{5000}.
\]
In particular \eqref{eq:reducedcriterion} holds. Combining these
estimates with \eqref{eq:auxcost} and the zero-frequency calculation
in \isec{sec:zerocheck}, we obtain \eqref{eq:compactcount} from
\eqref{eq:deltaiden}, completing the proof of
\Pref{prop:compactcount}.\qed

\section{Periodic weights and the direction of the dual product}\label{sec:refine}

We extend the range of $T$ in the counting problem by exploiting two
properties of \eqref{eq:crossweight}. The divisibility conditions are
invariant under multiplication by scalar units modulo the period.
Summing the periodic Fourier coefficients before estimating the
complete sums therefore removes a sum over residue classes. Moreover,
confining the second product to a narrow strip restricts the direction
of the corresponding product of dual frequencies. We incorporate
both observations into the proof of \Pref{prop:compactcount}, with
new values of the parameters.

\begin{prop}[Counting with a strip on the second product]\label{prop:fine}
Suppose that \eqref{eq:specdata}, \eqref{eq:slim} and the support
conditions of \isec{sec:special} hold with
\begin{equation}\label{eq:finepara}
 T=Z^{\mathfrak t},\qquad
 \mathfrak t=\frac{57}{25000},\qquad \lambda_0=\frac{24}{3125}.
\end{equation}
Let $e$ be a unit vector along the long axis of the strip, so that
$P_2(ae+be^\perp/T)$ has support radius and derivatives of each fixed
order $\lesssim1$ in $(a,b)$. Suppose also that $|Ge|\lesssim1$ and
that $|a|^{-1}\lesssim1$ on this support. Then
\[
 \sum_{\substack{x\in\OO^4\\\mathcal L(x)=0}} A(x)\Phi(x/\mathcal R)
   =Z^2 I(0)\mathfrak S(0)
      +O_\eps\!\left(Z^{2-\frac{23}{2500}+\eps}\right).
\]
\end{prop}

For the weight in \eqref{eq:crossweight}, we take $e$ to be a right
singular vector of $h^{-1}$ for its smaller singular value. Then
$|Ge|=|h'h^{-1}e|\ll1$, and $|a|\asymp g$ on the support of $\Psi(s/g)$
by \isec{sec:joint}. In particular, the two additional hypotheses hold
for each admissible pair of matrices.

\subsection{The periodic Fourier coefficients}

Write $V_i^0=\N v_i$ for $i=1,2$, so that the $V_j$ without superscripts
still denote the smooth functions in \eqref{eq:slim}. In the expansion
\[
 A(x)=\sum_{\eta\bmod M}\widehat A(\eta)e(\eta\cdot x/M),
\]
let $E^{(\eta)}_{m,k}(\alpha)$ denote the complete sum in \eqref{eq:Enew}
associated with $\eta$. The integral $I_j(\alpha)$ is independent of
$\eta$. We may therefore use the same sum
\begin{equation}\label{eq:aggE}
 \widetilde E_{m,k}(\alpha)
    =\sum_\eta\widehat A(\eta)E^{(\eta)}_{m,k}(\alpha)
\end{equation}
in \eqref{eq:de1} and \eqref{eq:de2}. With $a_i,b_i$ as in
\eqref{eq:abdual}, put
\[
 \ddI_i(m)=((\overline v_i),(m)),\qquad d_i=\N\ddI_i(m),\qquad
 \Lambda_m(\alpha)
   =\prod_{i=1}^2\frac{d_i}{V_i^0}\1_{\ddI_i(m)\mid a_i}.
\]
We claim that
\begin{equation}\label{eq:Fsum}
 \sum_{\substack{\eta\bmod M\\\alpha+m\eta\equiv0\bmod M}}
     |\widehat A(\eta)|\lesssim\Lambda_m(\alpha).
\end{equation}
In fact, the Fourier coefficients of $\1_{v_i\mid x_{2i-1}}$ give
the uniform probability measure on $\overline v_i^{-1}\OO/\OO$.
Multiplication by $m$ on this group has kernel of order $d_i$, so
the mass of each fibre is at most $d_i/V_i^0$. Fixing a Fourier term
of $\1_{g\mid x_3x_4}$ determines the images required in both groups.
We multiply the two bounds for the fibres and sum over the fixed terms,
whose Fourier coefficients have absolute sum $\lesssim1$. Finally,
for each contributing $\eta$ we have
\[
 a_i=g\overline v_i u_{2i-1}
      -m\frac{g\overline v_i\eta_{2i-1}}{M}.
\]
The quotient on the right is integral by the Fourier support of $A$,
so $\ddI_i(m)\mid a_i$. This proves \eqref{eq:Fsum}. In particular,
the majorant in \eqref{eq:projectivesum} for the combined sum acquires
the factor $\Lambda_m(\alpha)$, also when $k>1$.

For the first average we can further remove the partition into
residue classes modulo $M$ in the proof of \eqref{eq:mnet}. Suppose
that $C_z$ is irreducible and noncyclic. Write $m=bl$, where
$b=b_z(m)$ is the part of $m$ specified before \eqref{eq:bad1}.
Then $(l,bM)=1$ and $\ddI_i(m)=\ddI_i(b)$. For every unit $a\bmod M$
we have $A(ax)=A(x)$, since $a$ is a unit modulo each $V_i^0$ and
$a^2$ is a unit modulo $g$. Thus $\widehat A(a\eta)=\widehat A(\eta)$
by a change of variables in the finite Fourier transform.

Fix $b,\alpha$ and make the bijective substitution
$\eta'=l\eta\bmod M$ in \eqref{eq:aggE}. Choosing lifts with
$l\eta=\eta'+M\kappa$, we obtain
\[
 \alpha+m\eta\equiv\alpha+b\eta'\pmod M,\qquad
 u=\frac{\alpha+bl\eta}{M}
    =\frac{\alpha+b\eta'}{M}+b\kappa.
\]
Consequently the integrality of $u$ and, when integral, its residue
modulo $b$ depend only on $b,\alpha,\eta'$, even if $(b,M)>1$.
By \Lref{lem:projectivesum}, the scalar units introduced by the
Chinese remainder theorem leave the projective sums unchanged.
For fixed $\eta'$ the factor at $b$ is therefore independent of $l$,
while the factor at each prime dividing $l$ is given by \eqref{eq:frob}
and is independent of $\eta'$. Summing over $\eta'$ and applying
\eqref{eq:Fsum}, we obtain
\begin{equation}\label{eq:aggb}
 \1_{b=b_z(bl)}\frac{\widetilde E_{bl,1}(\alpha)}{bl}
     =\1_{(l,b)=1}B_b(\alpha)a_z(l),\qquad
 |B_b(\alpha)|\lesssim\widetilde c_b:=\Lambda_b(\alpha)c_b.
\end{equation}
Taking $l=1$ gives
$B_b(\alpha)=\1_{b\in\mathcal B_z}\widetilde E_{b,1}(\alpha)/b$.
The identity holds for all $b,l\ge1$. Indeed, both sides vanish for
$b\notin\mathcal B_z$ or $(b,l)>1$, and $a_z(l)$ vanishes if $l$ has
a repeated prime factor or a prime factor in $\mathcal S_z$. In either
of the latter cases $b_z(bl)\ne b$.

\subsection{An average over the bad part of the modulus}

The factor $\Lambda_b(\alpha)$ in \eqref{eq:aggb} restricts the first
coordinate of each pair of frequencies. We retain these divisibility
conditions when averaging the content of $C_z$.

\begin{lem}\label{lem:csharp}
Fix the two dyadic ranges $W_1,W_2$ in \eqref{eq:Wdef}. Summing over
$\alpha$ for which $z_1z_2\ne0$ and $C_z$ is separable, we have
\begin{equation}\label{eq:csharp}
 \sum_\alpha\ \sum_{\substack{b\le2M_1\\b\in\mathcal B_z}}
       \widetilde c_b\,b^{-\frac{2}{3}}
       \lesssim T^{\frac{7}{3}}\mathcal V.
\end{equation}
\end{lem}

\begin{proof}
We fix the ideals $\ddI_i=\ddI_i(b)$, of which there are $\lesssim1$
choices since $\ddI_i\mid(\bar v_i)$. The factor $\Lambda_b(\alpha)$
is then fixed for each $\alpha$. Extending the sum of $c_b b^{-\frac{2}{3}}$
to all $b\in\mathcal B_z$ up to $2M_1$ and applying \eqref{eq:bad1},
we are left with the sum over $\alpha$ of
\[
 \mathcal C^{\frac{1}{3}}\prod_{i=1}^2
    \left(\frac{d_i}{V_i^0}\1_{\ddI_i\mid a_i}\mathcal T_i\right).
\]
In the notation of \Lref{lem:jointcontent},
$\mathcal C^{\frac{1}{3}}\lesssim T^2h_0^{\frac{1}{3}}$ and
$|a_i b_i|\le Y_i\lesssim\sqrt{V_i^0}\,W_i^2$. For $k\mid h_0$,
write $k=k_1k_2$ with $(k_1,V_1^0V_2^0)=1$ and all prime factors of
$k_2$ dividing $V_1^0V_2^0$. We shall use the estimate
\begin{equation}\label{eq:k2}
 \sum_{\substack{k\mid a_i b_i\\\ddI_i\mid a_i}}\mathcal T_i
    \lesssim\frac{Y_i^2}{k_1\max(k_2,d_i)}
\end{equation}
for the frequencies of a single pair.

Omitting $\ddI_i\mid a_i$ gives the bound $Y_i^2/(k_1k_2)$, up to
$Z^\eps$, by the proof of \Lref{lem:jointcontent}. To obtain the
other bound, we omit $k_2\mid a_i b_i$ and sum over common ideal
divisors $\fff$ of $a_i$ and $b_i$. Since $[\fff,\ddI_i]\mid a_i$,
the nonzero product $a_i b_i$ is divisible by
$[\fff[\fff,\ddI_i],(k_1)]$. Counting these products and using the
divisor bound for their factorizations gives
\[
 \sum_{\substack{k_1\mid a_i b_i\\\ddI_i\mid a_i}}\mathcal T_i
   \lesssim Y_i^2\sum_{\N\fff\le Y_i}
       \frac{\N\fff}{\N[\fff[\fff,\ddI_i],(k_1)]}.
\]
Factor $\fff=\fff_1\fff_2$, where $\fff_2$ consists of the prime
ideal powers above $V_1^0V_2^0$. The sum over $\fff_1$ is
$\lesssim1/k_1$ by the calculation in \Lref{lem:jointcontent}.
For the remaining sum we group the ideals according to
$(\fff_2,\ddI_i)$ and use the harmonic sum over ideals to obtain
\[
 \sum_{\N\fff_2\le Y_i}\frac{1}{\N[\fff_2,\ddI_i]}
 \le \frac{1}{d_i}\sum_{\ee\mid\ddI_i}
            \sum_{\N\fff\le Y_i/\N\ee}\frac{1}{\N\fff}
 \lesssim\frac{1}{d_i}.
\]
This proves \eqref{eq:k2}.

We now use $h_0^{\frac{1}{3}}\le\sum_{k\mid h_0}k^{\frac{1}{3}}$ and apply
\eqref{eq:k2} to both pairs. After multiplication by $d_i/V_i^0$
the $i$th bound is
$\lesssim W_i^4 k_1^{-1}\min(1,d_i/k_2)$. The sum over $k_1$
converges since its exponent is $-\frac{5}{3}$, and $d_i\le T$ gives
\[
 k_2^{\frac{1}{3}}\min\left(1,\frac{d_1}{k_2}\right)
              \min\left(1,\frac{d_2}{k_2}\right)
       \le T^{\frac{1}{3}}.
\]
There are $\lesssim1$ possible $k_2\le Z^{O(1)}$ by Rankin's bound,
since $\prod_{p\mid V_1^0V_2^0}(1-p^{-\eps})^{-1}=Z^{o(1)}$
for each fixed $\eps>0$. Combining this with the factor $T^2$
in the estimate for $\mathcal C^{\frac{1}{3}}$ proves \eqref{eq:csharp}.
\end{proof}

\subsection{The first congruence average}

For the combined sum, the estimate of \Pref{prop:mnet} becomes
\begin{equation}\label{eq:msharp}
 \begin{aligned}
 &\sum_\alpha\max_{I\subset[M_1,2M_1]}
   \left|\sum_{m\in I}\frac{\widetilde E_{m,1}(\alpha)}{m}\right|\\
 &\qquad\lesssim M_1\left[T^{16}W^6+
    T^{\frac{7}{2}}\mathcal V\left(W_-^{-\frac{4}{9}}
            +M_1^{-\frac{9}{43}}W^{\frac{16}{43}}\right)\right].
 \end{aligned}
\end{equation}
Indeed, the estimate in \Pref{prop:mnet} for reducible or cyclic
cubics still applies. For the remaining cubics, on $b\asymp K_1$ the bound in
\eqref{eq:badlayer} is now $T^{\frac{7}{3}}K_1^{-\frac{1}{3}}$ by \eqref{eq:csharp}.
Since $\widetilde c_b\le c_b\lesssim T^4b$, the first factor in
H\"older's inequality satisfies
\[
 \left(\sum_\alpha\sum_{\substack{b\asymp K_1\\b\in\mathcal B_z}}
            \frac{\widetilde c_b^{\frac{9}{8}}}{b}\right)^{\frac{8}{9}}
 \lesssim
 \left(T^{\frac{1}{2}+\frac{7}{3}}K_1^{-\frac{5}{24}}\mathcal V\right)^{\frac{8}{9}}
 =T^{\frac{68}{27}}K_1^{-\frac{5}{27}}\mathcal V^{\frac{8}{9}}.
\]
For the second factor we apply \eqref{eq:nine} with $b$ fixed.
By \eqref{eq:aggb}, the coprimality condition $(l,b)=1$ is common to
all fields, and the sum over $l$ runs through a single interval.
The first term in the ninth moment thus gives the exponent
$\frac{68}{27}+\frac{8}{9}=\frac{92}{27}$ of $T$. Interpolating the
second term with the bound $T^{\frac{7}{3}}K_1^{-\frac{1}{3}}$, as in the proof of
\Pref{prop:mnet}, gives the exponent
\[
 \frac{36}{43}\left(\frac{68}{27}+\frac{10}{9}\right)
       +\frac{7}{43}\cdot\frac{7}{3}=\frac{147}{43}.
\]
Both exponents are less than $\frac{7}{2}$, and the powers of $K_1,M_1,W,W_-$
are unchanged. Summation over $K_1$ gives \eqref{eq:msharp}.

We can also replace $T^{\frac{9}{2}}$ in \eqref{eq:arch1} by $T^{\frac{7}{2}}$.
For $K\lesssim T^2$, we fix the second pair of variables and solve
for one member of the first pair. The volume of the support in the
second pair is $\lesssim T^{-1}$, giving the absolute bound
$\lesssim T^{-1}H_1^{-2}$. Since $K=H_1w$ and
$-1+2(2+\frac{9}{43})<\frac{7}{2}$, this implies the asserted estimate.

For larger $K$, let $\vartheta=\frac{9}{43}$ and consider the radial
integral in the proof of \Lref{lem:archnew}. On the remaining
dyadic intervals $r\asymp S$ we have $SH_e\asymp1$ for $H_e\ge1$,
and $S\asymp1$ for $H_e<1$, up to factors $Z^{O(\eps_2)}$.
As $T^{-1}\ll H_e\ll T$, it follows that
\[
 (SH_e)^{-2}(SH_e^2)^\vartheta
 \lesssim
 \begin{cases}
   T^\vartheta,& H_e\ge1,\\
   T^{2-2\vartheta},& H_e<1.
 \end{cases}
\]
The integral over the unit circle contributes $T^{2\vartheta}$ and
\eqref{eq:Ffourier} contributes $T^{\frac{3}{2}}$, so the combined factor
is $\lesssim T^{\frac{7}{2}}$. The same estimates apply to $m\partial_m I_1$
with $\rho$ fixed. Thus \eqref{eq:msharp} and the improved
\eqref{eq:arch1} replace $T^{\frac{23}{2}}$ in the first line of
\eqref{eq:eff1} by $T^7$. Summing over both frequency ranges gives
\begin{equation}\label{eq:sharpfirst}
 \frac{|\mathcal D_1|_{\mathrm{remaining}}}{Z^2}
 \lesssim Z^{6\lambda_0}
    \left(T^9 U^{-\frac{4}{9}}
          +T^{9+\frac{7}{43}} Z^{-\frac{9}{86}} U^{\frac{7}{43}}\right).
\end{equation}

\subsection{The direction of the dual product}

For $\mathcal D_2$ we refine the estimate for
$z_1z_2\ne0$ and $A_c\ne0$. To preserve the dependence on the
strip, we first apply Fourier inversion to $\Omega_2$ alone. For
each fixed value of the real Fourier parameter $\theta$, the
integral in the second pair of variables is
\begin{equation}\label{eq:shapeint}
 \mathcal J=\int_{\C^2} V_3(x)V_4(y)P_2(xy)
    e(\sigma\cdot(xy)-\xi\cdot x-\zeta\cdot y)\dd x\dd y,
\end{equation}
where
\[
 \xi=\frac{\mathcal R l_3\alpha_3}{mM},\qquad
 \zeta=\frac{\mathcal R l_4\alpha_4}{mM},\qquad
 \sigma=-H_2\theta\frac{d}{D} G^tc^\perp.
\]
We include $\theta=0$ for the constant term of $\Omega_2$ and
restrict to $|\theta|\lesssim1$ by rapid decay. Since
$d|c|\asymp D$, $\|G\|\ll T$ and $|Ge|\lesssim1$, we have
\[
 |\sigma|\lesssim TH_2,\qquad |\sigma\cdot e|\lesssim H_2.
\]
We identify the vectors $\sigma,\xi,\zeta,e$ with complex numbers,
retaining the notation $e(t)$ for the additive character.

\begin{lem}[Direction of the dual product]\label{lem:cone}
Let $Q=\max(1,|\xi|,|\zeta|)$. In \eqref{eq:shapeint} we may restrict
the frequencies to
\begin{equation}\label{eq:cone}
 Q\lesssim TH_2,\qquad
 |\Ima(\bar e\,\xi\zeta)|\lesssim QH_2.
\end{equation}
More precisely, for any fixed $\eps>0$ and $A>0$ we have
$\mathcal J=O_{\eps,A}(Z^{-A})$ if $Q>Z^\eps TH_2$ or
$|\Ima(\bar e\,\xi\zeta)|>Z^\eps QH_2$, uniformly for the
frequencies in the prescribed polynomial ranges.
\end{lem}

\begin{proof}
Write $z=xy=e(a+\ii b)$, with $b$ now the unscaled coordinate along
the short axis, so $|b|\lesssim1/T$. Put $H_*=\max(1,H_2)$ and
\[
 B(z)=P_2(z)e(\sigma\cdot z),\qquad V(x,y)=V_3(x)V_4(y).
\]
All derivatives of $V$ of fixed order are $\lesssim1$, and the
bounds for $\sigma$ yield
\begin{equation}\label{eq:weightjet}
 |\partial_a^j\partial_b^k B|\lesssim H_*^j(TH_*)^k.
\end{equation}
Since $H_2^{-1}\lesssim1$, we have $H_*\lesssim H_2$.
The derivatives of $V(x,y)B(xy)$ of order $j$ are
$\lesssim(TH_*)^j$. Integration by parts in a coordinate of largest
frequency gives the first restriction.

For the second, let $p_e(\xi,\zeta)=\Ima(\bar e\,\xi\zeta)$ and
let $\mathscr D=p_e(\partial_x,\partial_y)$ be the differential
operator with the real coefficients of this bilinear form. We have
\begin{align}
 \mathscr D[B(xy)]
   &=2B_b+2aB_{ab}-bB_{aa}+bB_{bb}\notag\\
   &=\partial_b\big((2a\partial_a+b\partial_b+1)B\big)
                   -\partial_a(b\partial_a B),\label{eq:coneop}
\end{align}
with the derivatives on the right evaluated at $z=xy$. Indeed, for
$e=1$ we have $a=x_1y_1-x_2y_2$, $b=x_1y_2+x_2y_1$ and
$\mathscr D=\partial_{x_1}\partial_{y_2}+\partial_{x_2}\partial_{y_1}$,
so the first equality follows by the chain rule. The rotation
$y\mapsto\bar e y$ gives the general case. The identity holds for
complex-valued $B$.

The two functions to which the outer derivatives in \eqref{eq:coneop}
apply satisfy \eqref{eq:weightjet} after division by $H_*$. Indeed,
the factor $b$ in $b\partial_b$ compensates for the width of the
strip. For fixed $x$ we express $\partial_a,\partial_b$ in terms
of the two derivatives in $y$ by inverting the map $y\mapsto\bar e xy$.
The coefficients and all their fixed-order derivatives are
$\lesssim1$ since $|x|^{-1}\lesssim1$ on the support of $V$.
We may thus move each outer derivative onto the whole product,
with the resulting derivatives of the smooth factors absorbed into
a new amplitude. For the mixed terms we use the identity
\[
 \partial_i\partial_j(VB)
 =V\partial_i\partial_j B
   +\partial_i(B\partial_j V)+\partial_j(B\partial_i V)
   -B\partial_i\partial_j V,
\]
where $B$ stands for $B(xy)$. It follows that $\mathscr D(VB)$
is a finite sum of expressions
\[
 H_*\partial^\nu\big(V'(x,y)B'(xy)\big),\qquad |\nu|\le1,
\]
with the same support and derivative bounds for $V',B'$ as for
$V,B$. The argument applies to arbitrary such amplitudes $V'(x,y)$
without a separation of variables.

Since $\mathscr D$ commutes with constant-coefficient derivatives,
we can iterate this decomposition $l$ times. Taking Fourier transforms
and using the support volume $\lesssim T^{-1}$ gives
\[
 (2\pi)^{2l}|p_e(\xi,\zeta)|^l\,|\mathcal J|
     \lesssim_l T^{-1}(QH_*)^l.
\]
Taking $l$ sufficiently large in terms of $\eps,A$ proves the
second restriction.
\end{proof}

\subsection{Common ideal factors in a sector}

To sum the frequencies satisfying \eqref{eq:cone}, we require a
lattice point estimate that retains the divisibility conditions in
\eqref{eq:Fsum}.

\begin{lem}\label{lem:sectorarith}
Let $\ddI$ be a Gaussian ideal of norm $d$, $0<\delta'\le1$, $A,B>0$
and $|\omega|=1$. Suppose that these parameters and their reciprocals
are bounded by fixed powers of $Z$. For $A/\sqrt d\ge(\delta')^{-\frac{5}{2}}$
we have
\begin{equation}\label{eq:sectorarith}
 \sum_{\substack{0<|a|\le A,\ 0<|b|\le B\\ \ddI\mid a\\
                |\Ima(\omega ab)|\le\delta' AB}}
        \N((a),(b))\lesssim\frac{A^2B^2}{d}\,\delta',
\end{equation}
where $a,b\in\OO$. For $\delta'=1$ the estimate holds without a
lower bound on $A/\sqrt d$.
\end{lem}

\begin{proof}
On dyadic ranges $|a|\asymp A'$, $|b|\asymp B'$, we use
$\N((a),(b))\le\sum_{(t)\mid a,b}\N t$. Write $a=tx$, $b=ty$
and restrict $|t|\asymp J'$. From $\ddI\mid tx$ we may sum over
$\ee\mid\ddI$ subject to $\ee\mid t$ and $\ddI/\ee\mid x$.
Extracting generators of these ideals leaves three nonzero variables
in discs of radii bounded by constant multiples of
\[
 R_1=\frac{J'}{\sqrt{\N\ee}},\qquad
 R_2=\frac{A'}{J'}\sqrt{\frac{\N\ee}{d}},\qquad
 R_3=\frac{B'}{J'}.
\]
On any nonempty range each $R_i\gg1$. Without the angular condition
the contribution is therefore
$\lesssim (J')^2R_1^2R_2^2R_3^2=(A'B')^2/d$.
This proves the case $\delta'=1$ and suffices whenever
$A'B'\le\sqrt{\delta'}AB$.

Otherwise $A'\gg\sqrt{\delta'}A$, and hence
$R_1R_2=A'/\sqrt d\gg(\delta')^{-2}$. We choose a variable with
$R_i\gg1/\delta'$ and fix the other two. Since $ab=t^2xy$, the
argument of $ab$ equals a fixed angle plus either once or twice the
argument of the chosen variable. Its allowed directions lie in a
bounded number of sectors of total width $\ll\delta' AB/(A'B')$.
By the area and perimeter bound, the number of lattice points in
these sectors is
\[
 \ll\frac{\delta' AB}{A'B'}R_i^2+R_i
 \ll\frac{\delta' AB}{A'B'}R_i^2.
\]
The contribution is now $\lesssim\delta' AB A'B'/d$. Summing over
the dyadic ranges and the divisors $\ee$ proves \eqref{eq:sectorarith}.
\end{proof}

\subsection{The second congruence average}

Fix $d,c,\rho=n/m$ and restrict $M_1\le m<2M_1$. Put
$H'=Y/(\rho M_1)$, so $H'/2\le H_2\le H'$. Both the phase and the
spacing of the frequencies in \eqref{eq:shapeint} depend on $m$.
We first obtain a common region for the integral frequencies over
this interval of moduli.

For fixed $m,\alpha$, expand $\Omega_2$, including its constant term.
We apply \Lref{lem:cone} to the full integral in \eqref{eq:shapeint}
before taking absolute values inside it. With
$Q=\max(1,|\xi|,|\zeta|)$, we may restrict to
\[
 Q\lesssim TH',\qquad |\Ima(\bar e\,\xi\zeta)|\lesssim QH'.
\]
These conditions are independent of $\theta$. Indeed, we truncate
$\theta$ at an arbitrarily small power of $Z$ and allow a slightly
larger power in the two bounds. The error is $O_A(Z^{-A})$ for every
$A>0$ even after summation over the polynomially bounded ranges.

Only on the resulting set do we expand $P_2$ by Fourier inversion.
As in \isec{sec:waves}, we divide the two bilinear frequencies into
dyadic ranges $Q_i'\asymp1+|s_i|$. By \eqref{eq:twoscales} we may
impose $Q\lesssim Q_2'$ up to rapidly decaying tails. We thus have
\[
 Q_1'\lesssim H',\qquad Q_2'\lesssim TH',\qquad
 |\Ima(\bar e\,\xi\zeta)|\lesssim Q_2'H'.
\]
On each such range the separate estimates for the two pairs and
the $L^1$ bounds for the Fourier transforms give
$\lesssim(Q_1'Q_2')^{-2}$ for the integral. The angular restriction
comes from the full integral and is imposed prior to this dyadic
decomposition.

Put $W_i'=M_1Q_i'/\mathcal R$ and
\[
 A_i=\frac{g\sqrt{V_i^0}\,W_i'}{l_{2i-1}},\qquad
 B_i=\frac{gW_i'}{l_{2i}}.
\]
By \eqref{eq:abdual}, $|a_i|\lesssim A_i$ and $|b_i|\lesssim B_i$.
Since $l_3l_4=1$, we also have
\[
 \bar e\,\xi\zeta
   =\left(\frac{\mathcal R}{m}\right)^2
       \frac{\omega a_2b_2}{g^2\sqrt{V_2^0}},\qquad
 \omega=\frac{\bar e\,v_2}{\sqrt{V_2^0}}.
\]
It follows that $|\Ima(\omega a_2b_2)|\lesssim\delta' A_2B_2$ with
$\delta'=\min(1,H'/Q_2')$. These bounds define a region $\mathscr B$
for the four nonzero Gaussian integers $a_i,b_i$ that is independent
of $m$ on $[M_1,2M_1)$. The map from $\alpha$ to this tuple is injective.

Fix $\ddI_i=\ddI_i(m)\mid(\bar v_i)$ and put
\[
 D_i(a_i,b_i)=\frac{d_i}{V_i^0}\1_{\ddI_i\mid a_i}\mathcal T_i,\qquad
 \Delta'=\begin{cases}
       \delta',&W_2'\ge T^4,\\
       1,&W_2'<T^4.
 \end{cases}
\]
For each choice of these ideals we have
\begin{equation}\label{eq:coneapply}
 \sum_{(a_1,b_1,a_2,b_2)\in\mathscr B}
       D_1(a_1,b_1)D_2(a_2,b_2)
     \lesssim(W_1'W_2')^4\Delta'.
\end{equation}
Indeed, the unrestricted case of \Lref{lem:sectorarith} bounds the
sum for each weighted pair by
$\lesssim A_i^2B_i^2/V_i^0=g^4(W_i')^4$, with $g=Z^{o(1)}$.
If $W_2'\ge T^4$, then
$A_2/\sqrt{d_2}\ge T^{\frac{7}{2}}$ and $(\delta')^{-\frac{5}{2}}\lesssim T^{\frac{5}{2}}$.
Thus we may apply the angular estimate to the second pair, even
after enlarging the radii and the angular width by arbitrarily small
powers of $Z$ in defining $\mathscr B$.

In \eqref{eq:de2} we have $n^{-1}m^{-4}=\rho^{-1}m^{-5}$.
Applying \eqref{eq:projectivesum} and \eqref{eq:Fsum} with all
congruence conditions in force gives, as in \isec{sec:sumall},
\[
 |\widetilde E_{m,k}(\alpha)|
   \lesssim h^2\gcd(k,A_c)D_1(a_1,b_1)D_2(a_2,b_2),
 \qquad h=(m,d),\quad k=m/h.
\]
For each fixed tuple in $\mathscr B$ under consideration,
$A_c=C_z(c^\perp)$ is a fixed nonzero integer. The majorant is
nonnegative, so we may enlarge the sum over moduli to obtain
\[
 \sum_{\substack{m\asymp M_1,\ d\mid\rho m\\
                 \ddI_i(m)=\ddI_i\ (i=1,2)}}
      \frac{h^2\gcd(k,A_c)}{m}
   \le\sum_{h\mid d}h\sum_{k\lesssim Y}\frac{\gcd(k,A_c)}{k}
   \lesssim d.
\]
The last inequality follows by expanding the greatest common divisor
over divisors of $|A_c|$, which is bounded by a fixed power of $Z$.
This estimate is uniform in the tuple and applies inside the sum in
\eqref{eq:coneapply}. There are $\lesssim1$ choices of the two ideals.

For fixed $d,c,\rho,M_1,Q_1',Q_2'$ the contribution, apart from
$Z^4/(D^2Y)$, is therefore bounded by
\[
 \lesssim\frac{d\,(W_1'W_2')^4\Delta'}{\rho M_1^4(Q_1'Q_2')^2}
   =\frac{d\,Y^4}{\rho^5\mathcal R^8}
           \frac{(Q_1'Q_2')^2\Delta'}{(H')^4}.
\]
When $W_2'\ge T^4$, the last ratio is $\lesssim T$, since
$(Q_2')^2\min(1,H'/Q_2')\le Q_2'H'$. When $W_2'<T^4$, the identity
$Q_2'/H'=\rho W_2'/V$ bounds the ratio by $\lesssim\rho^2T^8/V^2$.
We restore the factor $Z^4/(D^2Y)$, use $\mathcal R^8=Z^4$ and
$\sum_{d,c}d\lesssim D^2$, and sum over the logarithmically many
dyadic ranges. After division by $Y^3$ the total is
\[
 \lesssim T\sum_{\rho\ge1}\rho^{-5}
       +\frac{T^8}{V^2}\sum_{\rho\ge1}\rho^{-3}\ll T,
\]
since $V^2=D$ and $8\mathfrak t<\frac{1}{3}-\lambda_0$. We conclude that
\begin{equation}\label{eq:sharpsecond}
 |\mathcal D_2|_{\mathrm{ordinary}}\lesssim TY^3.
\end{equation}
Compared with \eqref{eq:eff2}, summing the periodic coefficients
eliminates the factors $V_1^0V_2^0$ in the frequency count, and
the restriction on the direction of the product saves a further
factor of $T$.

\subsection{Proof of \Pref{prop:fine}}\label{sec:fineproof}

The estimate \eqref{eq:sharpsecond} gives $\sigma=1$ in the lower
bound for $\lambda_0$ in \eqref{eq:powercriterion}, while
\eqref{eq:sharpfirst} gives $\kappa=9$ in the two upper bounds.
Substituting \eqref{eq:finepara} and $\eta_*=\frac{23}{2500}$ into
\eqref{eq:reducedcriterion} gives
\[
 s_2=\frac{1}{25000},\qquad
 E_*-530s_2=316s_2>129s_2.
\]
In particular $s_{\ncong}>s_2$, and the largest of the three
exponents is $-\eta_*-\frac{1}{25000}$, from the second average. For the
secondary terms at nonzero dual frequencies we apply
\eqref{eq:auxcost} to each periodic Fourier term and sum against
the moduli of the coefficients. At frequency zero we first
recombine the periodic Fourier coefficients as in
\isec{sec:zerocheck}. The identity \eqref{eq:deltaiden} now
gives \Pref{prop:fine}.\qed

\subsection{An intermediate height range}\label{sec:middle}

The argument of \isec{sec:sumall} already gives $\delta=\frac{1}{1500}$
with the periodic Fourier terms estimated separately. We record the
improvement obtained by combining the coefficients alone.

\begin{cor}\label{cor:middle}
Let $F,A,J_0'$ be as in \Tref{thm:main}. Then \eqref{eq:mainmax}
holds uniformly for $N^{\frac{133}{400}}\le H\le N$.
For the counting estimate it suffices to supplement the proof of
\Pref{prop:compactcount} with \eqref{eq:Fsum}, \eqref{eq:aggb} and
the unrestricted case of \Lref{lem:sectorarith}.
\end{cor}

\begin{proof}
Take $\mathfrak t=\frac{19}{10000}$ and
$\lambda_0=\eta_*=\frac{77}{10000}$. In the proof of \eqref{eq:mnet}
we bound $\widetilde c_b$ by $c_b$ and use \eqref{eq:aggb} to sum
over $l$ without partitioning into residue classes modulo $M$. The
two exponents of $T$ are then
\[
 4+\frac{8}{9}<5,\qquad
 \frac{36}{43}\left(4+\frac{10}{9}\right)+\frac{7}{43}\cdot4
      =\frac{212}{43}<5.
\]
Thus $T^5$ replaces $T^7$ in \eqref{eq:mnet}, with the term
$T^{16}W^6$ unchanged. Retaining $T^{\frac{9}{2}}$ in \eqref{eq:cost1}
and summing over the two frequency ranges as in \eqref{eq:eff1}
gives $\kappa=5+\frac{9}{2}+2=\frac{23}{2}$. This uses neither
\Lref{lem:csharp} nor the improvement to the integral in the proof
of \eqref{eq:sharpfirst}.

For the second average, \eqref{eq:Fsum} and \eqref{eq:sectorarith}
with $\delta'=1$ give \eqref{eq:coneapply} with $\Delta'=1$ for all
$W_2'$. The separate integral estimates of \isec{sec:waves} yield
$Q_1'\lesssim H'$ and $Q_2'\lesssim TH'$ without \Lref{lem:cone}.
Hence $(Q_1'Q_2')^2/(H')^4\lesssim T^2$, and the same summation
over moduli gives $\sigma=2$.

For $(\sigma,\kappa)=(2,\frac{23}{2})$ we find
$s_2=\frac{1}{20000}$ and $E_*-530s_2=533s_2$. By
\eqref{eq:reducedcriterion} and \eqref{eq:auxcost} the error in the
count is $O_\eps(Z^{2-\frac{77}{10000}+\eps})$. This establishes the
counting input of \isec{sec:joint} independently of the mean square.
Taking $\delta=\frac{1}{1200}$ and $u_*=30\delta$, we have
$\mathfrak t=57\delta/25$. The result follows from
\Pref{prop:joint} and \eqref{eq:transferloss}, since
$\frac{1}{3}-\frac{1}{1200}=\frac{133}{400}$.
\end{proof}

The three ranges $\delta=\frac{1}{1500},\frac{1}{1200},\frac{1}{1000}$
thus use the radial estimate \eqref{eq:spectral} and the joint mean
square \eqref{eq:joint} with the counting arguments given above.
Of the two alternatives using the estimates of~\cite{Bridge},
\Href{hyp:root} treats the cofactors separately in \eqref{eq:gapweak},
while \Href{hyp:count} gives $\delta=10^{-7}$ through the joint mean
square and \eqref{eq:spectral}. All these ranges use \eqref{eq:pntproj},
\Pref{hyp:res} and the projection argument of \isec{sec:lines}.

\section{A spectral estimate for roots of the quadratic congruence}
\label{sec:auxspec}

We prove \eqref{eq:spectral} by realizing the divisibility condition
$\ee\mid(y)$ as a level condition on a Poincar\'e series. We shall use
two mean square estimates, one for the values of the eigenfunctions
and the other for their Fourier coefficients. We give the details of
both estimates to record their uniformity in $\N\ee$.

\subsection{The Poincar\'e series}

Write $\ee=(a+\ii b)$, where $(a,b)=1$, and put $q=\N\ee=a^2+b^2$.
For $y=u+\ii v$ we have
\[
 \ee\mid(y)\quad\Longleftrightarrow\quad ub-va\equiv0\pmod q.
\]
Indeed, as $(b,q)=1$, the congruence implies $ua+vb\equiv0\pmod q$,
and the two congruences together are equivalent to the divisibility
of $y(a-\ii b)$ by $q$. The assertion is immediate if $q=1$.
Choose $\gamma_0\in\SL_2(\Z)$ with bottom row $(a,b)$. For primitive
$y$, let $\gamma_y$ have bottom row $(u,v)$ as in \isec{sec:joint}.
Then
\[
 \ee\mid(y)\quad\Longleftrightarrow\quad
 \gamma_y\gamma_0^{-1}\in\Gamma_0(q),\qquad
 \gamma_y\ii\equiv \xi_y+\frac{\ii}{\N y}\pmod{\Z}.
\]

Let $\Gamma_\infty$ be the stabilizer of $\infty$ in $\Gamma_0(q)$.
For a function $F$ of period one in the real variable write
\[
 P_F(z)=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma_0(q)}F(\gamma z).
\]
Taking $F(x'+\ii y')=W\bigl(\frac{1}{Z^2y'}\bigr)f(x')$, we obtain
\[
 \sum_{\substack{y\ {\rm primitive}\\ \ee\mid(y)}}
 W\left(\frac{\N y}{Z^2}\right) f(\xi_y)=2P_F(\gamma_0\ii).
\]
The factor $2$ accounts for the two choices of sign of the bottom row.
Since $f$ has mean zero, unfolding gives
\[
 \langle P_F,1\rangle
 =\int_0^\infty W\left(\frac{1}{Z^2y'}\right)
   \left(\int_0^1 f(x')\dd x'\right)\frac{\dd y'}{(y')^2}=0.
\]
Thus the orthogonal projection of $P_F$ onto the constant
eigenfunction vanishes.

We use the spectral decomposition of weight zero on
$\Gamma_0(q)\backslash\mathbb H$ with hyperbolic measure
$\dd x\dd y/y^2$ \cite{DI,I}. Denote the spectral functions by
$u_\sigma$ and their spectral parameters by $t_\sigma$. Integration
with respect to $\dd\sigma$ includes the sum over an orthonormal
basis of the nonconstant discrete spectrum and the integrals over the
Eisenstein spectrum. We write the $n$th Fourier term of $u_\sigma$
at $\infty$, for $n\ne0$, as
\[
 \sqrt y\,\rho_\sigma(n)K_{\ii t_\sigma}(2\pi |n|y)e(nx).
\]
By Selberg's $\frac{3}{16}$ theorem, $t_\sigma$ is real or purely
imaginary with $|\Ima t_\sigma|\le\frac{1}{4}$.

\subsection{Mean square estimates}

Uniformly in $q$, for $D,J\ge1$ we have
\begin{align}
 \int_{|t_\sigma|\le D}|u_\sigma(\gamma_0\ii)|^2\dd\sigma
   &\ll(1+D)^2,\label{eq:pointnew}\\
 \int_{|t_\sigma|\le D} e^{-\pi|\Rea t_\sigma|}
   \left|\sum_{J\le|j|\le2J}c_j\overline{\rho_\sigma(j)}\right|^2\dd\sigma
   &\ll(1+D)^C J\sum_{J\le|j|\le2J}|c_j|^2.\label{eq:weaknew}
\end{align}
To prove \eqref{eq:pointnew}, let $\mathcal B$ be the hyperbolic ball
about $\gamma_0\ii$ of radius $c/(1+D)$ with $c$ a sufficiently small
absolute constant. Periodize $\1_{\mathcal B}/\operatorname{area}(\mathcal B)$
over $\Gamma_0(q)$. Since $\gamma_0\in\SL_2(\Z)$, the multiplicity of
overlap of the translates is bounded by that of the translates of the
ball about $\ii$ under the full modular group. Hence the squared norm
of the periodization is $\ll(1+D)^2$. The corresponding spherical
multiplier is the average of $y^{\frac{1}{2}+\ii t_\sigma}$ over the ball
of the same radius about $\ii$. Its modulus is bounded below by an
absolute positive constant for $|t_\sigma|\le D$, since
$|\log y|\le c/(1+D)$ on this ball. Parseval's identity now gives
\eqref{eq:pointnew}.

For \eqref{eq:weaknew}, let $d,h\in\Z$ and take
\[
 F_{d,h}(x'+\ii y')=\1_{1\le Jy'\le2}\,e\left(\frac{hJy'}{4}\right)
 \sum_{J\le|j|\le2J}c_j e\left(\frac{d|j|}{4J}\right)e(jx').
\]
The translates of the strip $1\le Jy'\le2$ have multiplicity
$O(J)$ even for the full modular group. In fact, if $x+\ii y$ is
in the standard fundamental domain, the bottom row $(r,s)$ of a
matrix carrying this point into the strip satisfies
\[
 |r|\ll\sqrt{\frac{J}{y}},\qquad |rx+s|\ll\sqrt{Jy}.
\]
There are $O(J)$ such pairs with $r\ne0$, and for $r=0$ we have
$s=\pm1$. Cauchy--Schwarz followed by unfolding and orthogonality
in $x'$ therefore gives
\[
 \|P_{F_{d,h}}\|_2^2
 \ll J\int_{1/J}^{2/J}\int_0^1 |F_{d,h}(x'+\ii y')|^2
                 \dd x'\frac{\dd y'}{(y')^2}
 \ll J^2\sum_{J\le|j|\le2J}|c_j|^2 .
\]
One may smooth the endpoints of the strip and pass to the limit
in $L^2$.

We next remove the Bessel function from the unfolded inner products.
Put $g_t(x)=e^{\pi|\Rea t|/2}K_{\ii t}(x)$ and fix a nonnegative,
nonzero $\chi\in C_c^\infty((1,2))$. For
$\frac{1}{2}\le u\le\frac{5}{2}$ we claim that
\[
 A_t(u)=\int_0^\infty\chi(v)|g_t(2\pi uv)|^2
                         \frac{\dd v}{v^{\frac{3}{2}}}
 \gg (1+|t|)^{-1}.
\]
For bounded $t$ the claim follows by compactness, since $K_{\ii t}$
does not vanish identically on any interval. For large real $t$ we use
\[
 K_{\ii t}(x)=\frac{\pi(I_{-\ii t}(x)-I_{\ii t}(x))}{2\ii\sinh(\pi t)},
 \qquad I_{\ii t}(x)=\frac{(x/2)^{\ii t}}{\Gamma(1+\ii t)}
            \left(1+O\left(\frac{1}{|t|}\right)\right).
\]
On compact subintervals of $(0,\infty)$ the power series for
$I_{\ii t}$ gives the same bound for each fixed derivative of the
error in parentheses. By Stirling's formula the two terms in $g_t$
have amplitudes $\asymp |t|^{-\frac{1}{2}}$. Integration by parts in $\log v$
gives a further factor $|t|^{-1}$ in their cross term. This proves
the claim and also bounds every fixed derivative of $A_t$ by a
power of $1+|t|$.

Choose $\psi\in C_c^\infty((\frac{1}{2},\frac{5}{2}))$ with $\psi=1$ on
$[1,2]$. On $[0,4]^2$ write
\[
 \frac{\psi(u)\chi(v)\overline{g_t(2\pi uv)}}{A_t(u)}
   =\sum_{d,h\in\Z}\beta_{d,h}(t)e\left(\frac{du+hv}{4}\right),
\]
extending the left-hand side by zero off the support of $\psi\chi$.
The derivative bounds imply
$|\beta_{d,h}(t)|\ll(1+D)^C(1+|d|+|h|)^{-4}$ for $|t|\le D$.
Unfolding with $u=|j|/J$ and $v=Jy'$ gives
\[
 \sum_{d,h\in\Z}\beta_{d,h}(t_\sigma)
           \langle P_{F_{d,h}},u_\sigma\rangle
 =\sqrt J\,e^{-\pi|\Rea t_\sigma|/2}
             \sum_{J\le |j|\le2J}c_j\overline{\rho_\sigma(j)}.
\]
Here $K_{\ii t}$ is real for both real and purely imaginary $t$.
We obtain \eqref{eq:weaknew} by taking the $L^2(\dd\sigma)$ norm
over $|t_\sigma|\le D$ and applying the triangle inequality and
Parseval's identity.

\subsection{The spectral expansion at small arguments}\label{sec:specend}

For the original function $F$, unfolding and changing variables
to $u=Z^2 y'$ gives
\[
 \langle P_F,u_\sigma\rangle
 = Z\sum_{1\le|j|\le Z^{\frac{3}{2}}}a_j\overline{\rho_\sigma(j)}
      \mathcal K_{t_\sigma}\left(\frac{|j|}{Z^2}\right),\qquad
 \mathcal K_t(x)=\int_0^\infty W(1/u)K_{\ii t}(2\pi xu)
                              \frac{\dd u}{u^{\frac{3}{2}}}.
\]
For $x\asymp J/Z^2$, $1\le J\le Z^{\frac{3}{2}}$, and any fixed $k\ge0$
and $C'>0$, we have
\[
 (x\partial_x)^k\mathcal K_t(x)\lesssim
 \begin{cases}
 e^{-\pi|t|/2}(1+|t|)^{-C'},& t\in\R,\\
 (Z^2/J)^{\frac{1}{4}},& t\in\ii\R,\quad |\Ima t|\le\frac{1}{4} .
 \end{cases}
\]
Indeed, for real $t$ we shift the contour in
\[
 2K_{\ii t}(x)=\int_{\R}\exp(-x\cosh v+\ii tv)\dd v
\]
by $\ii\,\sgn(t)\bigl(\frac{\pi}{2}-\frac{1}{1+|t|}\bigr)$.
This gives the exponential factor with at most a logarithmic loss.
Since the argument of the Bessel function is $2\pi xu$, integration
by parts transfers each logarithmic derivative to the weight in $u$.
Repeated use of the Bessel equation then gives arbitrary polynomial
decay in $|t|$. For purely imaginary $t$ we use the original contour
and $|\Ima t|\le\frac{1}{4}$. The estimates are uniform for $W$ in a
bounded family of smooth functions with the given support.

On each dyadic interval $|j|\asymp J$, a smooth Fourier expansion
in $|j|/J$ separates the coefficients from the spectral parameter.
The preceding derivative bounds give absolute summability with the
same estimates for the sum of the moduli of the Fourier coefficients.
Applying Cauchy--Schwarz in $\sigma$ with \eqref{eq:pointnew} and
\eqref{eq:weaknew}, and using $\sum_j|a_j|^2=1$, we bound the
contribution of this interval by
\[
 \lesssim Z\sqrt J\left(\frac{Z^2}{J}\right)^{\frac{1}{4}}
       \le Z^{2-\frac{1}{8}}.
\]
Here we sum the real spectral parameters dyadically, taking $C'$
sufficiently large. The same argument applies to averages over
shrinking balls about $\gamma_0\ii$, and the rapid decay on the
real spectrum permits passage to the pointwise limit. Summing over
$J$ proves \eqref{eq:spectral}. For each fixed $\eps$ the argument
uses only finitely many derivatives of $W$, with linear dependence
on the maximum of their norms. Powers of $L$ in these bounds are
absorbed in $Z^\eps$ by first using $\eps/2$ in the estimate.

\section{Bilinear forms with weights on the ordinates}\label{sec:auxbil}

We prove the two estimates in \Pref{hyp:res}, following
\cite[Proposition~10.2 and Lemma~13.1]{P} in the notation of
\cite[Section~12]{Bridge}. In both estimates we first remove the
common divisor of the coordinates of one factor. We begin by showing
that the resulting weights on the ordinates satisfy the same Fourier
bounds as the original weights.

\subsection{Restriction to multiples of an integer}

Extend $b_m$ by zero outside $1\le m\le H$. Put $Q=T_0^{\frac{3}{4}}$, where
$T_0=L^D$ is the denominator bound in \isec{sec:orthog}. The estimates
for the remainder in that section give
\begin{align}
 &\sum_m |b_m|^2\le H,\qquad |b_m|\ll Q^3,\qquad
 B(t)=\sum_m b_m e(mt),\notag\\
 &\left|B\left(\frac{h}{q}+\frac{v}{H}\right)\right|\ll HQ^{-3}
      \qquad (q\le Q,\ |v|\le Q^2).
 \label{eq:minor}
\end{align}
For $g\le L^{E'}$ write $N'=N/g$, $H'=H/g$ and $b'_j=b_{gj}/g$.
Then $\sum_j|b'_j|^2\le H/g^2\le H'$ and $|b'_j|\ll Q^3$.
Detecting $g\mid m$ by additive characters gives
\[
 B'_g\left(\frac{h}{q}+\frac{v}{H'}\right)
 :=\sum_j b'_j e\left(\frac{hj}{q}+\frac{vj}{H'}\right)
 =\frac{1}{g^2}\sum_{a\bmod g}
     B\left(\frac{h+aq}{gq}+\frac{v}{H}\right).
\]
For $D>4E'+10$ and $q\le Q$ we have $gq\le T_0$.
It follows from \eqref{eq:ortho} that the right-hand side is
$\ll H'|v|T_0^{-6}\ll H'Q^{-3}$ for $|v|\le Q^2$. Thus
\eqref{eq:minor} holds at both scales. We suppress the primes in
what follows. In our applications $Q^{10}\le H\le N$, and the
exponents $C$ in factors $L^C$ are independent of $D$.

\subsection{Bilinear forms}

Let $1\le R\le N$. Suppose that $z,w\in\OO$ satisfy
$|z|\asymp\sqrt R$, $|w|\asymp N/\sqrt R$, with $z$ primitive,
and that $|\alpha_z|,|\gamma_w|\le1$. We shall prove
\begin{equation}\label{eq:bil2}
 \left|\sum_{z,w}\alpha_z\gamma_w b_{\Ima(zw)}\right|^2
   \ll (NH)^2\left(\frac{N}{RH}+L^C Q^{-\frac{1}{32}}\right).
\end{equation}
Let $W$ be a fixed nonnegative smooth majorant of the characteristic
function of the annulus for $w\sqrt R/N$, supported away from zero.
By Cauchy--Schwarz in $w$, the left-hand side is at most a constant
times
\[
 \frac{N^2}{R}\sum_w W\left(\frac{w\sqrt R}{N}\right)
                 \left|\sum_z\alpha_z b_{\Ima(zw)}\right|^2.
\]
On expanding the square we put $m_j=\Ima(z_jw)$ for $j=1,2$ and
$d=|\Ima(z_1\overline{z_2})|$. We estimate the sum without the
factor $N^2/R$. When $d=0$, primitivity and the positivity of both
ordinates imply $z_1=z_2$. For fixed $z$ and $m$, the solutions of
$\Ima(zw)=m$ lie on a line with spacing $|z|$. Hence the diagonal
contributes
\[
 \ll R\left(1+\frac{N}{R}\right)\sum_m|b_m|^2\ll NH.
\]

For $d>0$ the map $w\mapsto(m_1,m_2)$ has determinant $\pm d$.
Completing its first row to a unimodular basis, we may write its
second row in this basis as $(u,\pm d)$ with $(u,d)=1$. Thus
$z_2\equiv uz_1\bmod d$ and the image of $\OO$ consists precisely
of the pairs satisfying $m_2\equiv um_1\bmod d$. Furthermore,
\[
 |w|=\frac{|m_1z_2-m_2z_1|}{d},\qquad
 d\ll D_0':=\frac{RH}{N}\le H .
\]
For each $d$ there are $O(R)$ admissible pairs $(z_1,z_2)$. Indeed,
there are $O(R)$ choices of $z_1$, and for a fixed sign of the
determinant the possible $z_2$ lie on a line with spacing $|z_1|$.

\subsection{Small determinants}

For $d<H/Q^{\frac{1}{32}}$ we estimate each pair $(z_1,z_2)$ separately.
We detect $m_2\equiv um_1\bmod d$ by additive characters and apply
Fourier inversion to $W$. The two columns of the linear map from
$(m_1,m_2)$ to $w\sqrt R/N$ have lengths $\asymp R/(Nd)$. Thus, on
bounding the product of the two Fourier sums by half the sum of their
squared moduli and integrating perpendicular to the corresponding
column, we obtain the bound
\[
 \ll\frac{1}{d}\sum_{h\bmod d}\int_{\R}
     \left|B\left(\frac{h}{d}+\frac{v}{H}\right)\right|^2
     \left(1+\frac{|v|}{t}\right)^{-4}\frac{\dd v}{t},
 \qquad t=\frac{D_0'}{d}.
\]
Here multiplication by $u$ permutes the classes modulo $d$.

On a dyadic interval $d\asymp F_0$ we may replace $t$ by $D_0'/F_0$.
A reduced fraction of denominator $r$ now occurs with total weight
$\ll 1/r$, since $d$ must be a multiple of $r$. For $r\asymp J$ the
additive large sieve gives, uniformly in $v$,
\[
 \sum_{r\asymp J}\frac{1}{r}\sum_{a\bmod r}^{*}
 \left|B\left(\frac{a}{r}+\frac{v}{H}\right)\right|^2
       \ll\left(J+\frac{H}{J}\right)H.
\]
After summing over $J$ and including the number of pairs, we find that
$r>Q$ contributes $\ll R(F_0+H/Q)H$.

For $r\le Q$ we use \eqref{eq:minor} on $|v|\le Q^2$. On the
remaining range we use periodicity and the identity
\[
 \int_0^H\left|B\left(\frac{a}{r}+\frac{v}{H}\right)\right|^2\dd v
       =H\sum_m|b_m|^2\le H^2 .
\]
The kernel $t^{-1}(1+|v|/t)^{-4}$ is $\ll Q^{-2}$ for
$Q^2\le|v|\le H$ and $\ll j^{-4}/H$ for $jH\le |v|\le(j+1)H$,
$j\ge1$, since $t\ll H$. Thus the denominators $r\le Q$ contribute
$\ll RQH^2(Q^{-6}+Q^{-2}+H^{-1})$. As $F_0\le H/Q^{\frac{1}{32}}$,
the sum over all the dyadic intervals is $\ll RH^2LQ^{-\frac{1}{32}}$.

\subsection{Averaging over the residue class for large determinants}

When $d\ge H/Q^{\frac{1}{32}}$, we retain the average over $u\bmod d$.
For fixed $d,u$, the two rows of the matrix with columns $z_1,z_2$,
viewed as real vectors, form a basis of the lattice
\[
 \{(a,b)\in\Z^2:b\equiv ua\bmod d\}.
\]
This lattice has covolume $d$. The count of bases in the proof of
\Lref{lem:field} therefore gives $O(R/d)$ pairs. Write
\[
 a_v(m)=b_m e\left(\frac{vm}{H}\right),\qquad
 C_{d,u}(v_1,v_2)=\sum_{m_2\equiv u m_1\bmod d}
          a_{v_1}(m_1)\overline{a_{v_2}(m_2)}.
\]
Cauchy--Schwarz on the residue classes gives
$|C_{d,u}|\le(1+H/d)H$. By the rapid decay of $\widehat W$ we may
truncate its Fourier variable at $Q^{\frac{1}{32}}$, with an error smaller
than any fixed negative power of $Q$ times $RH^2$ after summation.
The column bounds above then give $|v_i|\ll Q^{\frac{1}{32}}D_0'/d\le
Q^{\frac{1}{16}}$ up to an absolute constant. Taking $V=Q^{\frac{1}{8}}$ and
using $1/d\le1/\varphi(d)$, we obtain an upper bound of $O(R)$
times
\begin{equation}\label{eq:bigdet}
 \sum_{d\ll H}\frac{1}{\varphi(d)}
           \sum_{u\bmod d}^{*}\sup_{|v_i|\le V}|C_{d,u}(v_1,v_2)|.
\end{equation}

For a pair in $C_{d,u}$ we have $(m_1,d)=(m_2,d)=g$, say.
Put $q=d/g$. After dividing the congruence by $g$ we apply
orthogonality of the multiplicative characters modulo $q$.
The contribution for each $g\mid d$ is
\[
 \frac{1}{\varphi(q)}\sum_{\chi\bmod q}\chi(u)
       S(\chi,v_1)\overline{S(\chi,v_2)},\qquad
 S(\chi,v)=\sum_j a_v(gj)\chi(j).
\]
Group the characters according to their primitive conductor $r\mid q$.
Write $\chi$ for the primitive character in each group, retaining in
$S$ the condition $(j,q)=1$, and put
\[
 \mathcal J_r(S)=\sum_{i=0}^1\int_{-V-1}^{V+1}
        \sum_{\chi\bmod r}^{*}|\partial_v^i S(\chi,v)|^4\dd v .
\]
For fixed $g,q,r$ the average over $u$ of the supremum of the
corresponding contribution is
\[
 \ll \frac{(1+V)^{\frac{1}{2}}}{\varphi(q)}\mathcal J_r(S)^{\frac{1}{2}}.
\]
Indeed, apply Cauchy--Schwarz to the average and the one-dimensional
Sobolev inequality successively in $v_1$ and $v_2$. This bounds the
squared supremum by integrals of the squared moduli of the sum,
its two first partial derivatives and its mixed derivative. After
orthogonality in $u$, each of the resulting integrals, apart from
the factor $\varphi(q)^{-2}$, has the form
\[
 \sum_{\chi\bmod r}^{*}\prod_{i=1}^2
   \int_{-V-1}^{V+1}|\partial_v^{k_i}S(\chi,v)|^2\dd v,
 \qquad k_1,k_2\in\{0,1\}.
\]
Cauchy--Schwarz in each integral and then in $\chi$ yields the
asserted bound.

Put $S_h(\chi,v)=\sum_j a_v(hj)\chi(j)$ with $\chi$ primitive.
Removing the condition $(j,q)=1$ by inclusion-exclusion gives
\[
 S(\chi,v)=\sum_{\substack{a\mid q\\(a,r)=1}}
       \mu(a)\chi(a)S_{ga}(\chi,v).
\]
By the triangle inequality in $L^4$ followed by Cauchy--Schwarz,
\[
 \mathcal J_r(S)^{\frac{1}{2}}\le\tau(q)
            \sum_{\substack{a\mid q\\(a,r)=1}}\mathcal J_r(S_{ga})^{\frac{1}{2}}.
\]
Writing $h=ga$ and $q=ar\ell$, we have $d=hr\ell$.
Using $1/\varphi(q)\ll L/q$, $\sum_{\ell\ll H}\tau(\ell)/\ell\ll L^2$
and $\sum_{a\mid h}\tau(a)/a\le\tau(h)^2$, we bound
\eqref{eq:bigdet} by
\begin{equation}\label{eq:mulLS}
 \ll L^3(1+V)^{\frac{1}{2}}\sum_{hr\ll H}
       \frac{\tau(h)^2\tau(r)}{r}\mathcal J_r(S_h)^{\frac{1}{2}}.
\end{equation}
The term with $r=1$ is included.

If $hr\le Q$, the function $\1_{h\mid m}\chi(m/h)$ has period $hr$.
By Parseval and Cauchy--Schwarz the sum of the moduli of its
additive Fourier coefficients is at most $\sqrt r$. Thus
\eqref{eq:minor} gives $|S_h|\ll\sqrt r\,HQ^{-3}$ for $|v|\le V+2$.
Since $|\partial_v^2S_h|\ll H$, taking a difference quotient with
step $Q^{-\frac{3}{2}}$ gives $|\partial_v S_h|\ll\sqrt r\,HQ^{-\frac{3}{2}}$ for
$|v|\le V+1$. The contribution to \eqref{eq:mulLS} is consequently
\[
 \ll L^3(1+V)H^2 Q^{-3}\sum_{hr\le Q}\tau(h)^2\tau(r)\sqrt r
 \ll L^C(1+V)H^2 Q^{-\frac{3}{2}}.
\]

Suppose now that $hr>Q$. Write
\[
 Y_2=\frac{H}{h},\qquad E_h=\sum_{n\le Y_2}\tau(n)|b_{hn}|^2.
\]
Squaring $S_h$ or its first derivative gives a character sum of
length at most $Y_2^2$. By Cauchy--Schwarz over factorizations and
the inequality $\tau(ab)\le\tau(a)\tau(b)$, the sum of the squared
moduli of its coefficients is $\ll E_h^2$. The multiplicative
large sieve therefore gives
\[
 \sum_{r\asymp J}\mathcal J_r(S_h)
              \ll (1+V)(J^2+Y_2^2) E_h^2 .
\]
For fixed $h,J$ it follows from Cauchy--Schwarz in $r$ that the
contribution to \eqref{eq:mulLS} is
\[
 \ll L^C(1+V)\tau(h)^2 E_h
                  \left(\sqrt J+\frac{Y_2}{\sqrt J}\right).
\]
The expression in parentheses is $\ll\sqrt H+H/\sqrt Q$ since
$Q\ll hJ\ll H$. Finally, H\"older's inequality with exponents $64$
and $\frac{64}{63}$ gives
\[
 \sum_h\tau(h)^2 E_h\le\sum_{m\le H}\tau(m)^4|b_m|^2
 \le\left(\sum_{m\le H}\tau(m)^{256}\right)^{\frac{1}{64}}
    \left(\sum_{m\le H}|b_m|^{\frac{128}{63}}\right)^{\frac{63}{64}}
 \ll H L^C Q^{\frac{6}{64}},
\]
by \eqref{eq:minor} and the divisor moment estimate. Since
$V=Q^{\frac{1}{8}}$ and $H\ge Q^{10}$, summing over $h$ and the dyadic
intervals for $r$ gives $\ll L^C H^2 Q^{-\frac{1}{4}}$. Combining both
ranges of $hr$ with the estimate for small determinants and
restoring the factor $N^2/R$ proves \eqref{eq:bil2} throughout
$1\le R\le N$.

\subsection{A smooth factor}

We now allow $1\le R\le NH$ and retain the assumptions on $z$ and
$\alpha_z$. Take $\gamma_w=V_1(\N w\,R/N^2)$ with $V_1$ as in
\Pref{hyp:res}. With $W$ as in \eqref{eq:goalweighted}, we claim that
\begin{equation}\label{eq:smooth2}
 \sum_{z,w}\alpha_z\gamma_w b_{\Ima(zw)}W(\Rea(zw),\Ima(zw))
           \ll NHQ^{-2}+Q^3L^2\sqrt{RNH},
\end{equation}
where the implied constant is bounded by a product of smooth norms
of fixed orders.

We first record the spacing of the fractions $\xi_z$. Multiplying
$z=a+\ii b'$ by a unit and $w$ by its inverse, we may assume that
$b'\gg\sqrt R$. Put $r=\N z$ and write $b't_z=a+cr$. As
$(a,b')=1$, reduction modulo $b'$ gives $ca\equiv-1\bmod b'$.
It follows that
\[
 \frac{t_z}{r}=\frac{c}{b'}+O\left(\frac{1}{R}\right).
\]
The fraction $c/b'$ is reduced, and fixing it modulo one determines
$a$ modulo $b'$. Since $|a|\ll\sqrt R$, each such fraction has
bounded multiplicity. Distinct reduced fractions are separated by
$\gg 1/R$. Hence each arc of length $1/R$ contains $O(1)$ of the
fractions $\xi_z$, counted with multiplicity. The large sieve gives
\[
 \sum_z\left|\sum_{j\le J}d_j e\left(\frac{jt_z}{r}\right)\right|^2
       \ll(R+J)\sum_{j\le J}|d_j|^2 .
\]

Writing $zw=n+\ii m$, we apply Poisson summation in $n$ as in
\eqref{eq:pois}, with prefactor of order $N/R$. At frequency zero,
Fourier inversion in $m/H$ and \eqref{eq:minor} give a contribution
$\ll NHQ^{-2}$, using rapid decay outside $|v|\le Q^2$. For
$|l|\asymp J_1$, $l\ne0$, we separate $r/R$, $m/H$ and $l/J_1$
by Fourier inversion. The integrals of the absolute values of
the Fourier transforms are $\ll (1+J_1N/R)^{-C}$ for any fixed $C$,
with the smooth norms in \eqref{eq:smooth2} depending on $C$.
Grouping the terms with $j=|l|m$ and using $|b_m|\ll Q^3$, we
bound the sum of the squared moduli of the resulting coefficients by
\[
 \ll Q^6\sum_{j\le 2J_1H}\tau(j)^2
       \ll Q^6 J_1 H\log^3(2J_1H).
\]
Cauchy--Schwarz in $z$ and the preceding large sieve inequality,
applied to each sign of $l$, give the bound
\[
 \ll Q^3\log^{\frac{3}{2}}(2J_1H)
    \frac{N}{R}\sqrt{R(R+J_1H)J_1H}
        \left(1+\frac{J_1N}{R}\right)^{-C}.
\]
Putting $s=J_1N/R$ and using $H\le N$, we have
\[
 \frac{N}{R}\sqrt{R(R+J_1H)J_1H}\le\sqrt{RNH}\sqrt{s(1+s)}.
\]
Summation over the dyadic intervals for $l$ gives \eqref{eq:smooth2}.

\subsection{Removal of the primitivity and coefficient restrictions}

We truncate the grouped coefficients at $L^E$. Since they are
bounded by a fixed divisor function times a power of $L$, any
coefficient exceeding this threshold forces a large divisor function
on the norm of the whole product. By \Lref{lem:envelope} with $B_0=1$
and $\sum_m|b_m|^2\le H$, we may make the contribution of these
terms $O_A(NHL^{-A})$ by taking $E$ sufficiently large.
Next, if $g=\cont(z)>L^{E'}$, then $g$ divides both coordinates
of $zw$. We estimate these terms as in \isec{sec:orthog}, choosing
$E'$ after $E$.

For the remaining terms we replace $z$ by $z/g$ and use
$(N',H',R')=(N/g,H/g,R/g^2)$ and $b'_j=b_{gj}/g$.
For a nonempty sum $R'\gg1$, and the same estimates apply with
adjusted support constants if $R'$ is bounded. The original sum
for each $g$ is $g$ times the rescaled sum, so
$gN'H'=NH/g$. In \eqref{eq:bil2} we take $R$ to be the length
of the shorter group and separate the common smooth weight in
norm and angle. Since $R\ge Y_0$, we have
\[
 \frac{N'}{R'H'}=\frac{g^2N}{RH}\le g^2L^{-C_*}.
\]
In \eqref{eq:smooth2} we take $R$ to be the length complementary
to the smooth factor, so that $R\ll N^2/Y_0$ and
\[
 \frac{R'}{N'H'}=\frac{R}{NH}\ll L^{-C_*}.
\]
Thus, apart from fixed powers of $L$ from the truncations and
separation of variables, the respective bounds relative to $NH/g$
are
\[
 \left(g^2L^{-C_*}+L^C Q^{-\frac{1}{32}}\right)^{\frac{1}{2}},
 \qquad Q^{-2}+Q^3L^{2-C_*/2}.
\]
We sum over $g\le L^{E'}$ and choose $D$ sufficiently large,
followed by $C_*$. This proves both assertions of \Pref{hyp:res}.

\subsection{Completion of the proof of \Tref{thm:lines}}\label{sec:finishlines}

\begin{cor}\label{cor:complete}
Let $F,A,J_0'$ be as in \Tref{thm:main}. The expansion
\eqref{eq:mainmax} holds unconditionally for
$N^{\frac{997}{3000}}\le H\le N$. In particular, for any fixed $B,C>0$,
outside a set of $O_{B,C}(HL^{-B})$ ordinates, we have simultaneously
for every interval $I\subset[N,2N]$ of length at least $NL^{-C}$
\[
 \pi_m(I)=\mathcal L_m(I)\big(1+O_{B,C}(L^{-B})\big),
 \qquad
 \sum_{n\in I\cap\Z} f(n^2+m^2)\ll_{B,C}|I|L^{-B}
 \quad(f=\lambda,\mu).
\]
The last bound also holds on restricting the sum to $(n,m)=1$.
\end{cor}

\begin{proof}
We collect the estimates used in \Tref{thm:main}. The contour shift in
\isec{sec:zerofree} gives \eqref{eq:pntproj}, including the range
needed for \Lref{lem:blockpnt}. The estimates \eqref{eq:bil2}
and \eqref{eq:smooth2}, with the rescaling just proved, give
\Pref{hyp:res}. They leave only the lengths in \eqref{eq:box}.

For these lengths we use the last row of the table in
\isec{sec:joint}. The spectral bound \eqref{eq:spectral} follows
from \isec{sec:specend}. The support calculation in
\isec{sec:match} places the nonorthogonal terms in the range of
\Pref{prop:fine}, proved in \isec{sec:fineproof}. With
$\delta=\frac{1}{1000}$, the saving is $\eta_*=\frac{23}{2500}$
and $\eta_*-4\mathfrak t=\frac{1}{12500}>0$.
This proves \eqref{eq:joint} and the first assertion of
\Corref{cor:res} without invoking Hypotheses~\ref{hyp:root}
or~\ref{hyp:count}.
This proves the expansion in the stated range.

The specializations in \isec{sec:consequence} now give
\eqref{eq:introprimes} and \eqref{eq:introsigns}, proving
\Tref{thm:lines}. To obtain the assertion for almost all ordinates,
take $A>2B+C+3$. Outside $O_{B,C}(HL^{-B})$ ordinates all the
maximal errors are at most $NL^{-B-C-2}$. By the estimate following
\eqref{eq:S}, $\Sf(m)^{-1}\ll(\log L)^{O(1)}$ uniformly for $m\le N$.
Hence $\mathcal L_m(I)\gg |I|L^{-2}$, which gives the stated
relative error.
\end{proof}

\part{The distribution of prime factors}

\section{The number of prime factors on a horizontal line}\label{sec:sathe}

Throughout Sections~\ref{sec:sathe}--\ref{sec:sharp} we take
$N^{\frac{997}{3000}}\le H\le N$. We shall use the expansion of
\Corref{cor:complete} with the number of prime factors growing with $N$. For each of the
three families of weights $F_z$ in \isec{sec:block}, write
\[
 C_{j,m}(I)=[z^j]\sum_{n\in I\cap\Z}F_z((n+\ii m)).
\]
Thus we count integers $n$ for which $n^2+m^2$ has $j$ prime factors
counted with multiplicity, has $j$ distinct prime factors, or is a
product of $j$ distinct primes, respectively. In each case we may
restrict the sum to $(n,m)=1$ by incorporating this condition in $F_z$.

For $t=x^2+m^2$ put
\[
 u=\log t,\qquad v=\log u,\qquad k=j-1,\qquad r=\frac{k}{v},
 \qquad g_m^*(z)=\frac{\mathcal H_{m,F_z}(1)}{\Gamma(1+z)}.
\]
The shift from $j$ to $k$ comes from the simple zero of
$1/\Gamma(z)$ at the origin. We use the superscript $*$ to
distinguish $g_m^*$ from the ideal weight $g_m$ in \eqref{eq:gm}.
Define
\[
 d_{j,m}(t)=\frac{v^k}{k!\,u}g_m^*(r),\qquad
 D_{j,m}(t)=d_{j,m}(t)
 \left(1-\frac{r}{2v}\frac{(g_m^*)''(r)}{g_m^*(r)}\right).
\]

\begin{cor}\label{cor:sathe}
Fix $A,R>0$, with
$R<\sqrt 2$ in the case of $z^\Omega$. For all but
$O_{A,R}(HL^{-A})$ integers $m\le H$, we have
\begin{equation}\label{eq:sathe}
 C_{j,m}(I)=\int_I\left(D_{j,m}(t)
  +O_R\!\left(d_{j,m}(t)\frac{(1+\log v)^4}{v^2}\right)\right)\dd x
  +O_{A,R}(NL^{-A})
\end{equation}
uniformly for $1\le j\le 1+R\log\log X$ and $I\subset[N,2N]$.
\end{cor}

For fixed $j$ one obtains a more precise expansion in powers of
$(\log t)^{-1}$ by applying \eqref{eq:cauchyc} directly. In particular,
\eqref{eq:prime} gives the result for $j=1$. For $z^\omega$ this last
assertion also requires a bound for proper prime powers. The identity
$(q-n)(q+n)=m^2$ gives at most $\tau_2(m^2)$ solutions of
$n^2+m^2=q^2$ with $n,q>0$. The number of powers $q^b\le5X$ with
$q\ge2$ and $b\ge3$ is $O(N^{\frac{2}{3}}\log N)$. These bounds are
$O_A(NL^{-A})$ on every line.

\begin{proof}
The contribution of $\nu=0$ to the coefficient of $z^j$ in
\eqref{eq:density} is
\[
 \frac{1}{u}[z^k]e^{vz}g_m^*(z).
\]
We first bound the variation of $g_m^*$ near $r$ uniformly in $m$.
Choose $R_1>R$, with $R_1<\sqrt2$ for $z^\Omega$. Write
$\chi=\chi_{-4}$ and put
\[
 B_{p,m}(z)=\left(1-\frac{1}{p}\right)^{z-1}
             \E F_{p,z}(\mathfrak R_{p,m}),\qquad
 L^{(2m)}(1,\chi)=L(1,\chi)\prod_{p\mid 2m}
                      \left(1-\frac{\chi(p)}{p}\right).
\]
We use the real logarithm for powers of positive real numbers.
For $p\nmid 2m$, primitivity at $p$ is automatic and the probability
that $V_{p,m}=1$ is $(1+\chi(p))/p+O(p^{-2})$. Each of the three
weights takes the value $z$ on this event. The contribution from
$V_{p,m}\ge2$ is $O_R(p^{-2})$ for $|z|\le R_1$. Hence
\[
 B_{p,m}(z)=1+\frac{(z-1)\chi(p)}{p}+O_R(p^{-2}).
\]
It follows from \eqref{eq:G} that
\[
 g_m^*(z)=
 \frac{L^{(2m)}(1,\chi)^{z-1}}{\Gamma(1+z)}
 \prod_{p\mid 2m}B_{p,m}(z)
 \prod_{p\nmid 2m}
 \left[B_{p,m}(z)\left(1-\frac{\chi(p)}{p}\right)^{z-1}\right].
\]
The factors in the last product are $1+O_R(p^{-2})$. The product
therefore converges absolutely and is bounded uniformly on $|z|\le R_1$.
On $[0,R]$ it is also bounded away from zero, by positivity of the
finitely many factors at small primes. We use this lower bound only
for real arguments.

The dependence on $m$ in the incomplete $L$-function matters even
at $z=0$. For example, let $m$ be the product of the primes $p\le y$
with $p\equiv1\bmod4$. By Mertens' theorem for arithmetic progressions,
\[
 \frac{\prod_{p\nmid 2m}B_{p,m}(0)}{\prod_{p\nmid2}B_{p,1}(0)}
 =\prod_{p\mid m}\frac{p-1}{p-2}\asymp(\log y)^{\frac{1}{2}}.
\]

For $p\mid2m$ the bound for $\Prb(V_{p,m}\ge a)$ in the proof of
\Lref{lem:uniformSD} gives $B_{p,m}(z)=1+O_R(p^{-1})$ on $|z|\le R_1$.
By Cauchy's formula $B'_{p,m}(z)\ll_R p^{-1}$ on a slightly smaller
disk containing $[0,R]$. The term with $V_{p,m}=0$ gives
$B_{p,m}(r)\gg_R1$. Since at most $\log(2m)/\log L$ primes exceeding
$L$ divide $2m$, we have
\[
 S_m:=\sum_{p\mid2m}\frac{1}{p}\ll1+\log\log L\ll 1+\log v,\qquad
 \big|\log L^{(2m)}(1,\chi)\big|\ll 1+S_m.
\]
Consequently $|g_m^*(z)|\ll_R v^{O_R(1)}$ for $|z|\le R_1$, and
$g_m^*(r)^{-1}\ll_R v^{O_R(1)}$ for $0\le r\le R$. Moreover,
if $c_R>0$ is sufficiently small, then
\begin{equation}\label{eq:Gsmall}
 |g_m^*(z)|\ll_R g_m^*(r)
 \qquad\left(|z-r|\le\frac{c_R}{1+\log v}\right).
\end{equation}
Indeed, in the quotient $g_m^*(z)/g_m^*(r)$, the incomplete
$L$-function contributes at most $\exp(O_R(|z-r|(1+S_m)))$ in
absolute value. By the derivative bound, the factors at $p\mid2m$
contribute at most $\prod_{p\mid2m}(1+O_R(|z-r|/p))$. Both quantities
are bounded in this disc, as is $\Gamma(1+r)/\Gamma(1+z)$.

To evaluate the coefficient, define
$\mathcal T_k(g)=k!v^{-k}[z^k]e^{vz}g(z)$. Applying this functional
to $e^{x(z-r)}$ gives
\[
 \mathcal T_k((z-r)^l)=l![x^l]\left(1+\frac{x}{v}\right)^k e^{-rx}.
\]
For $l=0,1,2,3$ the values are $1,0,-r/v,2r/v^2$, respectively.
In particular the linear term in the Taylor expansion of $g_m^*$ at
$r$ vanishes after applying $\mathcal T_k$. By \eqref{eq:Gsmall}
and Cauchy's formula, the cubic term contributes
$O_R(g_m^*(r)(1+\log v)^3/v^2)$.

If $k=0$, then $\mathcal T_0(g_m^*)=g_m^*(0)$. For $k\ge1$ we
integrate on $z=re^{\ii\theta}$. By Stirling's formula, the absolute
value of the normalized kernel satisfies
\[
 \frac{k!}{k^k}\exp(k\cos\theta)
 \ll\sqrt{k+1}\exp(-ck\theta^2)\qquad (|\theta|\le\pi).
\]
For $|z-r|\le c_R/(2(1+\log v))$, the Taylor remainder after the
cubic term is $O_R(g_m^*(r)(1+\log v)^4|z-r|^4)$. Since
$|z-r|\le r|\theta|$, the integral of $|z-r|^4$ against the absolute
kernel is $\ll r^4/(k+1)^2\ll_R v^{-2}$. On the complementary arc we
have $k\theta^2\gg_R v/(1+\log v)^2$, so the exponential decay
dominates every fixed power of $v$. We thus obtain, uniformly down
to $r=0$,
\[
 \mathcal T_k(g_m^*)=
 g_m^*(r)-\frac{r}{2v}(g_m^*)''(r)
 +O_R\!\left(g_m^*(r)\frac{(1+\log v)^4}{v^2}\right).
\]

For $\nu\ge1$ we use the identity
$\Gamma(1+z)/\Gamma(z-\nu)=z(z-1)\cdots(z-\nu)$.
After removing the factor $z$, the remaining analytic factor,
including the $\nu$th derivative in $s$ of $\mathcal H_{m,F_z}$ at
$1$, is $\ll_{R,\nu} v^{O_{R,\nu}(1)}$ on the disc by
\Lref{lem:uniformSD}. The same integral, or evaluation at zero
for $k=0$, bounds the contribution relative to $d_{j,m}(t)$ by
$u^{-\nu}v^{O_{R,\nu}(1)}$. The sum over the finitely many such
$\nu$ is absorbed by the error in \eqref{eq:sathe}.

Finally we apply \eqref{eq:cauchyc} with exponent $2A$ and then
Markov's inequality at level $NL^{-A}$. The supremum in
\eqref{eq:cauchyc} gives the same exceptional set for all $j$ and $I$.
Since $d_{j,m}(t)\gg L^{-C_R}$ throughout this range by Stirling's
formula and the lower bound for $g_m^*(r)$, we may also replace
$NL^{-A}$ by $NL^{-A}\inf_{x\in[N,2N]}d_{j,m}(x^2+m^2)$ upon
increasing the exponent in \eqref{eq:cauchyc}.
\end{proof}

\subsection{Uniformity in the scale}

Let $\theta$ be a fixed exponent for which the preceding estimates
hold when $N^\theta\le H\le N$. For $M_0\le m<2M_0$, with $M_0$
a power of two, consider all $N$ such that $2m\le N\le m^{1/\theta}$.
If $N_0\le N<2N_0$ with $N_0$ a power of two, we split $I$ at $2N_0$
and apply the estimates for the two base lengths $D=N_0,2N_0$, with
\[
 H_D=\max\{2M_0,\lceil D^\theta\rceil\}.
\]
In either case $H_D\ll M_0$ and $H_D\le D$. There are
$O(\log M_0)$ choices for $N_0$, and $\log D\asymp_\theta\log M_0$.
Thus, by increasing the exponent of the logarithmic saving before
taking the union, we obtain an exceptional set whose reciprocal sum
converges over all dyadic blocks $[M_0,2M_0)$. In applying
\eqref{eq:sathe} we may increase $R$ slightly within its admissible
range to account for the change in $X$. This argument applies in
particular to \eqref{eq:lambda}, \eqref{eq:prime} and the expansions
for fixed $j$ in terms of $t$. It gives no conclusion for a prescribed
ordinate, which may be exceptional at every scale.

\subsection{The contribution of small primes}\label{sec:mixture}
The restriction $R<\sqrt2$ in \Corref{cor:sathe} for $z^\Omega$
comes from the moment estimate uniform in the ordinate. For an
arbitrary fixed $R>0$ we separate the valuations at finitely many
primes. We apply \eqref{eq:mainmax} only on the unit circle and
enlarge the circle of integration for the analytic factors remaining
after this separation.

Retain the notation $t=x^2+m^2$, $u=\log t$, $v=\log u$ and $k=j-1$.
Fix $P_0=P_0(R)>2(R+2)^2$. Let $\iota_p$ be the indicator of
primitivity at $p$ if we require $(n,m)=1$, and put $\iota_p=1$
otherwise. For the weight in \eqref{eq:Fclass} with local factors
$\iota_p z^{V_{p,m}}$, consider the Euler product \eqref{eq:H} and
replace $\iota_p z^{V_{p,m}}$ by $\1_{V_{p,m}=0}$ for $p\le P_0$.
We denote the resulting function by
$\mathcal H_m^{>}(s,z)$ and put
\[
 g_m^{>}(z)=\frac{\mathcal H_m^{>}(1,z)}{\Gamma(1+z)},\qquad
 q_{a,m}=[z^a]\prod_{p\le P_0}
       \frac{\E(\iota_p z^{V_{p,m}})}{P_{0,p}}.
\]
The coefficients $q_{a,m}$ are nonnegative, $q_{0,m}=1$, and
$\sum_{a\ge0}q_{a,m}\ll_R1$ by evaluation at $z=1$.

\begin{cor}\label{cor:mix}
Fix $R,A>0$.
Let $C_{j,m}(I)$ count the integers $n\in I$ for which
$\Omega(n^2+m^2)=j$, with or without the condition $(n,m)=1$.
For all but $O_{A,R}(HL^{-A})$ integers $m\le H$, we have, uniformly
for $1\le j\le1+R\log\log X$ and $I\subset[N,2N]$,
\begin{align}
 C_{j,m}(I)
 &=\int_I\frac{1}{u}\sum_{a=0}^k q_{a,m}\frac{v^{k-a}}{(k-a)!}
 \bigg\{g_m^{>}(r_a)-\frac{r_a}{2v}(g_m^{>})''(r_a)\notag\\
 &\hspace{36mm}
 +O_R\!\left(g_m^{>}(r_a)\frac{(1+\log v)^4}{v^2}\right)\bigg\}\dd x
 +O_{A,R}(N L^{-A}),\label{eq:mixture}
\end{align}
where $r_a=\frac{k-a}{v}$. If we prescribe
$\sum_{p\le P_0}v_p(n^2+m^2)=a$, only the summand of index $a$
occurs in \eqref{eq:mixture}.
\end{cor}

\begin{proof}
Multiplying the weight at each $p\le P_0$ by $y^{V_{p,m}}$, we apply
\eqref{eq:cauchyc} in the two variables $z$ and $y$ on
$|z|=|y|=1$. The coefficient of $z^jy^a$ counts the integers for
which the primes up to $P_0$ supply exactly $a$ of the $j$ factors.
We may likewise prescribe the valuation at each of finitely many
primes by assigning a separate variable to each prime. For $\nu=0$
in \eqref{eq:density}, the identity $1/\Gamma(z)=z/\Gamma(1+z)$
gives the density
\[
 \frac{q_{a,m}}{u}[z^{k-a}]e^{vz}g_m^{>}(z).
\]

We verify the bounds needed to apply the coefficient estimate of
\isec{sec:sathe}. For $p>P_0$ the inequality $P_0>2(R+2)^2$
ensures absolute convergence of the local series, uniformly in a
neighbourhood of $|z|\le R+1$ and for $s$ in a fixed small neighbourhood
of $1$. For $p\le P_0$ the expectation in \eqref{eq:H} is simply
$P_{0,p}$. At $s=1$ we factor out $L^{(D_m)}(1,\chi_{-4})^{z-1}$
as in the proof of \eqref{eq:Gsmall}, where
$D_m=2m\prod_{p\le P_0}p$. The additional primes contribute $O_R(1)$
to $\sum_{p\mid D_m}p^{-1}$. Thus the proof of
\Lref{lem:uniformSD} applies on $|s-1|\le c_R/\log L$.
It gives the bound $v^{O_R(1)}$ for $g_m^{>}$ on $|z|\le R+1$,
and the same bound for its reciprocal on $[0,R]$ follows from
positivity as in \isec{sec:sathe}. The estimate \eqref{eq:Gsmall}
also holds for $g_m^{>}$ on discs of radius $c_R/(1+\log v)$
centred on this interval. Applying the preceding Taylor expansion
at $r_a$ now gives the integrand in \eqref{eq:mixture}.

For $\nu\ge1$, each term contributing to $q_{a,m}$ has norm at most
$P_0^a$ at the primes up to $P_0$. Consequently the corresponding coefficient
after at most $\nu$ differentiations of the small-prime part is
bounded in absolute value by
$(1+a\log P_0)^\nu q_{a,m}$. In particular it vanishes if $q_{a,m}=0$.
Otherwise the contribution of index $\nu$ relative to the leading
term of index $a$ is $\ll u^{-\nu}v^{O_{R,\nu}(1)}$, by the argument
of \Corref{cor:sathe}. When $a=j$, the zero of $1/\Gamma(z-\nu)$
at $z=0$ makes every density term vanish. The count itself is zero
since $P_0^j<X$ for sufficiently large $N$.

There are $O_R(v)$ choices for $a$. Applying Markov's inequality
with a sufficiently large exponent in \eqref{eq:cauchyc} gives the
asserted exceptional set and total absolute error. The leading
density for $a=0$ alone is $\gg L^{-C_R}$. In particular, on
$|I|\ge NL^{-B}$ with $B>0$ fixed, increasing $A$ makes the last
error in \eqref{eq:mixture} smaller than any prescribed negative
power of $L$ times the main term.
\end{proof}

\section{Averaging the multiplicity count over the ordinates}\label{sec:rectexp}

For comparison with the count on an individual line, let
$C_j^{\rm av}(I,H)$ denote the number of pairs $(n,m)\in\Z^2$ with
$n\in I$, $1\le m\le H$ and $\Omega(n^2+m^2)=j$. Here the interval
$I\subset[N,2N]$ is common to all the ordinates and we impose no
coprimality condition. When both coordinates vary, the local measure
is Haar probability measure on $\Z_p[\ii]$. Thus the probability that
the $p$-part is $\bbI$ is $h_p/\N\bbI$, and the corresponding factor
in \eqref{eq:gm} is one.

Writing $f_{\ppI}=\log_p\N\ppI$, we put
\[
 \mathcal H_{\rm av}(s,z)=\frac{4}{\pi}\big((s-1)\zeta_K(s)\big)^z
 \prod_p\left\{h_p(s)^z\prod_{\ppI\mid(p)}
   \left(1-\frac{z^{f_{\ppI}}}{(\N\ppI)^s}\right)^{-1}\right\}.
\]
At first we take $|z|\le1$. Since $2$ ramifies, the restriction
$v_2(n^2+m^2)=0$ gives the regular factor
\[
 \mathcal H_{\rm av}^{(2)}(s,z)=(1-z2^{-s})\mathcal H_{\rm av}(s,z).
\]
This function is analytic for $s$ near $1$ and $z$ in any fixed
compact subdisc of $|z|<3$. Indeed, the factors at split primes are
$1+O(p^{-2\Rea s})$ by cancellation of the linear terms, and the
prime ideal above an inert prime $p$ has norm $p^2$.

\begin{prop}\label{prop:rectangle}
Let $N^{\frac{997}{3000}}\le H\le N$ and let
$\mathcal D_{\rm av}^{[J]}(t,z)$ be given by \eqref{eq:density}
with $w=z$ and $\mathcal H_{m,F}$ replaced by
$\mathcal H_{\rm av}(\,\cdot\,,z)$. For every $A>0$ and $J$
sufficiently large in terms of $A$, we have
\[
 C_j^{\rm av}(I,H)
 =\int_0^H\int_I [z^j]\mathcal D_{\rm av}^{[J]}(x^2+y^2,z)
           \dd x\dd y+O_A(NH L^{-A})
\]
uniformly for $I\subset[N,2N]$ and $j\ge1$. To impose
$v_2(n^2+m^2)=a$, replace $\mathcal H_{\rm av}(s,z)$ by
\[
 \frac{\mathcal H_{\rm av}^{(2)}(s,z)}{1-bz2^{-s}}
\]
and take $[z^jb^a]$ in place of $[z^j]$. The error is uniform in
$a\ge0$.
\end{prop}

\begin{proof}
For $|z|=|b|=1$ take
$F(\aaI)=z^{\Omega(\N\aaI)}b^{v_2(\N\aaI)}$ in \eqref{eq:Fclass}.
Smooth the characteristic function of $I\times(0,H]$ inwards over
distances $NL^{-D}$ and $HL^{-D}$, respectively, and denote the
result by $W(x,y)$. The error in the lattice sum is
$O(NHL^{-D}+N+H)$, since $|F|=1$.

We apply the argument of \Pref{prop:zero} with $q=1$ directly to
this sum. Put $K_0=N/H$. In the variables $K_0\theta$ and
$\log(t/X)$, where $t=x^2+y^2$ and $\theta=\arg(x+\ii y)$, the
support of $W$ is bounded and its derivatives of each fixed order
are bounded by powers of $L$. Thus the Fourier coefficients satisfy
the bounds in \isec{sec:zeroangle}. Since
\[
 M=X^{\frac{167}{500}}\ge K_0 X^{\frac{1}{6000}},
\]
the same truncation at $|k|\le M$ and the estimates for the nonzero
angular frequencies there give a total error $O_A(NH L^{-A})$.

For $t>y^2$ put $f_y(t)=\frac{W(\sqrt{t-y^2},y)}{2\sqrt{t-y^2}}$ and
put $f_y(t)=0$ otherwise. At frequency zero the four generators
of an ideal of norm $t$ contribute
\[
 \frac{4}{2\pi}\int_{-\pi/2}^{\pi/2}
 W(\sqrt t\cos\theta,\sqrt t\sin\theta)\dd\theta
 =\frac{4}{\pi}\int_0^H f_y(t)\dd y,
\]
since $y=\sqrt t\sin\theta$ gives $\dd y=\sqrt{t-y^2}\dd\theta$.
The Dirichlet series for the resulting ideal sum is
\[
 \frac{4}{\pi}\sum_{\aaI}\frac{F(\aaI)}{(\N\aaI)^s}
 =(s-1)^{-z}\frac{\mathcal H_{\rm av}^{(2)}(s,z)}{1-bz2^{-s}}
 \qquad(\Rea s>1).
\]
For each $y$ we now apply the contour argument of \Pref{prop:SD}.
The regular Euler product after removal of $\zeta_K(s)^z$ converges
absolutely and uniformly for $\Rea s\ge\frac{3}{4}$, and
$\|f_y\|_1\le N$. Hence for $J$ sufficiently large the integrated
error is $O_A(NH L^{-A})$. In the main term the substitution
$t=x^2+y^2$ gives $f_y(t)\dd t=W(x,y)\dd x$. The density is
uniformly bounded on the two unit circles, so removing the smoothing
costs $O_J(NHL^{-D})$. Taking $D$ sufficiently large and applying
Cauchy's formula proves both assertions, with $b=1$ for the
unrestricted count.
\end{proof}

\section{The distribution of valuations at the critical prime}\label{sec:transition}

The first pole of the generating function in $z$ determines which
prime supplies the additional factors when $\Omega(n^2+m^2)$ is
large. In the rectangle the first pole is at $z=2$, owing to the
Euler factor at the ramified prime. For primitive points on a
horizontal line we have $v_2(n^2+m^2)\le1$. Moreover, no inert
prime or prime divisor of $m$ can divide $n^2+m^2$. The first pole
then occurs at the least split prime not dividing $m$.

\subsection{A Poisson approximation}

We consider the following two counting measures. In the rectangle
we use \Pref{prop:rectangle} and count all
pairs, setting
\[
 p=2,\qquad c_p=1,\qquad t=x^2+y^2,\qquad
 \int_{\mathcal D}\dd\mu=\int_0^H\int_I\dd x\dd y,\qquad
 V_{\mathcal D}=NH.
\]
On a horizontal line we use \Corref{cor:complete}
and count only the points with $(n,m)=1$. We fix a prime
$p\equiv1\bmod4$ and restrict $m$ to those ordinates for which
\[
 p=\min\{q\ \text{prime}:q\equiv1\bmod4,\ q\nmid m\}.
\]
In this case put
\[
 c_p=\frac{2(p-1)}{p-2},\qquad t=x^2+m^2,\qquad
 \int_{\mathcal D}\dd\mu=\int_I\dd x,\qquad V_{\mathcal D}=N.
\]

Let $\mathcal H^{(p)}(s,z)$ be the analytic factor obtained by
restricting to $v_p(n^2+m^2)=0$ in the corresponding model. Put
$u=\log t$, $v=\log u$, $k=j-1$ and
\[
 g^{(p)}(z)=\frac{\mathcal H^{(p)}(1,z)}{\Gamma(1+z)},\qquad
 \Pi_l(\lambda)=e^{-\lambda}\frac{\lambda^l}{l!},\qquad
 M_{j,p}(t)=c_p g^{(p)}(p)\,p^{-k}u^{p-1}.
\]
For some $\eps_p>0$ the function $g^{(p)}$ is analytic on a
neighbourhood of $|z|\le p+\eps_p$. This follows for the rectangle
from the Euler product in \isec{sec:rectexp}. For primitive points
on a line, each remaining split prime $q\nmid m$ contributes a
geometric series of radius $q$, so we can take $p+\eps_p$ smaller
than the next split prime.

In both cases the factor to be restored at $s=1$ is
\begin{equation}\label{eq:pgeom}
 1+c_p\sum_{a\ge1}\left(\frac{z}{p}\right)^a .
\end{equation}
Indeed, in the plane this is $(1-z/2)^{-1}$. On a line we have
$p\nmid m$, so that the two simple roots modulo $p$ give
$\Prb(V_{p,m}=a)=2(1-\frac{1}{p})p^{-a}$ for $a\ge1$ and
$P_{0,p}=1-2/p$. Dividing by $P_{0,p}$ gives \eqref{eq:pgeom}.

Let $C_{j,l}$ count the points satisfying
\[
 \Omega(n^2+m^2)=j,\qquad k-v_p(n^2+m^2)=l,
\]
and let $C_j$ denote the count with only the first condition.
For fixed $p,R$ and $1\le j\le1+R\log\log X$, we have $p^j<X$
for sufficiently large $N$. Thus $C_j=\sum_{l=0}^k C_{j,l}$.

\begin{thm}\label{thm:transition}
Fix $R,A>0$. Under the hypotheses above,
\begin{align}
 &\sum_{l=0}^k\left|C_{j,l}-
        \int_{\mathcal D} M_{j,p}(t)\Pi_l(pv)\dd\mu\right|\notag\\
 &\qquad\ll_{p,R,A}
       \int_{\mathcal D} M_{j,p}(t)\frac{1+\log v}{\sqrt v}\dd\mu
                      + V_{\mathcal D} L^{-A}\label{eq:transition}
\end{align}
uniformly for $1\le j\le1+R\log\log X$ and $I\subset[N,2N]$.
For primitive points on horizontal lines the estimate holds outside
a set of $O_{A,p,R}(HL^{-A})$ ordinates independent of $j$ and $I$.
\end{thm}

\begin{proof}
We mark $\Omega$ and $v_p$ separately and extract both coefficients
on the unit circles as in \Corref{cor:mix}. Put $a=k-l$. The term
with $\nu=0$ in the density is
\begin{equation}\label{eq:plleading}
 \frac{q_a}{u}[z^l]e^{vz}g^{(p)}(z),\qquad
 q_0=1,\qquad q_a=c_p p^{-a}\quad(a\ge1).
\end{equation}
We may now vary the radius of the circle in \eqref{eq:plleading}.

On $|z|\le p+\eps_p/2$ the function $g^{(p)}$ and its analogues
with any fixed number of $s$-derivatives on $\mathcal H^{(p)}$
are bounded by powers of $v$. We also have
$g^{(p)}(p)^{-1}\ll v^{O_p(1)}$ and the relative bound
\eqref{eq:Gsmall} near $p$. For the rectangle these estimates follow
from the fixed Euler product. For the line we extract
$L^{(2mp)}(1,\chi_{-4})^{z-1}$ as in \isec{sec:sathe}.
At each $q\mid m$, primitivity requires $q\nmid n$, so that the
local factor at $s=1$, including the probability of primitivity,
is $(1-1/q)^z$. The other exceptional factors at $2$ and $p$
have bounded ratios near $z=p$. This gives the asserted bounds by
the proof of \eqref{eq:Gsmall}.

For $\nu\ge1$ we integrate on $|z|=p$ after fixing the valuation
$a$. The derivatives at $p$ introduce at most a factor
$(1+a\log p)^\nu$. Since $q_a p^{-l}\ll_p p^{-k}$ and
$|e^{vz}|\le u^p$, the sum over $l$ of the absolute contributions
for $\nu\ge1$ is
$\ll M_{j,p}(t)u^{-1}v^{O_{p,R}(1)}$.

For $|l-pv|\le\sqrt v\log v$, the coefficient estimate in the proof
of \Corref{cor:sathe} gives
\[
 [z^l]e^{vz}g^{(p)}(z)=\frac{v^l}{l!}g^{(p)}(p)
 \left\{1+O_p\!\left(\frac{(1+\log v)|l-pv|}{v}
                       +\frac{(1+\log v)^2}{v}\right)\right\}.
\]
Indeed, the bound for the first derivative from \eqref{eq:Gsmall}
gives the first error on replacing $l/v$ by $p$. For $a>0$ we have
\[
 \frac{q_a}{u}\frac{v^l}{l!}g^{(p)}(p)
      =M_{j,p}(t)\Pi_l(pv).
\]
For $a=0$ the right-hand side must be divided by $c_p$. This
affects only the term $l=k$, whose Poisson mass is
$\ll_p v^{-\frac{1}{2}}$. Since
$\sum_{l\ge0}|l-pv|\Pi_l(pv)\le\sqrt{pv}$, the total error in
this range is $\ll_p M_{j,p}(t)(1+\log v)/\sqrt v$.

For $|l-pv|>\sqrt v\log v$ we use the circle of radius
$s=p+\sgn(l-pv)c\log v/\sqrt v$ in \eqref{eq:plleading}. Relative
to $M_{j,p}(t)$ the bound from Cauchy's formula is at most a fixed
power of $v$ times the exponential of
\[
 v(s-p)-l\log\left(\frac{s}{p}\right)
 =-\frac{(l-pv)(s-p)}{p}+O_{p,R}\big(v(s-p)^2\big)
 \le -c'(\log v)^2
\]
for $c=c(p,R)>0$ sufficiently small and some $c'>0$. The same
exponential bound, with possibly smaller $c'$, holds for the
Poisson tail by the exponential moment estimate. Summing over
$l$ and integrating gives \eqref{eq:transition}, upon taking
a sufficiently large logarithmic saving in the initial coefficient
extraction.
\end{proof}

\subsection{Conditional laws on either side of the transition}

Put $v_*=\log\log X$ and suppose $|I|\ge NL^{-B}$ for fixed $B>0$.
We choose a point uniformly from the appropriate set of lattice
points and condition on $\Omega(n^2+m^2)=j$. For a line we fix $p$
and exclude the exceptional ordinates of \Tref{thm:transition}. In particular,
the conclusions do not single out any prescribed ordinate.

Suppose first that $0\le k/v_*\le p-\eps$. In this range the
Poisson mass in \eqref{eq:transition} summed over $l\le k$ may be
smaller than the error. Instead we use the two-term expansion of
\isec{sec:sathe} with $g_m^*(z)$ replaced by
\[
 g^{(p)}(z)\left(1+\frac{c_pz}{p-z}\right).
\]
After the initial extraction on the unit circle, this function is
analytic on a disc of radius strictly between $p-\eps$ and $p$.
If $k/v_*\to r<p$, then for every fixed $a\ge0$,
\[
 \Prb\big(v_p(n^2+m^2)=a\mid\Omega(n^2+m^2)=j\big)
 \longrightarrow \frac{q_a r^a}{1+\frac{c_pr}{p-r}}.
\]
Indeed, dividing the leading term with valuation $a$ by the full
leading term gives the factorial ratio $(k)_a/v^a$, where
$(k)_a=k(k-1)\cdots(k-a+1)$. The arguments of $g^{(p)}$ in the
quotient differ by $a/v$, so the ratio of the two values tends to one
by \eqref{eq:Gsmall}. The numerator vanishes for $k<a$, and
\eqref{eq:pgeom} shows that the limiting probabilities sum to one.

To treat the transition and the upper range, let $Y$ be a Poisson
variable of mean $pv_*$. Since $v-v_*=O(1/\log X)$, coupling by
independent increments gives
$\sum_{l\ge0}|\Pi_l(pv)-\Pi_l(pv_*)|\ll_p1/\log X$.
Also $M_{j,p}(t)\gg L^{-C_{p,R}}$. Taking $A$ sufficiently large
in \eqref{eq:transition}, we obtain
\[
 \sum_{l=0}^k\left|
 \frac{C_{j,l}}{\int_{\mathcal D}M_{j,p}(t)\dd\mu}
 -\Prb(Y=l)\right|=o(1).
\]
Thus whenever $\Prb(Y\le k)$ is bounded away from zero, the law
of $k-v_p(n^2+m^2)$ differs by $o(1)$ in total variation from that
of $Y$ conditioned on $Y\le k$. This uses a bound for the sum of
the absolute errors over $l$, without requiring a relative estimate
for each $l$.

If $(k-pv_*)/\sqrt{pv_*}\to s\in\R$, the central limit theorem
for the Poisson distribution gives
\[
 \frac{C_j}{\int_{\mathcal D}M_{j,p}(t)\dd\mu}
 \longrightarrow \Phi_{\rm nor}(s),
\]
where $\Phi_{\rm nor}$ is the standard normal distribution function.
For a standard normal random variable $Z_0$, the limiting law of
$v_p(n^2+m^2)/\sqrt{pv_*}$ is the law of $s-Z_0$ conditional on
$Z_0\le s$.

If $p+\eps\le k/v_*\le R$, then $\Prb(Y\le k)\to1$ and the
preceding ratio tends to one. In this case $k-v_p(n^2+m^2)$
has total variation distance $o(1)$ from the unconditioned Poisson
law of mean $pv_*$. In particular, $v_p(n^2+m^2)$ is concentrated
about $k-pv_*$ with fluctuations of order $\sqrt{v_*}$.

\subsection{Concentration on a sparse set of ordinates}

In the rectangle, evaluation of the Euler product at $z=2$ after
removing the geometric series at $2$ gives
\[
 g^{(2)}(2)=\frac{\pi}{32}
    \prod_{q\equiv1\ (4)}\frac{(1-1/q)^4}{(1-2/q)^2}
    \prod_{q\equiv3\ (4)}\frac{(1-1/q^2)^2}{1-4/q^2}.
\]
Both products over primes converge absolutely. Suppose again that
$|I|\ge NL^{-B}$, and let $k/v_*\to r>2$. Since
$u=\log X+O(1)$, the result for the upper range gives
\[
 C_j^{\rm av}(I,H)\sim g^{(2)}(2)\frac{|I|H\log X}{2^{j-1}}
\]
in the range of \Pref{prop:rectangle}. Fix $0<\eps<r-2$.
By \Tref{thm:transition}, all but $o(C_j^{\rm av})$ of the pairs
counted satisfy $v_2(n^2+m^2)\ge(r-2-\eps/2)v_*$. Factoring
out the common power of $2$ from $n$ and $m$, we have
\[
 v_2(n^2+m^2)=2\min\{v_2(n),v_2(m)\}+\1_{v_2(n)=v_2(m)}.
\]
Consequently all but $o(C_j^{\rm av})$ of the pairs have
\begin{equation}\label{eq:concentrate}
 2^{\lfloor (r-2-\eps)v_*/2\rfloor}\mid m .
\end{equation}
These ordinates constitute a proportion
$O((\log X)^{-(r-2-\eps)\frac{\log 2}{2}})$ of all $m\le H$.

For primitive points the valuation at $2$ is at most one. On the
lines with $5\nmid m$ we have $p=5$ and $c_5=\frac{8}{3}$. Thus if
$5+\eps\le k/v_*\le R$, the valuation at $5$ accounts for
$k-5v_*$ factors up to fluctuations of order $\sqrt{v_*}$. For
$5\mid m$ and $13\nmid m$ the corresponding transition occurs
at $p=13$. Both assertions hold for the conditional distribution
on the lines outside the exceptional set specified above.

\section{Typical lines and moments over the ordinates}\label{sec:typical}

\subsection{The line and the rectangle}
We compare the frequency of $\Omega(n^2+m^2)=j$ on a typical line
with its frequency in the rectangle, allowing all pairs $(n,m)$ in
both counts. On a line of ordinate $m$, the exponent of $2$ in the
norm is at most $2v_2(m)+1$. For almost all $m$ this is small compared
with $v_*=\log\log X$. No such bound holds at the split prime $5$,

even when $5\mid m$. Recall the rate function $\mathcal I_p$ in
\eqref{eq:ratefn}.

\begin{cor}\label{cor:rate}
Let $B>0$
be fixed and let $I\subset[N,2N]$ have length at least $NL^{-B}$.
If $k=j-1$ satisfies $\frac{k}{v_*}\to r\in[0,\infty)$, then
\begin{equation}\label{eq:rateeq}
     \frac{C_{j,m}(I)}{|I|}=L^{-\mathcal I_5(r)+o(1)},\qquad
     \frac{C_j^{\rm av}(I,H)}{H|I|}=L^{-\mathcal I_2(r)+o(1)} .
\end{equation}
The first estimate holds uniformly for all but $o(H)$ ordinates
$m\le H$. The second uses only the expansion in
\Pref{prop:rectangle}. In particular, for $r>2$ and outside
the same exceptional set we have
\begin{equation}\label{eq:ratediff}
 \frac{H C_{j,m}(I)}{C_j^{\rm av}(I,H)}
 =L^{-\Delta(r)+o(1)},\qquad
 \Delta(r)=
 \begin{cases}
   2-r+r\log\frac{r}{2},&2<r\le5,\\
   -3+r\log\frac{5}{2},&r\ge5.
 \end{cases}
\end{equation}
Here $\Delta(r)>0$ for every $r>2$.
\end{cor}

\begin{proof}
Fix $R>r$ and take $P_0$ as in \eqref{eq:mixture}. For a fixed
$D'>0$ we omit the ordinates for which $v_p(m)>D'\log v_*$ for
some $p\le P_0$. Their number is $O_R(Hv_*^{-D'\log 2})$.
For the remaining ordinates and $0\le a\le Rv_*$ we claim that
\begin{equation}\label{eq:qfive}
     q_{a,m}\le v_*^{O_{R,D'}(1)}5^{-a},\qquad
     q_{0,m}=1,\qquad
     q_{a,m}\gg 5^{-a}\quad(a>2v_5(m)).
\end{equation}
Indeed, for $s=v_p(m)$ we have $V_{p,m}\le2s$ at an inert prime
and $V_{2,m}\le2s+1$ at $p=2$. If $p$ splits and $a>2s$, then
$V_{p,m}=a$ implies $p^s\mid U_p$. On dividing both coordinates
by $p^s$, we obtain two simple roots modulo $p$. Lifting these
roots gives
\[
     \Prb(V_{p,m}=a)
      =p^{-s}\cdot 2\left(1-\frac{1}{p}\right)p^{-(a-2s)}
      =2\left(1-\frac{1}{p}\right)p^{s-a}.
\]
Since $p\ge5$ at every split prime, the product of this probability
and $5^a$ is at most $v_*^{O_{R,D'}(1)}$. The same bound holds
trivially when $a\le2s+1$. Each $P_{0,p}$ is bounded away from
zero, and the number of decompositions of $a$ among the primes
$p\le P_0$ is at most $(1+a)^{\pi(P_0)}$. Convolution gives the
upper bound in \eqref{eq:qfive}. For the lower bound we take
valuation $a$ at $5$ and zero at the other primes.

Put $t=x^2+m^2$, $v=\log\log t$, $r_t=\frac{k}{v}$ and
$b=\frac{a}{v}$. Both $g_m^{>}(r_t-b)$ and its reciprocal are
$\ll v_*^{O_R(1)}$, and the correction and error terms in the
brackets in \eqref{eq:mixture} are $o(g_m^{>}(r_t-b))$. By
Stirling's formula and \eqref{eq:qfive}, the logarithm of each
nonzero summand of the integrand, divided by $v$, is at most
\begin{equation}\label{eq:variat}
        -1+(r_t-b)(1-\log(r_t-b))-b\log5+o(1).
\end{equation}
We use the continuous extension at $b=r_t$. For $a=0$ and for
$a>2v_5(m)$ the estimate is an equality up to $o(1)$.

The derivative of the main expression in \eqref{eq:variat} with
respect to $b$ is $\log((r_t-b)/5)$. Its maximum on $[0,r_t]$
is $-\mathcal I_5(r_t)$, attained at $b=(r_t-5)_+$. For $r\le5$
the term $a=0$ therefore gives the desired lower bound, including
when $r=5$. For $r>5$ we take $a$ to be the nearest integer to
$k-5v_*$. Then $a>2v_5(m)$ for all sufficiently large $N$.
Since $v=v_*+O(1/\log X)$, these choices give the same limiting
exponent uniformly in $x$. There are $O_R(v_*)$ terms in the sum.
Integrating over $I$ and taking the exponent in the absolute error
in \eqref{eq:mixture} sufficiently large in terms of $B$ and $R$
proves the first estimate in \eqref{eq:rateeq}.

In the rectangular model of \Pref{prop:rectangle} the corresponding
coefficient at the primes $p\le P_0$ is
\[
   [z^a]\prod_{p\le P_0}\prod_{\ppI\mid(p)}
            \left(1-\left(\frac{z}{p}\right)^{f_{\ppI}}\right)^{-1}.
\]
It lies between $2^{-a}$ and $O_R(2^{-a})$. Indeed, the factor
at $2$ is $(1-z/2)^{-1}$, and the remaining finite product has
nonnegative coefficients and converges at $z=2$. The factors at
$p>P_0$ satisfy the same bounds on the disc used in the proof of
\eqref{eq:mixture}. Thus the term $-b\log5$ in \eqref{eq:variat}
is replaced by $-b\log2$. Maximizing now gives the second estimate
in \eqref{eq:rateeq}. Taking the difference
$\mathcal I_5(r)-\mathcal I_2(r)$ gives \eqref{eq:ratediff}.
It vanishes at $r=2$ and is strictly increasing for $r>2$.
\end{proof}

For example, let $k$ be the nearest integer to $3v_*$. The exponents
on a typical line and in the rectangle are $3\log3-2$ and
$3\log2-1$, respectively. Hence
\[
       \frac{H C_{j,m}(I)}{C_j^{\rm av}(I,H)}
           = L^{-(3\log\frac{3}{2}-1)+o(1)}=o(1),
\]
since $\log\frac{3}{2}=\int_1^{\frac{3}{2}}\frac{\dd x}{x}>\frac{1}{3}$.
By \eqref{eq:concentrate}, almost all the points counted in the
rectangle lie on the sparse set of lines for which
$2^{\lfloor(1-\eps)v_*/2\rfloor}\mid m$, for any fixed $0<\eps<1$.

On the lines retained in the proof of \Corref{cor:rate}, choose
$n\in I\cap\Z$ uniformly subject to $\Omega(n^2+m^2)=j$. Then
\[
              \frac{v_5(n^2+m^2)}{v_*}\longrightarrow (r-5)_+
                   \quad\text{in probability}.
\]
In fact the maximum in \eqref{eq:variat} is unique, and outside
any fixed neighbourhood of the maximizer the exponent decreases
by a fixed positive amount. Thus the total multiplicity at the
primes $p\le P_0$, divided by $v_*$, converges in probability to
$(r-5)_+$. If at least $\eps v_*$ of these factors come from
primes other than $5$, all but $O_{R,D'}(\log v_*)$ of them must
come from split primes $p\ge13$. For this part of $q_{a,m}$ we
therefore gain a factor
$\left(\frac{5}{13}\right)^{\eps v_*-O_{R,D'}(\log v_*)}$ in \eqref{eq:qfive}.
To apply the estimate to the count, we mark the valuations at $5$
and the total at the other small primes separately in the proof of
\eqref{eq:mixture}. The $O_R(v_*^2)$ resulting absolute errors
are negligible on increasing the exponent of $L$ in that formula.

\subsection{Dependence on the prime powers dividing the ordinate}

The restriction $v_p(m)\le D'\log v_*$ in the preceding proof gives
an exceptional set of size $o(H)$, which need not be
$O_A(HL^{-A})$ for arbitrary $A$. To retain the latter bound we
include the valuations of $m$ in the exponent. Write
\[
   \mathcal P=\{2,3,5,7,11,13,17,19,23\},\qquad
   h_p=\frac{2v_p(m)}{v_*},\qquad r=\frac{j-1}{v_*},\qquad
   P_{j,m}(I)=\frac{C_{j,m}(I)}{|I|}.
\]
For an ordinate divisible by $p^d$, the condition $p^d\mid n$
has density $p^{-d}$ and implies $p^{2d}\mid n^2+m^2$. Thus each
of the $2d$ factors contributes $\frac{1}{2}\log p$ to the negative
logarithm of this density, up to a total multiplicity of $2v_p(m)$.
For $p\ge29$ this exceeds $\log5$, the slope of the linear part of
$\mathcal I_5$. Accordingly, for $\mathbf h=(h_p)_{p\in\mathcal P}$
we put
\begin{equation}\label{eq:heightcost}
 \mathcal J_{\mathbf h}(r)=
     \min_{\substack{0\le b_p\le h_p\ (p\in\mathcal P)\\\sum b_p\le r}}
         \left\{\mathcal I_5\!\left(r-\sum b_p\right)
                   +\frac{1}{2}\sum_{p\in\mathcal P} b_p\log p\right\}.
\end{equation}
Unless indicated otherwise, sums involving $b_p$ and $h_p$ are
over $\mathcal P$.

\begin{thm}\label{thm:hcost}
Fix
$A,B,R>0$. For all but $O_{A,B,R}(HL^{-A})$ ordinates $m\le H$
we have, uniformly for $I\subset[N,2N]$ with $|I|\ge NL^{-B}$
and $1\le j\le 1+Rv_*$,
\begin{equation}\label{eq:hcost}
    \log P_{j,m}(I)=-v_*\,\mathcal J_{\mathbf h}(r)+O_{B,R}(1+\log v_*).
\end{equation}
The minimum in \eqref{eq:heightcost} is attained uniquely at
\begin{equation}\label{eq:explicitb}
      b_p^*=\min\left(h_p,\ \left(r-\sqrt p-
                    \sum_{\substack{q\in\mathcal P\\q<p}}h_q\right)_+\right).
\end{equation}
Put $a_*=(r-\sum b_p^*-5)_+$. For each such $m$ choose
$n\in I\cap\Z$ uniformly subject to $\Omega(n^2+m^2)=j$. Then
for $p\in\mathcal P$ we have
\begin{equation}\label{eq:conden}
  \frac{2v_p((n,m))}{v_*}=b_p^*+o_{\Prb}(1),\qquad
  \frac{v_p(n^2+m^2)}{v_*}=b_p^*+\1_{p=5}a_*+o_{\Prb}(1),
\end{equation}
where $(n,m)$ denotes the greatest common divisor. The estimates
in probability hold for any fixed tolerance, with the precision in
the counting estimate chosen accordingly.
\end{thm}

\begin{proof}
Take $P_0>\max\{25,2(R+2)^2\}$ depending only on $R$. For each
$p\le P_0$ let $a_p$ denote the exact exponent of $p$ in the norm,
and put $A_0=\sum_{p\le P_0}a_p$. Since $P_0^j<X$, we have
$A_0\le k$. We insert separate variables $y_p$ for the valuations
at these primes in the proof of \eqref{eq:mixture} and extract the
coefficient of $z^j\prod_{p\le P_0}y_p^{a_p}$ on the product of
unit circles. As in \eqref{eq:cauchyc}, the integral of the absolute
error bounds the error in each coefficient. There are at most
$O_R((1+v_*)^{\pi(P_0)})$ tuples. Hence, by increasing the precision
in \eqref{eq:mainmax} before applying Markov's inequality, we may
make the sum of the absolute errors divided by $|I|$ smaller than
any prescribed negative power of $L$ outside the stated exceptional
set.

Up to factors of $v_*^{O_R(1)}$ in either direction, the main
term for a given tuple, divided by $|I|$, is
\begin{equation}\label{eq:config}
  \frac{e^{-v_*}v_*^{\,k-A_0}}{(k-A_0)!}
       \prod_{p\le P_0} Q_{p,m}(a_p),\qquad
       Q_{p,m}(a)=\frac{\Prb(V_{p,m}=a)}{P_{0,p}} .
\end{equation}
Indeed, $v-v_*=O(1/\log X)$ throughout the interval, and both
$\mathcal H_m^{>}(1,x)/\Gamma(1+x)$ and its reciprocal are bounded
by powers of $v_*$ for $0\le x\le R$. The term with $A_0=0$ is
$\gg L^{-C_R}$ for some $C_R>0$, so the additive errors may be
absorbed before taking the logarithm of the total count.

For $s=v_p(m)$ we have
\begin{align}
 Q_{p,m}(2d)&\asymp_p p^{-d} &&(0\le d\le s),\notag\\
 Q_{p,m}(a)&=0 &&(a<2s,\ a\ \text{odd}),\notag\\
 Q_{p,m}(a)&\asymp_p p^{s-a} &&(a>2s,\ p\equiv1\bmod4).
 \label{eq:localcost}
\end{align}
If $v_p(U_p)=d<s$, the valuation of the norm is exactly $2d$.
For $d=s$ we require $p^s\mid U_p$ and the norm after division
of both coordinates by $p^s$ to be a unit. This gives the first
two assertions, and lifting the two simple roots as in the proof of
\eqref{eq:qfive} gives the third. At an inert prime the valuation
cannot exceed $2s$. For $p=2$ the only further possibility is
$a=2s+1$, with $Q_{2,m}(2s+1)\asymp2^{-s}$.

For every admissible tuple,
\[
  2v_p((n,m))=2\min\left(v_p(m),\left\lfloor\frac{a_p}{2}\right\rfloor\right).
\]
Let $b_p$ be this quantity divided by $v_*$ when $p\in\mathcal P$,
and put $b_p=0$ otherwise. Write $a=A_0/v_*-\sum b_p$. It follows
from \eqref{eq:localcost} that
\[
 \prod_{p\le P_0}Q_{p,m}(a_p)
 \ll_R \exp\left\{-v_*\left(\frac{1}{2}\sum b_p\log p+a\log5\right)\right\}.
\]
The bound improves by a factor $e^{-cv_*}$ for some $c=c(\eps)>0$
if at least $\eps v_*$ of the $a v_*$ remaining factors come from
primes other than $5$. Indeed, a split prime in $\mathcal P$
other than $5$ contributes at least $\log13$ per remaining factor
to the negative logarithm, and a prime $p\ge29$ contributes at
least $\frac{1}{2}\log29$. The possible extra factor at $2$ changes
the bound by at most an absolute constant.

Let $I_0(x)=1-x+x\log x$ for $x>0$ and $I_0(0)=1$. The logarithm
of the first factor of \eqref{eq:config} is
\[
 -v_* I_0\left(r-\sum b_p-a\right)+O_R(1+\log v_*)
\]
by Stirling's formula. For $t\ge0$ the minimum
\[
    \min_{0\le a\le t}\{ I_0(t-a)+a\log5\}
                       =\mathcal I_5(t)
\]
is attained uniquely at $a=(t-5)_+$. Applying this with
$t=r-\sum b_p$ and summing over the tuples proves the upper
bound in \eqref{eq:hcost}.

For fixed $\sum b_p$, increasing $b_p$ at the expense of $b_q$
with $q>p$ strictly decreases the linear term in
\eqref{eq:heightcost}, whenever $b_p<h_p$ and $b_q>0$.
We may therefore minimize in increasing order of $p$. As $b_p$
increases, the derivative of the expression to be minimized is
\[
 \frac{1}{2}\log p-\log\min\left(r-\sum b_q,5\right)
\]
as long as $r-\sum b_q>0$. Since $\sqrt p<5$ for $p\in\mathcal P$,
this derivative changes sign precisely when the remaining argument
equals $\sqrt p$. We reach either this point or $b_p=h_p$, unless
the minimum already occurs at $b_p=0$. This proves
\eqref{eq:explicitb} and uniqueness. The minimizing value of $a$
is then $a_*$.

For the lower bound take $a_p=2\lfloor v_*b_p^*/2\rfloor$ for each
$p\le P_0$, extending $b_p^*$ by zero off $\mathcal P$. If $a_*>0$
then $b_p^*=h_p$ for every $p\in\mathcal P$, since the remaining
argument exceeds $5$. In particular $a_5=2v_5(m)$, and we may add
$\lfloor v_*a_*\rfloor$ to $a_5$. The resulting tuple has
$A_0\le k$, and its local factors attain the preceding upper bound
up to a constant depending only on $R$, by \eqref{eq:localcost}.
The change in the logarithm due to rounding is $O_R(1+\log v_*)$,
since the modulus of continuity of $x\log x$ on $[0,R]$ at scale
$1/v_*$ is $O_R((1+\log v_*)/v_*)$. This proves \eqref{eq:hcost}.

Finally, replacing $h_p$ by $\min(h_p,R+1)$ leaves the minimum
unchanged. On this compact parameter set the minimizer
$(\mathbf b^*,a_*)$ is continuous and unique. The exponent for
tuples a fixed distance away from it is therefore separated from
the minimum by a uniform positive amount. Together with the
exponential saving for the remaining factors away from $5$, this
bounds the conditional proportion of the tuples violating either
estimate in \eqref{eq:conden} by $O(L^{-c})$ for some $c>0$
depending on the tolerance.
\end{proof}

\subsection{Positive moments over the ordinates}

For fixed $q>0$ put
\[
  \mathcal M_q=\frac{1}{H}\sum_{m\le H}P_{j,m}(I)^q,\qquad
  \kappa_q=\min\left(5,2^{\frac{q+1}{2q}}\right),\qquad
  q_0=\frac{\log2}{\log\frac{25}{2}} .
\]
Thus $\mathcal M_1$ is the density in the rectangle, while
$\mathcal M_2$ counts, with the corresponding normalization, pairs
of abscissae on the same line. The dependence of $\kappa_q$ on $q$
arises from the frequency of the ordinates divisible by a given
power of $2$.

\begin{cor}\label{cor:allmom}
Under the hypotheses of \Tref{thm:hcost}, uniformly for the same
$j$ and $I$ and with $q,B,R$ fixed, we have
\begin{equation}\label{eq:moms}
          \log\mathcal M_q=-qv_*\,\mathcal I_{\kappa_q}(r)
                                      +O_{q,B,R}(1+\log v_*).
\end{equation}
The sum defining $\mathcal M_q$ includes all the ordinates $m\le H$.
Choose $m$ with probability proportional to $P_{j,m}(I)^q$. If
$q>q_0$, then
\begin{equation}\label{eq:qtyp}
     \frac{2v_2(m)}{v_*}=(r-\kappa_q)_++o_{\Prb}(1),\qquad
     \frac{v_p(m)}{v_*}=o_{\Prb}(1)\quad(p\in\mathcal P,\ p>2).
\end{equation}
For $0<q<q_0$ we have $v_p(m)=o_{\Prb}(v_*)$ for every
$p\in\mathcal P$. If $q=q_0$ and $r>5$, all values of
$\frac{2v_2(m)}{v_*}$ in $[0,r-5]$ give the same minimum in
\eqref{eq:qmin}.
\end{cor}

\begin{proof}
Group the ordinates according to $s_p=v_p(m)$ for $p\in\mathcal P$,
truncating each valuation at $\lceil(R+1)v_*\rceil$. The proportion
of ordinates in a given class is at most $\prod p^{-s_p}$, by
counting multiples of $\prod p^{s_p}$. With $h_p=2s_p/v_*$ this is
$\exp(-\frac{1}{2}v_*\sum h_p\log p)$. There are $v_*^{O(1)}$ classes,
and the truncation does not affect $\mathcal J_{\mathbf h}(r)$.
It follows from \Tref{thm:hcost} that an upper bound for the moment
is obtained by minimizing
\[
 q\mathcal J_{\mathbf h}(r)+\frac{1}{2}\sum h_p\log p
 \qquad(\mathbf h\ge0).
\]
Indeed $P_{j,m}(I)\le 1+|I|^{-1}$, so the exceptional ordinates
contribute $O_{A,q,B,R}(L^{-A})$ for any fixed $A>0$.

In the joint minimum over $\mathbf h$ and $\mathbf b$ we must have
$h_p=b_p$, since decreasing $h_p$ to $b_p$ leaves $\mathbf b$
admissible and reduces the second term. For fixed $\sum b_p=b$,
the sum $\sum b_p\log p$ is then minimized by taking $b_2=b$.
Consequently the required minimum is
\begin{equation}\label{eq:qmin}
 \min_{0\le b\le r}\left(q\mathcal I_5(r-b)+\frac{q+1}{2}b\log 2\right)
                            =q\mathcal I_{\kappa_q}(r).
\end{equation}
To see the equality, divide by $q$ and compare
$\mathcal I_5'(r-b)=\log\min(r-b,5)$ with
$\frac{q+1}{2q}\log2$. For $q>q_0$ the minimum is attained only
at $b=(r-\kappa_q)_+$, and for $q<q_0$ only at $b=0$. At
$q=q_0$ both slopes are $\log5$ whenever $r-b\ge5$, so every
$b\in[0,(r-5)_+]$ minimizes the expression. Taking $A$ large
in terms of $q,B,R$ now gives the upper bound in \eqref{eq:moms}.

Conversely, fix a minimizing $b$ and let $d=\lfloor b v_*/2\rfloor$.
There are $\gg H2^{-d}$ ordinates with $v_2(m)=d$ and $p\nmid m$
for all odd $p\in\mathcal P$. Indeed, after writing $m=2^d m'$
we have only a fixed set of coprimality conditions on $m'$, and
$2^d\le L^{O_R(1)}$. The same lower bound holds after removing the
exceptional ordinates if $A$ is sufficiently large. Applying
\eqref{eq:hcost} to these lines, with $b_2=2d/v_*$ and $b_p=0$
for odd $p$, proves the matching lower bound by \eqref{eq:qmin}.
Rounding again changes the logarithm by $O_{q,R}(1+\log v_*)$.
For $q\ne q_0$, compactness of the truncated range and uniqueness
of the minimizer give a uniform positive gap in the exponent
outside any fixed neighbourhood of the minimizer. This yields
\eqref{eq:qtyp} and the assertion for $q<q_0$.
\end{proof}

For $k$ the nearest integer to $3v_*$, the two choices $q=1$ and
$q=2$ give, respectively,
\[
 \frac{v_2(m)}{v_*}=\frac{1}{2}+o_{\Prb}(1),\qquad
 \frac{v_2(m)}{v_*}=\frac{3-2^{\frac{3}{4}}}{2}+o_{\Prb}(1)
\]
under the corresponding weighted measures. In this case
\[
 \frac{\mathcal M_2}{\mathcal M_1^2}
    =L^{\,2(2^{\frac{3}{4}}-2)+\frac{3}{2}\log2+o(1)} .
\]
The exponent is positive, since with $x=\frac{1}{4}\log2$ we have
$2(2^{\frac{3}{4}}-2)=4(e^{-x}-1)>-\log2$.

\section{Asymptotics for the moments}\label{sec:sharp}

When $q=q_0$ and $r>5$, every $b\in[0,r-5]$ minimizes
\eqref{eq:qmin}. To distinguish the contributions of the corresponding
ordinates, we refine the logarithmic estimate \eqref{eq:moms} to an
asymptotic formula for $\mathcal M_q$ by retaining the dependence
on $v_2(m)$ in \eqref{eq:mixture}.
The spacing of the even valuations of the norm enters the leading
constant.

As in \Tref{thm:momintro}, we count
$\Omega(n^2+m^2)=j$ without a coprimality condition. Fix $B,R,q>0$ and
let $I\subset[N,2N]$ have length at least $NL^{-B}$. In this section
we evaluate both logarithms at $X$, writing
\[
 \begin{gathered}
 u=\log X,\qquad v=\log u,\qquad 0\le k=j-1\le Rv,\qquad r=\frac{k}{v},\\
 a=\kappa_q,\qquad t_0=\frac{k-av}{\sqrt{av}},\qquad V_a=a^{-k}u^{a-1}.
 \end{gathered}
\]
We make no assertion of uniformity as $q$ approaches $q_0$.

\subsection{Local factors and statement of the asymptotics}

Write $s_p=v_p(m)$. Multiplication of the Haar variable by a unit shows
that the probabilities in \eqref{eq:config} depend on $m$ only through
$s_p$. For $s=s_p$ and $E\subseteq\{2,5\}$ put
\[
 U_{p,s}(z)=\sum_{d\ge0}Q_{p,m}(d)z^d,\qquad
 G_m^{[E]}(z)=g_m^{>}(z)
       \prod_{\substack{p\le P_0\\p\notin E}} U_{p,s_p}(z),
\]
where we choose $P_0$ as in the proof of \Tref{thm:hcost}, increasing
it if necessary so that $P_0>2(R+7)^2$. For $0\le z<5$ we recover
$G_m^{[\varnothing]}(z)=g_m^*(z)$, while at $z=5$ we take $5\in E$.
For $p\in E$ the probability $P_{0,p}$ of valuation zero remains in
$g_m^{>}$. In particular, $G_m^{[\{2\}]}$ is independent of $s_2$ since
$P_{0,2}=\frac{1}{2}$ for every $m$.

For $s_2=s$ the events $V_{2,m}=2d$, $0\le d\le s$, have probabilities
$2^{-d-1}$, and $V_{2,m}=2s+1$ has probability $2^{-s-1}$. Hence
\begin{equation}\label{eq:twoexact}
 U_{2,s}(z)=\sum_{d=0}^s\left(\frac{z^2}{2}\right)^d
                         +z\left(\frac{z^2}{2}\right)^s .
\end{equation}
For $s_5=s$ set
\[
 c_s=\begin{cases}
 \frac{8}{3},&s=0,\\
 2\cdot5^s,&s>0.
 \end{cases}
\]
By \eqref{eq:localcost} and the probabilities at the two split roots,
$5^d Q_{5,m}(d)=c_s$ for $d>2s$ and $5^d Q_{5,m}(d)\ll c_s$ for
$0\le d\le2s$.

Let the $S_p$ be independent with
$\Prb(S_p=s)=(1-\frac{1}{p})p^{-s}$ for $s\ge0$, and denote by
$G_{\mathbf S}^{[E]}$ the product obtained by replacing each $s_p$ by
$S_p$. Define
\begin{align}
 B_q(x)&=\E\big(G_{\mathbf S}^{[\varnothing]}(x)^q\big)
                                     \qquad(0\le x<a),\notag\\
 D_q&=\begin{cases}
 \E\big(G_{\mathbf S}^{[\{2\}]}(a)^q\big),&q>q_0,\\
 \E\big((c_{S_5}G_{\mathbf S}^{[\{2,5\}]}(5))^q\big),&q=q_0,\\
 \E\big((c_{S_5}G_{\mathbf S}^{[\{5\}]}(5))^q\big),&0<q<q_0 .
 \end{cases}\label{eq:constmoment}
\end{align}
We verify below that these expectations are finite and positive.
We use the argument $x$ to distinguish $B_q(x)$ from the semiprime
constant $B_m$.

\begin{thm}[Asymptotics for positive moments]\label{thm:sharpmoment}
Under the above hypotheses, if $t_0\to-\infty$, then
\begin{equation}\label{eq:sharpbelow}
 \mathcal M_q\sim B_q(r)\left(\frac{v^k}{u k!}\right)^q .
\end{equation}
Let $\Phi_0$ be the standard normal distribution function and put
$C_a=a+\frac{a^2}{a^2-2}$. If $t_0$ is bounded below by a fixed constant,
then
\begin{equation}\label{eq:sharpabove}
 \frac{\mathcal M_q}{D_q V_a^q}\sim
 \begin{cases}
 \displaystyle\frac{C_a^q}{4\sqrt q}\,(2\pi av)^{\frac{1-q}{2}}
                      \Phi_0(\sqrt q\,t_0),&q>q_0,\\[5pt]
 \displaystyle\frac{C_a^q}{4}\sqrt{av}
           \int_{-\infty}^{t_0}\Phi_0(x)^q\dd x,&q=q_0,\\[5pt]
 \displaystyle \Phi_0(t_0)^q,&0<q<q_0.
 \end{cases}
\end{equation}
Both equivalences hold with relative error $o(1)$ even when the
expressions on the right vary with $N$. In particular, $a=2$, $C_a=4$
and $D_1=g^{(2)}(2)$ for $q=1$, giving the rectangular asymptotic of
\isec{sec:transition}.
\end{thm}

\begin{cor}[Distribution of the weighted ordinates]\label{cor:criticalm}
Suppose that $t_0$ is bounded below by a fixed constant and choose $m$
with probability proportional to $P_{j,m}(I)^q$ for $1\le m\le H$.
\begin{enumerate}
\item If $q>q_0$ and $t_0\to t\in\R\cup\{+\infty\}$, then
$(k-2v_2(m)-av)/\sqrt{av}$ converges in distribution to a normal
variable of mean zero and variance $1/q$ conditioned to be at most $t$.
\item If $q=q_0$ and $t_0\to t\in\R$, the limiting density of the same
variable is proportional to $\1_{x\le t}\Phi_0(x)^q$. If $q=q_0$ and
$t_0\to+\infty$, then
\begin{equation}\label{eq:unif}
 \frac{2v_2(m)}{k-5v}\ \Longrightarrow\ \operatorname{Unif}[0,1].
\end{equation}
\item If $0<q<q_0$, the limiting probability that $v_2(m)=s$ is
proportional to $2^{-s}U_{2,s}(5)^q$ for $s\ge0$.
\end{enumerate}
\end{cor}

\subsection{Averages of the local factors}

To pass from arithmetic means to the expectations in
\eqref{eq:constmoment}, we first bound the contribution of the primes
exceeding $P_0$. For $0\le x\le R+6$ a common majorant for
$g_m^{>}(x)$, $1/g_m^{>}(x)$ and $|(g_m^{>})'(x)|$ is
\begin{equation}\label{eq:majoruniform}
 W_m=C\prod_{\substack{p>P_0\\p\mid m}}\left(1+\frac{C}{p}\right).
\end{equation}
Indeed, for $m=1$ we extract the incomplete $L$-factor with the primes
$p\le P_0$ omitted, as in \isec{sec:mixture}. The remaining product
converges absolutely on a slightly larger disc. In the quotient of
the local factors for $m$ and $1$ the powers $(1-\frac{1}{p})^{z-1}$ cancel.
For $p>P_0$ dividing $m$, \eqref{eq:localcost} gives a quotient of
expectations equal to $1+O_R(1/p)$ with derivative $O_R(1/p)$, and the
reciprocal satisfies the same estimates on the real interval. For
$p\le P_0$ the finitely many probabilities $P_{0,p}$ are bounded away
from zero. Increasing $C$ to absorb the sum obtained on differentiation
gives \eqref{eq:majoruniform}. The corresponding random product
converges almost surely since $\sum_p\Prb(S_p>0)/p<\infty$.

For each fixed $b>0$ and each choice of the $s_p$ for $p\le P_0$,
\[
 \frac{1}{H}\sum_{\substack{m\le H\\v_p(m)=s_p\ (p\le P_0)}}W_m^b
 \ll_b\prod_{p\le P_0}p^{-s_p}.
\]
To prove this, expand $W_m^b$ in squarefree divisors of $m$ and count
multiples of each divisor times $\prod_{p\le P_0}p^{s_p}$. The
resulting Euler product is bounded by
$\prod_{p>P_0}(1+O_b(p^{-2}))$. The contribution of terms involving
a prime $p>D>P_0$ is
\[
 \ll_b\left(\prod_{p\le P_0}p^{-s_p}\right)\sum_{p>D}p^{-2}.
\]
The same estimate bounds the mean error on replacing the local
quotients at $p>D$ by $1$, by expanding their deviations from $1$ in
absolute value. For any fixed finite set of primes the joint
frequencies of prescribed valuations tend by inclusion-exclusion to
the joint probabilities of the $S_p$. These arguments apply equally
to averages over odd $m'\le H/2^s$ with $m=2^s m'$ and $s_2=s$ fixed,
using odd moduli for the remaining valuations. The convergence is
uniform for $s\le C'v$ with $C'$ fixed, since $H/2^s\to\infty$
uniformly in this range.

By \eqref{eq:localcost}, for each retained prime $p\le P_0$ we have
\[
 U_{p,s}(x)\ll_{p,x}(1+s)\max\left(1,\left(\frac{x^2}{p}\right)^s\right)
\]
locally uniformly for $x\ge0$ below every retained split prime.
Consequently $\sum_{s\ge0}p^{-s}U_{p,s}(x)^q$ converges whenever
$x^{2q}<p^{q+1}$. This strict inequality holds for every $p$ if
$x<a$, and for all the factors retained in $D_q$ if $x=a$.
Moreover, $c_s$ occurs only for $q\le q_0<1$, when
$\sum_s 5^{-s}c_s^q$ converges. Together with \eqref{eq:majoruniform}
these estimates prove the finiteness and positivity asserted in
\eqref{eq:constmoment}. For some $\eps>0$ the retained factors
$U_{p,s}(a+\eps)$ in the product defining $D_q$ still have a
bounded moment of order $q+\eps$. The same increase of the moment
order is admissible for $c_s$ itself.

For $q=1$, integration over the ordinate at each odd prime converts the
conditional Haar expectation into the planar one. At $2$ the factor
retained in $D_1$ is the probability $\frac{1}{2}$ of valuation zero.
Comparison of \eqref{eq:G} with the product in \Pref{prop:rectangle}
therefore gives $D_1=g^{(2)}(2)$.

\subsection{Moments below the transition}

We prove \Tref{thm:sharpmoment} and \Corref{cor:criticalm} together.
Writing $Q_m(d)=[z^d]\prod_{p\le P_0} U_{p,s_p}(z)$, put
\begin{equation}\label{eq:exactmodel}
 F_m=\frac{1}{u}\sum_{0\le d\le k} Q_m(d)
              \frac{v^{k-d}}{(k-d)!}\,g_m^{>}\left(\frac{k-d}{v}\right).
\end{equation}
We claim that
\[
 \frac{1}{H}\sum_{m\le H}\left|P_{j,m}(I)^q-F_m^q\right|
       =o\left(\frac{1}{H}\sum_{m\le H}F_m^q\right).
\]
In \eqref{eq:mixture}, $\log(x^2+m^2)=u+O(1)$ and
$\log\log(x^2+m^2)=v+O(1/u)$ uniformly on $I$. Since $k\le Rv$,
\eqref{eq:Gsmall} and Cauchy's inequalities show that replacing these
logarithms by $u,v$ changes each nonzero summand by a relative $o(1)$.
The second derivative term is also uniformly $o(1)$ relative to its
leading term. The bounds for $g_m^{>}$ in \isec{sec:mixture} give
$u^{-C_R}\ll F_m\ll u^{C_R}$, the lower bound following from $d=0$.
After division by $|I|$ the absolute error in \eqref{eq:mixture} is
$O_{A,R}(L^{B-A})$. Taking $A$ sufficiently large in terms of $q,B,R$
makes this $o(F_m)$ and the contribution from the $O_{A,R}(HL^{-A})$
exceptional lines negligible, since $P_{j,m}(I)\le1+|I|^{-1}$.
This proves the claim, which also controls sums over arbitrary subsets
of the ordinates with an error $o(\mathcal M_q)$. Likewise we may
discard all $m$ for which some $s_p>C'v$, $p\le P_0$, by taking $C'$
sufficiently large.

Suppose first that $t_0\to-\infty$. On dividing \eqref{eq:exactmodel}
by $v^k/(u k!)$ the factorial ratio becomes
$(k)_d/v^d\le r^d$, interpreted as zero for $d>k$. If $r\le a-\eta$
with $\eta>0$ fixed, the preceding moment bounds at $a-\eta/2$
allow us to truncate both $d$ and the valuations $s_p$, $p\le P_0$,
at fixed large constants. For bounded $d$ we have
$(k)_d/v^d=r^d+o(1)$ uniformly, including when $r\to0$.
For $d\le k$ the change in $g_m^{>}$ on replacing $(k-d)/v$ by $r$
is at most $dW_m/v$. Thus the normalized sum may be replaced in the
moment by $G_m^{[\varnothing]}(r)$, whose $q$th powers have mean
$B_q(r)+o(1)$ by the preceding estimates. This gives
\eqref{eq:sharpbelow} in this range.

It remains to treat $r\to a$ with $\delta'=a-r>0$ and
$\delta'\sqrt v\to\infty$. For $q\ge q_0$, \eqref{eq:twoexact} gives
\[
 \sum_{s\ge0}2^{-s}U_{2,s}(r)^q
 \asymp_q\sum_{s\ge0}\left(\frac{r^{2q}}{2^{q+1}}\right)^s
 \asymp_q\frac{1}{\delta'}.
\]
For $q\le q_0$ the corresponding moment at $5$ is of order
$(\delta')^{-q}$, by $5^d Q_{5,m}(d)\ll c_{s_5}$ for the upper bound
and the term $s_5=0$ for the lower bound. All remaining factors have
moments bounded above and away from zero uniformly. It follows that
\[
 B_q(r)\asymp_q(\delta')^{-\1_{q\ge q_0}-q\1_{q\le q_0}},
 \qquad B_q(r+\delta'/2)\ll_q B_q(r).
\]

For $x=r$ or $r+\delta'/2$ we also have
\[
 \frac{1}{H}\sum_{m\le H}G_m^{[\varnothing]}(x)^q\sim B_q(x).
\]
Indeed, in both means the terms with $s_2>C'v$ contribute a relative
$O(\exp(-c\delta' C'v))$ by the geometric sum above, or decay at a
fixed geometric rate when $q<q_0$. For odd $p\le P_0$ the tails
$s_p>C'v$ decay at a fixed geometric rate after accounting for the
factor $(\delta')^{-q}$ at $5$ when $q\le q_0$. For any fixed $D>P_0$
we may impose the same truncation at $P_0<p\le D$. The moduli in
inclusion-exclusion for $p\le D$ are then at most $\exp(O_D(v))$,
so the relative error in each joint frequency tends to zero uniformly.
By the divisor estimate following \eqref{eq:majoruniform}, omitting
the changes at $p>D$ contributes
$O_q(B_q(x)\sum_{p>D}p^{-2})$ to either mean. Letting $D$ tend to
infinity proves the asserted equivalence.

Choose $D'\to\infty$ with $D'=o(\delta'\sqrt v)$. For $d>D'/\delta'$
we have $r^d\le e^{-cD'}(r+\delta'/2)^d$. By positivity the tail of
the normalized sum in \eqref{eq:exactmodel} is bounded by
\[
 e^{-cD'} W_m \prod_{p\le P_0} U_{p,s_p}(r+\delta'/2).
\]
Its $q$th moment is $O_q(e^{-cqD'}B_q(r))$ by the divisor estimate
and the local bounds above. The same argument applies to the tail
of $G_m^{[\varnothing]}(r)$. For $d\le D'/\delta'=o(\sqrt v)$ we have
$(k)_d/v^d=(1+o(1))r^d$ and, by \eqref{eq:Gsmall},
\[
 g_m^{>}\left(\frac{k-d}{v}\right)=(1+o(1))g_m^{>}(r).
\]
Using $|x^q-y^q|\le|x-y|^q$ for $0<q<1$ and the triangle inequality
in $L^q$ for $q\ge1$, we obtain \eqref{eq:sharpbelow} throughout
the stated range.

\subsection{Decomposition according to the valuation at two}

Suppose henceforth that $t_0$ is bounded below. Write $m=2^s m'$ with
$m'$ odd. Uniformly for $s\le C'v$ the proportion of such ordinates is
$(1+o(1))2^{-s-1}$. Set
\[
 l_s=k-2s,\qquad y_s=\frac{l_s-av}{\sqrt{av}},\qquad
 L_s(e)=
 \begin{cases}
 (2/a^2)^d,&e=-2d,\ 0\le d\le s,\\
 a,&e=1,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Thus $\sum_e L_s(e)\to C_a$ as $s\to\infty$. For the odd primes put
\[
 R_m(d)=a^d[z^d]\prod_{3\le p\le P_0}U_{p,s_p}(z).
\]
Writing the valuation of the norm at $2$ as $2s+e$ and using
\eqref{eq:twoexact} in \eqref{eq:exactmodel}, we obtain the identity
\begin{equation}\label{eq:kernelQ}
 \frac{F_m}{V_a\left(\frac{a^2}{2}\right)^s}
   =\sum_{e,d}L_s(e)R_m(d)\Pi_{l_s-e-d}(av)\,
                g_m^{>}\left(\frac{l_s-e-d}{v}\right)=:K_m .
\end{equation}
As usual $\Pi_n(av)=e^{-av}(av)^n/n!$ for $n\ge0$.
We take $\Pi_n=0$ for $n<0$ and omit the corresponding evaluation of
$g_m^{>}$. Dividing the contribution of $v_2(m)=s$ to the mean of
$F_m^q$ by $V_a^q$ gives
\begin{equation}\label{eq:oddmean}
 (1+o(1))\frac{1}{2}\left(\frac{a^{2q}}{2^{q+1}}\right)^s
                   \E_{m'\ {\rm odd}} K_{2^s m'}^q ,
\end{equation}
where the average is over odd $m'\le H/2^s$. The ratio
$a^{2q}/2^{q+1}$ is one for $q\ge q_0$ and strictly less than one
for $0<q<q_0$.

\subsection{Moments of order greater than \texorpdfstring{$q_0$}{q0}}

Let $q>q_0$, so that $a<5$. We show that, uniformly for bounded
$y_s$ as $s\to\infty$,
\begin{equation}\label{eq:oddlimit1}
 \E_{m'\ {\rm odd}} K_{2^s m'}^q
   =(2\pi av)^{-\frac{q}{2}}\big(C_a^q D_q e^{-\frac{q y_s^2}{2}}+o(1)\big).
\end{equation}
For bounded $e,d$, Stirling's formula gives
\[
 \sqrt{2\pi av}\,\Pi_{l_s-e-d}(av)=e^{-\frac{y_s^2}{2}}+o(1).
\]
Since $(l_s-e-d)/v\to a$, we may replace $g_m^{>}$ by $g_m^{>}(a)$
in these terms with a mean error controlled by \eqref{eq:majoruniform}.

To justify summation over the shifts and over $s$, we use Stirling's
formula and the Poisson tail estimates in the form
\[
 \Pi_n(av)\ll_{a,J}v^{-\frac{1}{2}}
  \left(1+\frac{|n-av|}{\sqrt{av}}\right)^{-J}
 \qquad(J\ge1).
\]
At $n=l_s-e-d$ the last factor is
$\ll_{a,J}(1+|y_s|)^{-J}(1+|e|+d)^J$. The sum of
$L_s(e)(1+|e|)^J$ is bounded uniformly in $s$, and
\[
 \sum_{d\ge0}R_m(d)(1+d)^J
       \ll_{a,J,\eps}\prod_{3\le p\le P_0}U_{p,s_p}(a+\eps).
\]
Multiplied by $W_m$, the product on the right has a uniformly bounded
moment of order $q+\eps$ for sufficiently small $\eps>0$.
Using $a+\eps/2$ to absorb the polynomial weight leaves an
exponentially decreasing bound for the tail in $d$ in terms of the
product at $a+\eps$. The tail in $|e|$ decreases geometrically
since $a>\sqrt{2}$. We can therefore sum the local limit over both
shifts. The sum over $e$ gives $C_a$ in the limit, and the sum over
$d$ together with $g_m^{>}(a)$ gives $G_m^{[\{2\}]}(a)$. Taking the
$q$th moment over odd $m'$ proves \eqref{eq:oddlimit1}. Increasing
the initial exponent $J$ if necessary, we also obtain
\[
 \E_{m'\ {\rm odd}} K_{2^s m'}^q
       \ll_{q,J}v^{-\frac{q}{2}}(1+|y_s|)^{-J}
\]
for all $s\le C'v$.

The values of $y_s$ decrease from $t_0$ in steps of $2/\sqrt{av}$,
and the lower endpoint tends to $-\infty$ for $C'>R+1$. In
\eqref{eq:oddmean} the contribution of any bounded range of $s$ is
$O(v^{-\frac{q}{2}})$. We may thus apply \eqref{eq:oddlimit1} on a fixed
bounded interval of $y_s$ and then let that interval increase to
$\R$, by the last bound. The resulting Riemann sum gives
\[
 \frac{\mathcal M_q}{V_a^q}
 \sim \frac{C_a^q D_q}{4}(2\pi av)^{-\frac{q}{2}}\sqrt{av}
            \int_{-\infty}^{t_0}e^{-\frac{q y^2}{2}}\dd y .
\]
This proves the first case of \eqref{eq:sharpabove}, including
$t_0\to+\infty$. Inserting a bounded continuous function of $y_s$
into the sum and dividing by the moment proves the first assertion
of \Corref{cor:criticalm}.

In particular, at $q=1$ the density $\frac{1}{2}$ of odd integers and
the factor $\frac{1}{2}$ from the spacing of $2s$ cancel $C_2=4$.
The latter constant includes the contribution of the valuation $2s+1$
in \eqref{eq:twoexact}. Together with $D_1=g^{(2)}(2)$ this recovers
the planar normalization.

\subsection{The critical order}\label{sec:critorder}

For $q=q_0$ we have $a=5$. We separate the factor at $5$ in
\eqref{eq:kernelQ}. With $S=s_5$ and $l$ the index remaining after
the other shifts, its contribution is
\[
 T_m(l)=\sum_{d=0}^l5^d Q_{5,m}(d)\,
             \Pi_{l-d}(5v)\,g_m^{>}\left(\frac{l-d}{v}\right).
\]
For $0\le l\le k$ the replacement of $5^d Q_{5,m}(d)$ by $c_S$
affects at most $2S+1$ terms. Its error is
$O((1+S)c_S W_m v^{-\frac{1}{2}})$ by the maximal Poisson mass. If
$Z$ has the Poisson law of mean $5v$, then
$\E|Z-5v|\le\sqrt{5v}$. The derivative bound in
\eqref{eq:majoruniform} therefore yields
\[
 T_m(l)=c_S g_m^{>}(5)\Prb(Z\le l)
          +O\left(\frac{(1+S)c_S W_m}{\sqrt v}\right).
\]
For bounded $S$ the Poisson central limit theorem and continuity of
$\Phi_0$ give
\[
 T_m(l)=c_S g_m^{>}(5)\Phi_0\left(\frac{l-5v}{\sqrt{5v}}\right)
                +o(1)W_m
\]
uniformly for $l\le k$, including $l<0$ where the sum is empty.

For arbitrary $S$ we have $T_m(l)\ll c_S W_m\Prb(Z\le l)$.
We may consequently truncate $S$ before taking the limit, since
$c_S$ has a finite moment of order greater than $q$. The other odd
primes and the shift $e$ admit the exponential tail estimates used
above, now with the factor at $5$ omitted. For bounded shifts,
replacing the argument of $\Phi_0$ by $y_s$ changes its value by
$O(v^{-\frac{1}{2}})$ uniformly in $y_s$. Summing over the shifts and taking
the mean over odd $m'$ gives, as $s\to\infty$,
\begin{equation}\label{eq:oddlimit2}
 \E_{m'\ {\rm odd}}K_{2^s m'}^q
           =C_5^q D_q\Phi_0(y_s)^q+o(1)
\end{equation}
uniformly in $y_s$, where $C_5$ is $C_a$ at $a=5$. Moreover, for all
$s\le C'v$ and every fixed $J\ge1$,
\[
 \E_{m'\ {\rm odd}}K_{2^s m'}^q
     \ll_{q,J}\big(1+(-y_s)_+\big)^{-J}.
\]
Indeed, the Poisson left tail is bounded by any fixed negative power
of $1+(5v-l)_+/\sqrt{5v}$, and the shifts are summed with polynomial
weights as in the proof of \eqref{eq:oddlimit1}.

If $t_0$ is bounded, summing \eqref{eq:oddlimit2} in
\eqref{eq:oddmean} with mesh $2/\sqrt{5v}$ gives
\[
 \frac{\mathcal M_q}{V_5^q}
 \sim \frac{C_5^q D_q}{4}\sqrt{5v}
             \int_{-\infty}^{t_0}\Phi_0(x)^q\dd x .
\]
As before, a bounded set of $s$ contributes $O(1)$ to this sum.
For $t_0\to t\in\R$, inserting a bounded continuous test function
gives the limiting density in \Corref{cor:criticalm}.

If $t_0\to+\infty$, the terms with $y_s<0$ contribute $O(\sqrt v)$
and the total error for $y_s\ge0$ is $o(t_0\sqrt v)$, by uniformity
in \eqref{eq:oddlimit2}. Since
$\int_{-\infty}^{t_0}\Phi_0(x)^q\dd x=t_0+O_q(1)$, the same
asymptotic holds, proving the second case of \eqref{eq:sharpabove}.
More precisely, choose $w\to\infty$ with $w=o(t_0)$. Throughout
\[
 w\sqrt{5v}\le2s\le k-5v-w\sqrt{5v}
\]
both $s$ and $y_s$ tend uniformly to infinity. Each term of
\eqref{eq:oddmean} is thus $\frac{1}{2}C_5^qD_q+o(1)$ there.
The omitted end intervals contain $o(k-5v)$ indices of bounded
contribution. Summing over any subinterval of $[0,1]$ for
$2s/(k-5v)$ proves \eqref{eq:unif}.

\subsection{Moments of order less than \texorpdfstring{$q_0$}{q0}}

For $0<q<q_0$ we still have $a=5$, but the geometric factor in
\eqref{eq:oddmean} now permits an initial restriction to bounded $s$.
Set
\[
 D_q'=\E\big((c_{S_5}G_{\mathbf S}^{[\{2,5\}]}(5))^q\big).
\]
For fixed $s$ the argument giving \eqref{eq:oddlimit2} applies with
$D_q'$ in place of $D_q$ and with the finite sum
\[
 \sum_e L_s(e)=\left(\frac{2}{25}\right)^sU_{2,s}(5)
\]
in place of $C_5$. Also $\Phi_0(y_s)=\Phi_0(t_0)+o(1)$.
By the uniform bound for the odd mean, summation in
\eqref{eq:oddmean} gives
\[
 \frac{\mathcal M_q}{V_5^q}
 \sim D_q'\Phi_0(t_0)^q\,\frac{1}{2}
               \sum_{s\ge0}2^{-s}U_{2,s}(5)^q
 =D_q\Phi_0(t_0)^q.
\]
This proves the last case of \eqref{eq:sharpabove}. Taking the ratio
of the summand at $s$ to the full sum gives the final assertion of
\Corref{cor:criticalm}.\qed

\begin{proof}[Proof of \Tref{thm:momintro}]
By \Corref{cor:complete} we may use the coefficient estimates
throughout $N^{\frac{997}{3000}}\le H\le N$.
With $v_*=v$, \Corref{cor:allmom} gives \eqref{eq:introMq}.
For $r\to r_0>5$ and $q\ne q_0$, the two constant limits follow
from concentration in \Corref{cor:allmom}, since $\kappa_q<5$
for $q>q_0$. At $q=q_0$, \Corref{cor:criticalm} gives
\eqref{eq:introUnif} as soon as $t_0\to+\infty$. Multiplication
by $(k-5v)/v\to r_0-5$ gives the stated uniform law.
\end{proof}

\subsection{The distribution of prime densities}

For each $m$ choose an interval $I_m\subset[N,2N]$ of length at least
$NL^{-B}$. With $m$ uniform on the integers in $[1,H]$, put
$Y_m=2L\,\pi_m(I_m)/|I_m|$. At $j=1$ we have $r=0$ and
$G_m^{[\varnothing]}(0)=\Sf(m)$. Since the reduction to
\eqref{eq:exactmodel} is uniform in the choice of the intervals,
\eqref{eq:sharpbelow} gives the limit of every fixed positive moment
of $Y_m$.

\begin{cor}\label{cor:lawprime}
For $N^{\frac{997}{3000}}\le H\le N$,
$Y_m$ converges in distribution to
\begin{equation}\label{eq:randomS}
 \mathscr S=\prod_{p>2}
       \left(1-\frac{\chi_{-4}(p)}{p-1}\1_{S_p=0}\right).
\end{equation}
The law of $\mathscr S$ has no atoms and assigns positive probability
to every nonempty open interval in $(0,\infty)$. Its mean and
relative standard deviation are given by
\begin{equation}\label{eq:cv}
 \E\mathscr S=\frac{4}{\pi},\qquad
 \frac{\sqrt{\operatorname{Var}(\mathscr S)}}{\E\mathscr S}
  =\left(\prod_{p>2}
     \left(1+\frac{1}{(p-1)(p-\chi_{-4}(p))^2}\right)-1\right)^{\frac{1}{2}}.
\end{equation}
\end{cor}

\begin{proof}
The local root counts give $\Sf(m)$ upon replacing $S_p$ by $v_p(m)$
in \eqref{eq:randomS}. After division by $\Sf(1)$, only primes dividing
$m$ contribute to the logarithm of the ratio. Each increment is
$O(1/p)$ and occurs with frequency at most $1/p$. Thus the mean
absolute contribution from $p>D$ is $O(\sum_{p>D}p^{-2})$ in both
the arithmetic and the random model. Inclusion-exclusion at the
remaining primes proves convergence in distribution of $\Sf(m)$ to
$\mathscr S$. The product bounds above give convergence of all fixed
positive moments. Since $\log(x^2+m^2)=2L+O(1)$, \eqref{eq:prime}
and the bounded first moment of $\Sf(m)$ imply
$\E|Y_m-\Sf(m)|=o(1)$, proving the asserted convergence for $Y_m$.

The factor at $p>2$ has mean $1-\chi_{-4}(p)/p$ and variance
$1/(p^2(p-1))$. Its second moment divided by the square of its mean
is therefore
\[
 1+\frac{1}{(p-1)(p-\chi_{-4}(p))^2}.
\]
The product of these ratios converges absolutely to a number greater
than one since each correction is positive and $O(p^{-3})$.
Independence and $L(1,\chi_{-4})=\pi/4$ give \eqref{eq:cv}.

To exclude atoms, realize each $\1_{S_p>0}$ as the product of a
Bernoulli variable of parameter $2/p$ and a fair coin, with all these
variables independent. Condition on the Bernoulli variables for
$p\le D$ and on all variables for $p>D$. If $n$ Bernoulli variables
up to $D$ equal one, $\log\mathscr S$ is a constant plus a sum of
$n$ independent fair coins with nonzero coefficients. Reversing the
coins with negative coefficients makes all coefficients positive.
The subsets yielding any prescribed sum then form an antichain, so
the conditional probability of a single value is at most
$2^{-n}\binom{n}{\lfloor n/2\rfloor}$. Since $\sum_{p>2}2/p$ diverges,
$n\to\infty$ almost surely as $D\to\infty$. Averaging the bound proves
that the law is atomless.

Finally, the logarithmic increments at split and inert primes have
opposite signs. In each class their absolute values tend to zero and
have divergent sum. Finite subsums can consequently approximate any
real number. The corresponding finite choices have positive
probability, and the independent tail can be made arbitrarily small
with positive probability by the preceding mean bound. Thus
$\log\mathscr S$ has support $\R$, as required.
\end{proof}

\section{Mean values of the prime and semiprime densities}\label{sec:localmeans}

In the asymptotic formula \eqref{eq:semiprime} the same factor
$\Sf(m)$ multiplies both $\log\log(x^2+m^2)$ and $B_m$. Thus on
averaging over $m$ we are led to consider the mean of $B_m$ with
weight $\Sf(m)$. We shall see that this mean is strictly smaller
than the ordinary mean of $B_m$, and that the difference is
accounted for entirely by the primes $p\equiv1\bmod4$.

\subsection{A joint mean value}
Put $\chi=\chi_{-4}$ and write
\[
 a_p=\left(1-\frac{\chi(p)}{p-1}\right)^{-1},
 \qquad b_p=b_p(1),
\]
where $b_p(m)$ is defined in \isec{sec:semi}. In particular
$a_2=b_2=1$. The number of roots of $n^2+m^2$ modulo $p$ is
$1+\chi(p)$ for $p\nmid m$ and one for $p\mid m$. It follows from
the definition of $\Sf(m)$ and \eqref{eq:Bm} that
\[
 \Sf(m)=\Sf(1)\prod_{p\mid m}a_p,\qquad
 B_m=B_1-\sum_{p\mid m}b_p.
\]
Since $b_p=\frac{1+\chi(p)}{p}+O(p^{-2})$, we may separate the
terms of order $\frac{1}{p}$ in \eqref{eq:Bm} to obtain
\begin{equation}\label{eq:Blocal}
 B_1=\gamma+\log L(1,\chi)
 +\sum_p\left(b_p+\log\left(1-\frac{1}{p}\right)
                 +\log\left(1-\frac{\chi(p)}{p}\right)\right).
\end{equation}
The series on the right converges absolutely. Here we have used
the prime number theorem in arithmetic progressions modulo four
to evaluate the Euler product for $L(1,\chi)$ in increasing order
of the primes. The same argument applied to
$\log\Sf(1)=-\sum_p\log a_p$ gives $0<\Sf(1)<\infty$.

For a positive integer $H$ put
$\langle F\rangle_H=\frac{1}{H}\sum_{1\le m\le H}F(m)$.
We define complex powers of positive real numbers by means of
the real logarithm.

\begin{prop}\label{prop:localjoint}
Let $K$ be a compact subset of $\C^2$ and let $0<\eps<1$.
Uniformly for $(s,z)\in K$, we have
\begin{equation}\label{eq:localjoint}
 \left\langle\Sf(m)^s e^{z(B_m-B_1)}\right\rangle_H
 =\Sf(1)^s\prod_p\left(1+\frac{a_p^s e^{-zb_p}-1}{p}\right)
     +O_{K,\eps}(H^{-1+\eps}).
\end{equation}
The product converges absolutely and locally uniformly. The
formula holds after any fixed number of differentiations in $s$
and $z$, with the implied constant depending also on their orders.
\end{prop}

\begin{proof}
Let $f$ be the multiplicative function supported on squarefree
integers given by $f(p)=a_p^s e^{-zb_p}-1$. As
$|\log a_p|+b_p\ll p^{-1}$, we have $|f(p)|\le C_Kp^{-1}$ and hence
\[
 \sum_{d\ge1}\frac{|f(d)|}{d^\eps}
 \le\prod_p\left(1+\frac{C_K}{p^{1+\eps}}\right)\ll_{K,\eps}1.
\]
Expanding $\prod_{p\mid m}(1+f(p))$ and summing first over
multiples of $d$, we obtain
\[
 \left\langle\Sf(m)^s e^{z(B_m-B_1)}\right\rangle_H
 =\Sf(1)^s\sum_{d\le H}f(d)\frac{\lfloor H/d\rfloor}{H}.
\]
The last sum differs from $\sum_{d\ge1}\frac{f(d)}{d}$ by at most
\[
 \frac{1}{H}\sum_{d\le H}|f(d)|+\sum_{d>H}\frac{|f(d)|}{d}
 \le H^{-1+\eps}\sum_{d\ge1}\frac{|f(d)|}{d^\eps}.
\]
Factoring the series gives \eqref{eq:localjoint}. The assertion
on derivatives follows from Cauchy's integral formula applied on
a compact neighbourhood of $K$.
\end{proof}

\subsection{The mean of \texorpdfstring{$B_m$}{Bm} with weight
\texorpdfstring{$\Sf(m)$}{S(m)}}
At $(s,z)=(1,0)$ the factor at $p$ in \eqref{eq:localjoint},
including the contribution from $\Sf(1)$, is
\[
 a_p^{-1}\left(1+\frac{a_p-1}{p}\right)=1-\frac{\chi(p)}{p}.
\]
Consequently
\[
 \langle\Sf(m)\rangle_H
 =\frac{1}{L(1,\chi)}+O_\eps(H^{-1+\eps})
 =\frac{4}{\pi}+O_\eps(H^{-1+\eps}).
\]
To determine the effect of the weight on divisibility by a fixed
prime $p$, write $m=pj$ and expand the factors at primes other
than $p$ as in the proof of \Pref{prop:localjoint}. The sum over
$j\le\frac{H}{p}$ then replaces $1+\frac{a_p-1}{p}$ by
$\frac{a_p}{p}$ in the product. Hence
\[
 \lim_{H\to\infty}
 \frac{\langle\Sf(m)\1_{p\mid m}\rangle_H}{\langle\Sf(m)\rangle_H}
 =\frac{a_p}{p+a_p-1}=\frac{1}{p-\chi(p)}.
\]
In particular the weight increases the frequency of divisibility
by a split prime from $\frac{1}{p}$ to $\frac{1}{p-1}$.

Differentiating \eqref{eq:localjoint} with respect to $z$ at
$(0,0)$ and $(1,0)$ gives, respectively,
\begin{align}
 \lim_{H\to\infty}\langle B_m\rangle_H
 &=B_1-\sum_p\frac{b_p}{p},\notag\\
 B_{\rm av}:=\lim_{H\to\infty}
 \frac{\langle\Sf(m)B_m\rangle_H}{\langle\Sf(m)\rangle_H}
 &=B_1-\sum_p\frac{b_p}{p-\chi(p)}.\label{eq:Bweighted}
\end{align}
Both series converge absolutely. Since $b_p=0$ at inert primes
and $\chi(2)=0$, only split primes contribute to the difference.
For each such prime
\[
 b_p\left(\frac{1}{p-1}-\frac{1}{p}\right)
 =\frac{2}{p^2(p-2)}.
\]
Multiplication by the limiting mean of $\Sf(m)$ now gives
\begin{equation}\label{eq:localcov}
 \lim_{H\to\infty}
 \big(\langle\Sf(m)B_m\rangle_H
 -\langle\Sf(m)\rangle_H\langle B_m\rangle_H\big)
 =-\frac{8}{\pi}\sum_{p\equiv1\ (4)}\frac{1}{p^2(p-2)}<0.
\end{equation}

We may also compute the local coefficients of $B_{\rm av}$ by
averaging both coordinates over $\Z_p$. In fact, for independent
Haar distributed $x,y\in\Z_p$, we have
\[
 \frac{\Prb(v_p(x^2+y^2)=1)}{\Prb(v_p(x^2+y^2)=0)}
 =\frac{1+\chi(p)}{p}
 =b_p\left(1-\frac{1}{p-\chi(p)}\right).
\]
At a split prime the two linear factors of $x^2+y^2$ have
independent geometric valuations, whereas the valuation at an
inert prime is even. At $2$ the valuation is one if both coordinates
are odd and zero if they have opposite parities. Substitution in
\eqref{eq:Blocal} and \eqref{eq:Bweighted} yields
\[
 B_{\rm av}=\gamma+\log L(1,\chi)
 +\sum_p\left(\frac{1+\chi(p)}{p}
    +\log\left(1-\frac{1}{p}\right)
    +\log\left(1-\frac{\chi(p)}{p}\right)\right).
\]
All the identities for the local constants above are unconditional.

\subsection{Consequences for the counting functions}\label{sec:localcounts}
Fix $B>0$ and choose an interval $I_m\subset[N,2N]$ of length at
least $NL^{-B}$ for each $m\le H$. For $m\le N$ we have
\[
 |B_m|\ll 1+\sum_{\substack{p\mid m\\p\le L}}\frac{1}{p}
          +\frac{1}{L}\sum_{\substack{p\mid m\\p>L}}1
 \ll 1+\log\log L
\]
by Mertens' theorem and the bound $\frac{L}{\log L}$ for the
number of prime divisors of $m$ exceeding $L$.

For $N^{\frac{997}{3000}}\le H\le N$ put
$Y_m=\frac{2L}{|I_m|}\pi_m(I_m)$ as in \Corref{cor:lawprime}.
Since $\log(x^2+m^2)=2L+O(1)$ uniformly on $I_m$, taking $A>B+2$
in \eqref{eq:prime} gives
\[
 \langle|Y_m-\Sf(m)|\rangle_H
 \ll_A L^{B+1-A}+L^{-1}\langle\Sf(m)\rangle_H
 \ll_A L^{-1}.
\]
It follows that the change in the covariance in \eqref{eq:localcov}
on replacing $\Sf(m)$ by $Y_m$ is
$O_A\big(L^{-1}(1+\log\log L)\big)$. Thus whenever $H$ tends to
infinity in the range of \eqref{eq:prime},
\[
 \lim_{N\to\infty}
 \big(\langle Y_m B_m\rangle_H
 -\langle Y_m\rangle_H\langle B_m\rangle_H\big)
 =-\frac{8}{\pi}\sum_{p\equiv1\ (4)}\frac{1}{p^2(p-2)}.
\]

Finally, in the same range of $H$, \Corref{cor:semi} gives
\begin{equation}\label{eq:semimean}
 \frac{1}{H}\sum_{m\le H}\frac{2L}{|I_m|}C_{2,m}(I_m)
 =\frac{4}{\pi}\big(\log(2L)+B_{\rm av}\big)+o(1).
\end{equation}
Indeed, for $A>B+1$ the error in \eqref{eq:semiprime} contributes
$O_A(L^{B+1-A})$ after normalization. For each fixed $\nu\ge1$,
\eqref{eq:Cm} gives
\[
 C_{\nu,m}=C_{\nu,1}-\sum_{p\mid m}b_p(\log p)^\nu
 \ll_\nu 1+(\log L)^\nu.
\]
For $p\le L$ this follows by partial summation using
$b_p\ll p^{-1}$ and Mertens' theorem. For $p>L$ we use the
decrease of $\frac{(\log x)^\nu}{x}$ for $x>e^\nu$, together
with the preceding bound for the number of such primes dividing
$m$. Since $u=2L+O(1)$ and $v=\log(2L)+O(L^{-1})$ uniformly on
$I_m$, the normalized integrals in \eqref{eq:semiprime} have mean
\[
 \log(2L)\langle\Sf(m)\rangle_H+\langle\Sf(m)B_m\rangle_H
 +O_A\left(\frac{\log L}{L}\langle\Sf(m)\rangle_H\right).
\]
Applying \eqref{eq:localjoint} and its first $z$-derivative at
$(1,0)$ proves \eqref{eq:semimean}, since $H$ is at least a fixed
positive power of $N$ in each of the ranges under consideration.

\label{last}
\end{document}